\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{array}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={How many renormalization levels determine the Feigenbaum fixed point}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\V}{\mathcal V}
\newcommand{\Ps}{\Psi}

\title[How many renormalization levels determine the Feigenbaum fixed point]{How many renormalization levels determine\\ the Feigenbaum fixed point}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 20, 2026}

\begin{document}
\begin{abstract}
Let \(g_*\) be the period-doubling fixed point with a quadratic critical point.
Its inverse near the critical value continues to a slit plane and has square-root
singularities at the points \(q_*^{-i}\), where \(q_*\) is the spatial scale.
Take a real profile near \(g_*\) whose inverse has the same continuation up to radius
\(c|q|^{-N}\) and singularities at \(N\) levels, up to small fixed relative windows.
We prove that the profile, the spatial scale and Feigenbaum's constant \(\delta\) are then
determined up to \(\exp(-\Theta(F(N)))\).
Here \(F(N)=N\) if the defect of the fixed-point equation is bounded on a fixed domain,
\(F(N)=N(1+\log(R/R_0))\) if it is bounded on a disk of radius \(R\ge2R_0\),
and \(F(N)=N\log N\) for a fixed finite-order entire envelope.
Only the number \(M\) of observed levels matters.
The full rate holds exactly when \(\liminf M/N>0\), even if the last gap is infinite.
The same laws hold at exact positions for every fixed even critical order and every periodic point
of the renormalization horseshoe, but no absolute law is common to all of them.
Without a size bound on the defect a ball of scale pairs stays undetermined for every \(N\).
For defects with a prescribed finite set of Taylor powers, six powers are necessary and sufficient
at three levels, the defect is forced to vanish once \(N\ge Cb\) for \(b\) powers, and the least number of powers
that can give an open set of scale pairs lies between \(\max\{7,cN\}\) and \(2N\) for \(N\ge4\).
At four levels seven-power supports whose first four gaps exceed a multiple of the logarithm of the largest power are excluded, and at most \(O(H^5(1+\log H)^{56})\) of the seven-subsets of \(\{1,\ldots,H\}\) can give an open set.
The proof uses Lanford's computer-assisted enclosure of the fixed point and finite certified computations derived from it.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{se:intro}

\subsection{The problem and the results}\label{su:results}

Let \(g_*\) be the real analytic solution of the Cvitanovi\'c--Feigenbaum equation
\begin{equation}\label{eq:feig}
 g(0)=1,\qquad -1<q=g(1)<0,\qquad g(g(qx))=qg(x),
\end{equation}
with a quadratic critical point at zero.
Write \(g_*(x)=f_*(x^2)\), \(q_*=g_*(1)=-a_*\) and \(Q_*=q_*^2\).
In the variable \(t=x^2\) the equation reads \(f(S(t))=qf(t)\) with \(S(t)=f(Qt)^2\).
The derivative of renormalization at \(g_*\) has one expanding eigenvalue \(\delta_*=4.669\ldots\)
Thus the fixed point carries two scales, the spatial scale \(a_*\) and the eigenvalue \(\delta_*\).

The germ \(h_*=f_*^{-1}\) with \(h_*(1)=0\) extends to a slit plane.
The slit plane is
\(\Pi_*=\C\setminus((-\infty,q_*^{-1}]\cup[Q_*^{-1},\infty))\).
Moreover \(h_*\) has a square-root singularity at each real point \(q_*^{-i}\) with \(i\ge1\).
These points are the levels of the renormalization tower seen from the critical value.
We ask how much of the fixed point is determined if a profile \(f\) near \(f_*\) has an
inverse with the same kind of singularities at \(N\) levels.

Fix a thin closed stadium \(J\) about \([0,1]\) and the sup norm on \(J\).
Take real profiles \(f\) holomorphic inside \(J\), continuous on \(J\), with \(f(0)=1\).
Write \(q=f(1)=-a\) and \(Q=q^2\), and define
\begin{equation}\label{eq:defect}
 S(t)=f(Qt)^2,\qquad E=f\circ S-qf.
\end{equation}
The function \(E\) is the defect of the fixed-point equation.
Let \(\delta\) be the simple eigenvalue of
\(T_fv(t)=v(Qt)/Q+v(S(t))/S'(t)\)
that continues the expanding eigenvalue of \(T_{f_*}\).
Section~\ref{se:profiles} explains this operator.

\begin{definition}\label{de:adm}
Fix \(1<c<1/a_*\) and \(\omega\ge0\).
Let \(\mathcal I\subset\{1,\ldots,N\}\) be a set of levels.
A profile \(f\) is \emph{admissible} for \(\mathcal I\) if the germ \(h=f^{-1}\) with \(h(1)=0\)
has one holomorphic continuation to \(\{\Im z>0,\ |z|<ca^{-N}\}\)
and, for every \(i\in\mathcal I\), there is a real \(y_i\) with \(|q^iy_i-1|\le\omega\)
through which this continuation does not extend holomorphically.
The marks are \emph{exact} if \(\omega=0\).
A \emph{prefix} is the set \(\mathcal I=\{1,\ldots,N\}\).
\end{definition}

The continuation of the germ \(h=f^{-1}\) in Definition~\ref{de:adm} is called the \emph{upper inverse} of \(f\).
The same name is used for a holomorphic continuation of this germ to a larger part of the upper half-plane.

All positions are measured with the scale \(q\) of the tested profile.
The windows are relative.
Admissibility asks for no common radius of the continuation of a singular germ.

A bound on the defect is needed.
We use three priors, each on the holomorphic continuation of the same defect.
\begin{enumerate}
\item[(B)] A fixed bounded connected open set \(O\supset\overline{\V_*}\) and \(\|E\|_O\le A\).
Here \(\V_*=h_*(\Pi_*)\).
\item[(D)] \(\|E\|_{\mathbb D_R}\le A\), where \(\mathbb D_s=\{|t|<s\}\) and \(R\ge2R_0\).
Put \(s=1+\log(R/R_0)\).
\item[(E)] \(E\) is entire and \(|E(t)|\le A\exp(\tau|t|^p)\).
\end{enumerate}
In (D) and (E) fix \(1<r<R_0\) with \(\overline{\V_*}\cup J\Subset\mathbb D_r\).
The numbers \(A,\tau,p>0\) are fixed.
Let \(K\Subset O\) or \(K\Subset\mathbb D_r\) be a fixed compact set containing \(J\) in its interior.

For a prior, let \(I\) be the supremum of the radii of Euclidean balls about \((a_*,\delta_*)\)
that lie in the set of pairs \((a,\delta)\) attained by admissible profiles in a fixed neighborhood of \(f_*\).
We call \(I\) the \emph{centered inradius}.
Let \(H\) be the supremum of \(\|f-f_*\|_J\) over these profiles.
Let \(U\) be the supremum of
\(\|f-f_*\|_J+|a-a_*|+|\delta-\delta_*|+\|E\|_K\).
Since \(a=-f(1)\), we have \(I\le H\le U\).
The number \(I\) measures what the data cannot exclude.
The number \(U\) measures what they force.

\begin{theorem}\label{th:laws}
Choose a sufficiently small fixed neighborhood of \(f_*\) and a sufficiently small \(\omega_0>0\).
Take any one of the priors (B), (D), (E) and put
\(F(m)=m\) for (B), \(F(m)=ms\) for (D), and \(F(m)=m\log(2+m)\) for (E).
There are constants \(C,\eta>0\), independent of \(N\), \(\omega\le\omega_0\) and \(R\), such that
for all large \(N\) and the prefix
\begin{equation}\label{eq:sandwich}
 e^{-CF(N)}\le I\le H\le U\le Ce^{-\eta F(N)}.
\end{equation}
The lower bound holds for exact marks and polynomial defects of degree \(O(N)\).
It holds for every \(R\ge2R_0\).
The upper bound holds for real windows \(0\le\omega\le\omega_0\) and for every \(R\ge2R_0\).
\end{theorem}

Thus \(N\) levels determine both Feigenbaum scales, and the fixed point itself on \(J\),
to accuracy \(e^{-\Theta(N)}\) if the defect is bounded on a fixed domain.
The exponent is the same as for exact positions.
In particular the least prefix length that guarantees worst error \(\epsilon\) has order
\(\log(1/\epsilon)\) in case (B) and \(\log(1/\epsilon)/\log\log(1/\epsilon)\) in case (E).
The comparison is in the exponent.
It does not assert a common exponential base or a common leading constant.

The next theorem says that only the number of observed levels matters.

\begin{theorem}\label{th:masks}
Let \(\mathcal I\subset\{1,\ldots,N\}\) be any set of \(M\) levels.
Under the hypotheses of Theorem~\ref{th:laws} the upper bound
\(U\le Ce^{-\eta F(M)}\) holds for large \(M\), and the lower bound
\(I\ge e^{-CF(M)}\) holds with exact marks and defects of degree \(O(1+M)\).
For bounded \(M\) the lower bound holds with \(M+1\) in place of \(M\).
The witnesses can have one upper inverse on the whole upper half-plane, and the gaps may be
arbitrarily large, including an infinite last gap.
Consequently the prefix rate in \eqref{eq:sandwich} holds for \(\mathcal I\) exactly when
\(\liminf M/N>0\).
For the priors (B) and (E) the data force convergence to \((a_*,\delta_*)\) exactly when \(M\to\infty\).
\end{theorem}

At exact positions the laws are not special to the quadratic case or to doubling.

\begin{theorem}\label{th:universal}
Fix an even integer \(d\ge2\) and a real periodic point of the unimodal renormalization horseshoe.
Observe at the exact positions \(q^{-i}\) of the full return of that periodic point.
Then the three prefix laws \eqref{eq:sandwich} hold with constants that depend on \(d\) and on the return.
For period doubling of every even order they hold for arbitrary masks as in Theorem~\ref{th:masks}.
There is no positive lower bound for the centered inradius that is uniform over all stationary
quadratic types, at any fixed \(N\).
The infimum is also zero over periodic orbits of unbounded least period on a fixed two-symbol horseshoe.
\end{theorem}

Theorem~\ref{th:universal} is stated precisely in Section~\ref{se:universal}.
The size bound on the defect cannot be dropped.

\begin{theorem}\label{th:ambiguity}
In every sufficiently small fixed neighborhood of \(f_*\) there is \(\rho_0>0\) with the following property.
For every \(N\) and every pair \((a,\delta)\) with \(|(a,\delta)-(a_*,\delta_*)|\le\rho_0\)
there is a real polynomial profile with these scales, with exact marks at all levels \(1,\ldots,N\)
and with one upper inverse on \(\{\Im z>0,\ |z|<ca^{-N}\}\).
Its defect is a polynomial, hence entire.
\end{theorem}

So the inradius \(I\) is bounded below by \(\rho_0\) for the exact prefix when no common size bound is imposed.
The proof uses a quasiconformal change of variable and Runge approximation.

Finally we ask how many Taylor powers of the defect are needed.
This is the sparse analogue of asking how many parameters the data determine, since a defect with \(b\) prescribed powers has \(b\) real parameters and the first \(N\ge2\) levels impose \(2N-2\) real conditions.
It is also where the arithmetic of the physical angles first enters, because whether a few monomials can be real or proportional at the critical points of the direct branches depends on the arguments of these points.
A \emph{literal support} is a finite set \(A\) of positive integers.
A profile has support \(A\) if its defect is a real polynomial with exponents in \(A\).
Say that \(A\) has \emph{local scale interior} at \(N\) levels if, for every sufficiently small neighborhood of \(f_*\),
the pairs \((a,\delta)\) attained by profiles with exact prefix marks \(1,\ldots,N\) and support \(A\)
have nonempty interior in the plane.
Let \(b_{\min}(N)\) be the least \(|A|\) with this property.

\begin{theorem}\label{th:bmin}
The values \(b_{\min}(1)=3\), \(b_{\min}(2)=4\) and \(b_{\min}(3)=6\) hold.
For \(N\ge4\) there is \(c>0\) with
\[
 \max\{7,cN\}\le b_{\min}(N)\le2N .
\]
In particular six powers are necessary and sufficient at three levels, and six powers are never enough at four levels.
Moreover there is \(C\) with the following property.
If \(N\ge Cb\) and the defect is bounded by a fixed constant on a fixed domain, then every profile with exact prefix marks
and a support of \(b\) powers has \(E=0\).
\end{theorem}

The value of \(b_{\min}(N)\) for \(N\ge4\) is not determined here.
Sections~\ref{se:supports} to~\ref{se:general} prove Theorem~\ref{th:bmin}, an exact criterion for an individual support, and several
exclusions of supports with fewer than \(2N\) powers.
Section~\ref{se:seven} proves partial results on the remaining question at four levels.
Seven powers do not suffice if they are aligned at the third site, if six of them are aligned at both nonreal sites (the first two cases occur only if the corresponding physical angles are rational multiples of \(\pi\)), or if the first four gaps exceed \(C\log(2e_7)\).
At most \(O(H^5(1+\log H)^{56})\) seven-subsets of \(\{1,\ldots,H\}\) succeed.
What is settled and what is open for \(N\ge4\) is stated in full at the start of Section~\ref{se:general}, and the open problem is restated in Section~\ref{se:open}.

\subsection{Earlier work}\label{su:history}

Feigenbaum \cite{F78,F79} and, independently, Coullet and Tresser \cite{CT} conjectured universality
for period doubling.
Lanford \cite{Lanford} gave a computer-assisted proof of the existence and hyperbolicity of the fixed point.
Campanino and Epstein \cite{CampaninoEpstein} proved existence of an even real-analytic solution. We use Lanford's \cite{Lanford} numerical enclosure.
Epstein and Lascoux \cite{EpsteinLascoux} and Epstein \cite{Epstein} studied its analyticity and its inverse.
Eckmann and Epstein \cite{EckmannEpstein} bounded the unstable eigenvalue.
Sullivan \cite{Sullivan} and McMullen \cite{McMullen} proved the convergence of renormalization for real
quadratic-like germs of bounded type.
Lyubich \cite{Lyubich} proved hyperbolicity of renormalization with a one-dimensional unstable direction and universality.
Smania \cite{Smania} gave another proof of hyperbolicity.
Avila and Lyubich \cite{AL11} treated all fixed even degrees and proved exponential contraction along hybrid classes.
Gorbovickis and Yampolsky \cite{GY} and Levin and \'Swi\k{a}tek \cite{LS} studied non-integer and infinite critical orders.

The description of the inverse is due to Epstein (see Buff \cite[Theorems 3 and 4]{Buff}, and Epstein and Lascoux \cite{EpsteinLascoux}).
It shows that the inverse of the fixed point extends injectively to the finite closed upper side of the slit plane,
has simple square-root singularities at \(q_*^{-j}\), and has a bounded image with a nonreal limit at infinity.
We use these facts throughout.
Validated numerical enclosures of the fixed point have been computed by Breden, Gonzalez and Mireles James \cite{BGM}.
Burbanks, Osbaldestin and Thurlby \cite{BOT2021} also give rigorous bounds on the quadratic fixed point, the eigenvalues and the eigenfunctions.

Stability of analytic continuation from finite data has a long history.
The basic tool is Hadamard's three circles theorem.
Grabovsky and Hovsepyan \cite{GH,GH2} determine exact power laws for continuation under global bounds,
and Hovsepyan \cite{Hov} treats optimal continuation from discrete data in a Hilbert space.
These results concern linear samples of a fixed function.
Here the data are the singularities of the moving inverse of the tested profile.

We state plainly what is new and what is expected.
That a profile with many correct levels is close to the fixed point is qualitatively expected.
It follows the pattern of hyperbolicity of renormalization \cite{Lyubich,McMullen} combined with three-circles stability of continuation.
The closest earlier work is Lyubich \cite{Lyubich}, McMullen \cite{McMullen} and Buff \cite{Buff}.
We know no earlier statement of the sharp orders, of the mask law, of the necessity of the uniform defect bound,
or of the universality statements above.

\subsection{What is needed beyond the existing methods}\label{su:needed}

Hyperbolicity and rigidity theorems control orbits of renormalization.
They need a profile that lies on such an orbit or in a hybrid class.
The data here do not say this.
They say only that the inverse of one profile has a prescribed continuation and prescribed singularities.
The defect \(E\) measures failure of a single equation, and the tested profile appears inside its own observation.
The positions \(q^{-i}\) move with the profile.
Three difficulties follow.
\begin{enumerate}
\item A singularity at a prescribed point must be turned into an analytic condition on the defect in a chart that does not move.
\item A real window gives only an inequality, and the condition obtained is one on the imaginary part of a stationary value.
\item A sharp lower bound needs profiles that meet all prescribed singularities exactly, with a polynomial defect of controlled degree, while the unobserved levels remain harmless.
\end{enumerate}
Three-circles stability alone gives a rate, but a rate with the wrong exponent and no matching construction.

\subsection{The new ideas}\label{su:ideas}

\begin{enumerate}
\item \emph{A stationary-value identity.}
The inverse of the physical profile has a boundary two-cycle \(b_*,\overline{b_*}\).
Near it the return map linearizes in a fixed Koenigs chart.
A singularity of the tested inverse at level \(m+2n\) forces a critical value of a direct chart to be real.
This critical value is the stationary value of \(\mathcal C(u)+Q^nD(\mu^ne^u)\), where \(\mathcal C\) is the chart in a logarithmic Koenigs coordinate and \(D\) is a power series built from the defect.
The defect enters linearly, through exponentials \(\mu^{kn}\) with separated rates.
\item \emph{Dominance counting.}
For exponentials with separated rates, at most \(O(l)\) integers \(n\) have a cancellation.
This gives a relative estimate \(\|E\|\le CLe^{-\eta M}\) for exact marks.
For real windows the physical quadratic coefficient of the chart is nonreal, so the imaginary part of the stationary value
carries the leading term, and the remaining alternative is a tiny defect.
\item \emph{Moving double zeros.}
The lower bounds use real polynomial defects with a double zero at each moving center.
The centers are fixed points of a contraction, and a Brouwer argument closes the two scale equations.
\item \emph{Masks and phases.}
A polynomial with controlled phase at every unobserved level pushes the critical values there to the safe side.
One inverse then exists on the whole upper half-plane, whatever the gaps.
\item \emph{A multiple-root estimate for every even order.}
For critical order \(d\ge4\) the critical point of the perturbed chart may split.
A necessary multiple root at the prescribed value gives a bound that does not depend on the splitting.
\item \emph{Surgery and approximation.}
A quasiconformal change of variable adjusts both scales exactly.
Runge approximation then gives polynomial profiles, which proves that the uniform bound is necessary.
\item \emph{Sampling and jet orders for literal supports.}
A sampling lemma for complex exponentials with arbitrary gaps gives \(N\ge Cb\).
An exact criterion on each support uses the orders of the jets of the two scale readouts on the moving equations.
Finite-rank results on unit equations, and a pointwise angular argument at four levels,
exclude short supports.
\item \emph{Branches, transported curvature and sparse sampling at four levels.}
At an aligned pair the two moving equations factor exactly into a derivative branch and an angular branch, and cutting a hypothetical surface by both gives curves along which jets can be computed.
The curvature of the fourth chart sees the second derivative of the defect at the third site, and the fourth node sees the cubic term of the transported baseline, which gives nonreal coefficients that cannot cancel.
A Galois average excludes equal sines in geometric progression, and a sampling lemma for oscillatory sums with polynomial coefficients counts the exceptional powers.
\end{enumerate}

\subsection{Computer assistance}\label{su:computer}

The only external computer-assisted input is Lanford's work \cite{Lanford}.
It supplies the existence of the quadratic fixed point and a numerical enclosure of it.
The spectral facts used in Section~\ref{su:coordinate} are not taken from Lanford.
They are Proposition~2.2 of the author's paper \cite{Hyper} and its proof, which rests on Lyubich's hyperbolicity theorem \cite[Section~5.3, Theorems~6.3 and~6.6]{Lyubich}.
Section~\ref{se:physical} takes from Lanford's enclosure a quantitative description of the physical solution, and Section~\ref{su:lanford} states exactly which numbers are used.
All other numerical facts are finite certified computations derived locally from these numbers, in exact rational or outward-rounded interval arithmetic.
Each is stated as an explicit inequality where it is used.
They occur in Section~\ref{se:physical}, in the proofs of Proposition~\ref{pr:disk} and Theorems~\ref{th:detect}, \ref{th:three}, \ref{th:rankloss}, \ref{th:translate} and~\ref{th:sixfour}, in the inputs of Sections~\ref{se:small} and~\ref{se:general}, in Remark~\ref{re:inverse-model}, and in the inputs of Appendix~\ref{ap:seven}.
The rule by which each is checked is given at the same place or in Appendix~\ref{ap:computations}.
The scripts that carry them out, together with their saved outputs, are deposited with the paper as ancillary files.
They are in the folder \texttt{paper-inverse/anc} of
\url{https://github.com/slitsey/catalan-irrationality-measure}.
Each computation has a producing script and a second script, written separately, that recomputes it from Lanford's table.
The exception is the script for Section~\ref{se:seven} and Appendix~\ref{ap:seven}, whose transport inequalities are checked again by hand from Table~\ref{ta:centers} and whose model computation is exact integer arithmetic.
The producing scripts use exact rational arithmetic or ball arithmetic with outward rounding at \(112\) to \(160\) bits.
The second scripts use exact rational arithmetic or ball arithmetic with outward rounding at \(160\) to \(256\) bits.
The covering of Appendix~\ref{su:Acovering} has a further rerun in \(75\)-digit disk arithmetic without directed rounding.
Where a computation is used we name both scripts.
The file \texttt{README.md} in that folder gives the command, the arithmetic, the expected output and the running time of each script.

\subsection{Organization and notation}\label{su:org}

Section~\ref{se:physical} describes the physical solution.
Section~\ref{se:profiles} sets up profiles, the local coordinate and the continuation of the defect.
Section~\ref{se:stationary} turns an observed level into a stationary equation.
Section~\ref{se:relative} proves the relative estimates.
Section~\ref{se:laws} proves the upper bounds of Theorems~\ref{th:laws} and~\ref{th:masks}.
Section~\ref{se:construction} proves the lower bounds.
Section~\ref{se:universal} treats other orders and returns.
Section~\ref{se:ambiguity} proves Theorem~\ref{th:ambiguity}.
Section~\ref{se:supports} sets up literal supports and proves the exact criterion and the detection length.
Section~\ref{se:small} treats one, two and three levels.
Section~\ref{se:general} proves that six powers never suffice at four levels and collects the partial exclusions for \(N\ge4\).
Section~\ref{se:seven} states further partial results for seven powers at four levels.
Section~\ref{se:open} lists what remains open.
Each result is proved where it is stated, except the four theorems of Section~\ref{se:seven}, whose proofs are in Appendix~\ref{ap:seven}.
Appendix~\ref{ap:computations} gives the checking rules of the finite certified computations.
It also contains the short analytic estimates that extend the finite data on the centers to all levels, namely the bounds \eqref{eq:N3} for large \(j\), the tail estimate \eqref{eq:N4}, the separation bounds \eqref{eq:N3b} and the bound on the denominators of the physical angles.

A star marks the physical solution.
We write \(\mathbb D_s=\{|t|<s\}\), \(\mathbb D(z,\rho)=\{|t-z|<\rho\}\) and \(\overline z\) for complex conjugation.
Constants \(C,c,\eta\) depend only on the fixed data and may change from line to line.
We say that a profile is at \emph{matching}, or that data \emph{force matching}, when its defect vanishes, \(E=0\).
By \eqref{eq:coord} this means \(f=f_*\) in the fixed neighborhood, so that ``at matching'' means at the physical solution.
In Section~\ref{se:universal} the physical solution is the fixed point of the chosen return.
Table~\ref{ta:notation} lists the recurring symbols.

\begin{table}[ht]
\centering
\caption{Recurring notation.}\label{ta:notation}
\small
\begin{tabular}{>{\raggedright}p{3.1cm}>{\raggedright}p{8.1cm}l}
\hline
Symbol & Meaning & Where\tabularnewline
\hline
\(f_*,\ q_*,\ a_*,\ Q_*,\ \delta_*\) & physical profile, \(q_*=f_*(1)=-a_*\), \(Q_*=q_*^2\), Feigenbaum's constant & \S\ref{su:results}\tabularnewline
\(E,\ S\) & defect \(E=f\circ S-qf\) of a profile \(f\), with \(S(t)=f(Qt)^2\); \(S_*\) is the map \(\sigma\) of \cite{Hyper} & \eqref{eq:defect}\tabularnewline
\(I\) & centered inradius of the attained scale pairs & \S\ref{su:results}\tabularnewline
\(h_*,\ \Pi_*,\ \V_*\) & inverse of \(f_*\), its slit plane (called \(V\) in \cite{Hyper}), its image \(\V_*=h_*(\Pi_*)\) & \S\ref{su:results}, \S\ref{su:geometry}\tabularnewline
\(Y_j\) & critical point of the direct branch of \(f_*\) at the site \(q_*^{-j}\) & \S\ref{su:geometry}\tabularnewline
\(b_*\) & limit of \(Y_j\), point of the boundary two-cycle \(b_*,\overline{b_*}\) & \S\ref{su:geometry}\tabularnewline
\(\Ps,\ \phi,\ \mu\) & inverse of \(S\) near \(b_*\), its Koenigs function, the multiplier of \(\Ps^2\) & \S\ref{su:geometry}, \S\ref{su:continuation}\tabularnewline
\(W_\pm,\ b_f\) & small disks about \(b_*,\overline{b_*}\), fixed point of \(\Ps^2\) in \(W_+\) for the profile \(f\) & \S\ref{su:continuation}\tabularnewline
\(L,\ X\) & \(L=\|E\|_\Omega\) on a larger domain, \(X=\|E\|_K\) on a fixed compact set & \S\ref{su:propagation}, \S\ref{se:relative}\tabularnewline
\(M\) & number of observed levels & Theorem~\ref{th:masks}\tabularnewline
\(m\) & seed index, the level of the chart at which observations are read & \S\ref{su:forced}\tabularnewline
\(\mathcal F_j,\ c_j\) & corrected charts and their critical values & \eqref{eq:sums}, \S\ref{su:forced}\tabularnewline
\(\mathcal C,\ D\) & chart and defect series in the logarithmic coordinate & \S\ref{su:single}\tabularnewline
\(Z_j\) & moving centers of a perturbed profile & \eqref{eq:centers}\tabularnewline
\(\tilde Y_i\) & moving nodes of a literal support & \S\ref{su:moving}\tabularnewline
\hline
\end{tabular}
\end{table}
\section{The physical solution}\label{se:physical}

This section collects what we need to know about \(f_*\) and its inverse.
The geometry is due to Buff.
The numbers come from Lanford's enclosure.
Section~\ref{su:lanford} states which numbers.

\subsection{Inverse geometry}\label{su:geometry}

Let \(h_*=f_*^{-1}\) with \(h_*(1)=0\).
By Buff \cite[Definition 7 and Theorems 3 and 4]{Buff} at order two, \(h_*\) is univalent on \(\Pi_*\).
It takes the upper half-plane into the lower half-plane.
It extends injectively to the finite closed upper side.
It has a simple square-root singularity at each \(x_j=q_*^{-j}\), \(j\ge1\), and regular analytic arcs between them.
Its limit \(b_*\) at upper infinity lies in the lower half-plane.
The image \(\V_*\) is bounded.
Reflection gives the other side.
Put \(Y_j=h_*(x_j+i0)\).
The first two points \(Y_1,Y_2\) are real.
All later ones lie in the lower half-plane, and \(Y_j\to b_*\).
These are the critical points of the direct branches of \(f_*\) at the sites.

Continuation of the fixed-point equation gives
\begin{equation}\label{eq:hfix}
 Q_*h_*(z)=h_*\big(\sqrt{h_*(q_*z)}\big),\qquad S_*(h_*(z))=h_*(q_*z).
\end{equation}
Indeed \(q_*z\) stays in the slit domain.
The root is positive on the real gap and stays in the slit domain by the signs of the half-planes and the bound
\(\sqrt{h_*(0)}/a_*<1/Q_*\) at its upper limit.
The identities hold first near the interval and then by analytic continuation.
They give \(Q_*\overline{\V_*}\Subset\V_*\).
They also give
\[
 Y_1=h_*(0)/Q_*,\qquad S_*(Y_1)=0,\qquad S_*(Y_j)=\overline{Y_{j-1}}\ (j\ge2),\qquad S_*(b_*)=\overline{b_*}.
\]
The map \(\Ps(t)=Q_*^{-1}h_*(\sqrt t)\), with the principal root, interchanges the open half-planes.
It is univalent on each and inverts \(S_*\) on its images.
Its second iterate is a bounded univalent self-map of the lower half-plane with the fixed point \(b_*\).
Hence
\[
 \mu=(\Ps^2)'(b_*)=|S_*'(b_*)|^{-2}\in(0,1).
\]
The Koenigs function \(\phi\) with \(\phi(b_*)=0\), \(\phi'(b_*)=1\) and \(\phi\circ\Ps^2=\mu\phi\) is univalent on the whole lower half-plane.
Write \(F_j\) for the direct branch of \(f_*\) at \(Y_j\).
It has a simple critical point there.
For a function \(F\) we write \(F^{\rm ref}(t)=\overline{F(\bar t)}\) for its reflection.
For \(j\ge3\) use the parameter \(u=\log(\phi(t)/\phi(Y_j))\).
The quadratic coefficient of \(F_j\) in this parameter is
\begin{equation}\label{eq:P2j}
 \mathcal C_{2,j}=\tfrac12F_j''(Y_j)\left(\frac{\phi(Y_j)}{\phi'(Y_j)}\right)^2 .
\end{equation}

\begin{lemma}\label{le:physical}
One has \(.15<Q_*<.17\) and \(.25<\mu<.27\).
In particular \(\mu^2<Q_*<\mu\).
More precisely the two-step multiplier \(\mu\) lies between \(0.25768\) and \(0.25874\), and \(|Q_*-0.15962844|<6\cdot10^{-9}\).
For every \(j\ge8\) one has \(\Im\mathcal C_{2,j}\neq0\).
\end{lemma}

The lemma says that the physical stationary value in the chart at \(b_*\) has a nonreal curvature.
This is the quantity that makes real windows detectable.

\subsection{The numbers taken from Lanford's enclosure}\label{su:lanford}

Lanford \cite[Section 4, Remark 2 and Table 1, pp.~431--432]{Lanford} gives the fixed point as the polynomial in \(t=x^2\) through \(t^{40}\)
with an error of at most \(5.5\cdot10^{-13}\) on \(|t|\le2\).
In our normalization \(f_*(0)=1\) and \(f_*(1)<0\).
The enclosure therefore transfers to the variable \(t\) with no rescaling.
Table entries 1 to 9, rounded to multiples of \(10^{-9}\), define the polynomial \(p\) with ascending coefficients
\[
 10^{-9}\,(10^9,\,-1527632997,\,104815195,\,26705671,\,-3527410,\,81601,\,25285,\,-2556,\,-97,\,28).
\]
For the degree-nine approximation used here, entries 10 to 40 enter only through bounds on their absolute values.
Sections~\ref{se:small} and~\ref{se:general} and Appendix~\ref{ap:computations} also use entries 10 through 24 explicitly.
On \(|t|\le1.8\) the error \(|f_*-p|\) is below \(6\cdot10^{-7}\).
Rounding costs at most \(5\cdot10^{-10}\sum_{j=1}^91.8^j\).
The absolute table terms at \(1.8\) over rows 10 to 12, 13 to 16 and 17 to 40 cost less than \(3.31\cdot10^{-7}\), \(3.8\cdot10^{-9}\) and \(10^{-10}\).
At \(t=1\) the error is below \(6\cdot10^{-9}\).
Since \(p(1)=-0.39953528\), this gives \(|Q_*-Q_c|<6\cdot10^{-9}\) with \(Q_c=0.15962844\).
On \(|t|\le1.7\) the derivative errors through order two are at most \(6\cdot10^{-6}\) and \(1.2\cdot10^{-4}\) by Cauchy's estimate.
The absolute coefficient sums of \(p,p',p''\) at \(1.8\) are below \(4.29\), \(2.26\) and \(0.66\), and \(\Re p'<-0.7\) on the smaller disk.

Section~\ref{su:supportphys} uses the same table truncated at degree 24.
The truncation costs less than \(10^{-16}\) on \(|t|\le1.8\), and the full degree-\(24\) error is below \(7\cdot10^{-13}\) on \(|t|\le1.8\).
No other numerical input is taken from outside the paper.
The numerical inequalities concerning the quadratic physical input are derived from this table by the exact estimates or finite computations stated where they are used.
Each finite certified computation is stated as an explicit inequality where it is used, with the rule by which it is checked.
At each one we name the ancillary script that carries it out and the script that reruns it (Section~\ref{su:computer}).
The inequalities of this section and of Section~\ref{su:physproof} are checked in exact rational arithmetic by \texttt{sec2\_rational.py}.
They were rerun from a separate transcription of Lanford's table, in \(160\)-bit ball arithmetic with outward rounding, by \texttt{sec2\_arb.py}.
The covering of Lemma~\ref{le:reflection}, its rule, its producing script and its two reruns are described in Appendix~\ref{su:Acovering}.

\subsection{Proof of Lemma~\ref{le:physical}}\label{su:physproof}

Scale the centers by \(Q_*\), so that the return becomes \(\widehat S(w)=Q_*f_*(w)^2\).
Then \(\widehat S(Q_*t)=Q_*S_*(t)\) and \(\widehat S'(Q_*t)=S_*'(t)\).
Put \(\widehat S_c=Q_cp^2\).
By the bounds of Section~\ref{su:lanford}, on \(|w|\le1.7\)
\begin{equation}\label{eq:Tbounds}
 |\widehat S-\widehat S_c|<10^{-6},\qquad |\widehat S'-\widehat S_c'|<2\cdot10^{-5},\qquad |\widehat S''|<5.
\end{equation}
Table~\ref{ta:centers} lists rational approximations \(z_j\) of the scaled centers \(w_j=Q_*Y_j\), and \(v_j\) of \(\widehat S'(w_j)\).
In each later row \(|\widehat S_c(z_j)-\overline{z_{j-1}}|<3\cdot10^{-6}\), \(|\widehat S_c'(z_j)-v_j|<10^{-3}\), \(|v_j|>1.04\), and \(|p(z_1)|<3\cdot10^{-6}\).
These follow by Horner evaluation of \(p\) and \(p'\) at the integer columns of the table.
The residuals in units of \(10^{-7}\) are below \(3,3,7,12,6,7,14,6,1,12\).
The last row is the limit and is its own predecessor.

\begin{table}[ht]
\centering
\caption{Rational approximations of the scaled centers and of \(\widehat S'\) there.}\label{ta:centers}
\small
\begin{tabular}{crrrr}
\hline
\(j\) & \(10^6\Re z_j\) & \(10^6\Im z_j\) & \(10^3\Re v_j\) & \(10^3\Im v_j\)\\
\hline
1 & 692835 & 0 & --- & ---\\
2 & \(-683218\) & 0 & \(-1083\) & 0\\
3 & 478970 & \(-1425983\) & 286 & \(-1011\)\\
4 & \(-942867\) & \(-1061938\) & \(-1393\) & \(-1048\)\\
5 & \(-295986\) & \(-1634310\) & \(-432\) & \(-1715\)\\
6 & \(-728482\) & \(-1447444\) & \(-1117\) & \(-1572\)\\
7 & \(-531968\) & \(-1593987\) & \(-794\) & \(-1753\)\\
8 & \(-645412\) & \(-1538450\) & \(-980\) & \(-1697\)\\
9 & \(-592807\) & \(-1575787\) & \(-891\) & \(-1742\)\\
\(\infty\) & \(-613897\) & \(-1568683\) & \(-925\) & \(-1737\)\\
\hline
\end{tabular}
\end{table}

Take \(\rho=2\cdot10^{-4}\).
In the first disk \(\mathbb D(z_1,\rho)\) the zero of \(f_*\) is real and unique, by the derivative bound and the opposite signs at the ends.
Given \(w\) in the preceding closed disk, the equation \(\widehat S(t)=\overline w\) has exactly one solution in \(\mathbb D(z_j,\rho)\).
On the boundary the linear term dominates because \(1.038\,\rho>\rho+4\cdot10^{-6}+\tfrac52\rho^2\), and Rouch\'e's theorem applies.
In the last disk the resulting antiholomorphic map is a contraction since \(|\widehat S'|>1.03\).
It has a fixed point \(\beta\).

These roots lie on the physical sheet.
Integrating \(\Re f_*'<-0.7\) vertically shows that \(f_*\) maps the lower half of \(|t|<1.7\) into the upper half-plane.
Thus \(h_*(f_*(t))=t\) throughout that half-disk.
The second root is real and lies in the gap.
At the third site the upper imaginary root is forced, and thereafter each square root of an upper half-plane value is principal.
This proves successively \(w_j\in\mathbb D(z_j,\rho)\), and \(\beta=Q_*b_*\) by uniqueness of the interior fixed point of \(\Ps^2\).
Moreover \(|S_*'(b_*)-v_\infty|<.003\).
This gives the bounds on \(\mu\) and \(Q_*\).

For the quadratic coefficient, differentiate \(F_{j-1}^{\rm ref}\circ S_*=q_*F_j\) twice at \(Y_j\).
This gives \(q_*F_j''(Y_j)=\overline{F_{j-1}''(Y_{j-1})}\,\widehat S'(w_j)^2\).
The initial second derivative is real and nonzero.
Put \(H_1=1\) and \(H_j=\overline{H_{j-1}}v_j^2\), and for \(j=8,9\) put \(V_j=H_j(z_j-z_\infty)^2\).
Direct multiplication gives \(.020<|z_j-z_\infty|<.045\) and \(|\Re V_j|<|\Im V_j|/4\).
Replacing each \(v_k\) by \(\widehat S'(w_k)\) costs a relative error below \(.003\) per factor.
Replacing the displacement by \(w_j-\beta\) costs below \(.02\) per factor.
The product error is at most \(1.003^{16}\cdot1.02^2-1<.10\).
The scaled Koenigs function \(\Phi(w)=Q_*\phi(w/Q_*)\) is normalized univalent on the disk about \(\beta\) of radius \(d=|\Im\beta|\).
At the two points \(x=|w_j-\beta|/d<.03\).
The Bieberbach--de Branges bound \(|a_n|\le n\) gives
\(|\Phi(w_j)/(w_j-\beta)-1|\le(1-x)^{-2}-1\) and \(|\Phi'(w_j)-1|\le(1+x)(1-x)^{-3}-1\).
Consequently the squared ratio \(\big(\Phi(w_j)/((w_j-\beta)\Phi'(w_j))\big)^2\) differs from \(1\) by less than \(.49\).
The combined relative error is below \(.10+1.10\cdot.49<.95\).
Hence \(\mathcal C_{2,j}\) is nonreal for \(j=8,9\).
Finally \(Y_{j+2}=\Ps^2(Y_j)\) and \(F_{j+2}\circ\Ps^2=F_j/Q_*\) as germs.
Shifting by two preserves \(u\) and divides \(\mathcal C_{2,j}\) by \(Q_*\).
Both parities are therefore nonreal for all \(j\ge8\).
\qed
\section{Profiles, defects and the local coordinate}\label{se:profiles}

This section sets up the functional analysis.
Its purpose is to show that the defect \(E\) controls the profile and both scales, and that a small relative defect on a
fixed domain extends to a perturbation of the physical geometry on larger compact sets.

\subsection{The coordinate}\label{su:coordinate}

Let \(J\) be a sufficiently thin closed stadium about \([0,1]\).
The two maps \(t\mapsto Q_*t\) and \(S_*\) have separated real images, preserve the interval, and have derivatives of modulus below \(1\) there.
They map \(J\) strictly inside itself.
This is Lemma~2.1 of the author's paper \cite{Hyper}, where \(S_*\) is denoted \(\sigma\).
That lemma shows \(a_*<11/25\), that \(S_*\) is strictly convex on \([0,1]\) with \(S_*(1)>Q_*\), and that \(Q_*<|S_*'|<1\) on \([0,1]\).
Let \(\mathcal N(f)=f\circ S/q\) be the normalized return.
Proposition~2.2 of \cite{Hyper} transfers Lyubich's hyperbolicity theorem \cite[Section~5.3, Theorems~6.3 and~6.6]{Lyubich} to this normalization.
By that proposition, the only eigenvalue of modulus at least \(1\) of the derivative of \(\mathcal N\) on variations vanishing at zero is the simple positive eigenvalue \(\delta_*\).
In particular this derivative has no eigenvalue \(1\).
Proposition~2.2 of \cite{Hyper} and its proof show that \(T_{f_*}\) has \(\delta_*\) as a simple eigenvalue, with an eigenfunction \(v>0\) on the interval, and that the spectral projection of the constant function \(1\) at \(\delta_*\) is nonzero.
These statements hold on sufficiently thin stadia.
We use the analytic space itself, complexifying before restriction to real functions.

Strict inclusions and Cauchy's formula give analytic dependence of the return and of \(T_f\), and compactness of the composition operators.
The differential of \(E\) at the fixed point is \(q_*(D\mathcal N-I)\).
It is invertible because \(D\mathcal N\) is compact.
The analytic inverse function theorem gives a coordinate and, by simplicity of \(\delta_*\), an analytic continuation of \(\delta\), real by conjugation.
Hence
\begin{equation}\label{eq:coord}
 \|f-f_*\|_J+|a-a_*|+|\delta-\delta_*|\le C\|E\|_J .
\end{equation}

\begin{lemma}\label{le:rank}
The differential of \((a,\delta)\) with respect to the defect has rank two.
There are real polynomials \(p_1,p_2\) vanishing at zero, regarded as defect directions, whose scale derivative matrix \(\Sigma_0\) is invertible.
\end{lemma}

\begin{proof}
Since \(a=-f(1)\), vary \(f\) by a function \(u\) vanishing at \(0\) and \(1\).
Put \(\psi(t)=2f_*(Q_*t)u(Q_*t)\).
The variation of \(T\) is
\[
 (DT[u])v=-\frac{v(S_*)}{(S_*')^2}\psi'+\frac{v'(S_*)}{S_*'}\psi .
\]
The coefficient of \(\psi'\) does not vanish on a collar of \(J\).
Solve this first-order equation with right side \(1\) and \(\psi(0)=0\) on a slightly larger stadium.
Divide by \(2f_*(Q_*t)\) to prescribe \(u\) on a collar of \(Q_*J\).
Approximate \(u(z)/(z(z-1))\) there by real polynomials and multiply back.
Cauchy's estimate gives convergence of both jets on \(Q_*J\).
For a left eigenfunctional \(\mathcal L\), differentiating the eigenvalue equation gives
\(D\delta[u]=\mathcal L((DT[u])v)/\mathcal L(v)\).
Since \(\mathcal L(1)\ne0\), this is nonzero for some such \(u\), and the first scale is read by evaluation at \(1\).
Real polynomials vanishing at zero are dense in the coordinate space.
\end{proof}

\subsection{Propagation of smallness}\label{su:propagation}

Let \(\Omega\) be a fixed bounded connected open neighborhood of \(\overline{\V_*}\).
Put \(L=\|E\|_\Omega\le A_0\).
The following rule is used for functions divided by \(L\).
A holomorphic function bounded by \(A'\) on a connected open set and by \(u\le A'\) on a fixed inner disk is bounded by
\(C(A')^{1-\gamma}u^\gamma\) on each fixed compact set, with \(\gamma>0\).
Apply Hadamard's three circles theorem at radii \(d,2d,4d\) to get \(\sqrt{uA'}\) on the middle disk, then use finite chains of disks and a finite cover.
The same proof works for disks with centers varying in a small neighborhood.

Thus closeness on \(J\) and the bound \(A_0\) give arbitrarily small \emph{absolute} defect on any fixed chart collars in \(\Omega\).

\subsection{Continuation of the nearby profile}\label{su:continuation}

The nearby profile continues close to \(f_*\) on every compact set of \(\V_*\).
The two physical self-maps in \eqref{eq:hfix} are strict hyperbolic contractions on each fixed closed hyperbolic tube about the interval,
by the Schwarz--Pick lemma and compactness.
Neither is an automorphism.
Tubes of this kind exhaust \(\V_*\).
Starting inside \(J\), extend in finitely many steps by
\begin{equation}\label{eq:ext}
 S(t)=f(Qt)^2,\qquad f(t)=q^{-1}\big(f(S(t))-E(t)\big).
\end{equation}
The margins persist, and the formulas agree on overlaps by continuation from the interval.
These extensions and their derivatives on smaller compact sets are Lipschitz in the sup norm of the defect on the fixed larger sets,
by \eqref{eq:coord} and Cauchy's estimate.

Since \(Q_*\overline{\V_*}\Subset\V_*\), this defines \(S\) on a fixed neighborhood of the closed physical image.
Take small disjoint disks \(W_\pm\) about \(b_*\) and \(\overline{b_*}\).
A regular inverse \(\Ps\) of \(S\) persists.
It commutes with reflection and maps each disk strictly into the other with Lipschitz constant below \(1\).
Let \(b_f\) be the fixed point of \(\Ps^2\) in \(W_+\).
Then \(\Ps b_f=\overline{b_f}\) and \(\mu=(\Ps^2)'(b_f)>0\) stays close to \(\mu_*\).
Choose \(\mu_-\le\mu\le\mu_+<\lambda<\sqrt{\mu_-}\).
Displacement contracts by \(\lambda\) under \(\Ps^2\), and the successive differences of \(\mu^{-j}(\Ps^{2j}t-b_f)\) are bounded by
\(C(\lambda^2/\mu_-)^j|t-b_f|^2\).
The limit \(\phi\) is a linearizing coordinate with derivative close to \(1\) on a smaller disk.
It has a common inverse disk and tends to the physical coordinate as the profile tends to \(f_*\).
\section{From an observed level to a stationary equation}\label{se:stationary}

An observed singularity of the moving inverse is a condition on the direct function at a point that moves with the profile.
We transfer it to a fixed chart at the boundary two-cycle.
There it becomes the statement that a stationary value is real.

\subsection{The critical value forced by a mark}\label{su:forced}

Fix a large integer \(m\) of each parity.
We call \(m\) the \emph{seed index}, \(Y_m\) the \emph{seed point} and the direct chart there the \emph{seed chart}.
Where the moving centers \(Z_j\) of \eqref{eq:centers} are used, the seed point is \(Z_m\).
Take a disk about \(Y_m\) in \(W_+\), away from \(b_f\), whose \(\phi\)-image lies within one quarter of the common inverse radius.
Extend \(f\) to a direct chart \(F\) there by \eqref{eq:ext} along the finite reflected chain of preceding centers ending near zero.
It agrees with the interior extension near \(h_*(x_m^*+i\epsilon)\), where \(x_m^*=q_*^{-m}\) and \(\epsilon>0\) is small.
The physical chart has one simple critical point at \(Y_m\).
On the two limiting disks put
\begin{equation}\label{eq:sums}
 G=\sum_{i\ge1}q^{i-1}E\circ\Ps^i,\qquad
 \mathcal F_j=F-\sum_{i=1}^jq^{i-1}E\circ\Ps^i,\qquad \mathcal F_\infty=F-G .
\end{equation}
We call \(\mathcal F_j\) the \emph{corrected charts}.
The sum is absolutely small on the chosen collars and bounded by \(CL\).
By Rouch\'e's theorem applied to the derivative and to the function minus a value, every \(\mathcal F_j\), including \(\mathcal F_\infty\), has one simple critical point \(\tau_j\)
with critical value \(c_j\), and exactly two roots over each value in a common small disk about \(x_m^*\), with no boundary roots.
The critical points and values stay close to the physical ones uniformly in \(j\).

\begin{proposition}\label{pr:forced}
Suppose \(f\) is admissible and \(i=m+2n\) belongs to the set of marked levels.
Then \(c_{2n}=q^{2n}y_i\) and in particular \(c_{2n}\) is real.
For exact marks \(c_{2n}=q^{-m}\).
\end{proposition}

\begin{proof}
First choose \(H_0\) so large that the upper-side images at \(iH_0\) and \(-iq_*H_0\), and throughout the intervening range of large moduli, lie strictly in \(W_+\).
Then take \(m\) large.
Join these points to \(x_m^*+i\epsilon\) by paths in the upper half-plane of moduli below \((1+c)|x_m^*|/2\), and reflect below.
On connected relatively compact neighborhoods of the path images in \(\V_*\cap W_\pm^\circ\) use \eqref{eq:sums} with the interior function for \(F\).
There are strict margins in the imaginary sign of \(\mathcal F_j\) and in the bound \(|\mathcal F_j|<ca^{-m}\), by compactness, \eqref{eq:ext} and geometric summation.
At \(j=0\) one has \(h(\mathcal F_0(t))=t\) on the path neighborhoods.
At the anchors of modulus \(H_0\), the point \(St\) lies in the opposite neighborhood, \(\Ps(St)=t\), and \(\mathcal F_{j+1}(St)=q\mathcal F_j(t)\).
Induction followed by the identity theorem gives
\begin{equation}\label{eq:cont}
 h(q^{-j}\mathcal F_j(t))=\Ps^j(t),\qquad 0\le j\le N-m .
\end{equation}
The argument has modulus below \(ca^{-m-j}\), and its sign selects the prescribed upper branch or its reflection.

For an observation at \(i=m+2n\), the point \(q^{2n}y_i\) lies in the common value disk.
Suppose it differs from \(c_{2n}\).
Continue the selected root from the reference patch along a path in the upper side of the disk that avoids the one critical value.
End in a regular disk across the real point.
The two-root count and the absence of boundary roots guarantee the lift.
Composing with \(\Ps^{2n}\) in \eqref{eq:cont} would extend the prescribed branch holomorphically through \(y_i\).
This contradicts the definition of an observation.
Hence \(c_{2n}=q^{2n}y_i\in\mathbb R\).
\end{proof}

The argument uses no boundary regularity of a competitor and no common radius for a singular germ.

\subsection{A single coordinate}\label{su:single}

Put \(d=\phi(\tau_c)\) with \(\tau_\infty=\tau_c\), and define
\[
 \mathcal C(u)=\mathcal F_\infty(\phi^{-1}(de^u)),\qquad D(z)=G(\phi^{-1}(dz))=\sum_{k\ge0}d_kz^k .
\]
Then \(|d|\) is bounded away from zero for each fixed seed.
Use a small fixed \(u\)-disk and \(|z|\le2\).
We have \(\mathcal C'(0)=0\).
By Lemma~\ref{le:physical} and uniform convergence on collars, the coefficient \(\mathcal C_2=[u^2]\mathcal C\) satisfies
\begin{equation}\label{eq:bounds}
 |\mathcal C_2|\ge c_1,\qquad |t_2|\ge c_1,\quad t_2=\Im\Big(-\frac1{4\mathcal C_2}\Big),\qquad
 |d_k|\le CL2^{-k},\quad |d_k|\le\epsilon_*2^{-k}.
\end{equation}
Here \(\epsilon_*\) can be made as small as needed by the fixed initial neighborhood.
By telescoping \eqref{eq:sums} and linearization, \(c_{2n}\) is exactly the stationary value near \(0\) of
\begin{equation}\label{eq:stat}
 \mathcal C(u)+Q^nD(\mu^ne^u).
\end{equation}

The estimates of the next section bound the series \(D\).
The following lemma turns such a bound into a bound for the defect on a fixed compact set.
Its second part removes the constant term of \(D\).
That part is needed only for real windows, where a mark tells us that the stationary value is real but not what it is.

\begin{lemma}\label{le:transport}
Let \(K\Subset\Omega\) be a fixed compact set containing \(J\), and put \(X=\|E\|_K\).
\begin{enumerate}
\item[(i)] If \(\|D\|_{|z|\le1/2}\le CLe^{-\eta M}\), then \(X\le C'Le^{-\eta'M}\) with \(C',\eta'>0\) depending only on \(C\), \(\eta\) and the fixed data.
\item[(ii)] The same conclusion holds if only \(\|D-D(0)\|_{|z|\le1/2}\le CLe^{-\eta M}\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), the bound on \(D\) gives the same bound for \(G\) on a uniform disk about \(b_f\), and by reflection about \(\overline{b_f}\).
The identity
\begin{equation}\label{eq:EG}
 E(\Ps t)=G(t)-qG(\Ps t)
\end{equation}
then bounds \(E\) on a common subdisk of \(\Omega\), since the local inverse derivatives stay nonzero.
Propagating \(E/L\) by Section~\ref{su:propagation} gives \(X\le C'Le^{-\eta'M}\).

For (ii), the hypothesis says that \(G\) is close to \(d_0\) and \(\overline{d_0}\) on the respective disks.
By \eqref{eq:EG}, \(E-d_0+q\overline{d_0}\) is then small on the image of the first disk.
Propagate \((E-d_0+q\overline{d_0})/L\) from there, using \(|d_0|\le CL\).
At \(0\) the identity \(E(0)=0\) removes the constant.
\end{proof}
\section{Relative estimates}\label{se:relative}

The estimate we need compares the defect on a small fixed compact set with its size on a larger domain.
We write \(\Omega\) for a fixed bounded connected open neighborhood of \(\overline{\V_*}\), \(L=\|E\|_\Omega\le A_0\),
and \(X=\|E\|_K\) for a fixed compact \(K\subset\Omega\) enlarged to contain \(J\).

\begin{theorem}\label{th:relative}
Under the hypotheses of Theorem~\ref{th:laws} on the continuation and on \(\Omega\), there are \(b,\eta>0\) and \(C<\infty\) such that
for any set of \(M\) observed levels
\begin{equation}\label{eq:rel}
\begin{array}{ll}
\text{exact marks:}& X\le CLe^{-\eta M},\\[2pt]
\text{real windows:}& L\le e^{-bM^2}\quad\text{or}\quad X\le CLe^{-\eta M}.
\end{array}
\end{equation}
The bounds on \(X\) control the profile and scale errors up to a constant, by \eqref{eq:coord}.
In particular every nonzero exact competitor on the disks \(\mathbb D_{R_0}\supset\mathbb D_r\) has \(\log(L/X)\ge\eta M-O(1)\).
\end{theorem}

The constants are uniform in the mask, in \(N\), in \(\omega\), and in how late the largest mark is.
The proof occupies Sections~\ref{su:dominance} to~\ref{su:real}.
Section~\ref{su:everydisk} then removes the alternative \(L\le e^{-bM^2}\) for real windows.

\subsection{Dominance counting}\label{su:dominance}

The stationary values \eqref{eq:stat} are sums of exponentials in the level index with separated rates.
The next lemma says that one term dominates at all but a few levels.

\begin{lemma}\label{le:dominance}
Let \(a_ie^{\lambda_in}\), \(1\le i\le p_0\), be nonzero exponentials with real rates separated by \(\Delta>0\).
Outside at most \(C_{\Delta,\epsilon}p_0\) integers \(n\), the sum of the moduli other than the largest is at most \(\epsilon\) times the largest.
\end{lemma}

\begin{proof}
Each function \(\log|a_i|+\lambda_in\) is maximal on an interval, possibly empty or a point.
Delete the integers within distance \(B_0\) of the finite ends of these intervals.
At a remaining \(n\), comparison at \(n\pm B_0\) bounds a term \(j\) places away in rate order by \(e^{-\Delta B_0j}\) times the maximum.
Sum both geometric series and choose \(B_0\) large.
The constant does not depend on the coefficients.
\end{proof}

\subsection{Exact positions}\label{su:exact}

Suppose the marks are exact.
By Proposition~\ref{pr:forced} and \eqref{eq:stat}, at every marked \(m+2n\) the stationary value equals \(q^{-m}=\mathcal C(0)\).
The distance of the critical point of \eqref{eq:stat} from zero is at most \(CQ^n|\mu^nD'(\mu^n)|\).
Indeed on a small convex disk the second derivative differs from \(2\mathcal C_2\) by less than half its modulus by \eqref{eq:bounds}.
Integrate along the segment between the two points.
Taylor expansion at the stationary point gives
\begin{equation}\label{eq:value}
 c_{2n}=\mathcal C(0)+Q^nD(\mu^n)+O\big(Q^{2n}|\mu^nD'(\mu^n)|^2\big).
\end{equation}
If \(D=0\), then Lemma~\ref{le:transport} gives \(X=0\).
Otherwise put \(b_n=\max_k|d_k|\mu^{kn}\) and let \(k_n\) be the least maximizing index.
These indices decrease weakly in \(n\), by comparing two powers.
On each consecutive interval of integers with the same \(k_n=k\), remove \(p_0\) integers at each finite end.
At the others, comparison at \(n\pm p_0\) gives \(|d_i|\mu^{in}\le b_n\mu_+^{p_0|i-k|}\).
Take \(Q\le Q_+<1\) and choose \(\xi>0\) with \(1-\xi>Q_+(1+\xi)\).
For fixed large \(p_0\), the sum off the maximum is at most \(\xi b_n/2\), and \(|\mu^nD'(\mu^n)|\le C(k+1)b_n\).
Relative to \(Q^nb_n\), the error in \eqref{eq:value} is at most \(C(k+1)^2\epsilon_*2^{-k}<\xi/2\), after shrinking the initial neighborhood.
Thus \(|c_{2n}-\mathcal C(0)|\) lies between \((1\pm\xi)Q^nb_n\), read as two endpoints.
The later of two retained rows has strictly smaller modulus because \(b_n\) is nonincreasing.
At most one can have the prescribed common value.

One parity has at least \(M/2-O(1)\) observations past its fixed seed.
After dropping \(n<M/8\) there are at least \(M/3\) distinct integers.
There are at most \(1+k_0\) intervals, where \(k_0\) is the maximizing index at zero.
Hence \(M/3\le(2p_0+1)(1+k_0)\) for large \(M\).
The second bound in \eqref{eq:bounds} gives
\[
 \|D\|_{|z|\le1/2}\le2b_0\le CL2^{-k_0}\le C'Le^{-\eta M}.
\]
Lemma~\ref{le:transport}(i) proves the first line of \eqref{eq:rel}.
The tested profile is never rescaled and its marks are never changed.

\subsection{Real windows}\label{su:real}

A real window gives only that \(c_{2n}\) is real.
On a row with \(n\ge M/8\) write \(d_k=a_k+ib_k\) with real \(a_k,b_k\).
Truncate \eqref{eq:stat} at \(l=\lfloor\varepsilon M\rfloor\) with \(0<\varepsilon<1\) to be chosen.
Set
\[
 A(u)=\sum_{k=0}^lA_ke^{ku},\quad B(u)=\sum_{k=0}^lB_ke^{ku},\quad (A_k,B_k)=Q^n\mu^{kn}(a_k,b_k),
\]
\[
 V=\max_{1\le k\le l}k|A_k|,\qquad W=\max_{0\le k\le l}|B_k| .
\]
Both budgets are \(O(e^{-c_2M})\) by \eqref{eq:bounds}.
The next lemma shows that the imaginary part of the stationary value is governed by the linear budget \(W\) and by the square of the budget \(V\).
The second contribution carries the factor \(t_2\), which is nonzero by Lemma~\ref{le:physical}.

\begin{lemma}\label{le:stationary}
For the truncated problem the imaginary part of the stationary value is
\begin{equation}\label{eq:imag}
 \Im\mathcal C(0)+B(0)+t_2A'(0)^2+o(W+V^2),
\end{equation}
uniformly, with zero error for zero budget.
\end{lemma}

\begin{proof}
Write \(H=A+iB\).
On \(|u|\le c_3/(l+1)\) the first three derivatives of \(H\) are bounded by \(C(l+1)^4(V+W)\), by summing \(k^je^{k|u|}\).
The stationary point lies at distance \(O((l+1)^4(V+W))\) from zero by Rouch\'e's theorem applied to \(\mathcal C'+H'\).
Taylor expansion gives
\(u_c=-H'(0)/(2\mathcal C_2)+O((l+1)^{12}(V+W)^2)\) and
\((\mathcal C+H)(u_c)=\mathcal C(0)+H(0)-H'(0)^2/(4\mathcal C_2)+O((l+1)^{24}(V+W)^3)\).
Terms involving \(B'\) in the square cost \(O((l+1)^8(V+W)W)\).
Since \((V+W)^2\le2(V^2+W)\) for \(W\le1\), the error after taking imaginary parts is as stated, even for arbitrarily small \(W\) or \(V\).
\end{proof}

The omitted analytic tail with its first two derivatives is bounded by \(CLQ^n\mu^{(l+1)n}\).
Indeed \(e^{|u|}<3/2\) and \(\sum C(k+1)^2(3/4)^k\) is finite by \eqref{eq:bounds}.
Interpolate the tail by a scalar from \(0\) to \(1\).
The stationary point stays simple.
The derivative of the stationary value in that scalar equals the tail there.

The rates in the list of moduli
\(|\Im\mathcal C(0)|\), \(|B_k|\) for \(0\le k\le l\), and \(|t_2||kA_k|^2\) for \(1\le k\le l\)
are \(0\), \(\log Q+k\log\mu\) and \(2\log Q+2k\log\mu\).
They have a fixed positive gap.
For the cross comparisons use that \(\log Q/\log\mu\) lies in a compact subinterval of \((1,2)\), by Lemma~\ref{le:physical}.
Apply Lemma~\ref{le:dominance} with error \(1/20\) to this list and to the individual terms of \(A'(0)\) and \(B(0)\).
Outside \(C_4(l+1)\) integers, if the largest modulus is \(D_{\max}>0\), the three main terms in \eqref{eq:imag} have sum of modulus at least
\(\big((1-\tfrac1{20})^2-(1+\tfrac1{20})^2/20\big)D_{\max}>\tfrac12D_{\max}\).
Choose \(\varepsilon\) so small that \(C_4(l+1)<M/4\), before choosing \(b\).

Put \(h_0=\lfloor l/4\rfloor\).
If every \(1\le k\le h_0\) has \(\max(|a_k|,|b_k|)<L2^{-h_0}\), then \(\|D-D(0)\|_{|z|\le1/2}\le CL2^{-h_0}\), and Lemma~\ref{le:transport}(ii) proves the relative alternative.
Otherwise there is a witness \(k_0\le h_0\), and \(W+V^2\ge L^24^{-h_0}Q^{2n}\mu^{2k_0n}\).
The tail divided by this budget is at most
\begin{equation}\label{eq:tailratio}
 CL^{-1}4^{h_0}\exp\Big(-n|\log\mu|\Big[l+1-2h_0-\frac{\log Q}{\log\mu}\Big]\Big).
\end{equation}
The bracket is at least \(l/3\), also \(l\ge\varepsilon M/2\) and \(n\ge M/8\).
Take \(b=\varepsilon|\log\mu_+|/100\).
If \(L>e^{-bM^2}\), then \eqref{eq:tailratio} tends to zero uniformly, including arbitrarily late marks.
By \eqref{eq:imag} and the tail bound, the stationary value is nonreal at every retained nonexceptional integer.
There is at least one such integer since \(M/3>M/4\).
This contradicts Proposition~\ref{pr:forced} and proves the second line of \eqref{eq:rel}.
\qed

\subsection{Real windows on every disk}\label{su:everydisk}

The alternative in \eqref{eq:rel} would limit the disk law to \(s\le c_0M\).
It can be removed.
Let \(R_\sharp\) be a fixed large radius, chosen in Step~3 of the proof below, and put \(L=\|E\|_{\mathbb D_{R_\sharp}}\le A\).

\begin{proposition}\label{pr:disk}
For real windows, exact or not, there are \(R_\sharp,C,c'>0\) such that, with \(L=\|E\|_{\mathbb D_{R_\sharp}}\), one has \(\|E\|_{\mathbb D_r}\le CLe^{-c'M}\).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{pr:disk}]
The proof has three steps.
First we show that the imaginary part of the series \(D\) is small relative to \(L\), with no small-norm alternative.
Second, a reflection at the boundary fixed point turns this into a near-symmetry of an expression built from the defect, and we continue that expression to the point at infinity of the value plane.
Third, a maximum principle argument at a large radius isolates the defect.
Throughout the proof \(\Omega=\mathbb D_{R_\sharp}\), and \(D^\#(z)=\overline{D(\bar z)}\).
The parity is the one with at least \(M/2-O(1)\) observations, as in Section~\ref{su:exact}.

\emph{Step 1: an imaginary part that is small relative to the defect.}
We claim that
\begin{equation}\label{eq:I1}
 \|D-D^\#\|_{|z|\le1/2}\le CLe^{-cM}.
\end{equation}
If \(L=0\) there is nothing to prove.
Let \(L>0\) and use the notation of Section~\ref{su:real}, with \(d_k=a_k+ib_k\), \(l=\lfloor\varepsilon M\rfloor\) and \(h_0=\lfloor l/4\rfloor\).
The coefficients of \(D-D^\#\) are \(2ib_k\).
If \(|b_k|<L2^{-h_0}\) for every \(0\le k\le h_0\), then \eqref{eq:bounds} gives \(|d_k|\le CL2^{-k}\) for \(k>h_0\), and so \(\|D-D^\#\|_{1/2}\le CL2^{-h_0}\).
This is \eqref{eq:I1}, since \(h_0\ge cM\).

Suppose instead that some \(0\le k\le h_0\) has \(|b_k|\ge L2^{-h_0}\).
Then the linear budget satisfies \(W\ge L2^{-h_0}Q^n\mu^{kn}\).
The omitted tail is bounded by \(CLQ^n\mu^{(l+1)n}\).
The ratio of the tail to this budget is at most
\[
 C2^{h_0}\mu^{(l+1-k)n}\le C2^{h_0}\mu^{(l+1-h_0)n}.
\]
The factor \(L\) cancels, so the ratio tends to zero as \(M\to\infty\) uniformly in \(L\).
Apply Lemma~\ref{le:dominance} to the list of moduli of Section~\ref{su:real}.
Outside \(C_4(l+1)<M/4\) integers the three main terms in \eqref{eq:imag} have sum of modulus above \(\tfrac12D_{\max}\), and \(D_{\max}\ge W\).
The error \(o(W+V^2)\) is \(o(D_{\max})\), because \(|t_2|\ge c_1\) and \(|A'(0)|\) is comparable to \(V\) by the same dominance.
There is a retained integer \(n\ge M/8\) off the exceptional set, since \(M/3>M/4\).
At that integer the imaginary part of the stationary value is nonzero.
This contradicts Proposition~\ref{pr:forced}, even if the quadratic term wins.
So the second case does not occur, and \eqref{eq:I1} holds.

Now freeze the geometry.
Let \(D_*\) be the series obtained from \(D\) by replacing \(\Ps\), \(\phi\), \(b_f\) and \(d\) in \eqref{eq:sums} by the physical ones, while the tested defect \(E\) is kept.
Put \(d_*=\phi_*(Y_m)\).
We claim that \(D_*\) also satisfies \eqref{eq:I1}.
Theorem~\ref{th:relative} with \(\Omega=\mathbb D_{R_\sharp}\) gives either \(L\le e^{-bM^2}\) or \(\|E\|_K\le CLe^{-\eta M}\).
In both cases \(\|E\|_K\le Ce^{-cM}\).
Hence \(\|f-f_*\|_J\) and the scale errors are \(O(e^{-cM})\) by \eqref{eq:coord}.
The extensions \eqref{eq:ext}, the contracting inverse \(\Ps\), the linearizing coordinate and the simple stationary point then move by \(O(e^{-cM})\) on smaller collars.
For the linearization one applies the scalar Cauchy argument to the variation of the defect on a smaller disk.
Successive iterates of \(\Ps\) have uniformly bounded variation, because \(\Ps\) is a contraction.
By Cauchy's estimate the derivative of the tested \(E\) is at most \(CL\) on the smaller disk, and \(\sum_ii|q|^{i-1}\) is finite.
So freezing the geometry costs \(O(Le^{-cM})\).
This uses an absolute estimate only for the geometry, never for \(E\) itself.

\emph{Step 2: a reflection.}
We pass to the scaled plane \(w=Q_*t\) and write the physical data without stars.
Put
\[
 \beta=Qb_*,\qquad \widehat S(w)=Qf_*(w)^2,\qquad \widehat\Psi(w)=h_*\Big(\sqrt{\overline w/Q}\Big),\qquad \Phi(w)=Q\phi_*(w/Q).
\]
The map \(\widehat\Psi\) is antiholomorphic on the lower half-plane and fixes \(\beta\).
It satisfies \(\Phi(\widehat\Psi^2w)=\mu\Phi(w)\), and its local inverse is \(w\mapsto\overline{\widehat S(w)}\).
For the chosen parity let \(m\) be the seed index and put
\[
 \sigma=\frac{\Phi(QY_m)}{\overline{\Phi(QY_m)}},\qquad \mathcal R(w)=\Phi^{-1}\big(\sigma\overline{\Phi(w)}\big),
\]
where \(\mathcal R\) is defined near \(\beta\).
The next lemma continues \(\mathcal R\) along a path in the \(w\)-plane from \(\beta\) to \(b_*\).
Along this path the point \(y\) of the upper half-plane with \(h_*(y)=w\) tends to infinity.
Everything in the lemma takes place in the \(w\)-plane.

\begin{lemma}\label{le:reflection}
Let \(L_0\) be the segment from \(Q\beta\) to \(\widehat\Psi(Q\beta)\), and put
\[
 \gamma=\bigcup_{j\ge0}\widehat\Psi^j(L_0),\qquad \gamma_0=\{w/Q:w\in\gamma\}.
\]
Then \(\gamma\) is a path from \(Q\beta\) to \(\beta=Qb_*\) in the lower half of the disk \(|w|<1.79\).
Its image \(\gamma_0\) under \(w\mapsto w/Q\) is a path in the lower half-plane from \(\beta\) to \(b_*\).
The map \(\mathcal R\) continues along \(\gamma_0\) and to a neighborhood of its endpoint \(b_*\), with values strictly in the lower half of the disk \(|w|<1.79\).
For \(w\in\gamma_0\) let \(y=f_*(w)\) be the point of the upper half-plane with \(h_*(y)=w\).
Then \(y\) tends to infinity in the upper half-plane as \(w\) tends to \(b_*\) along \(\gamma_0\).
\end{lemma}

\begin{proof}
We prove the assertions about \(y\) and reduce the rest to a finite computation.
On \(v\in L_0\) we have \(|v|<1.7\) and \(|f_*(v)^2|<1.7\), with \(\Re f_*(v)>0\) and \(\Im f_*(v)>0\).
So \(z=f_*(f_*(v)^2)/q_*\) has positive imaginary part, \(h_*(q_*z)=f_*(v)^2\), and \eqref{eq:hfix} gives \(h_*(z)=v/Q\).
The next piece uses
\[
 \widehat\Psi(Qh_*(y))/Q=h_*(\bar y/q_*),\qquad \Im y>0,
\]
which is again \eqref{eq:hfix}.
The initial value curve is compact in the open upper half-plane.
Hence the values \(y\) tend uniformly to infinity on successive pieces of \(\gamma_0\), and the points of \(\gamma_0\) tend to \(b_*\).
This proves the assertions about \(y\).

The remaining assertions are finite checks with disks, using the polynomial \(p\) and the errors of Section~\ref{su:lanford}.
Appendix~\ref{su:Acovering} states the rules of the disk arithmetic and the five groups of inequalities that are checked.
They place \(\beta\) in a disk of radius \(3\cdot10^{-6}\), enclose the two phases \(\sigma\), cover \(L_0\) by \(100\) disks and follow each of them under \(\widehat\Psi\) to within \(0.005\) of \(\beta\).
These disks cover \(\gamma\) and have modulus below \(1.7\).
Since \(L_0\) lies in the lower half-plane and \(\widehat\Psi\) maps the lower half-plane into itself, \(\gamma\) lies in the lower half of \(|w|<1.79\).
Each of these disks, divided by \(Q\), is a disk about a piece of \(\gamma_0\).
The terminal disk of radius \(0.005\) about \(\beta\), divided by \(Q\), is a neighborhood of \(b_*\).
On each of these divided disks eight steps of \(\widehat\Psi\), the reflection, and eight steps of \(w\mapsto\overline{\widehat S(w)}\) are enclosed.
All outputs lie strictly below the real line with modulus below \(1.79\).
This finite composition agrees with \(\mathcal R\) near \(\beta\), because eight steps in \(\Phi\) multiply by the positive number \(\mu^4\).
The same formulas on overlapping open neighborhoods give the continuation along \(\gamma_0\), including a neighborhood of \(b_*\).
No global inverse of the linearizing coordinate outside its image is used.
\end{proof}

Let \(G_*\) be the sum \eqref{eq:sums} formed with the physical inverse iterates and the tested defect.
It is holomorphic on both open half-planes, because \(\Ps\) interchanges them and has bounded image.
Enlarge the fixed disk so that it contains that image strictly.
For \(w=Q\Ps^2(t)\) near \(\beta\) put
\[
 \mathcal H(w)=E\big(f(w)^2\big)+qE(w/Q)+q^2G_*(w/Q).
\]
Since \(S(\Ps^2t)=\Ps t\), we have \(f(w)^2=\Ps t\).
By \eqref{eq:EG} applied twice,
\[
 G_*(t)=E(\Ps t)+qG_*(\Ps t)=E(\Ps t)+qE(\Ps^2t)+q^2G_*(\Ps^2t)=\mathcal H(w).
\]
Because \(\Phi(w)=Q\phi_*(w/Q)=Q\mu\phi_*(t)\), we get \(\mathcal H(w)=D_*\big(\Phi(w)/(Q\mu d_*)\big)\).
Moreover \(\Phi(QY_m)=Qd_*\), so
\[
 \frac{\Phi(\mathcal R(w))}{Q\mu d_*}\ \text{is}\ \frac{\sigma\overline{\Phi(w)}}{Q\mu d_*}=\overline{\Big(\frac{\Phi(w)}{Q\mu d_*}\Big)} .
\]
Therefore \(\mathcal H(w)-\overline{\mathcal H(\mathcal R(w))}=D_*(z)-D_*^\#(z)\) with \(z=\Phi(w)/(Q\mu d_*)\).
By Step~1,
\begin{equation}\label{eq:I2}
 \big|\mathcal H(w)-\overline{\mathcal H(\mathcal R(w))}\big|\le CLe^{-cM}
\end{equation}
on a fixed disk about \(\beta\).

\emph{Step 3: recovery on one circle.}
Let \(\mathcal H^-(w)=\mathcal H(w)-\overline{\mathcal H(\mathcal R(w))}\) be the function inside the modulus in \eqref{eq:I2}.
It is a holomorphic function of \(w\).
Lemma~\ref{le:reflection} continues \(\mathcal H^-\) along the path \(\gamma_0\) from \(\beta\) to \(b_*\).
On \(\gamma_0\) pull it back by \(w=h_*(y)\), with \(y\) as in the lemma.
In the first term of \(\mathcal H\) the argument is \(f(w)^2=y^2\), so this term is \(E(y^2)\).
In the reflected expression \(f\) is evaluated at \(\mathcal R(w)\), so by the lemma it is always the regular disk germ on \(|w|<1.8\).
On a neighborhood of the endpoint \(b_*\) of \(\gamma_0\), the reflected expression and the last two summands of \(\mathcal H\) are regular.
All their defect arguments lie in some fixed disk \(\mathbb D_d\) with \(d>r\).
This uses that \(b_*\) lies strictly in the lower half-plane and that the images of \(\Ps\) are bounded.
The same \(d\) works along the whole path for both parities, by compactness.

Choose \(Y\) large and follow the path in the variable \(y\) up to its first hit of \(|y|=Y\).
Then follow the closed upper semicircle \(|y|=Y\), avoiding the discrete corner radii.
Since \(h_*(y)\to b_*\) as \(y\to\infty\), including both edges, this semicircle is mapped into the end neighborhood above.
At its two real endpoints use the finite regular upper-side continuations of \(h_*\).
All terms of \(\mathcal H^-\) other than \(E(y^2)\) are bounded on the semicircle by \(C_1\|E\|_{\mathbb D_d}\).
Here \(C_1\) is independent of \(Y\), because the sums defining \(G_*\) are geometric.
Require \(Y^2>2C_1d\) and \(Y^2>d\).
Then fix \(R_\sharp>Y^2\) large enough for the paths with collars and for the local arguments of Step~1.

On these fixed paths \(|\mathcal H^-|\le CL\).
Propagation of \eqref{eq:I2} along finite chains of disks, by the rule of Section~\ref{su:propagation}, gives \(|\mathcal H^-|\le C'Le^{-c'M}\) on the semicircle.
Hence
\[
 |E(y^2)|\le C'Le^{-c'M}+C_1\|E\|_{\mathbb D_d}\qquad(|y|=Y,\ \Im y\ge0).
\]
Squaring maps the semicircle onto the full circle \(|t|=Y^2\).
Put \(Z=\|E\|_{\mathbb D_{Y^2}}\).
The maximum principle gives \(Z\le C'Le^{-c'M}+C_1\|E\|_{\mathbb D_d}\).
Since \(E(0)=0\), Schwarz's lemma gives \(\|E\|_{\mathbb D_d}\le(d/Y^2)Z\).
So
\[
 Z\le C'Le^{-c'M}+C_1\frac d{Y^2}Z\le C'Le^{-c'M}+\tfrac12Z .
\]
Absorbing the last term, \(Z\le2C'Le^{-c'M}\).
Since \(d>r\), this proves \(\|E\|_{\mathbb D_r}\le CLe^{-c'M}\) with no small-norm alternative.
The argument used one fixed physical continuation of a linear expression.
It imposed no additional continuation on the tested inverse.
This proves Proposition~\ref{pr:disk}.
\end{proof}

The proposition gives the disk law for real windows at every radius \(R\ge2R_0\), as used in Section~\ref{se:laws}.
It is asserted relative to a fixed larger disk.
A homogeneous version on every thin neighborhood is not asserted.
\section{The upper bounds}\label{se:laws}

We now derive the upper estimates of Theorems~\ref{th:laws} and~\ref{th:masks} from Theorem~\ref{th:relative}.
The estimates use only the number \(M\) of observed levels.
They hold for every set of levels, with no condition on the gaps.

\subsection{A fixed bounded domain}\label{su:bounded}

Take \(\Omega=O\) and \(L=\|E\|_O\le A\).
Either line of \eqref{eq:rel} gives \(X\le Ce^{-\eta M}\), also in the alternative \(L\le e^{-bM^2}\) since then \(X\le L\).
Here \(K\) contains \(J\).
By \eqref{eq:coord}, the profile error on \(J\), the two scale errors and \(\|E\|_K\) are all at most \(C'e^{-\eta M}\).
Hence \(U\le Ce^{-\eta F(M)}\) with \(F(M)=M\).

\subsection{Disks}\label{su:disks}

Take \(\Omega=\mathbb D_{R_0}\) in Theorem~\ref{th:relative} and fix the local allowance \(A_0=A\) for (D) and \(A_0=A\exp(\tau R_0^p)\) for (E).
Put \(X=\|E\|_{\mathbb D_r}\) and \(A_R=\|E\|_{\mathbb D_R}\).
For exact marks, absorb the constant in the relative estimate to get \(X\le Le^{-\eta_1M}\) for large \(M\).
Hadamard's three circles theorem gives
\[
 L\le X^\theta A_R^{1-\theta},\qquad 1-\theta=\frac{\log(R_0/r)}{\log(R/r)} .
\]
Therefore
\begin{equation}\label{eq:threecircles}
 X\le A_R\exp\Big(-\eta_1M\frac{\log(R/r)}{\log(R_0/r)}\Big).
\end{equation}
The exponent is comparable to \(Ms\).
The zero case follows from \eqref{eq:coord}.
For real windows Proposition~\ref{pr:disk} replaces Theorem~\ref{th:relative} on the fixed disk \(\mathbb D_{R_\sharp}\).
Apply the same three circles argument between \(\mathbb D_r\), \(\mathbb D_{R_\sharp}\) and \(\mathbb D_R\) for \(R\ge2R_\sharp\).
For \(2R_0\le R\le2R_\sharp\) the original relative estimate suffices, with the alternative \(L\le e^{-bM^2}\) covering \(s\le c_0M\).
This gives \(U\le Ce^{-\eta Ms}\) at every \(R\ge2R_0\).

\subsection{The entire envelope}\label{su:entire}

Take \(R=M^{1/p}\) for large \(M\) in \eqref{eq:threecircles}.
The cost \(\log A_R\le\log A+\tau M\) leaves a strictly negative term of order \(M\log M\).
The tiny-norm alternative is stronger.
Hence \(U\le Ce^{-\eta M\log(2+M)}\).

\subsection{Consequences}\label{su:consequences}

Inverting \eqref{eq:sandwich} as \(\epsilon\downarrow0\) shows that the least prefix length guaranteeing worst error at most \(\epsilon\) has order \(\log(1/\epsilon)\) in case (B).
In case (E) it has order \(\log(1/\epsilon)/\log\log(1/\epsilon)\).
The comparison \(I\le H\) gives necessity.

The disk comparison excludes one universal exponential base across all fixed disks.
Fix a lower exponent on one disk.
Then choose a larger fixed disk whose upper exponent in \eqref{eq:threecircles} exceeds it.

For exact marks even a bounded count on growing disks has the separate order \(1+\log(R/R_0)\) as \(R\to\infty\).
The reason is that the defect vanishes at \(0\).
Schwarz's lemma on \(\mathbb D_R\) and \eqref{eq:coord} give \(\|E\|_{\mathbb D_{R_0}}\le(R_0/R)A\).

Also the prefix laws depend on the same \(M\) and \(F\) in the three cases, so the order of the negative logarithm is determined by \(M\) alone.
This is the upper half of the mask statement in Theorem~\ref{th:masks}.
The lower half is proved in Section~\ref{se:construction}.
The two together give the following criterion.
The prefix order \(F(N)\) holds for a mask exactly when \(F(M)\) is comparable to \(F(N)\).
For \(F(m)=m\) and \(F(m)=ms\) this means \(\liminf M/N>0\).
For \(F(m)=m\log(2+m)\) the same condition is needed, since \(M\log(2+M)\asymp N\log(2+N)\) holds exactly when \(M\asymp N\).
For (B) and (E), convergence \(U\to0\) is equivalent to \(M\to\infty\), and subsequences with bounded \(M\) retain a fixed ball by Section~\ref{se:construction}.
\section{The lower bounds}\label{se:construction}

The lower bounds need profiles that satisfy all prescribed marks exactly.
Their defects must be polynomials of controlled degree and size.
Their scales must fill a ball of the stated radius.
We first show that double zeros of the defect at the moving centers suffice.
Then we build such defects.
Finally we price them on each prior, and we treat arbitrary masks.

\subsection{Moving centers and one common inverse}\label{su:centers}

Fix \(\Omega\supset\overline{\V_*}\), equal to \(O\) in case (B) and to \(\mathbb D_{R_0}\) in the other cases.
Take a sufficiently small real defect on \(\Omega\) vanishing at zero and its profile from Section~\ref{su:coordinate}.
Put
\begin{equation}\label{eq:centers}
 Z_1=h(0)/Q,\qquad S(Z_j)=\overline{Z_{j-1}}\quad(j\ge2),
\end{equation}
on the branches near the physical centers.
The first center is a double zero of \(S\).
After it every inverse step is regular.
The first two centers are real.
The center map is Lipschitz from the sup norm on \(\Omega\) to the maximum norm of any finite list, with one common constant.
On the tail the input error per step is at most \(C\|\Delta E\|_\Omega\), and previous errors are multiplied by a fixed contraction.

\begin{proposition}\label{pr:suff}
For all large \(N\), the conditions
\begin{equation}\label{eq:zeros}
 E(Z_j)=E'(Z_j)=0,\qquad 1\le j\le N,
\end{equation}
suffice for a single inverse to \(\{\Im z>0,\ |z|<ca^{-N}\}\) with genuine square-root singularities at exactly \(q^{-1},\ldots,q^{-N}\).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{pr:suff}]
The proof has four steps.
We first fix an annulus in the physical plane and a direct function \(F\) near its image.
We then show that the inverse of \(F\) exists on each closed side, with square roots at the prescribed values.
Next we glue the inverses over the rescaled annuli.
Finally we show that the result is univalent.
The profile \(f\) is real and close to \(f_*\) on \(J\), and its defect \(E\) is small on \(\Omega\) and vanishes at zero.
The maps \(S\), \(\Ps\), \(W_\pm\), \(b_f\) and the sums \eqref{eq:sums} are those of Sections~\ref{se:profiles} and~\ref{se:stationary}.

\emph{Step 1: an annulus and a direct function.}
Fix \(1<c_-<c<c_+<1/a_*\).
Choose \(m\) so large that both closed sides of the annulus
\begin{equation}\label{eq:annulus}
 l_0=c_-a_*^{1-m}\le|z|\le u_0=c_+a_*^{-m}
\end{equation}
are mapped by \(h_*\) strictly inside the disks \(W_\pm\).
This is possible because \(h_*(z)\to b_*\) as \(z\to\infty\) in the upper half-plane and \(h_*(z)\to\overline{b_*}\) in the lower one.
The annulus contains the single physical site \(x_m^*=q_*^{-m}\).
We have \(a_*^{1-m}<l_0<a_*^{-m}<u_0<a_*^{-1-m}\), \(l_0/a_*<u_0\) and \(u_0a_*^m>c\).
These strict inequalities persist for \(a\) near \(a_*\), after shrinking the neighborhood of \(f_*\).

Let \(K_0\) be the physical image under \(h_*\) of the closed upper half-disk of radius slightly larger than \(u_0\), taken together with its reflection.
The radius is below the next site \(q_*^{-m-1}\).
By \eqref{eq:hfix}, \(Q_*K_0\Subset\V_*\) and \(S_*K_0\subset K_0\).
Moreover \(S_*^{d_0}K_0\Subset\V_*\) for a fixed \(d_0\).
Indeed each application of \(S_*\) corresponds to a multiplication of the argument by \(q_*\), and after enough multiplications the bounded arguments lie in the disk about \(0\) on which \(h_*\) is the interval germ.
Choose a hyperbolic tube about the interval that contains the terminal compact set and the scaled arguments in its interior.
The inclusions are strict, so they persist for the nearby profile \(f\) on a neighborhood of \(K_0\).
By \eqref{eq:ext} the function \(f\) extends to this neighborhood.
On a neighborhood of \(K_0\) put
\begin{equation}\label{eq:Fdirect}
 F(t)=q^{-d_0}\Big(f(S^{d_0}t)-\sum_{i=0}^{d_0-1}q^{d_0-1-i}E(S^it)\Big).
\end{equation}
Replacing \(d_0\) by \(d_0+1\) does not change \(F\), by \eqref{eq:ext}.
Hence \(F\) agrees with the interval germ of \(f\) on the overlap with the tube, and
\[
 F(St)=qF(t)+E(t)
\]
on all patches where both sides are defined.
At \(Z_1\) we have \(S(Z_1)=S'(Z_1)=0\), and \(F(0)=1\).

The first \(m\) designated points are critical points of \(F\) with critical value \(q^{-j}\) for \(1\le j\le m\).
We use \eqref{eq:centers}, the vanishing \eqref{eq:zeros}, reflection and differentiation in turn.
At \(Z_1\) we have \(F(0)=1=qF(Z_1)+E(Z_1)\), so \(F(Z_1)=q^{-1}\).
Differentiating \(F(St)=qF(t)+E(t)\) at \(Z_1\) gives \(F'(0)S'(Z_1)=qF'(Z_1)+E'(Z_1)\), hence \(F'(Z_1)=0\).
At \(Z_j\) with \(j\ge2\) the same relation and \(S(Z_j)=\overline{Z_{j-1}}\) give \(F(Z_j)=q^{-1}F(\overline{Z_{j-1}})\).
Differentiating gives \(qF'(Z_j)=F'(\overline{Z_{j-1}})S'(Z_j)\), and \(F'(\overline{Z_{j-1}})=0\) by induction.
Thus \(F'(Z_j)=0\) and by induction \(F(Z_j)=q^{-j}\).
The critical points are simple, because simplicity holds for \(f_*\) at the finitely many fixed charts and persists for \(f\) close to \(f_*\).

\emph{Step 2: inverse branches on a closed side.}
A \emph{closed side} is the closed upper or lower half-annulus in \eqref{eq:annulus}.

\begin{lemma}\label{le:Acover}
Let \(F\) be as in \eqref{eq:Fdirect}.
Assume that its critical points over the real values \(x\) in the annulus are simple and lie near the physical positions.
Assume also that the critical values are the real numbers \(x\).
Then \(F\) has an inverse branch \(B\) on each closed side of the annulus, with a square-root singularity at each such value \(x\).
The branches are uniformly close to the physical branch.
They are unique given their value at one point.
\end{lemma}

\begin{proof}
Cover a closed side by finitely many disks.
Take small disjoint corner disks about the physical critical values and finitely many regular patches covering the remainder.
Take slightly larger patches with strict margins.
On a regular patch the physical inverse has derivative bounded away from zero.
The inverse function theorem gives a branch of the inverse of \(F\) on a slightly smaller patch.
It is close to the physical one, since \(F\) is close to the physical direct function on the fixed collar.

Near a corner of value \(x\) with critical point \(Z\), write
\[
 1-F(t)/x=(t-Z)^2u(t),\qquad u(Z)\ne0.
\]
The factorization is analytic, and \(u\) stays close to the physical \(u\).
The function \(\varsigma(t)=(t-Z)\sqrt{u(t)}\) is a regular coordinate near \(Z\).
We have \(\varsigma^2=1-F(t)/x\).
Invert \(\varsigma\) at the square root of \(1-z/x\) selected by the physical side.
Since \(x\) is real, this square root is a single-valued branch on the open side of the plane.
It extends continuously to the corner.
Two branches of this kind are close on each smaller closed side, by uniform convergence of the regular coordinates and continuity of the selected roots as the real number \(x\) moves.

Arrange the overlaps away from the corner centers.
On a compact regular overlap, two inverse branches that are close to each other and to the physical branch agree, by local uniqueness of inverses of a function with nonvanishing derivative.
They then agree on the whole connected overlap, by the identity theorem.
Away from the listed corners, regularity also follows by differentiating \eqref{eq:hfix} after a long return to the interior.
The branches obtained on the patches therefore define one branch \(B\) on the closed side.
\end{proof}

\emph{Step 3: rescaled annuli and the gluing.}
For \(0\le j\le N-m\) form the corrected charts \(\mathcal F_j\) of \eqref{eq:sums} with the direct function \eqref{eq:Fdirect}, on the images under \(h_*\) of the two closed sides of \eqref{eq:annulus} with collars.
The correction term has norm at most \(\|E\|_\Omega/(1-|q|)\).
At \(Z_m\) and at its reflection each summand \(q^{i-1}E\circ\Ps^i\) vanishes doubly.
Indeed the successive inverse steps from \(Z_m\) hit the centers \(Z_{m-i}\) or their reflections, and \eqref{eq:zeros} applies.
Hence \(\mathcal F_j\) has the same critical point and value as \(F\) at \(Z_m\), namely a simple critical point with the value \(q^{-m}\).
Lemma~\ref{le:Acover}, applied with \(\mathcal F_j\) in place of \(F\), gives branches \(B_j\) of \(\mathcal F_j^{-1}\) on both closed sides with the same corner at \(q^{-m}\).
The control is uniform in \(j\), since \(\mathcal F_j\) differs from \(F\) by at most \(\|E\|_\Omega/(1-|q|)\) with all derivatives on the fixed collars.
On the rescaled annuli \(q^{-j}\{l_0\le|z|\le u_0\}\) put
\begin{equation}\label{eq:glue}
 h(z)=\Ps^jB_j(q^jz).
\end{equation}
At \(j=0\) this is the central branch of Lemma~\ref{le:Acover} and agrees with the germ at \(1\).

Adjacent annuli overlap in a connected half-annulus.
Choose a point \(w\) on the corresponding imaginary ray with \(l_0/a<|w|<u_0\), and put \(t=B_j(w)\).
Near this anchor, \(\Ps(St)=t\) and \(\mathcal F_{j+1}(St)=q\mathcal F_j(t)\), by \eqref{eq:Fdirect} and \eqref{eq:sums}.
By uniqueness of regular inverses \(B_{j+1}(qw)=St\) on a patch about the anchor.
Hence the definitions \eqref{eq:glue} for \(j\) and \(j+1\) agree near the anchor.
By the identity theorem they agree on the whole overlap.
Overlaps of non-adjacent annuli are reached through the intermediate annuli.

The outer radius of the last annulus is \(u_0a^{-(N-m)}\).
It exceeds \(ca^{-N}\) because \(u_0a^m>c\).
The central branch covers the radii up to \(u_0\).
Together the annuli and the central branch define one holomorphic function on \(\{\Im z>0,\ |z|<ca^{-N}\}\).
This function is the continuation of the germ \(h\) of \(f^{-1}\).

\emph{Step 4: univalence and genuine corners.}
Let \(\ell=N-m+d_0\).
The function \(F\) of \eqref{eq:Fdirect}, taken with the common length \(\ell\), is a left inverse of the function in \eqref{eq:glue} on all these images.
On a point \(\Ps^jt\), the first \(j\) steps of \(S\) return to \(t\) because \(S\Ps=\mathrm{id}\).
The remaining steps reach the invariant tube.
By telescoping \eqref{eq:Fdirect} the value of \(F\) is \(q^{-j}\mathcal F_j(t)\), which equals \(z\) when \(t=B_j(q^jz)\).
All steps use the same map \(S\), defined at the \(Q\)-scaled interior arguments.
So the continuation has a single left inverse on the union of its images, and it is univalent.
This needs no assumption on the necessity of \eqref{eq:zeros}.

Finally the derivative of each finite inverse iterate \(\Ps^j\) is nonzero.
Therefore the singularity of \(h\) over each point \(q^{-i}\), \(1\le i\le N\), has the same exponent \(1/2\) as the singularity of \(B_j\) at the corner.
It is a genuine square root.
This proves Proposition~\ref{pr:suff}.
\end{proof}

The proof used the vanishing \eqref{eq:zeros} only to know that each chart \(F\) and \(\mathcal F_j\) has a simple critical point with the real critical value \(q^{-i}\) at the designated point.
Any defect with this property gives the same conclusion.
Section~\ref{su:moving} uses this remark.

\subsection{Polynomial defects and a ball of scales}\label{su:polydefect}

Choose two nested closed ellipses with foci \(0\) and \(1\) in \(\V_*\), avoiding small disks about the physical centers and their reflections, with \(J\) inside the smaller one.
On the product of the first \(N\) center disks put
\[
 B_Z(t)=\prod_{j=1}^N(t-Z_j)^2(t-\overline{Z_j})^2 .
\]
The norm and Lipschitz constant of \(B_Z\) on \(\Omega\), and of \(1/B_Z\) on the larger ellipse, are at most \(e^{C_6N}\).
No separation between centers is used.

\begin{lemma}\label{le:W}
There is a real polynomial \(W_Z\) of degree \(O(N)\) with
\begin{equation}\label{eq:W}
 \|B_ZW_Z-1\|_J\le e^{-N},\qquad \|B_ZW_Z\|_\Omega+\mathrm{Lip}_Z(B_ZW_Z;\Omega)\le e^{C_7N}.
\end{equation}
\end{lemma}

\begin{proof}
Pull the reciprocal back by \(t=(2+w+w^{-1})/4\).
For ellipse radii \(1<r_e<R_e\) in this coordinate the Laurent coefficients of opposite indices coincide and are at most \(e^{C_6N}R_e^{-|k|}\) in modulus.
The same holds for differences divided by the tuple distance.
Truncate at \(\lceil C_8N\rceil\).
Each \(w^k+w^{-k}\) is a polynomial in \(t\) by the recurrence with trace \(4t-2\), with at most exponential growth in \(k\) on bounded \(\Omega\).
The omitted series on the smaller ellipse costs \(O(e^{C_6N}(r_e/R_e)^{C_8N})\).
The maximum principle gives the same error inside.
Make \(C_8\) large enough.
\end{proof}

Use the directions \(p_1,p_2\) of Lemma~\ref{le:rank} and put \(E_{Z,v}=B_ZW_Z(v_1p_1+v_2p_2)\) for \(v\in\R^2\).
For \(|v|\le e^{-C_9N}\) with \(C_9\) large, the center map \eqref{eq:centers} applied to this defect is a self-map of the product of disks with Lipschitz constant at most \(1/2\).
Its fixed point \(Z(v)\) varies continuously.
Thus \(E_v=E_{Z(v),v}\) vanishes at zero and satisfies \eqref{eq:zeros}.
There are fixed \(d_1,D_1,C_{10}>0\) such that for all these \(v\)
\begin{equation}\label{eq:scalemap}
\begin{split}
 &\deg E_v\le d_1N,\qquad \|E_v\|_\Omega\le e^{D_1N}|v|,\\
 &(a_v,\delta_v)-(a_*,\delta_*)=\Sigma_0v+\mathcal E(v),\qquad |\mathcal E(v)|\le C_{10}(e^{-N}|v|+|v|^2).
\end{split}
\end{equation}
Indeed on \(J\) the defect differs from \(v_1p_1+v_2p_2\) by \(O(e^{-N}|v|)\).
Increase \(C_9>D_1\) if needed.
For every \(0<t_N\le e^{-C_9N}\), the scale image of \(|v|\le t_N\) contains the ball of radius \(t_N/(2\|\Sigma_0^{-1}\|)\) about the physical pair, for large \(N\).
Given an increment \(y\) in that ball, the continuous map \(v\mapsto\Sigma_0^{-1}(y-\mathcal E(v))\) sends the closed parameter disk into itself.
It has a fixed point by Brouwer's theorem.
The result is uniform under shrinking \(t_N\).

\subsection{Pricing on each prior}\label{su:pricing}

On a bounded \(O\) take \(t_N=e^{-C_9N}\), increasing the constant to fit the allowance \(A\).
For disks, \eqref{eq:scalemap} is used on \(\Omega=\mathbb D_{R_0}\) only.
The maximum principle for polynomials gives \(\|E_v\|_{\mathbb D_R}\le e^{D_1N}|v|(R/R_0)^{d_1N}\).
Take \(t_N=e^{-C_9N}(R_0/R)^{d_1N}\).
This gives the lower bound \(e^{-CNs}\) at every radius \(R\ge2R_0\).
For the entire prior put
\[
 L_N=\max\Big(0,\ \sup_{u\ge R_0}\{d_1N\log(u/R_0)-\tau u^p\}\Big).
\]
For large \(N\) the maximizer is \(u=(d_1N/(p\tau))^{1/p}\), so \(L_N=(d_1/p)N\log N+O(N)\).
With \(t_N=e^{-C_9N-L_N}\) one has \(|E_v(z)|\le Ae^{\tau|z|^p}\) for all \(z\).
Exact marks satisfy every window.
This proves the lower bounds in Theorem~\ref{th:laws}, and the lower bounds of Theorem~\ref{th:masks} for a prefix.

\subsection{Arbitrary masks}\label{su:maskconstruction}

Let \(\mathcal I\) be any subset of \(\{1,\ldots,N\}\) with \(M\) elements.
Now the unobserved levels are a problem.
A critical value above the real line in a gap could destroy the specified inverse.
We make every unused critical value strictly lower, even if the last gap is infinite.
The correction uses the sum \(G\) of \eqref{eq:sums}.
Imposing zeros on selected summands only would give no such conclusion.
The construction has four parts: a coordinate in which the return is a rotation, a polynomial whose phase is controlled at every level, a polynomial defect whose sum realizes that polynomial, and a fixed-point argument that closes the scale equations.

\emph{Coordinates.}
Freeze a small real trial defect \(e\) vanishing at zero.
Let \(\hat\phi(t)=\phi(t)/\phi(Z_m)\), \(z_j=\hat\phi(Z_{m+j})\) and \(\rho=\sqrt\mu\).
The antiholomorphic return map is exactly \(z\mapsto\rho e^{i\theta}\bar z\) in this coordinate, so that
\(z_{2l}=\rho^{2l}\) and \(z_{2l+1}=\rho^{2l+1}e^{i\theta}\).
The angle \(\theta\) depends Lipschitz on \(e\), with \(|\theta-\theta_*|\le C\|e\|_\Omega\).
This follows from Cauchy's inequality for a complexified scalar variation of the defect.
For a real polynomial \(P\) define
\(\mathcal T_eP(z)=\sum_{l\ge1}q^{l-1}P(\Ps^l\hat\phi^{-1}(z))\).
It is real-linear with norm bounded by a fixed constant on the coordinate disk \(|z|\le R_2\), where \(1<R_1<R_2\) are close to \(1\).

\emph{A polynomial with controlled phase.}
Let \(\mathcal I_0=\{0\}\cup\{i-m:i\in\mathcal I,\ i>m\}\) be the set of marked offsets, and put \(n=M+1\).
For each \(j\in\mathcal I_0\) choose an integer \(k_j\) between fixed \(K\) and \(K'\), and put
\begin{equation}\label{eq:phasepoly}
 V(z)=-i\prod_{j\in\mathcal I_0}\big(e^{-ik_j\arg z_j}z^{k_j}-|z_j|^{k_j}\big)^2,\qquad\arg z_j\in\{0,\theta\}.
\end{equation}
Order the marked indices from largest to smallest separately on each parity.
Choose the increments \(k_j\) so that every partial sum \(s\) has \(|\arg\exp(2is\theta_*)|<1/20\).
This is possible by recurrence of \(\exp(2i\theta_*)\) in the compact group it generates.
Require \(2K'n|\theta-\theta_*|<1/20\).
Then for every unmarked \(l\ge1\), with \(x=|z_l|\),
\begin{equation}\label{eq:phaseprop}
 -\Im V(z_l)\ge\tfrac12|V(z_l)|,\qquad |V(z_l)|\ge e^{-Cn}x^{2K'n},\qquad |z_lV'(z_l)|\le Cn|V(z_l)|.
\end{equation}
Indeed at \(z_l\) the dominant squared factor for \(j<l\) is positive real.
For \(j>l\) its phase is \(2k_j(\arg z_l-\arg z_j)\).
Only the opposite parity contributes, and these indices form a controlled partial sum.
After removing the dominant factors the rest has factors \((1-u)^2\) with \(|u|\le\rho_+^{K|j-l|}\).
Its logarithm has modulus at most \(4\sum_{s\ge1}\rho_+^{Ks}/(1-\rho_+^{Ks})\), which is below \(1/10\) for \(K\) large.
No arithmetic condition on the angle is used.

\emph{Realizing the jets of the sum by one polynomial defect.}
We now find a real polynomial defect whose sum \(\mathcal T_eP\) is close to \(V\) and agrees with it to high order at the origin and at the marked points.
Put \(B(z)=z^{2K'n+2}\prod_{j\in\mathcal I_0}(z-z_j)^2\), so that \(\deg B\le2K'n+2+2n\).

\begin{lemma}\label{le:jets}
Let \(\eta_*\) be a fixed constant, taken sufficiently large.
For every real trial defect \(e\) with \(\|e\|_\Omega\le e^{-C_0n}\) and every \(v\in\R^2\) with \(|v|\le1\) there is a real polynomial \(P=P(e,v)\), continuous in \((e,v)\), such that
\begin{gather*}
 \deg P\le C_{\eta_*}n,\qquad\|P\|_\Omega\le e^{C_{\eta_*}n},\qquad P(0)=0,\qquad P(Z_i)=P'(Z_i)=0\ (1\le i\le m),\\
 \|P-v_1p_1-v_2p_2\|_J\le e^{-\eta_*n},\qquad\|\mathcal T_eP-V\|_{|z|\le R_1}\le e^{-\eta_*n},
\end{gather*}
and \(\mathcal T_eP-V\) is divisible, as a germ at the origin and at each \(z_j\), by \(B\).
Neither the degree nor the norm involves the smallest distance between the nodes \(z_j\).
\end{lemma}

\begin{proof}
\emph{Data on three compact sets.}
We first define the sets.
Let \(K_+=\hat\phi^{-1}(\{|z|\le R_2\})\), the closed disk in the coordinate \(\hat\phi\).
It lies in \(W_+\) and contains the seed point \(Z_m\) in its interior, since \(\hat\phi(Z_m)=1<R_2\).
Let \(K_-=\overline{K_+}\subset W_-\) be its reflection.
Let \(K_b=\Ps(K_-)\) be the \emph{successor disk}.
In the coordinate \(\hat\phi\) the map \(t\mapsto\Ps(\bar t)\) is \(z\mapsto\rho e^{i\theta}\bar z\), so \(K_b=\hat\phi^{-1}(\{|z|\le\rho R_2\})\subset K_+\), and \(S(K_b)=K_-\) because \(S\circ\Ps\) is the identity.
Its reflection is \(\overline{K_b}=\Ps(K_+)\subset K_-\).
Let \(J'\) be a slightly enlarged closed stadium about \(J\).
The three compact sets on which data are prescribed are \(J'\), \(K_b\) and \(\overline{K_b}\).
They are closed Jordan disks, pairwise disjoint because \(W_+\), \(W_-\) and \(J'\) are disjoint.

For a polynomial \(U(z)\) on \(|z|\le R_2\) write \(U_+(t)=U(\hat\phi(t))\) on \(K_+\), and let \(U_-(t)=\overline{U_+(\bar t)}\) be the reflected function on \(K_-\).
On \(K_b\) prescribe \(U_-(St)-qU_+(t)\), and on \(\overline{K_b}\) prescribe the reflected data \(U_+(St)-qU_-(t)\).
For \(t\in K_+\) the points \(\Ps^lt\), \(l\ge1\), lie alternately in \(\overline{K_b}\) and \(K_b\).
Under \(\mathcal T_e\) the sum of the prescriptions is therefore \(U\), by telescoping, including the first term \(U_+(t)\) at the original point \(t=\hat\phi^{-1}(z)\).
On \(J'\) prescribe \(v_1p_1+v_2p_2\).
The data are holomorphic on fixed separated collars.
They are bounded by \(e^{Cn}\) for \(U=V\), and by \(e^{Cn}\|U\|_{\rm coef}\) for \(\deg U<\deg B\), where \(\|U\|_{\rm coef}\) is the sum of the absolute values of the coefficients.
For the second kind of data prescribe zero on \(J'\).

\emph{Simultaneous approximation.}
Divide the prescriptions by the fixed polynomial that has a simple zero at \(0\) and double zeros at the first \(m\) centers and their reflections, counting real centers once.
The quotient is removable at zero, and all remaining denominators are separated on the collars after shrinking them.
Approximate the quotient by a polynomial and multiply back.
More explicitly, the three closed Jordan disks \(J'\), \(K_b\) and \(\overline{K_b}\) are disjoint and have connected complement.
Fix small contours in the collars enclosing the compact targets.
For each contour point \(\zeta\), Runge's theorem gives polynomials \(p\) in \(t\) with \(|1-(\zeta-t)p(t)|\le\tfrac12\) on the targets, and finitely many contour arcs suffice with fixed polynomials.
The kernel
\[
 p(t)\sum_{j=0}^{L-1}\big(1-(\zeta-t)p(t)\big)^j
\]
approximates \(1/(\zeta-t)\) with geometric error on the targets, and it has degree \(O(L)\) and norm \(e^{O(L)}\) on \(\Omega\).
Cauchy integration over the fixed contours, followed by real symmetrization, gives a continuous real-linear approximation operator.
For any fixed \(\eta_*'\) its error is \(e^{-\eta_*'n}\) times the norm of the data, and its cost is \(e^{C_{\eta_*'}n}\), by taking \(L=\lceil C_{\eta_*'}n\rceil\).
Call the polynomial produced for the data of \(V\) by this procedure \(P_0\), and let \(L_e\) denote the correction operator, which maps data of norm one to polynomials by the same procedure.
The errors of \(\mathcal T_e\) on \(|z|\le R_2\) obey the same estimates up to fixed factors.

\emph{The remainder operator.}
For analytic \(H\) on the larger disk, the unique remainder \(\mathcal R_BH\) modulo \(B\) of degree below \(\deg B\) is
\[
 \mathcal R_BH(z)=\frac1{2\pi i}\int_{|\zeta|=R_1}H(\zeta)\,\frac{B(\zeta)-B(z)}{(\zeta-z)B(\zeta)}\,d\zeta .
\]
This follows by subtraction from Cauchy's formula for \(H\) and for \(HB(z)/B(\zeta)\).
The operator into coefficient norm costs at most \(e^{Cn}\), since \(|B(\zeta)|\ge(R_1-1)^{\deg B}\) and the polynomial divided difference has coefficient sum at most \(e^{Cn}\).
On the real vector space of polynomials of degree below \(\deg B\), the operator \(\mathcal R_B\mathcal T_eL_e\) differs from the identity by at most \(\tfrac12\), if \(\eta_*'\) is chosen large.
So it is invertible.
Set
\[
 P=P_0+L_e\big(\mathcal R_B\mathcal T_eL_e\big)^{-1}\mathcal R_B\big(V-\mathcal T_eP_0\big).
\]
The correction data have norm at most \(e^{Cn-\eta_*'n}\) up to a fixed factor.
Their sup norm on \(R_2\) costs at most another \(e^{Cn}\), independently of \(\eta_*'\).
By construction \(\mathcal R_B(\mathcal T_eP-V)=0\), so \(\mathcal T_eP-V\) is divisible by \(B\).
The approximation bounds on \(J\) and for the sum, together with the coarse global bound, give the lemma on choosing \(\eta_*'\) last.
All contours are fixed.
Evaluation of the series is continuous by geometric convergence, so the coefficients depend continuously on \(e\) and \(v\).
\end{proof}

The high zero at the origin transfers the phase properties of \(V\) to the actual sum.

\begin{corollary}\label{co:jetsbound}
Put \(\widetilde V=\mathcal T_eP\).
Then on \(|z|\le1\),
\[
 |\widetilde V-V|+|z(\widetilde V'-V')|\le C(n+1)e^{-\eta_*n}|z|^{2K'n+2}.
\]
At every unmarked index \(l\) the inequalities \eqref{eq:phaseprop} hold for \(\widetilde V\) with phase constant \(1/3\) and enlarged other constants, and at every marked index \(\widetilde V\) vanishes doubly, including the seed.
\end{corollary}

\begin{proof}
The difference \(\widetilde V-V\) is divisible by \(z^{2K'n+2}\), is bounded by \(e^{-\eta_*n}\) on \(|z|\le R_1\), and has the bound from Lemma~\ref{le:jets}.
Schwarz's lemma applied to the quotient by \(z^{2K'n+2}\) on \(|z|\le R_1\) gives the first term, and Cauchy's estimate gives the second.
At an unmarked index \(x=|z_l|\) the bound \(|V(z_l)|\ge e^{-Cn}x^{2K'n}\) of \eqref{eq:phaseprop} dominates the error \(C(n+1)e^{-\eta_*n}x^{2K'n+2}\) once \(\eta_*\) is large, so the phase and size conditions survive.
At a marked index the double zero of \(V\) at \(z_j\), together with the divisibility by \((z-z_j)^2\), gives a double zero of \(\widetilde V\).
The extra zero was imposed on the error, so the displacement at the limit need not vanish.
\end{proof}

\emph{Closing the equations.}
Let \(0<\lambda\le e^{-C_1n}\) and let \(|y|\le\lambda/(2\|\Sigma_0^{-1}\|)\) be a desired scale increment.
Write \(\mathcal S(E)\) for the scale increment \((a,\delta)-(a_*,\delta_*)\) of the profile with defect \(E\).
Apply Brouwer's theorem to
\((e,v)\mapsto\big(\lambda P(e,v),\ \Sigma_0^{-1}(y/\lambda-[\mathcal S(\lambda P(e,v))/\lambda-\Sigma_0v])\big)\)
on the product of the trial ball \(\|e\|_\Omega\le e^{-C_0n}\) with \(|v|\le1\).
At a fixed point the defect is \(E=\lambda P\), all coordinates used are its own, and its scales are exact.

\emph{The unmarked levels.}
On the seed chart \(F\) has critical point \(Z_m\) with value \(q^{-m}\), and so does \(\mathcal F_\infty=F-G\) because \(G=\lambda\widetilde V\circ\hat\phi\) there.
For the observation at \(m+j\), the stationary value of \(q^{-j}\mathcal F_j\) is
\begin{equation}\label{eq:A5}
 q^{-m-j}+\lambda\widetilde V(z_j)+O\big(|q|^j\lambda^2|z_j\widetilde V'(z_j)|^2\big).
\end{equation}
At marked indices the value and the critical point are exact.
At the others the error divided by \(\lambda|\widetilde V(z_j)|\) is at most \(C\lambda n^2e^{Cn}<1/6\).
Hence the critical value is strictly below the real axis in the upper observation plane.
The covering of Section~\ref{su:centers} applies again.
In a corner disk the regular square-root coordinate is inverted at a root centered at a value on or outside the chosen open half-disk.
That half-disk is simply connected and avoids the center.
One can glue all annuli, with a common left inverse on each finite union.
The new critical values in the gaps allow regular continuation across the real points there.
This gives one inverse on the whole upper half-plane.
Pricing the degree \(C_{\eta_*}n\) and norm \(\lambda e^{C_{\eta_*}n}\) as in Section~\ref{su:pricing} proves the lower bounds of Theorem~\ref{th:masks}.
In particular no density of the mask in shorter intervals and no bound on the largest gap is needed.
\section{Every even order and periodic return}\label{se:universal}

The results above concern period doubling with a quadratic critical point.
We now extend the exact-position laws to every fixed even critical order and every periodic return.
We also show that no absolute law is common to all of them.
After the statement, Section~\ref{su:counter} gives the counterfamilies, Sections~\ref{su:geom} and~\ref{su:hyp} transfer the physical inputs, and Sections~\ref{su:multiple} to~\ref{su:evenmasks} adapt the upper and lower bounds.

\subsection{Setting and statement}\label{su:univstate}

Fix an even integer \(d\ge2\).
Fix a real periodic point of the unimodal renormalization horseshoe of Avila and Lyubich \cite{AL11}.
Take one full period of renormalization, of total dynamical return time \(p\), the product of the successive return times.
In coordinates with critical value \(1\), write \(g(x)=f(x^d)\).
For a tested profile define
\begin{equation}\label{eq:Bdefs}
\begin{split}
 &H_f(t)=f(t)^d,\quad q=g^{\circ p}(0),\quad a=|q|,\quad Q=q^d,\\
 &A_i=H_f^{\circ i}\circ(Q\,\mathrm{id})\ (0\le i<p),\quad S=A_{p-1},\quad E=f\circ S-qf .
\end{split}
\end{equation}
Then \(E(0)=0\) and \(q\) has the physical sign.
The second scale is the simple full-return expanding multiplier of
\(T_fv=\sum_{i=0}^{p-1}(v\circ A_i)/A_i'\).
The spatial scale is \(a\).
For \(p=2\) these conventions give the experiment of Section~\ref{su:results} with \(Q=a^d\).
In general \(f(1)\) is only the second critical iterate.

Take the inverse of \(f\) at \(1\) and the same upper continuation to radius \(ca^{-N}\), and observe nonextendibility at \(q^{-i}\).

\begin{theorem}[Theorem~\ref{th:universal}, precise form]\label{th:univprecise}
With these conventions all three prefix laws \eqref{eq:sandwich} hold for exact positions, at every outer radius.
In the comparison \(I\le H\) a factor \(C_p\) is allowed on the right, since \(g^{\circ p}(0)\) is locally Lipschitz in the profile norm.
The upper bounds use the number of observed levels with no condition on the gaps, and the relative estimate \eqref{eq:rel} for exact marks holds.
The lower construction uses degree \(O(N)\).
For period doubling in every fixed even order the prefix may be replaced by an arbitrary mask in the lower bounds, as in Theorem~\ref{th:masks}.
Constants can be made common on every finite list of orders and periodic returns.

There is no positive uniform lower bound for the absolute centered inradius at any fixed \(N\) over all stationary quadratic types.
The infimum is also zero over periodic orbits of unbounded least period on a suitable fixed two-symbol quadratic horseshoe.
Thus there is no uniform two-sided rate of the stated kind, even with a different positive function of \(N\).
\end{theorem}

The exact-site hypothesis is essential for \(d\ge4\), where a perturbation can split the critical point.
We do not assert the fixed-tolerance theorem for other orders.

\subsection{Counterfamilies to a common law}\label{su:counter}

Take the quadratic stationary maps of return time \(p\) closest to the Chebyshev map, with critical itinerary positive at time one and negative at times \(2,\ldots,p-1\).
By Avila and Lyubich \cite[Section 4.1, Lemma 4.1(5)]{AL08} their signed scales \(\lambda_p\) tend to zero.
In the normalization \(g_p(x)=f_p(f_p(0)x)/f_p(0)\) of that paper one has \(g_p^{\circ p}(0)=\lambda_p\).
A centered Euclidean ball of radius larger than \(|\lambda_p|\) contains a pair with negative spatial scale.
Hence \(I_{p,N}\le|\lambda_p|\to0\) for every prior and every \(N\).
The reference itself meets the exact observations by Section~\ref{su:geom}.
No common bound on the images of the inverse can hold either.
By the same lemma the normalized maps tend on the real interval to \(1-2x^2\).
The inverse profiles then converge on \(0<y<1\) to \((1-y)/2\).
A common bound on the images would give a bounded normal limit on the half-planes across that interval, contradicting the identity theorem.

Alternatively take primitive periodic words with \(r-1\) doublings followed by one tripling.
On the compact horseshoe on those symbols each one-step spatial magnitude is at most \(\kappa<1\), by continuity on the two compact cylinders and strict restriction.
The full-period magnitude is the product of these \(r\) factors, by conjugating successive returns with linear changes of scale.
Thus \(I\le\kappa^r\) even with bounded combinatorics.
This uses least periods and does not recount a fixed orbit.
For the separate issue of unbounded order, Levin and \'Swi\k{a}tek \cite[Theorem 1 and (3)]{LS} give \(a_d=\tau_d^{-1/d}\to1\) for a fixed type.
So the restriction on \(c\) has no common choice there.
These obstructions concern the absolute inradius.
They assert nothing about a rescaled relative metric.
This proves the second paragraph of Theorem~\ref{th:univprecise}.

\subsection{Inverse geometry for a long return}\label{su:geom}

Let \(g:U\to V_0\) be the standard real connected-filled-set representative of the periodic point, proper of degree \(d\) with sole critical point \(0\).
Its filled interval is \([-\beta,\beta]\) with \(g(\pm\beta)=-\beta\) and \(\beta>1\).
Since the critical orbit is infinite and recurrent, \(g(1)>-1\).
So \([-1,1]\) is forward invariant.
The scaling of the central copy gives
\begin{equation}\label{eq:B2}
 g^{\circ p}(qx)=qg(x),\qquad 0<|q|<1 .
\end{equation}
It implies the \(d\)-fold symmetry.
A first Taylor term of degree \(l\) not divisible by \(d\) would require \(q^{l-d}=1\).
The local rotations are deck transformations on \(U\), by the uniformization of the proper map as a power.
Hence \(g(x)=f(x^d)\) on \(U\) with a univalent defactored inverse \(h_0\).

For a large radius \(L\) choose \(n\) with \(|q|^nL\) inside \(V_0\).
The map \(t\mapsto q^{-n}g^{\circ p^n}(q^nt^{1/d})\) is single-valued on its natural preimage domain.
Each critical point other than \(0\) has local degree exactly \(d\), because an orbit meets \(0\) at most once.
Inverting over the open upper half-disk near \(1\) gives one branch by covering theory.
At each real point the proper map has either a regular inverse or a regular coordinate in a \(d\)-th root.
All these inverses agree as \(L\) increases.
Each finite closed side is injective by the common left inverse.

The return at infinity follows as for period doubling.
Put \(\epsilon_i=\mathrm{sign}\,g^{\circ i}(0)\), \(w_{p-1}=\epsilon_{p-1}t^{1/d}\), \(w_i=\epsilon_ih(w_{i+1})^{1/d}\) and \(\Ps(t)=Q^{-1}h(w_1)\).
Then \(h(z)=\Ps(h(qz))\) and \(S(h(z))=h(qz)\).
The self-map \(\Ps^2\) of the lower half-plane has an interior attracting fixed point.
A boundary attractor is excluded by three facts.
A negative real input becomes nonreal at the first root and stays so.
A real cycle on the finite closed side would act as \(y\mapsto y/q\) in value coordinates, so only \(h(0)\) is possible, and its multiplier \(q^{-2}\) exceeds \(1\).
At infinity the first root takes \(-iY\) to a ray of modulus \(Y^{1/d}\), and the remaining maps are half-plane contractions, while the Julia inequality would need growth at least \(Y\).
Denjoy--Wolff and strict Schwarz contraction give uniform convergence, a finite gap, a bounded image, and two distinct limit points at infinity.
Finally \(q^{-1}\) is a genuine corner of exponent exactly \(1/d\).
For doubling the corners are exactly the geometric sequence of exponent \(1/d\), by Buff \cite{Buff}.

\subsection{Hyperbolicity and the two scales}\label{su:hyp}

All \(A_i\) are holomorphic self-maps of \(\V\) preserving \([0,1]\), and the intervals \(A_i[0,1]\) are separated.
An endpoint contact would repeat a critical orbit value.
So every derivative \(A_i'\) is nonzero on the interval and no \(A_i\) is an automorphism.
Take a thin closed hyperbolic tube \(J\) about \([0,1]\).
Then \(A_iJ\Subset J^\circ\).
Hold \(q\) fixed and differentiate \(\mathcal N(f)=f\circ S/q\).
The frozen derivative \(D_q\mathcal N\) satisfies
\(D_q\mathcal N(f'v)=f'T v\) and \(D_q\mathcal N\pi=\pi\) with \(\pi(t)=f(t)-dtf'(t)\).
Freeing \(q\) subtracts \(\pi\dot q/q\).
So the normalized derivative \(D\mathcal N\) is the quotient by the scaling line.

By Gorbovickis and Yampolsky \cite[Definitions 1.3--1.6 and Theorem 1.7]{GY}, for a finite alphabet and an exactly even exponent the iterate of their renormalization operator \(\mathcal R_{\rm GY}\) is hyperbolic on analytic spaces in endpoint coordinates.
Its unstable dimension is one.
The change of normalization \(\iota\) to critical-value coordinates is injective and has dense range.
For a power \(l\) of the full return, \((D\mathcal N)^l\iota=\iota D\mathcal R_{\rm GY}^{lr}\), with \(r\) the word length.
The spectral projection at modulus at least one therefore sees only the unstable line.
Hence \(D\mathcal N\) has one simple multiplier of modulus greater than one and no other spectrum of modulus at least one.
This uses hyperbolicity at the fixed point only.
No hybrid membership of a tested profile is needed.

As a result \(DE=q(D\mathcal N-I)\) is invertible, \eqref{eq:coord} holds for \eqref{eq:Bdefs}, and the scale differential has rank two.
For the rank, vary \(f\) only on the penultimate input \(A_{p-2}J\), with zero variation at all \(A_i(0)\).
Then \(\dot q=0\) and one can prescribe \(\psi=\dot S\) with \(\psi(0)=0\).
The closure of the tests of \((DT)v\) contains \(-v(S)\psi'/(S')^2+v'(S)\psi/S'\).
Taking \(\psi=v(S)w\) with \(w(0)=0\) gives all polynomial multiples of \(v(S)^2\).
A left eigenfunctional that killed this ideal would be a finite sum of jets.
Under \(T^*\) a highest jet at each support point produces a highest jet at each of its \(p\) distinct images.
There are no collisions by disjointness and univalence of the \(A_i\), so the support could not be invariant.
This gives rank two.

\subsection{Perturbed profiles: the evaluation tree and a multiple root}\label{su:multiple}

For a perturbed profile the continuation equation is
\begin{equation}\label{eq:B5}
 f(t)=q^{-1}\big(f(A_{p-1}t)-E(t)\big).
\end{equation}
Compact inclusion of every intermediate argument on the entire closed side is not available.
We replace it by the following finite tree.
Let \(K_L\) be the two physical closed inverse sides through a fixed finite radius \(L\), as in Section~\ref{su:geom}, with room at the outer circle.
Each finite composition of the maps \(A_i\) on a side has continuous traces, remaining in the closure of the image domain.
We interpret the compositions by limits from inside.
At depth \(n\) their values at \(t=h(z)\) are
\begin{equation}\label{eq:B6}
 \big(g^{\circ k}(q^nt^{1/d})\big)^d,\qquad0\le k<p^n .
\end{equation}
For \(k=0\) this is \(Q^nt\).
This is the base-\(p\) expansion of the iterate by \eqref{eq:B2}, first near \(z=1\), and then by continuation over the open half-disk.
The outputs \(g^{\circ(k+1)}(q^nt^{1/d})\), before raising to the \(d\)-th power at the next step, are precisely \(f\) of the corresponding arguments.
For nonreal \(z\) they are nonreal, by reality of the remaining orbit.
At a real edge they lie in the filled set by the choice of \(n\), so each is either nonreal, or in \([-\beta,\beta]\) and strictly inside the gap.
So the depth-\(n\) arguments are the images by \(h\) of a compact subset of the slit domain.
All of them lie strictly inside one fixed invariant tube, enlarged to contain the required compact sets.
Formula \eqref{eq:B6} is used only for the physical tree.

Start with the interior extension on that tube and evaluate \eqref{eq:B5} upwards through this finite tree on a neighborhood of \(K_L\).
At each node compute the \(p\) children successively, beginning with \(Qt\), and apply the already constructed deeper function to each input before taking its \(d\)-th power for the next.
At matching the child values are exactly the side limits above, by induction from the leaves and continuity from the open sides.
The defect arguments have fixed collars in \(\Omega\), and the leaf margins are strict.
So the evaluation exists, is close to the matching one with all fixed derivatives on smaller collars, and depends in a Lipschitz way on nearby data, by finite composition.
This is a single direct function \(F\) agreeing with the germ.
One extra depth makes no change, since the tube is invariant and the interior function satisfies \eqref{eq:B5}.
Any finite collection of input compact sets may use one common depth, by enlargement.
Include the first-child compact sets, evaluate them with that common depth, and use one extra step for each parent.
Then the child evaluations agree with the same direct function on overlaps.
This constructs the direct patches without continuing a competitor around a branch point.

At infinity all the intermediate arguments \(A_i\), \(i<p-1\), at the two limiting points are interior, by the nonreal roots of Section~\ref{su:geom}.
So \(S\) is defined on a fixed collar there, with a regular contracting inverse between the appropriate disks.
At each of the finitely many early inputs it is defined by the finite tree.
These statements give the anchor paths, the finite charts and the uniform tail disks of Section~\ref{su:continuation}, with the following changes.
For \(q>0\) use the same side at consecutive steps and take the anchors at \(iH_0\) and \(iq_*H_0\) on it.
For \(q<0\) use the reflected anchors.
The identity \(\mathcal F_{j+1}(St)=q\mathcal F_j(t)\) on the overlap follows from \eqref{eq:B5} and the corresponding identity for the inverse.
The proof of \eqref{eq:cont} is unchanged, since both path margins and the geometric bound on the sums are strict.

At a marked value the direct equation has \(d\) roots counted with multiplicity on a fixed disk and no boundary root.
If all were regular, one could lift a path from the anchor avoiding the finite critical values to a regular neighborhood across the marked value.
This would extend the specified inverse by \eqref{eq:cont}.
Hence the equation at the prescribed value has a multiple root.
No choice of which critical point survives a splitting is required.
The next proposition turns this multiple root into the relative estimate.

\begin{proposition}\label{pr:multiple}
For an observed level \(m+2n\), the function \(F_0+H_n\) has a multiple zero near the seed point, where
\(F_0(u)=\mathcal F_\infty(t(u))-q^{-m}\) and \(H_n(u)=q^{2n}D(\nu^ne^u)\).
Here \(\nu\) is the multiplier of the linearization, with \(0<\nu_-\le|\nu|\le\nu_+<1\), and it may be complex when \(q>0\).
This implies \(\|D\|_{1/2}\le CLe^{-\eta M}\).
\end{proposition}

\begin{proof}
At the fixed point \(F_0\) has order \(d\).
After shrinking the neighborhood, \(F_0(u)=U(u)\prod_{i=1}^d(u-r_i)\) with \(|U|+|1/U|+|U'/U|\le C\).
Use the winning indices of Section~\ref{su:exact} with \(|\nu|\) in place of \(\mu\), and delete a fixed number of rows at the ends of each interval.
On remaining rows \(H_n(u)=q^{2n}d_k\nu^{kn}e^{ku}(1+\varepsilon_n(u))\) with \(|\varepsilon_n|+|\varepsilon_n'|\le1/4\).
At a multiple zero \(u\) one has \(F_0H_n\ne0\) and
\begin{equation}\label{eq:B7}
 \Big|\sum_i\frac1{u-r_i}\Big|\le k+C,\qquad 0<r_*:=\min_i|u-r_i|\le C\epsilon_*^{1/d}(e^r/2)^{k/d}.
\end{equation}
Let \(r_i\) be a nearest root.
For \(A=10(d+1)\) some \(r_j\) satisfies \(r_*/A\le|r_j-r_i|\le Ar_*\).
Otherwise multiply the sum in \eqref{eq:B7} by \(u-r_i\).
Every near summand differs from \(1\) by at most \(1/(A-1)\), and each far one has modulus at most \(1/(A-1)\).
There is at least one near summand, which contradicts \eqref{eq:B7}.
This is where multiplicity is used.
With \(\Delta=|r_j-r_i|\), comparison with the nearest root gives
\[
 |q|^{2n}|d_k||\nu|^{kn}\exp(k\Re r_i)\asymp\prod_{l=1}^d\max(\Delta,|r_l-r_i|).
\]
For a fixed winner and ordered pair the right side is fixed and positive.
The left side decreases by a fixed geometric factor at each step.
So only \(O_d(1)\) retained rows per winner are possible, for any splitting.
Including the deleted rows gives \(M\le C(1+k_0)\), and the relative bound on \(d_{k_0}\) follows.
\end{proof}

Transport by Lemma~\ref{le:transport}, propagation and Section~\ref{se:laws} give all the upper estimates of Theorem~\ref{th:univprecise}.
The proof used neither a simple perturbed critical point nor preservation of multiplicity.

\subsection{Synthesis at the finite set of corners}\label{su:synth}

The lower bound needs defects with a zero of order \(d\) at every critical parent in the finite tree.
We first locate these parents continuously in the trial defect, then impose the zeros, and finally run the polynomial construction of Section~\ref{su:polydefect}.

Choose the base annulus of Section~\ref{su:centers}, moving its two radii slightly if necessary to miss all physical corner moduli.
They are locally finite.
Keep the overlap and cutoff margins.
Include all central corners through a slightly larger fixed radius and all the base-annulus corners, on both sides.
There may be several on one annulus.

Use the finite evaluation tree of Section~\ref{su:multiple} on these charts.
At every physical node the direct function is regular or has local degree \(d\).
This follows from limits of the traces and the finite-side inverse charts of Section~\ref{su:geom}, or by inverting their root coordinates.
The tree leaves are regular.
At a critical node the composition \(f(H_f^{\circ(p-1)}(Qt))\) has at matching exactly one critical factor of local degree \(d\), since local degrees multiply.
Either one of the child direct functions is critical, or one intermediate power is taken at zero.
All other factors are regular.
In the first case continue the child center recursively.
In the second case continue the simple zero of the preceding direct function.
Pull the designated input back by the preceding regular factors to get the center at the parent.
This recursion defines the centers continuously for trial defects, even before any vanishing conditions are imposed.
It uses only fixed regular implicit inversions.
In the case of a critical child, the continued center is used as a point whether or not the trial child is still critical.

Impose a zero of \(E\) of order at least \(d\) at each such critical parent, recursively including the required children, with reflections.
At a self-consistent trial all the designated points are then critical of local degree \(d\).
Indeed subtracting \(E\) preserves the lower vanishing jets, and the leading coefficient stays nonzero by closeness on the fixed collars.
Their values are real.
Start with the zero supplied to an intermediate power, or the real critical value of the child.
All later evaluations in that node are at real arguments and are real by reflection, and the final division is by the real number \(q\).
The finite extensions on reflected real patches agree by the single tree formula.
Every imposed center is exterior to \(J\) with a fixed margin, since at matching it is a critical point on a finite side and the interior \(f\) is univalent.
This also shows that the prescription needs no extra zeros at regular preimages of critical points.

At \(x=q_*^{-1}\) the final power forming \(S\) is at zero, since \(S(h(x))=0\).
Its input is regular by the degree count, and the resulting value of the continued parent is exactly \(1/q\).
At \(x=q_*^{-i}\) with \(i>1\) the last child has the preceding critical point, with the appropriate reflection.
The regular pullback therefore gives \(q^{-i}\) inductively.
Use the same child choices on identical patches.
Equivalently the continued degree-\(d\) point, once the conditions hold, is unique in a small disk by the derivative root count.
All central inverse patches then persist by the factorization of Step~3 of the proof of Proposition~\ref{pr:suff}, with exponent \(1/d\).

For each base-annulus center and its reflection add zeros of order \(d\) at the first \(N\) iterates under the local map \(\Psi\).
These are again continuous functions of the trial and stay uniformly away from \(J\).
All sums in \eqref{eq:sums} through the required length preserve the designated jets.
So every \(\mathcal F_j\) has the same real critical values on the chosen side and local degree \(d\).
The leading coefficients stay nonzero by uniform smallness on collars.
The covering and overlap argument of the proof of Proposition~\ref{pr:suff} works with finitely many disjoint root patches, a \(d\)-th root on each open side, and regular patches elsewhere.
For \(q>0\) use upper anchors throughout.
A common forward length followed by the common finite tree gives the left inverse as in Step~4 of that proof.
The geometric sites are genuinely singular, since every intervening inverse derivative is nonzero.

There are \(O(N+1)\) centers.
Use the product of Section~\ref{su:polydefect} with exponent \(d\) on every factor.
Its reciprocal on the fixed ellipse and its norm on the fixed bounded outer domain cost \(e^{O(N+1)}\), also with repeated centers.
The tube \(J\) was chosen thin enough to fit in the ellipse.
The polynomial approximation of Section~\ref{su:polydefect} gives a polynomial of degree \(O(N+1)\) with exponentially small error on the interval.
Apply the simultaneous Brouwer argument of Section~\ref{su:maskconstruction} to this product times its approximate reciprocal times the two polynomial directions, with a trial radius small enough for the fixed initial tree.
This uses only continuity, and the output satisfies the vanishing conditions at its own centers.
The parameter radius and the outer growth calculation of Section~\ref{su:pricing} finish the three prefix lower estimates.

\subsection{Arbitrary masks for even-order doubling}\label{su:evenmasks}

For \(p=2\), Buff \cite[Definition 7 and Theorems 3 and 4]{Buff} give exactly the geometric corners.
In Section~\ref{su:maskconstruction} replace every squared factor in \eqref{eq:phasepoly} by a \(d\)-th power, every prescribed double zero by a zero of order \(d\), and the high order \(2K'n+2\) by \(dK'n+d\).
Use recurrence of \(\exp(id\theta_*)\), and take \(K\) large for the logarithm error multiplied by \(d/2\).
The signs of the dominant inner factors stay positive because \(d\) is even.
Then \eqref{eq:phaseprop} and Lemma~\ref{le:jets} hold with \(dK'n\) in the modulus exponent.
The elementary finite tree here is the tree of Section~\ref{su:multiple} with a first zero of order \(d\).
The limiting seed has a critical point of degree \(d\) at \(1\) in the normalized coordinate.

At an unused index \(j\) put \(x=|z_j|\) and \(b_j=|\widetilde V(z_j)|>0\).
On a fixed sufficiently small disk \(|w-1|\le r_1\),
\[
 |\widetilde V(z_jw)|\le e^{Cn}b_j .
\]
Indeed each factor of the phase polynomial at \(z_jw\) costs at most a fixed multiple of its dominant modulus at \(z_j\).
The product of the relative errors at \(z_j\) is bounded away from zero.
For the approximation error use the high zero as in Corollary~\ref{co:jetsbound}, with \(1+r_1<R_1\) and \(\eta_*\) large.
The same estimate holds for the \(w\)-derivative on a smaller disk.
The local stationary equation for \(\mathcal F_j\) thus confines every critical point to
\[
 |w-1|\le C\big(|q|^j\lambda e^{Cn}b_j\big)^{1/(d-1)} .
\]
This follows from the lower bound \(c|w-1|^{d-1}\) for the limiting seed derivative and the uniform derivative count on its boundary.
The unscaled value of each critical point, after division by \(q^j\), differs from \(q^{-m-j}+\lambda\widetilde V(z_j)\) by at most
\[
 C\lambda b_je^{Cn}\big(|q|^j\lambda e^{Cn}b_j\big)^{1/(d-1)} .
\]
Use the upper bound \(C|w-1|^d\) for the limiting value change and integrate the perturbation derivative.
Since \(b_j\le e^{Cn}\), this is less than \(\lambda b_j/6\) for \(\lambda\le e^{-C_1n}\) with \(C_1\) large.
So all critical values lie strictly on the safe side.
Over the open half of the value disk the local proper degree-\(d\) map is unbranched, so the anchored inverse exists there by simple connectivity.
It is uniformly close on smaller regular overlaps, by continuation from the anchor.
Outside any fixed small disk about the limiting value the physical roots stay separated on the closed half-annulus.
Inside it all roots stay close to the center, by the degree-\(d\) factorization and small perturbation.
At used indices the jets of order \(d\) give the exact root chart.
This proves the gluing and pricing of Section~\ref{su:maskconstruction} without assuming that the unused corners stay multiple.
No multiplicity hypothesis at the unmarked sites is used.
Together with Sections~\ref{su:counter} to~\ref{su:synth} this proves Theorem~\ref{th:univprecise}.
\qed
\section{The uniform bound is necessary}\label{se:ambiguity}

Theorem~\ref{th:laws} needs a bound on the defect.
This section proves Theorem~\ref{th:ambiguity}.
It shows that without such a bound the data leave a ball of scale pairs undetermined for every \(N\).
The idea is to build an exact inverse with both prescribed scales by a quasiconformal change of variable.
Then we replace the direct function on each finite window by a polynomial.
No degree budget is imposed.

\subsection{A reference inverse at both scales}\label{su:reference}

Given \(a\) near \(a_*\), put \(\nu=\log a/\log a_*\).
Choose the symmetric quasiconformal map of the sphere \(\chi(re^{i\theta})=r^\nu e^{i\gamma(\theta)}\).
Here \(\gamma(\theta)=\theta+(\nu-1)\zeta(\theta)\), where \(\zeta\) is a smooth odd \(2\pi\)-periodic function equal to the signed angular displacement from \(0\) or \(\pi\) near these axes and cut off elsewhere.
For \(\nu\) near \(1\) the lift is increasing, and in log-polar coordinates the two stretches \(\nu\) and \(\gamma'\) are uniformly close to \(1\).
So the dilatation tends to \(1\).
The map \(\chi\) is conformal in sectors about the two real rays off zero, and it carries \(q_*^{-j}\) to \(q^{-j}\) and \(q_*\) to \(q\).

On \(\V_*\) take the Beltrami coefficient of \(\chi\circ h_*^{-1}\) and extend it by zero elsewhere.
The measurable Riemann mapping theorem \cite{Ahlfors} gives a solution \(\Lambda\) fixing \(0,1,\infty\).
Symmetry and normalized uniqueness make it real symmetric.
Quasiconformal compactness gives uniform spherical convergence to the identity as \(a\to a_*\).
Then
\[
 h_a=\Lambda\circ h_*\circ\chi^{-1}
\]
is holomorphic and univalent on the slit plane with endpoints \(q^{-1}\) and \(Q^{-1}\), because equal Beltrami coefficients cancel.
Its image lies in a common bounded disk, and \(h_a(1)=0\), \(h_a(q)=1\).

At the image of every finite point of either cut, \(\Lambda\) is conformal on a neighborhood.
Otherwise a sequence in \(\V_*\) on one closed side would approach it from arguments outside the conformal sectors.
For a finite limit, side injectivity and the opposite signs of Section~\ref{su:geometry} force a preimage on the cut in the sectors.
An infinite limit is impossible because \(b_*,\overline{b_*}\) form a cycle under \(S_*\), whereas every finite side value eventually enters \(\V_*\) by \eqref{eq:hfix}.
Hence the square roots and all regular arcs persist.

For the second scale choose a fixed real polynomial \(p\) vanishing at \(0\) and \(1\) whose differential \(-pf_*'\) has nonzero eigenvalue derivative.
It exists by Section~\ref{su:coordinate}.
Postcompose \(h_a\) with \(t\mapsto t+sp(t)\) for small real \(s\).
On a common convex disk the derivative of the added term has modulus below \(1/2\), so the map is injective, and the normalizations persist.
The derivative of the eigenvalue in \(s\) has fixed sign and modulus bounded below uniformly for \(a\) near \(a_*\).
Vary \(s\) over one small interval, then restrict \(a\).
The intermediate value theorem gives every pair in one fixed ball, with profiles inside any prescribed neighborhood.
Call the selected inverse \(h_0\) and its direct function \(F_0\).

\subsection{Polynomial replacement at each window}\label{su:replace}

Fix a pair and \(N\), and choose \(c<c'<1/a\).
Let \(K_N\) be the image under \(h_0\) of the closed upper half-disk of radius \(c'a^{-N}\), together with its reflection.
For large \(N\) it contains \(J\) in its interior.
By injectivity and the signs it is homeomorphic to two closed half-disks glued along the closed gap.
It is contractible, so its complement is connected.
The regular inverse charts, and inversion in the square-root variable at each corner, give a holomorphic \(F_0\) on a neighborhood of \(K_N\).

Choose a conjugation-symmetric compact neighborhood of \(K_N\) in this domain with connected complement.
Take a small closed distance neighborhood and fill its bounded complementary components.
Runge approximation gives real polynomials converging uniformly to \(F_0\) there, with exact values at \(0\) and \(1\) and exact values and first derivatives at all corners.
To impose these, subtract the finite Hermite interpolant, divide by the product of the corresponding linear factors, approximate the holomorphic quotient, multiply back and symmetrize.

To keep \(\delta\) exact, fix a real polynomial direction \(v_N\) that vanishes at \(0\) and \(1\) and doubly at the corners, with nonzero eigenvalue derivative at \(F_0\).
The tangent to postcomposition at the chosen \(s\) is \(-F_0'(t)\,p((\mathrm{id}+sp)^{-1}(t))\) on \(J\).
Divide it by the two endpoint factors and the corner factors before polynomial approximation, then multiply back.
The first two zeros are removable and the corners lie outside \(J\).
By the implicit function theorem a real multiple of \(v_N\) tending to zero restores \(\delta\) exactly along the approximating sequence.

The covering argument of Section~\ref{su:centers} on this finite disk with the specified corners then gives one inverse from \(1\) up to \(ca^{-N}\) with genuine simple square roots.
The polynomial is a left inverse on the resulting images.
The polynomial profile has a polynomial defect, and the ball of pairs does not depend on \(N\).
Any shorter window follows by restriction.
This proves Theorem~\ref{th:ambiguity}.

\begin{remark}
The ambiguity ball and the lower bound of Theorem~\ref{th:laws} use different witnesses.
The witnesses of Section~\ref{se:construction} have degree \(O(N)\) and defect of size \(e^{-CN}\).
The witnesses here have a defect of unrestricted size.
Their degree grows with the accuracy of the approximation.
\end{remark}
\section{Literal Taylor supports: the moving equations, the criterion and detection}\label{se:supports}

Observing \(M\) levels is a different experiment from requiring the defect to have only \(b\) Taylor powers.
In this section and the next two the profile is quadratic and the first \(N\) marks are exact.
A literal support \(A\) requires every term of the defect to be a monomial \(t^e\) with \(e\in A\).
Since \(E(0)=0\), the exponents are positive integers.
For a finite set \(A\) of integers write \(\operatorname{wd}A=\max A-\min A\) for its width.

This section sets up the equations for a fixed support and proves the results that hold for every \(N\).
Section~\ref{su:moving} writes the exact marks as \(2N-2\) real analytic equations in the coefficients.
Section~\ref{su:criterion} proves an exact criterion for local scale interior in terms of jets of these equations.
Sections~\ref{su:Azeros} to~\ref{su:detect} show that the defect must vanish once \(N\ge Cb\).
Section~\ref{se:small} determines \(b_{\min}(N)\) for \(N\le3\), and Section~\ref{se:general} treats \(N\ge4\).

\subsection{The moving equations}\label{su:moving}

Recall the reflection \(F^{\rm ref}(t)=\overline{F(\bar t)}\) of Section~\ref{su:geometry}.
Put \(F_0=f\) near zero, and for \(i\ge1\) define the oriented direct chart near \(Y_i\) by
\[
 H_i=F_{i-1}^{\rm ref}\circ S,\qquad F_i=q^{-1}(H_i-E).
\]
This is the continuation \eqref{eq:ext}.
The function \(F_0\) has a simple critical point \(\hat Y_0=0\) with critical value \(\xi_0=1\).
For \(i\ge1\) let \(\hat Y_i\) be the critical point of \(F_i\) near \(Y_i\), and \(\xi_i=F_i(\hat Y_i)\).
These exist and are simple for small \(E\), because they are simple at \(E=0\).

The function \(H_1=f\circ S\) has a simple critical point at \(u_1=Z_1\), because \(S\) has a double zero there and \(f'(0)\ne0\).
For \(i\ge2\) the function \(H_i\) has a simple critical point \(u_i\) with \(S(u_i)=\overline{\hat Y_{i-1}}\), because \(S'(Y_i)=S_*'(Y_i)\ne0\).
We have \(H_i(u_i)=\overline{\xi_{i-1}}\).
So \(H_i-\overline{\xi_{i-1}}\) has a double zero at \(u_i\), and \(H_i-E-q\xi_i=qF_i-q\xi_i\) has a double zero at \(\hat Y_i\).
Choose holomorphic functions \(C_i,\tilde C_i\) near \(Y_i\) with
\[
 C_i^2=H_i-\overline{\xi_{i-1}},\qquad \tilde C_i^2=H_i-E-q\xi_i .
\]
They have simple zeros.
At \(E=0\) the two radicands coincide, because \(\overline{\xi_{i-1}}=q\xi_i\).
We choose the signs so that \(C_i=\tilde C_i\) at \(E=0\).
Then \(C_i+\tilde C_i=2C_i\) has a simple zero at \(Y_i\) when \(E=0\).
By the implicit function theorem, for small \(E\) there is a unique zero \(\tilde Y_i\) of \(C_i+\tilde C_i\) near \(Y_i\).
We call \(\tilde Y_i\) the \emph{moving node} at level \(i\).

The defect is \(E(t)=\sum_{e\in A}x_et^e\) with real coefficients \(x=(x_e)\), and \(|x|\) is small.
By \eqref{eq:coord} and equivalence of norms on the finite-dimensional space \(\mathcal P_A=\mathrm{span}\{t^e:e\in A\}\), a small coefficient vector corresponds to a profile in a small neighborhood of \(f_*\), and conversely.
The node \(\tilde Y_i\) depends analytically on \(x\).

\begin{lemma}\label{le:moving}
For all small \(x\) and \(1\le i\le N\),
\begin{equation}\label{eq:C1}
 \overline{\xi_{i-1}}-q\xi_i=E(\tilde Y_i),\qquad \tilde Y_i(0)=Y_i .
\end{equation}
For a variation \(E=\varepsilon P\) with \(P\in\mathcal P_A\), the derivatives at \(\varepsilon=0\) satisfy
\begin{equation}\label{eq:C1b}
 \dot{\tilde Y}_i[P]=\dot u_i[P]+\frac{P'(Y_i)}{2h_i},\qquad h_i=H_i''(Y_i)\big|_{E=0},\qquad \dot{\hat Y}_i[P]=\dot u_i[P]+\frac{P'(Y_i)}{h_i}.
\end{equation}
The marks at the levels \(1,\ldots,N\) are exact if and only if \(E(\tilde Y_i)=0\) for \(1\le i\le N\).
\end{lemma}

\begin{proof}
At \(\tilde Y_i\) we have \(C_i=-\tilde C_i\), so \(C_i^2=\tilde C_i^2\), that is \(H_i-\overline{\xi_{i-1}}=H_i-E-q\xi_i\).
This gives \eqref{eq:C1}.
Near \(Y_i\) write \(C_i=c(t-u_i)+\ldots\) and \(\tilde C_i=c(t-\hat Y_i)+\ldots\) with the same constant \(c\ne0\) at \(E=0\).
The zero of \(C_i+\tilde C_i\) moves with the mean \((\dot u_i+\dot{\hat Y}_i)/2\) of the velocities of the two zeros.
Stationarity of \(F_i\) at \(\hat Y_i\) gives \(H_i'(\hat Y_i)=E'(\hat Y_i)\), hence \(H_i''(u_i)(\hat Y_i-u_i)\) equals \(E'(u_i)\) to first order.
This gives \(\dot{\hat Y}_i=\dot u_i+P'(Y_i)/h_i\), and so the formula for \(\dot{\tilde Y}_i\).

By \eqref{eq:C1}, \(\xi_i=q^{-1}(\overline{\xi_{i-1}}-E(\tilde Y_i))\).
Since \(\xi_0=1\), induction shows that \(\xi_i=q^{-i}\) for \(i\le N\) if and only if \(E(\tilde Y_i)=0\) for \(i\le N\).
It remains to show that the marks at the levels \(1,\ldots,N\) are exact if and only if \(\xi_i=q^{-i}\) for \(i\le N\).
Suppose \(\xi_i=q^{-i}\) for all \(i\le N\).
Then every chart has a simple critical point with the real critical value \(q^{-i}\).
By the remark after the proof of Proposition~\ref{pr:suff}, that proof gives one inverse on \(\{\Im z>0,\ |z|<ca^{-N}\}\) with genuine square roots at \(q^{-1},\ldots,q^{-N}\).
Conversely suppose the marks are exact.
The necessity argument of Proposition~\ref{pr:forced}, applied to the finitely many charts of the levels \(\le N\), shows that the critical value of the chart of level \(i\) is the observed position \(q^{-i}\).
\end{proof}

The moving nodes \(\tilde Y_i\) cannot in general be frozen at the physical points.
At the real sites \(i=1,2\) the points \(\tilde Y_i\) are real and the equations are real.
At each site \(j\ge3\) they are complex, and we split them into two real equations.
Let \(M_A(x)\) denote the vector of these \(2N-2\) real equations for \(N\ge2\), or the single real equation for \(N=1\).
Let \(L_A(x)=(a-a_*,\delta-\delta_*)\).
Both maps are real analytic on a small ball, by \eqref{eq:coord} and the analytic dependence of the simple eigenvalue.
Write \(\theta_j=\arg Y_j\).
Since \(\tilde Y_i(0)=Y_i\), the linear part of \(M_A\) at \(x=0\) is the real evaluation of \(P\in\mathcal P_A\) at the physical points \(Y_1,\ldots,Y_N\), split into real and imaginary parts.
Call it the \emph{observation differential}.

Let \(\mathcal Q_\rho=\{x:|x|\le\rho,\ M_A(x)=0\}\).
By Lemma~\ref{le:moving} the pairs attained by profiles with support \(A\), exact prefix marks and defect coefficients of norm at most \(\rho\) form the set \(L_A(\mathcal Q_\rho)\), up to the equivalence of neighborhoods stated above.
So \(A\) has local scale interior at \(N\) levels exactly when \(L_A(\mathcal Q_\rho)\) has nonempty interior for every \(\rho>0\).

\subsection{An exact criterion on each support}\label{su:criterion}

Whether \(L_A(\mathcal Q_\rho)\) has interior is a question about the real analytic germ of \((M_A,L_A)\) at zero.
We express it through finite jets.
Fix a finite support \(A\).
Let \(r\ge2\) be an integer.
Take a vector \(v\) of \(|A|\) real polynomials without constant term in two variables \(s,t\) of total degree at most \(r\), with indeterminate coefficients.
Substitute \(x=v\) into the Taylor coefficients of \(M_A\) and \(L_A\) at \(x=0\).
Consider the conditions
\begin{equation}\label{eq:L1}
 [s^it^j]\,M_A(v)=0\ \ (i+j\le r),\qquad [s^it^j]\det\partial_{s,t}\big(L_A(v)\big)\ne0\ \text{for some }i+j\le d .
\end{equation}
Let \(d_A(r)\) be the least \(0\le d<r\) for which \eqref{eq:L1} is feasible, and \(r\) if there is none.
These Taylor coefficients involve only the physical jets and the specified monomials.

\begin{theorem}\label{th:criterion}
The supports with local scale interior are exactly those with
\(\sup_{r\ge2}d_A(r)<\infty\), and also exactly those with \(\liminf_{r\to\infty}d_A(r)/r=0\).
On every other support \(d_A(r)\ge c_Ar-1\) with \(c_A>0\).
Consequently the Boolean test \(d_A(r)\le\lfloor\sqrt r\rfloor\) eventually gives the correct truth value.
\end{theorem}

No uniform or effective stopping index is claimed.
The criterion involves exact real coefficients.
Three examples show the range of behavior.
The regular \(2N\)-column construction of Proposition~\ref{pr:upper} below has \(d_A(r)=0\) for every \(r\).
For an abstract map with free coordinates \(s,t\) and readouts \(s^3,t^3\), the Jacobian first appears at order four, and the bounded-order alternative still detects interior.
For a real fiber \(\sum x_i^2=0\), every input component of a feasible jet has order above \(r/2\), which gives linear growth even with a zero observation differential.

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
All maps are taken on a small ball depending on \(A\) and \(N\).
Let \(\operatorname{ord}\) denote the order of vanishing at \(0\) of a germ of an analytic function of \((s,t)\), with \(\operatorname{ord}0=\infty\).
It satisfies \(\operatorname{ord}(fg)=\operatorname{ord}f+\operatorname{ord}g\).
We use the facts of Bierstone and Milman \cite[Theorems 0.1, 6.1 and 6.4]{BM}.
They are the following.
A real analytic set is the image of a proper real analytic map from a real analytic manifold.
The image of a compact semianalytic set under a proper analytic map is subanalytic.
A subanalytic subset of the plane is semianalytic.

\emph{Interior implies bounded order.}
Assume that \(L_A(\mathcal Q_\rho)\) has interior for every \(\rho\).
Fix \(\rho\) small and a proper real analytic map \(\pi\) from a manifold \(\mathcal M\) onto \(\mathcal Q_\rho\).
Put \(F=L_A\circ\pi\).
Since \(|L_A(x)|\le C|x|\), the interior of \(L_A(Z_{\rho'})\) lies in a ball of radius \(C\rho'\) for each \(\rho'\le\rho\).
By Sard's theorem there is a point \(p_{\rho'}\) with \(\pi(p_{\rho'})\in Z_{\rho'}\), \(F(p_{\rho'})\ne0\) and \(\operatorname{rank}dF=2\) at \(p_{\rho'}\).
Otherwise the image of this interior would have measure zero.
Since \(\pi\) is proper and \(|\pi(p_{\rho'})|\le\rho'\), a subsequence converges to a point \(p_0\) with \(\pi(p_0)=0\).
Use analytic coordinates centered at \(p_0\), so that \(F(0)=0\).
The set of rank-two points is open and dense near \(0\), since it is nonempty arbitrarily close to \(0\) and defined by the analytic minors.
If \(dF_{sp}(p)=0\) for all \(s\in[0,1]\), then \(F(p)=\int_0^1dF_{sp}(p)\,ds=0\).
So for a point \(p\) near \(0\) with \(F(p)\ne0\) there is \(s\) with \(dF_{sp}(p)\ne0\).
Replacing \(p\) by a nearby rank-two point, we obtain \(p\) with \(\operatorname{rank}dF_p=2\) and \(dF_p(p)\ne0\).
Choose \(v_0\) with \(dF_p(v_0)\) independent of \(dF_p(p)\).
On the plane \(\Pi=\operatorname{span}(p,v_0)\) the Jacobian determinant of \(F|_\Pi\) is not zero at \(p\).
Hence it is a nonzero analytic germ at \(0\), of some finite order \(d_0\).

Identify \(\Pi\) with the \((s,t)\)-plane and let \(v_r\) be the Taylor polynomial of degree \(r\) of \(\pi|_\Pi\) at \(0\).
It has no constant term, since \(\pi(0)=0\).
Because \(M_A(\pi)=0\), we have \([s^it^j]M_A(v_r)=0\) for \(i+j\le r\).
The germs \(L_A(v_r)\) and \(F|_\Pi\) agree through order \(r\).
Hence the Jacobian determinants agree through order \(r-1\).
For \(r\ge d_0+2\) the second condition of \eqref{eq:L1} holds with \(d=d_0\).
So \(d_A(r)\le d_0\) for these \(r\), and \(\sup_rd_A(r)<\infty\).
Then \(\liminf d_A(r)/r=0\).

\emph{No interior implies linear growth.}
Assume that \(L_A(\mathcal Q_\rho)\) has empty interior for some \(\rho\), hence for every smaller \(\rho\).
The set \(L_A(\mathcal Q_\rho)\) is compact and subanalytic, hence semianalytic.
Near \(0\) it is a finite union of sets \(\{f_1=\cdots=f_k=0,\ g_1>0,\ldots,g_l>0\}\) with analytic germs \(f_a,g_b\).
If every \(f_a\) were identically zero on such a piece, the piece would be open.
So each piece has some \(f_a\not\equiv0\) vanishing on it.
The product \(g_A\) of these germs is a nonzero analytic germ vanishing on \(L_A(\mathcal Q_\rho)\).
Let \(\nu=\operatorname{ord}g_A\).
Since \(\{M_A=0\}\cap\{|x|\le\rho\}\subset\{g_A\circ L_A=0\}\), the \L ojasiewicz inequality gives \(\lambda>0\) and \(C\) with
\[
 |g_A(L_A(x))|^\lambda\le C\|M_A(x)\|
\]
for small \(x\).

Let \(r\ge2\) and suppose \(v\) is a feasible vector for \eqref{eq:L1} with the least \(d<r\), so \(d=d_A(r)\).
Put \(F=L_A(v)\), a polynomial map of \((s,t)\) into the plane with \(F(0)=0\).
Since \(M_A(v)\) vanishes through order \(r\), \(\|M_A(v(s,t))\|\le C|(s,t)|^{r+1}\).
So \(\operatorname{ord}g_A(F)\ge(r+1)/\lambda\).
Let \(d'\le d\) be the actual order of \(\det DF\).
For any analytic \(\psi\), \(D(\psi\circ F)=DF^{T}(\nabla\psi)(F)\).
Multiplying by the adjugate of \(DF^{T}\) gives
\begin{equation}\label{eq:adjugate}
 \det(DF)\,(\nabla\psi)(F)=\operatorname{adj}(DF^T)\,\nabla(\psi\circ F).
\end{equation}
The right side has order at least \(\operatorname{ord}(\psi\circ F)-1\).
So \(\operatorname{ord}(\partial_k\psi)(F)\ge\operatorname{ord}(\psi\circ F)-1-d'\) for each \(k\).
This also holds when \(\psi\circ F\equiv0\).
Apply this \(\nu\) times, starting from \(\psi=g_A\) and ending at a derivative \(\partial^\alpha g_A\) with \(|\alpha|=\nu\) and \(\partial^\alpha g_A(0)\ne0\).
The final order is \(0\), because \(F(0)=0\).
Hence \(\nu(1+d')\ge(r+1)/\lambda\), and so \(1+d_A(r)\ge(r+1)/(\lambda\nu)\).
If no feasible system exists, \(d_A(r)=r\) and the same inequality holds with \(c_A=\min(1,1/(\lambda\nu))\).
This gives \(d_A(r)\ge c_Ar-1\).

\emph{Conclusion.}
We have shown that interior implies \(\sup_rd_A(r)<\infty\), that bounded \(d_A\) implies \(\liminf d_A(r)/r=0\), and that absence of interior implies \(d_A(r)\ge c_Ar-1\).
So the three conditions are equivalent, and the dichotomy holds.
If \(A\) has interior, \(d_A(r)\le K\le\sqrt r\) for \(r\ge K^2\).
Otherwise \(d_A(r)\ge c_Ar-1>\sqrt r\) for large \(r\).
So the test \(d_A(r)\le\lfloor\sqrt r\rfloor\) is eventually correct.
\end{proof}

The criterion has no stopping index, but the adjugate argument also gives a finite sufficient test for the absence of interior.
It cuts the equations by one linear form and measures the length of what remains.
Proposition~\ref{pr:section} and Lemma~\ref{le:products} are used in Lemma~\ref{le:fullrank} and throughout Section~\ref{su:partial}, where they give the exclusions for \(N\ge4\).

\begin{proposition}\label{pr:section}
Let \(\lambda\) be a real linear form in the coefficients.
Let \(I_\lambda\) be the ideal of \(\C[[x]]\) generated by the complexified components of \(M_A\) and \(\lambda\), and \(\mathrm{in}(I_\lambda)\) the ideal of its initial forms.
Suppose that for all \(\lambda\) in a nonempty open set the quotient \(\C[x]/\mathrm{in}(I_\lambda)\) has finite dimension at most \(\ell_0\).
Then \(1+d_A(r)\ge(r+1)/\ell_0\) for all \(r\), and \(A\) has no local scale interior.
\end{proposition}

\begin{proof}
Let \(\mathcal U\) be the nonempty open set of forms \(\lambda\) in the hypothesis.
Let \(I_M\subset\C[[x]]\) be the ideal generated by the complexified components of \(M_A\), and \(R=\C[[x]]/I_M\).
For \(\lambda\in\mathcal U\) the quotient \(R/\lambda R=\C[[x]]/I_\lambda\) has dimension \(\dim\C[x]/\mathrm{in}(I_\lambda)\le\ell_0\).
Indeed for an ideal \(I\) of a power series ring the associated graded ring of the quotient is \(\C[x]/\mathrm{in}(I)\), and it has the same length.

\emph{A finite module over one variable.}
Since \(R/\lambda R\) has finite length, a power of the maximal ideal of \(R\) lies in \(\lambda R\).
So the \(\lambda\)-adic and maximal-ideal topologies of \(R\) agree, and \(R\) is complete for both.
By Nakayama's lemma \(R\) is a finitely generated module over \(\C[[\lambda]]\), generated by at most \(\ell_0\) elements.

\emph{A monic relation.}
Fix a coordinate \(x_l\).
Multiplication by \(x_l\) is an endomorphism of \(R\) over \(\C[[\lambda]]\).
Present \(R\) as a quotient of \(\C[[\lambda]]^{\ell'}\) with \(\ell'\le\ell_0\).
The endomorphism lifts to a matrix over \(\C[[\lambda]]\), whose characteristic polynomial \(\chi(\lambda,X)\in\C[[\lambda]][X]\) is monic of degree \(\ell'\) in \(X\).
By the Cayley--Hamilton theorem \(\chi(\lambda,x_l)\) annihilates the generators, hence \(R\).
Applying it to \(1\) shows that \(\Pi_l(\lambda,x_l):=\chi(\lambda,x_l)\in I_M\).
Its order, as a series in the two variables, is at most \(\ell'\le\ell_0\), since it contains the monomial \(X^{\ell'}\).
Write \(\Pi_l=\sum_ka_kM_{A,k}\) with \(a_k\in\C[[x]]\).

\emph{The order bound.}
\begingroup\sloppy
Let \(v\) be a feasible vector for \eqref{eq:L1}.
Then \(\Pi_l(\lambda(v),v_l)=\sum_ka_k(v)M_{A,k}(v)\) vanishes through order \(r\).
Let \(\Phi=(\lambda(v),v_l)\) and \(d_\Phi=\operatorname{ord}\det D\Phi\).
The argument after \eqref{eq:adjugate} uses only the adjugate identity, so it holds for formal series.
It gives \(\nu(1+d_\Phi)\ge r+1\) with \(\nu=\operatorname{ord}\Pi_l\le\ell_0\).
Thus \(\operatorname{ord}\det D\Phi\ge(r+1)/\ell_0-1\).

\endgroup

\emph{All minors.}
The determinant \(\det D(\lambda(v),v_l)=\sum_k\lambda_k\Delta_{kl}\), where \(\Delta_{kl}=\det D(v_k,v_l)\).
Choose a basis \(\lambda^{(1)},\ldots,\lambda^{(n)}\) of the dual space inside the open set \(\mathcal U\).
Each combination \(\sum_k\lambda^{(m)}_k\Delta_{kl}\) has order at least \((r+1)/\ell_0-1\).
Inverting the invertible matrix \((\lambda^{(m)}_k)\) shows that every \(\Delta_{kl}\) has order at least \((r+1)/\ell_0-1\).
By the Cauchy--Binet formula,
\[
 \det D\big(L_A(v)\big)=\sum_{k<l}\frac{\partial(L_{A,1},L_{A,2})}{\partial(x_k,x_l)}(v)\,\Delta_{kl},
\]
so it has order at least \((r+1)/\ell_0-1\).
If the second condition of \eqref{eq:L1} holds with some \(d\), then \(d\) is at least this order.
So \(1+d_A(r)\ge(r+1)/\ell_0\), and the fallback value \(r\) satisfies the same inequality.
Thus \(\liminf d_A(r)/r\ge1/\ell_0>0\), and Theorem~\ref{th:criterion} shows that \(A\) has no local scale interior.
\end{proof}

The bound \(\ell_0\) is often computed by the following lemma.
Suppose \(\mathrm{in}(I_\lambda)\) contains a set of linear forms and \(p\) products \(fg\) of two linear forms.
Suppose also that every choice of one factor from each product, together with the linear forms, spans the dual space.
Then \(\C[x]/\mathrm{in}(I_\lambda)\) is a quotient of the ring of Lemma~\ref{le:products}, so \(\ell_0\le2^p\).

\begin{lemma}\label{le:products}
Let \(f_1g_1,\ldots,f_pg_p\) be products of pairs of linear forms in the polynomial ring \(\C[x]\), and let \(\Lambda\) be a set of linear forms.
Suppose that for every choice of one factor from each product, the chosen factors together with \(\Lambda\) span the dual space.
Then the quotient of \(\C[x]\) by the ideal generated by \(\Lambda\) and the products has dimension at most \(2^p\).
\end{lemma}

\begin{proof}
Let \(J'\) be an ideal and \(f,g\) linear forms.
The quotient \(\C[x]/(J'+(fg))\) maps onto \(\C[x]/(J'+(f))\).
The kernel is \((J'+(f))/(J'+(fg))\), generated by the class of \(f\).
The map \(\C[x]/(J'+(g))\to(J'+(f))/(J'+(fg))\) sending \(1\) to the class of \(f\) is well defined and surjective, because \(fg\in(J'+(fg))\).
Hence \(\dim\C[x]/(J'+(fg))\le\dim\C[x]/(J'+(f))+\dim\C[x]/(J'+(g))\).
Applying this to the products one at a time, with \(J'\) generated by \(\Lambda\) and the remaining products, bounds the dimension by the sum over all \(2^p\) choices.
For each choice the quotient by \(\Lambda\) and the chosen forms is \(\C\), of dimension one.
\end{proof}

\subsection{Zeros of the defect at consecutive exact levels}\label{su:Azeros}

The remaining results of this section rest on one fact.
If the first \(N\) marks are exact, the defect vanishes at a sequence of moving points that converge geometrically to \(b_f\).
A literal support with \(b\) powers then gives \(b\) linear conditions on the coefficients at these points.
We use the seed index \(m\) and the normalized Koenigs coordinate \(\hat\phi\) of Section~\ref{su:maskconstruction}.
Thus \(\hat\phi(t)=\phi(t)/\phi(Z_m)\), \(\rho=\sqrt\mu\), and the antiholomorphic map \(t\mapsto\Ps(\bar t)\) is \(z\mapsto\rho e^{i\theta}\bar z\) in this coordinate.

\begin{lemma}\label{le:zeros}
Fix \(\epsilon>0\) and let the neighborhood of \(f_*\) be small enough.
For every \(1\le j\le N-m\) there is a point \(w_j\) with \(E(w_j)=0\) such that \(\overline{w_j}\) or \(w_j\), according to the parity of \(j\), lies in the disk \(W_+\) and satisfies
\begin{equation}\label{eq:zerosize}
 (1-\epsilon)\rho^j\le|\hat\phi(w_j)|\le(1+\epsilon)\rho^j .
\end{equation}
Here \(w_j=\Ps^j(t_j)\) with \(t_j\) in an arbitrarily small fixed neighborhood of the seed point \(Z_m\), uniformly in \(j\).
\end{lemma}

\begin{proof}
By \eqref{eq:cont} the direct chart at the level \(m+j\) is \(F_{m+j}=q^{-j}\mathcal F_j\circ\Ps^{-j}\) near \(\Ps^j(Z_m)\).
Its critical value is \(q^{-j}c_j\), and the oriented chart of the previous level, pulled back by \(S\), is \(H_{m+j}\).
Since \(\Ps\) commutes with reflection, \(H_{m+j}(\Ps^js)=q^{-(j-1)}\mathcal F_{j-1}^\#(s)\) with \(\mathcal F^\#(s)=\overline{\mathcal F(\bar s)}\).
The relation \(F_{m+j}=q^{-1}(H_{m+j}-E)\) becomes
\begin{equation}\label{eq:Pdiff}
 \mathcal F_j(s)=\mathcal F_{j-1}^\#(s)-q^{j-1}E(\Ps^js).
\end{equation}
The marks at levels \(m+j-1\) and \(m+j\) are exact.
By Proposition~\ref{pr:forced} the critical values of \(\mathcal F_{j-1}^\#\) and \(\mathcal F_j\) are both \(q^{-m}\).
Put \(C(s)^2=\mathcal F_{j-1}^\#(s)-q^{-m}\) and \(\tilde C(s)^2=\mathcal F_j(s)-q^{-m}\).
Both functions have a simple zero near \(Z_m\), uniformly in \(j\), by Section~\ref{su:forced}.
So \(C\) and \(\tilde C\) are holomorphic near \(Z_m\) after a common choice of sign.
They agree at \(E=0\), and the sum \(C+\tilde C\) has a nonvanishing derivative there.
Since \(\tilde C^2-C^2=-q^{j-1}E\circ\Ps^j\) is bounded by \(C'|q|^{j-1}\|E\|\), the equation \(C+\tilde C=0\) has a unique solution \(t_j\) in a small disk about \(Z_m\), by the inverse function theorem.
It lies within \(C''\|E\|\) of the critical point.
At \(t_j\) we have \(\tilde C^2=C^2\), so \eqref{eq:Pdiff} gives \(E(\Ps^jt_j)=0\).
Put \(w_j=\Ps^j(t_j)\).

For even \(j\), \(\phi(\Ps^jt)=\mu^{j/2}\phi(t)\), so \(\hat\phi(w_j)=\rho^j\hat\phi(t_j)\).
For odd \(j\), \(\overline{w_j}=\Ps^j(\overline{t_j})\) lies in \(W_+\) and equals the \(j\)-th iterate of the antiholomorphic map applied to \(t_j\).
So \(|\hat\phi(\overline{w_j})|=\rho^j|\hat\phi(t_j)|\).
Since \(t_j\) is within a small fixed distance of \(Z_m\) and \(\hat\phi(Z_m)=1\), we have \(|\hat\phi(t_j)|\in[1-\epsilon,1+\epsilon]\).
This proves \eqref{eq:zerosize}.
\end{proof}

Since \(E\) is real, \(E(\overline{w_j})=0\) as well.
We replace \(w_j\) by \(\overline{w_j}\) when \(j\) is odd, so that all the points lie near \(b_f\) in \(W_+\).
Choose \(\epsilon\) with \((1+\epsilon)\rho_+<1-\epsilon\).
Then the \(w_j\) are distinct, \(|w_j-b_f|\le C\rho_+^j\), and any two with indices at most \(N\) are separated by at least \(c\rho_-^N\).
This uses the bounds on \(\hat\phi\) and \(\phi^{-1}\) of Section~\ref{su:continuation}.
The lemma uses only consecutive exact marks.
It charges no extra zero to an arbitrary observation.

\subsection{The cost of a support}\label{su:cost}

The zeros of Lemma~\ref{le:zeros} cluster at \(b_f\).
A short support must therefore make an alternant nearly singular, and this costs width.

\begin{proposition}\label{pr:cost}
Let \(b\) be the number of allowed powers of a support \(A\).
There are \(c,C,\kappa>0\) such that for \(b\le N-m\) a nonzero competitor requires \(1+\operatorname{wd}A\ge ce^{\kappa(N-b)}/b\).
With a fixed common bound on the defect on a fixed domain, and irrespective of the exponents, the errors in \eqref{eq:coord} and on any fixed interior compact set are at most \(C\exp(CN^3-ce^{\kappa(N-b)}/b)\).
A displacement of size at least \(\exp(-N^K)\) for fixed \(K>0\) requires \(b\ge N-O_K(\log(2+N))\).
Conversely \(O(N)\) powers give the full balls of Theorem~\ref{th:laws}.
\end{proposition}

The proof rests on a lower bound for alternants at nearby points.

\begin{lemma}\label{le:schur}
Let \(x_1,\ldots,x_b\) be complex numbers with \(\eta=\max|x_i-1|\) and \(0\le e_1<\cdots<e_b\) integers with \(b\,(e_b-e_1)\,\eta\le1/4\).
Then
\[
 \big|\det(x_i^{e_j})\big|\ge\tfrac12\prod_{i<j}|x_i-x_j|\prod_i|x_i|^{e_1} .
\]
\end{lemma}

\begin{proof}
After removing the factor \(\prod_ix_i^{e_1}\) we may take \(e_1=0\).
The alternant \(\det(x_i^{e_j})\) is the product of the Vandermonde determinant \(\prod_{i<j}(x_j-x_i)\) and a Schur polynomial \(s_\lambda\).
Here \(\lambda_{b+1-j}=e_j-(j-1)\).
The polynomial \(s_\lambda\) has nonnegative integer coefficients, degree \(\sum_je_j-b(b-1)/2\le be_b\), and \(K=s_\lambda(1,\ldots,1)\) is the number of semistandard tableaux of shape \(\lambda\).
So \(K\ge1\).
Write \(s_\lambda=\sum_Tx^T\), a sum of \(K\) monomials counted with multiplicity.
Each monomial has degree at most \(be_b\), so \(|x^T-1|\le e^{be_b\eta}-1<1/2\).
Hence \(|s_\lambda(x)-K|\le K/2\), and \(|s_\lambda(x)|\ge K/2\ge1/2\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:cost}]
Let the support have \(b\) exponents \(e_1<\cdots<e_b\), so that \(\operatorname{wd}A=e_b-e_1\).
Write \(E(t)=\sum_jc_jt^{e_j}\).

\emph{The width.}
Suppose \(E\ne0\) and \(b\le N-m\).
Take the last \(b\) of the points of Lemma~\ref{le:zeros}, and put \(x_i=w_{j_i}/b_f\).
By \eqref{eq:zerosize} and the bounds on \(\phi\), \(|x_i-1|\le Ce^{-\kappa(N-b)}\), with \(\kappa=|\log\rho_+|\).
Also \(|x_i-x_j|\ge e^{-CN}\) for \(i\ne j\).
The vector \((c_jb_f^{e_j})_j\) is a nonzero solution of \(\sum_jc_jb_f^{e_j}x_i^{e_j}=0\).
So the determinant \(\det(x_i^{e_j})\) vanishes.
By Lemma~\ref{le:schur} this is impossible when \(b\operatorname{wd}A\max|x_i-1|\le1/4\).
Therefore \(b\operatorname{wd}A\,Ce^{-\kappa(N-b)}>1/4\), that is \(1+\operatorname{wd}A\ge ce^{\kappa(N-b)}/b\).
This is the first assertion.

\emph{The error bound.}
Now let \(E\) be bounded by \(A_0\) on the fixed domain.
Fix a circular arc of radius \(R_b>|b_*|\) in this domain, with \(|w_j|\), \(|b_f|\) and \(\sup_J|t|\) smaller than \(R_b\) by a fixed positive factor.
Such an arc exists by taking it just outside \(b_*\) and thinning the neighborhood of \(f_*\).
Sample \(E\) at \(b\) equally spaced angles with step \(h\in[\alpha/(2b),\alpha/b]\) on a subarc of length \(\alpha\).
The values are \(\sum_jc_jR_b^{e_j}e^{ie_jkh}\).
For each nonzero integer gap \(g\) between exponents, the set of \(h\) with \(|e^{igh}-1|<\delta\) has length at most \(C\delta(\alpha/b+1/|g|)\), by counting periods.
The union over pairs misses some step when \(\delta=c_2b^{-3}\) with \(c_2\) small.
For such a step the Vandermonde matrix of the unit phases has inverse entries at most \(2^{b-1}\delta^{1-b}\), by the coefficients of the Lagrange polynomials.
Hence
\begin{equation}\label{eq:coefbound}
 |c_j|R_b^{e_j}\le A_0e^{Cb\log(2+b)} .
\end{equation}

Retain the exponents with \(e_j\le d'=\lfloor c_1e^{\kappa(N-b)}/b\rfloor\) and call the remaining ones high.
We may assume \(N-b\) exceeds a fixed constant, since otherwise the bound to be proved exceeds the local bound.
At a selected zero \(w\) the high terms satisfy, by \eqref{eq:coefbound},
\[
 \Big|\sum_{e_j>d'}c_jw^{e_j}\Big|\le bA_0e^{Cb\log(2+b)}e^{-c\,d'}\le C\exp\big(Cb\log(2+b)-c_3d'\big).
\]
Let \(l\le b\) be the number of low exponents.
Evaluate the low terms at the last \(l\) zeros.
In the unknowns \(u_j=c_jb_f^{e_j}\) the matrix has entries \(x_i^{e_j}\) of modulus at most \(2\), and by Lemma~\ref{le:schur} its determinant has modulus at least \(\tfrac12\prod_{i<j}|x_i-x_j|\ge e^{-CN^3}\).
The right side is minus the high tail.
By Cramer's rule \(|u_j|\le C\exp(CN^3-c_3d')\).
Since \(\sup_J|t|<|b_f|\), the whole defect satisfies \(\|E\|_J\le C\exp(CN^3-c_3d')\).
With \(d'\ge ce^{\kappa(N-b)}/b\) this gives the bound of the proposition on \(J\).
Equation \eqref{eq:coord} and propagation on the connected domain give the same bound for the profile, the scales and any fixed interior compact set.

\emph{The displacement.}
If the displacement is at least \(\exp(-N^K)\), the bound just proved gives \(CN^3-ce^{\kappa(N-b)}/b\ge-N^K\).
Hence \(e^{\kappa(N-b)}\le Cb\,N^{K+3}\), that is \(N-b\le O_K(\log(2+N))\).
For the converse, \(O(N)\) powers give the balls of Theorem~\ref{th:laws} by Section~\ref{su:polydefect}.
For a fixed support without a common bound, norm equivalence on its polynomial space shrinks the neighborhood.
\end{proof}

The proposition says that saving any positive fraction of \(N\) costs at least doubly exponential smallness.
It does not say that no such support has an open image.
The image could be open but tiny.

\subsection{Detection length}\label{su:detect}

\begin{theorem}\label{th:detect}
There is a constant \(C\) such that \(N\ge Cb\) forces \(E=0\) on every literal support of \(b\) powers.
This holds in one common neighborhood under a fixed common bound on the defect on a fixed domain, and as a germ on each support without a common bound.
In this range \(d_A(r)=r\) for every \(r\ge2\), with \(d_A\) defined in Section~\ref{su:criterion}.
In particular \(cN\le b_{\min}(N)\le2N\) for \(N\ge2\).
\end{theorem}

The proof is a sampling lemma for complex exponentials.
Zero counts for exponential sums in a sector depend on the spread of the frequencies.
Here the frequencies are the exponents of the support, and their gaps can be arbitrary.
The lemma uses instead the geometric decay of the sample points.
For frequency-sensitive zero counts on squares and for norming inequalities on finite real sets, see Tijdeman \cite{Tijdeman1971} and Friedland and Yomdin \cite{FriedlandYomdin}.
Here the samples have geometrically separated radii or satisfy a relative exponential decrease condition, and the required count is uniform in their phases.
Write \(0\le\alpha<\pi/2\) and \(0<\tau<1\).
Suppose nonzero points \(z\), in their given order, satisfy \(|\arg z|\le\alpha\) and \(|z_{\rm next}|\le\tau|z|\).

\begin{lemma}\label{le:sampling}
For any real \(a_1<\cdots<a_b\), the matrix with rows \((e^{-a_jz})_{j=1}^b\) has column rank \(b\) over \(\C\) on the first \(C_{\alpha,\tau}b\) points.
No lower ratio condition on the gaps \(a_{j+1}-a_j\) is needed.
\end{lemma}

\begin{proof}
Constants depend only on \(\alpha\) and \(\tau\).
We select \(b\) rows by a greedy rule, change to a basis of divided differences, and show that the selected square matrix is diagonally dominant after scaling.

\emph{Choosing rows.}
Fix a small \(\epsilon>0\) and a large \(H\ge2\), both depending only on \(\alpha\).
Thin the sequence by a fixed stride so that each modulus is at most \(1/(2H)\) times the previous one.
At a trial for the \(i\)-th retained row put \(t=|z|\) and \(d_l=a_l-a_i\) for \(l\ge i\).
Start at \(i=n=1\).
At each trial proceed as follows.
Set \(R=n/t\).
If more than \(n\) of the distances \(d_l\) are at most \(R\), raise \(n\) to their count and repeat with the same point.
Stop when the count equals \(n\).
Reject the point if
\begin{equation}\label{eq:reject}
 \sum_{l>i}\min(d_l/R,\,R/d_l)>\epsilon .
\end{equation}
Then keep \(i\) and \(n\).
On acceptance retain \(z_i=z\), \(t_i=t\), \(R_i=R\), \(n_i=n\), increase \(i\) by one, and replace \(n\) by \(\max(1,n-1)\).
In either case pass to the next point, and stop after \(b\) acceptances.
The count never falls below its starting value, since after an acceptance at least \(n-1\) close columns remain and the next radius is larger.
So each count loop terminates.
The radii of successive trials grow by at least \(H\).
For a fixed column \(l\), the ratios \(d_l/R\) at the trials with \(i<l\) therefore decrease geometrically.
Their total contribution to \eqref{eq:reject} over all trials is at most \(2/(1-H^{-1})\), by summing the terms on either side of \(1\).
Hence at most \(4b/\epsilon\) rejections occur, and the first \(Cb\) points suffice.

\emph{A basis.}
Replace column \(j\) by
\[
 U_j(z)=\sum_{l=j}^b\frac{e^{-a_lz}}{\prod_{h\ge j,\,h\ne l}(a_h-a_l)} .
\]
This change of columns is triangular and invertible.
It is the residue sum of \(e^{vz}/\prod_{l=j}^b(v+a_l)\).
In one selected row drop the subscript \(i\) on \(t,R,n,z\), so that \(Rt=n\).
Put \(S=\{i,\ldots,i+n-1\}\), \(F=\{i+n,\ldots,b\}\), \(\Delta_F=\prod_{l\in F}d_l^{-1}\) and \(T=t^{n-1}/(n-1)!\).
An empty product is \(1\).
Acceptance gives
\begin{equation}\label{eq:accept}
 \sum_Sd_l/R+\sum_FR/d_l\le\epsilon .
\end{equation}
Choose \(\pi/2+\alpha<\vartheta<\pi\).
In the variable \(p=v+a_i+\sigma\) take the contour that comes from infinity along \(\arg p=-\vartheta\) to radius \(R\), follows the arc from \(-\vartheta\) to \(\vartheta\) at radius \(R\), and returns to infinity along \(\arg p=\vartheta\).
Throughout we require \(d_l-\sigma\ge0\) for the indices involved, extending the definition of \(d_l\) to earlier indices.
Closing on the left encloses all the poles.
The closing integral tends to zero, because \(\Re(pz)\le-c|p|t\) on the contour.
Hence the integral divided by \(2\pi i\), times \(e^{-(a_i+\sigma)z}\), equals \(U_j(z)\).

Put \(u=|p|/R\).
On this contour, for \(x\ge0\),
\[
 |p+x|\ge c(|p|+x),\qquad \Big|\frac p{p+x}\Big|\le e^{Cx/|p|},\qquad \Big|\frac x{p+x}\Big|\le e^{C|p|/x}\ (x>0).
\]
The first inequality holds with \(\cos(\vartheta/2)\), and the others follow by subtracting \(1\).
Constants depend only on the chosen angles.
For every fixed \(C_0\), every small enough \(\epsilon\) and \(0\le k\le n\),
\begin{equation}\label{eq:M3}
 \int|e^{pz}p^{-n}|\,u^k(1+u)e^{C_0\epsilon(1+u)}\,|dp|\le CT .
\end{equation}
On the arc the integral is at most \(CR^{1-n}e^n/\sqrt n\).
This follows by integrating \(\exp(n\cos(\theta+\arg z))\) over at most a full turn and using the quadratic bound for the cosine about its maximum.
On the rays \(u^{k-n}\le1\), and the exponential is bounded by \(C\exp(-cnu/2)\) after including the perturbation.
By Stirling's formula \(R^{1-n}e^n/\sqrt n\asymp T\), also for \(n=1\).

For \(j=i\) and \(\sigma=0\), the rational part divided by \(\Delta_Fp^{-n}\) is
\[
 \prod_S\frac p{p+d_l}\prod_F\frac{d_l}{p+d_l} .
\]
By \eqref{eq:accept} the sum of the absolute differences of the factors from \(1\) is at most \(C\epsilon(1+u)\).
So the product differs from \(1\) by at most \(C\epsilon(1+u)e^{C\epsilon(1+u)}\).
The integral with only \(p^{-n}\) equals \(z^{n-1}/(n-1)!\) after division by \(2\pi i\).
By \eqref{eq:M3},
\begin{equation}\label{eq:M4}
 U_i(z)=e^{-a_iz}\Delta_F\Big(\frac{z^{n-1}}{(n-1)!}+O(\epsilon T)\Big).
\end{equation}
We fix \(\epsilon\) so that the error in the parentheses is at most \(T/2\), and decrease it further below.

\emph{Off-diagonal bounds.}
Let \(j<i\) and put \(h=i-j\), \(d=a_i-a_j\), \(\sigma=-d\).
The additional \(h\) reciprocal factors cost at most \((C/R)^h\).
For \(l\in S\) compare with \(p^{-1}\) using \(x=d_l+d\).
Their combined ratio costs at most \(\exp(C\epsilon+Cnd/R)\).
For \(l\in F\) compare with \(1/(d_l+d)\le1/d_l\), at a cost of at most \(\exp(C\epsilon u)\).
By \eqref{eq:M3}, \eqref{eq:M4} and \(n/R=t\),
\begin{equation}\label{eq:M5}
 |U_j(z)/U_i(z)|\le C^{h+1}R^{-h}e^{Ctd}.
\end{equation}
Let \(j>i\) and put \(h=j-i\), \(d=a_j-a_i\), \(\sigma=d/2\).
The retained slow factors have \(0\le d_l-\sigma\le d_l\).
The \(k=\min(h,n)\) missing slow factors cost \((Ru)^k\) relative to \(p^{-n}\).
On the retained fast factors \(d_l-\sigma\ge d_l/2\).
So the cost against the corresponding part of \(\Delta_F\) is at most
\[
 \exp\Big(C(uR+d)\sum_{l\in F}1/d_l\Big)\le\exp\big(C\epsilon(u+d/R)\big).
\]
Each missing fast factor costs at most \(d\).
Moreover \(|e^{-\sigma z}|\le e^{-td\cos(\alpha)/2}\) and \(d/R\le td\).
By \eqref{eq:M3} and \eqref{eq:M4},
\begin{equation}\label{eq:M6}
 |U_j(z)/U_i(z)|\le CR^h(1+d/R)^he^{-ctd}\le C^{h+1}(1+h)^hR^he^{-c'td}.
\end{equation}
Here \(\epsilon\) is small compared with \(\cos\alpha\), and the second inequality follows by maximizing \((1+x)^he^{-cx/2}\) over \(x\ge0\).

\emph{Scaling.}
Multiply column \(l\) by a positive weight \(w_l\), where \(w_1=1\) and
\[
 \frac{w_{l+1}}{w_l}=(R_lR_{l+1})^{-1/2}\exp\big(\gamma t_l(a_{l+1}-a_l)\big),\qquad0<\gamma<c'.
\]
Divide row \(i\) by its weighted diagonal entry.
In \eqref{eq:M6} the extra exponent is at most \(\gamma t_id\).
In \eqref{eq:M5} it is at most \(-\gamma t_{i-1}d\le-2H\gamma t_id\), which absorbs \(Ct_id\) for \(H\) large.
The radius factors on the two sides cost at most \(H^{-h^2/2}\), by summing \(1/2,3/2,\ldots,h-1/2\) in the logarithms.
So the sum of the moduli of the off-diagonal entries in each row is at most
\[
 2\sum_{h\ge1}C^{h+1}(1+h)^hH^{-h^2/2}<1
\]
for a fixed large \(H\).
Strict diagonal dominance proves that the matrix is invertible.
Since the change of columns is invertible, the original matrix has column rank \(b\) on the first \(Cb\) points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:detect}]
We apply Lemma~\ref{le:sampling} to the zeros of Lemma~\ref{le:zeros} on the even subsequence, where the displacement from \(b_*\) is nontangential.

\emph{A nontangential sequence.}
We use the numerical facts of Section~\ref{su:physproof}, where the scaled centers \(Q_*Y_j\) and \(Q_*b_*\) are compared with the rational points \(z_j\) and \(z_\infty\) of Table~\ref{ta:centers}.
There \(Q_*Y_8\in\mathbb D(z_8,2\cdot10^{-4})\) and \(Q_*b_*\in\mathbb D(z_\infty,2\cdot10^{-4})\).
The vector \(z_8-z_\infty=-0.031515+0.030233i\) has scalar product \(-0.02808\) with \(Q_*b_*\), up to the disk errors.
So the vector \(Q_*Y_8-Q_*b_*\) has scalar product with \(Q_*b_*\) below \(-0.026\), and the product of the lengths is below \(0.076\).
These two bounds are checked in exact rational arithmetic by the ancillary script \texttt{sec2\_rational.py} and rerun in \(160\)-bit ball arithmetic by \texttt{sec2\_arb.py}.
The cosine of the angle is therefore below \(-0.34\).
The Bieberbach--de Branges bound of Section~\ref{su:physproof} shows that the passage to the scaled Koenigs function \(\Phi\) changes the vector by at most \(((1-0.03)^{-2}-1)|Q_*Y_8-Q_*b_*|<0.064|Q_*Y_8-Q_*b_*|\).
Hence
\begin{equation}\label{eq:nontan}
 \Re\big(\phi(Y_8)/b_*\big)<-0.2\,|\phi(Y_8)/b_*|.
\end{equation}
The positive two-step dilation \(\mu\) preserves this angle.

Take the seed \(m\) even and large.
For even offsets \(j\) the points \(w_j\) of Lemma~\ref{le:zeros} satisfy \(\phi(w_j)=\mu^{j/2}\phi(t_j)\) with \(t_j\) uniformly close to the seed.
Put \(x_j=w_j/b_f\), \(s_j=-\log|x_j|\).
Using \(\phi^{-1}(\zeta)=b_f+\zeta+O(|\zeta|^2)\) uniformly, \(\log(1+\zeta)=\zeta+O(|\zeta|^2)\) and \eqref{eq:nontan}, we get
\begin{equation}\label{eq:C8}
 s_j>0,\qquad|x_j-1|\le C_0s_j,\qquad c\rho^j\le s_j\le C\rho^j .
\end{equation}
The ratio \(\phi(t_j)/b_f\) stays in the same strict left cone with a slightly smaller constant.
Discard a fixed initial segment and take a fixed even stride, so that \(0<\sigma_-\le s_{i+1}/s_i\le\sigma_+<1\).
Write \(x_j=e^{-\zeta_j}\).
Then \(\Re\zeta_j=s_j\) and \(|\zeta_j|\le C_0's_j\), so \(|\arg\zeta_j|\le\alpha<\pi/2\) and \(|\zeta_{j+1}|\le\tau|\zeta_j|\) for fixed \(\alpha,\tau\).
The points \(\zeta_j\) play the role of the points \(z\) of Lemma~\ref{le:sampling}.
A further fixed stride gives the modulus ratios required in Lemma~\ref{le:sampling}.

\emph{Matching.}
Let \(E=\sum_{l=1}^bc_lt^{e_l}\) with real exponents \(e_1<\cdots<e_b\) and put \(a_l=e_l\).
At the selected zeros \(E(w_j)=0\) reads
\[
 \sum_lc_lb_f^{a_l}e^{-a_l\zeta_j}=0 .
\]
By Lemma~\ref{le:sampling} the matrix \((e^{-a_l\zeta_j})\) has column rank \(b\) on the first \(C_{\alpha,\tau}b\) selected points.
The number of available points is at least \((N-m)/(2\cdot\mbox{stride})\).
So \(N\ge Cb\) gives \(c_lb_f^{a_l}=0\) for all \(l\), hence \(E=0\).
Equation \eqref{eq:coord} gives the profile and both scales.
The neighborhood and the constants depend only on the geometry and on \(\alpha,\tau\), so the conclusion holds in one common neighborhood under a fixed bound on the defect.
For a fixed support we shrink the neighborhood by norm equivalence, and no common bound is needed.

\emph{The value \(d_A(r)=r\).}
At matching \(E=0\), and the points of Lemma~\ref{le:zeros} are the physical centers \(Y_{m+j}\).
The same selection applies to them.
By Lemma~\ref{le:moving} the linear part of \(M_A\) at \(x=0\) is the evaluation of \(P\in\mathcal P_A\) at \(Y_1,\ldots,Y_N\), and by the sampling argument this evaluation is injective on \(\mathcal P_A\) when \(N\ge Cb\).
Let \(r\ge2\) and let \(v\) be a vector of real polynomials in \(s,t\) of total degree at most \(r\) without constant term, satisfying the first condition of \eqref{eq:L1}.
If \(v\ne0\), let \(k\le r\) be the least degree of a nonzero homogeneous part \(v_k\).
The degree-\(k\) part of \(M_A(v)\) is \(DM_A(0)v_k\), because the higher Taylor terms of \(M_A\) applied to \(v\) have degree at least \(2k>k\).
This is nonzero by injectivity, which contradicts \([s^it^j]M_A(v)=0\) for \(i+j\le r\).
Hence \(v=0\).
Then \(\det\partial_{s,t}L_A(v)=0\), so the second condition of \eqref{eq:L1} fails for every \(d<r\).
Thus \(d_A(r)=r\).

\emph{The bounds on \(b_{\min}\).}
The inequality \(cN\le b_{\min}(N)\) follows from the first assertion of the theorem.
Indeed a support with local scale interior at \(N\) levels cannot force \(E=0\), so \(N<Cb\).
The upper bound \(b_{\min}(N)\le2N\) is Proposition~\ref{pr:upper} below.
\end{proof}
\section{One, two and three levels}\label{se:small}

This section proves \(b_{\min}(1)=3\), \(b_{\min}(2)=4\), \(b_{\min}(3)=6\) and the upper bound \(b_{\min}(N)\le2N\).
The upper bound is a submersion argument.
The lower bounds show that the observation differential has nearly full rank on short supports.
At three levels this needs a finite certified computation for small exponent gaps and an analytic argument for large ones.
We use the notation of Section~\ref{su:moving}.
Write \(u=Y_1\), \(v=Y_2\), \(z=Y_3\), \(R=|z|\) and \(S_i'=S_*'(Y_i)\).

\subsection{Physical inputs}\label{su:supportphys}

The arguments below use the following facts about the first sites.
They are finite certified computations from the enclosure of Section~\ref{su:lanford}, with the table truncated at degree \(24\).
Appendix~\ref{su:Gphys} states each of them as an explicit inequality, with the rule by which it is checked and the ancillary scripts.
The two real centers have distinct moduli, with \(0.985<|v|/u<0.987\), and \(2.16<R/u<2.18\).
The derivative \(S_*'(v)\) lies in \((-1.1,-1.06)\), and \(|\Im(zS_*'(z))|>4\), \(|zS_*'(z)|<11\).
The matched second derivatives \(h_1,h_2\) of \eqref{eq:C1b} satisfy \(0.03<|h_1|<1\) and \(0.06<|h_2|\).
These bounds are \eqref{eq:G4}.
The argument of \(z\) satisfies \eqref{eq:C5}, so that \(|\sin\arg z|\) and \(|\sin(3\arg z)|\) exceed \(0.5\) and \(|\sin(5\arg z)|>0.049\).
The sine bound \eqref{eq:sine1000} gives \(|\sin(l\arg z)|>10^{-5}\) for \(1\le l<1000\).
The differential of the fixed-point equation has inverse of norm below \(10\) in the coefficient norm of power series about \(\tfrac12\), by \eqref{eq:Dinv}.
This gives the first-site velocity bounds \eqref{eq:C6}.
Section~\ref{se:general} uses further facts about all the centers, collected in Appendix~\ref{su:Hinputs}.

\subsection{The rank of the observation differential and the upper bound}\label{su:small}

Short supports fail because the observation differential already has nearly full rank on them.

\begin{lemma}\label{le:rankcurve}
If the observation differential has rank at least \(|A|-1\) on the support, then the scale image has empty interior.
\end{lemma}

\begin{proof}
By the implicit function theorem the solution set of \(M_A=0\) is contained locally in a real analytic submanifold of dimension at most one.
The map \(L_A\) is Lipschitz on a small ball.
The image under a Lipschitz map into the plane of a piece of a submanifold of dimension at most one has area zero, and so has no interior.
\end{proof}

Conversely, a support on which the equations and the two readouts form a submersion has interior.

\begin{proposition}\label{pr:upper}
For every \(N\ge1\) there is a support with \(2N\) positive powers, \(2\) for \(N=1\) replaced by \(3\), and with local scale interior at \(N\) levels.
More precisely \(b_{\min}(1)\le3\), \(b_{\min}(2)\le4\) and \(b_{\min}(N)\le2N\) for \(N\ge3\).
\end{proposition}

\begin{proof}
There are \(2N-2\) real equations at \(N\ge2\) levels and one real equation at \(N=1\).
Together with the two readouts they define a map into \(\R^{n}\) with \(n=3\) for \(N=1\) and \(n=2N\) for \(N\ge2\).
Consider the linear map \(\mathcal B\) from real polynomials with \(P(0)=0\) to \(\R^n\) given by the observation differential and the scale differential \(DL\).
We claim that \(\mathcal B\) is onto.
Let \((y,s)\in\R^{n-2}\times\R^2\) be given.
By Lemma~\ref{le:rank} there is a real direction \(w\) vanishing at \(0\), holomorphic near \(J\), with \(DL[w]=s\).
Define a function on a neighborhood of \(J\cup\{Y_i,\overline{Y_i}\}_{i\le N}\) that equals \(w\) near \(J\) and constants near the points, chosen conjugate-symmetric and equal to the prescribed values of \(P(Y_i)\).
The compact set \(J\cup\{Y_i,\overline{Y_i}\}\) has connected complement, since \(J\) is a thin stadium and the points lie outside it.
By Runge's theorem there are polynomials approximating the function uniformly.
Symmetrize them to be real, and subtract the value at \(0\).
Since \(DL\) is a bounded functional on the sup norm on \(J\), the images under \(\mathcal B\) of these polynomials approach \((y,s)\).
The image of the linear map \(\mathcal B\) restricted to a finite-dimensional space of polynomials is a closed subspace.
So the image of \(\mathcal B\) is dense and closed, hence all of \(\R^n\).
Choose \(n\) monomials whose images span \(\R^n\) and let \(A\) be their exponents.
The map \((M_A,L_A)\) has an invertible differential at \(0\), so it is a local diffeomorphism.
For every \(\rho>0\) the set \(L_A(\mathcal Q_\rho)\) therefore contains a neighborhood of \(0\) in the plane.
\end{proof}

For \(N=1\) there is one real row, the evaluation at \(Y_1\ne0\), which is nonzero on every positive power.
A support of at most two powers has rank at least \(|A|-1\).
By Lemma~\ref{le:rankcurve} it has no interior.
So \(b_{\min}(1)=3\).
For \(N=2\) take two distinct exponents \(e<e'\).
The determinant of the real rows at \(u\) and \(v\) on these two powers is \((uv)^e(v^{e'-e}-u^{e'-e})\), which is nonzero because \(|v|\ne u\).
So a support of at most three powers has rank at least \(|A|-1\) and no interior.
Hence \(b_{\min}(2)=4\).

\subsection{The three-column fact}\label{su:Gthree}

At three levels the evaluations at \(Y_1,Y_2,Y_3\) are independent on every triple of distinct exponents.
The proof uses the moduli of the real centers and the angle enclosure \eqref{eq:C5}.

\begin{lemma}\label{le:three}
For every triple of distinct positive integers \(e_1<e_2<e_3\) the matrix \((Y_i^{e_k})_{1\le i,k\le3}\) is invertible.
\end{lemma}

\begin{proof}
Put \(g=e_2-e_1\), \(h=e_3-e_2\), \(x=|v|/u\) and \(\beta=z/u\), so that \(v/u=-x\) and \(\varrho_{31}=|\beta|\in(2.16,2.18)\).
Dividing the rows by \(u^{e_1}\), the determinant vanishes exactly when
\begin{equation}\label{eq:ratio}
 \frac{\beta^{g+h}-1}{\beta^g-1}=\frac{1-(-x)^{g+h}}{1-(-x)^g}.
\end{equation}
The left side has modulus at least \((\varrho_{31}^{g+h}-1)/(\varrho_{31}^g+1)>1\).
If \(g\) is odd, the right side is \((1\pm x^{g+h})/(1+x^g)\) with the sign chosen by the parity of \(h\), and it is at most \(1\).
So \(g\) is even.
If \(h\) is also even, the right side is \((1-x^{g+h})/(1-x^g)\).
For \(h<g\) it is below \(2\).
For \(h\ge g\) it is at most \(1+h/g\le1+h/2\), because \(s\mapsto(1-x^s)/s\) decreases.
The left side exceeds \(0.78\,\varrho_{31}^h\ge3.6\) and also exceeds \(1+h/2\).
So \(h\) is odd.
Then the right side is the positive real number \((1+x^{g+h})/(1-x^g)\).
It follows that the left side is real, and multiplying by the conjugate of the denominator gives
\[
 \varrho_{31}^{2g+h}\sin h\theta-\varrho_{31}^{g+h}\sin(g+h)\theta+\varrho_{31}^g\sin g\theta=0,\qquad\theta=\arg z .
\]
Hence
\begin{equation}\label{eq:C11}
 \varrho_{31}^g|\sin h\theta|\le1+\varrho_{31}^{-h}.
\end{equation}
For \(h=1,3\) the sine has modulus above \(0.5\) by \eqref{eq:C5}, while \(\varrho_{31}^g\ge4.6\).
This contradicts \eqref{eq:C11}.
For \(h=5\) and \(g\ge4\) we have \(|\sin h\theta|>0.049\) and \(\varrho_{31}^g\ge21.7\), so \(\varrho_{31}^g|\sin h\theta|>1.06>1+\varrho_{31}^{-5}\).
For \(g=2\) and \(h=5\), the left side of \eqref{eq:ratio} has modulus at most \((\varrho_{31}^7+1)/(\varrho_{31}^2-1)<62.7\) for \(\varrho_{31}\le2.18\), while the right side is at least \((1+0.985^7)/(1-0.985^2)>63.7\).
For \(h\ge7\) the left side has modulus at least \((2^h-\tfrac14)/(1+\tfrac14)\ge102\), while the right side is at most \(2/(1-0.987^2)<78\).
The numerical constants in this case analysis are checked in exact rational arithmetic by \texttt{sites\_rational.py}.
All cases are excluded.
\end{proof}

\begin{corollary}\label{co:fourpowers}
At three levels every support of at most four positive powers has no local scale interior.
\end{corollary}

\begin{proof}
Let \(x\) be a real coefficient vector on three exponents in the kernel of the four real rows \(u,v,\Re z,\Im z\).
Then the complex matrix of Lemma~\ref{le:three} annihilates \(x\), so \(x=0\).
Hence the real observation differential is injective on any three columns.
On a support of four powers its rank is therefore at least \(3=|A|-1\).
Restriction from any three-column extension shows that on a support of at most three powers it is injective.
In both cases Lemma~\ref{le:rankcurve} applies.
\end{proof}

\subsection{Five powers at three levels}\label{su:three}

\begin{theorem}\label{th:three}
At three levels, \(b_{\min}(3)=6\).
Every support of at most five positive powers has a scale image of area zero on a sufficiently small neighborhood, which may depend on the support.
This includes all gaps and all translations.
\end{theorem}

Six powers suffice by Proposition~\ref{pr:upper}.
The proof that five do not suffice splits by the size of the offset \(\varpi\) between the second and the fourth exponent.
For \(\varpi<1000\) the first four columns have full rank, by a sine bound for large gaps and a finite certified computation for small ones.
For \(\varpi\ge1000\) we assume a curve of exact solutions and derive from it five exponentials with large rates whose sum has a derivative of modulus above \(1\) at zero.
A differential operator annihilates the sum and gives a contradiction.

\begin{proof}[Proof of Theorem~\ref{th:three}]
\emph{Reduction.}
Let \(A\) have at most five powers.
Padding by further powers preserves feasibility, so we may assume five exponents
\[
 i<j<j+k<n<n+g,\qquad h=j-i,\qquad \varpi=n-j,\qquad0<k<\varpi .
\]
The observation differential has four real rows \(u,v,\Re z,\Im z\) on these five columns.
If its rank is four, Lemma~\ref{le:rankcurve} applies.
By Lemma~\ref{le:three} the rank is at least three.
Suppose the rank is three.
Eliminate three independent equations by the implicit function theorem.
This leaves a real plane of free coefficients and one real analytic residual function \(\mathcal G\) on it.
The solution set of \(M_A=0\) is the graph over the zero set of \(\mathcal G\).
If \(\mathcal G\not\equiv0\), its zero set has area zero, and so does its image under the Lipschitz map \(L_A\).
So it remains to exclude \(\mathcal G\equiv0\).

\emph{The case \(\varpi<1000\).}
We show that the first four columns have real rank four.
Put \(x=u/R\), \(y=v/R\), \(\tau=y/x\), \(\zeta=z/R\), \(\theta=\arg z\).
Suppose the rank of the first four columns is three.
Then a real functional of the complex row at \(z\) lies in the span of the real rows.
This gives real \(A,B\) and a phase \(\varphi\) with
\[
 s_c:=\sin(c\theta-\varphi)=Ax^c+By^c
\]
for the four exponents \(c=n_1,\ldots,n_4\), where \(n_1<\cdots<n_4\) are \(i,j,j+k,n\).
Eliminating \(A,B\) with the first two columns gives, for \(c=n_{\nu}\), \(\nu=3,4\),
\[
 (1-\tau^{h})s_c=x^{c-j}\Big((1-\tau^{h+c-j})s_{j}-(1-\tau^{c-j})y^{h}s_{i}\Big).
\]
Every \(1-\tau^a\) with \(a\ge1\) lies between \(0.013\) and \(2\), because \(|\tau|<0.987\).
Hence \(|s_{j+k}|\le320x^k\le320\cdot2^{-k}\), and likewise \(|s_n|\le320\cdot2^{-\varpi}\).
By the identity \(\sin((n-j-k)\theta)=\sin(n\theta-\varphi)\cos(j'\theta-\varphi)-\cos(n\theta-\varphi)\sin(j'\theta-\varphi)\) with \(j'=j+k\),
\[
 |\sin((\varpi-k)\theta)|\le|s_n|+|s_{j+k}|\le640\cdot2^{-k}.
\]
For \(k\ge26\) this is below \(10^{-5}\), which contradicts \eqref{eq:sine1000} with \(l=\varpi-k\).

For \(1\le k\le25\) we use a finite certified computation.
Shift the columns by \(-j\) and normalize by powers of \(R\).
Eliminating the real rows with the columns \(-h\) and \(0\) leaves, at the columns \(l=k\) and \(l=\varpi\), the two complex entries
\[
 A_l+D_l\frac{(y\bar\zeta)^h-\tau^h}{1-\tau^h},\qquad A_l=\zeta^l-x^l,\quad D_l=x^l-y^l .
\]
The real determinant of these two entries, multiplied by \(1-\tau^h\), is
\[
 c+d\tau^h+\Im\big((y\bar\zeta)^he\big),\qquad c=\Im(A_k\bar A_\varpi),\quad e=D_k\bar A_\varpi-D_\varpi\bar A_k,\quad d=-c-\Im e .
\]
The certified computation of Appendix~\ref{su:Acensus} establishes
\begin{equation}\label{eq:census}
 c+d\tau^h+\Im\big((y\bar\zeta)^he\big)\ne0\qquad(1\le k\le25,\ k<\varpi<1000,\ h\ge1).
\end{equation}
This covers \(24{,}650\) pairs \((k,\varpi)\) and, for each pair, every \(h\ge1\).
The infinitely many \(h\) are handled by monotonicity of \(d\tau^h\) on each parity of \(h\) and the bound \(|\Im((y\bar\zeta)^he)|\le|y|^h|e|\).
So the four columns have rank four, and Lemma~\ref{le:rankcurve} applies.

\emph{The case \(\varpi\ge1000\): earlier charts.}
Assume \(\varpi\ge1000\) and \(\mathcal G\equiv0\).
Complexify all analytic equations, with conjugates on the real parameter set continued by conjugating coefficients.
The first two charts are real.
Use the monomials \((t/R)^l\).
Set the coefficient of the column \(j+k\) to zero.
Write \(\alpha\) and \(\gamma\) for the real coefficients of the columns \(n\) and \(n+g\).
Solve the first two equations for the coefficients of the columns \(i,j\).
By Lemma~\ref{le:moving} this is exactly interpolation of the defect at the two moving points \(\tilde Y_1,\tilde Y_2\).

Assume \(\|E\|_{\mathbb D_5}\le10^{-85}\) and \(E(0)=0\).
We use the following size estimates.
They follow from \eqref{eq:G4}, the continuation of Section~\ref{su:continuation}, the operator bound \eqref{eq:Dinv}, and Cauchy's estimate.
\begin{enumerate}
\item The profile differs from \(f_*\) by at most \(40\|E\|_{\mathbb D_5}\) in the coefficient norm, and the scales by at most \(10^{3}\|E\|_{\mathbb D_5}\).
\item For \(|t-Y_l|\le0.01\), \(l=1,2,3\), both children in \eqref{eq:ext} lie in the disk of radius \(0.96\) about \(\tfrac12\).
The variation of \(f(Qt)\) is below \(10^6\|E\|_{\mathbb D_5}\), and that of \(S(t)\) below \(10^8\|E\|_{\mathbb D_5}\).
The earlier charts and the three baselines are bounded by \(10^4\) there, with variation below \(10^{20}\|E\|_{\mathbb D_5}\).
\item The matched second derivatives at \(Y_1,Y_2\) have modulus above \(0.03\), by \eqref{eq:G4}.
So the critical points of the two earlier charts lie within \(10^{-50}\) of each other and the points \(\tilde Y_1,\tilde Y_2\) lie within \(10^{-6}\) of \(u,v\).
They are Lipschitz in the inner norm with constant \(10^{92}\).
\end{enumerate}
These generous constants are used only against exponential suppression.

At trial points \(a,b\) within \(0.001\) of \(u,v\), correct the monomial \((t/R)^l\), \(l=n,n+g\), by multiples of \((t/R)^i\) and \((t/R)^j\) so that it vanishes at \(a\) and \(b\).
Explicitly
\[
 c_{jl}=-(a/R)^{l-j}\frac{1-(b/a)^{l-i}}{1-(b/a)^{j-i}},\qquad c_{il}=-(b/R)^{l-i}-c_{jl}(b/R)^{j-i}.
\]
Here \(|b/a|<0.99\), both radii are below \(4.4\), and \(4.4/R<0.49\).
So \(|c_{dl}|\le300(0.49)^{l-d}\) for \(d=i,j\), and the derivatives in the points are at most \(10^6(0.49)^{l-d}\).
The corrected column has norm at most \(10^3(5/R)^l\) on \(\mathbb D_5\).
Put \(\hat\alpha=\alpha e^{nw}\), \(\hat\gamma=\gamma e^{(n+g)w}\) and work on \(|w|\le2\cdot10^{-8}\), \(|\hat\alpha|,|\hat\gamma|\le10^{18}n\).
The two-column sum, and its derivatives in the points, are at most \(10^{26}n(0.56)^n\).
The map from the trial points to their own \(\tilde Y_1,\tilde Y_2\) is a contraction on the half polydisk.
Its fixed point differs from \((u,v)\) by at most \(10^{119}n(0.56)^n\).
By uniqueness this is the same elimination as before.

At \(t=ze^w\) the third stationary equation is \(F=F_w|_{\alpha,\gamma}=0\), where
\begin{equation}\label{eq:J2}
 F=H(w)-\hat\alpha U(w)-\hat\gamma V(w)+r(w,\hat\alpha,\hat\gamma),\qquad U_l(w)=\zeta^l+\sum_{d=i,j}c_{dl}(u,v)\zeta^de^{-(l-d)w},
\end{equation}
\(U=U_n\), \(V=U_{n+g}\), and
\[
 H(w)=q_*^{-2}\big(f_*(S_*^3(ze^w))-1\big)
\]
is the matched baseline minus its critical value.
Indeed \(F=H_3(ze^w)-\xi_2-E(ze^w)\).
On the polydisk
\begin{equation}\label{eq:J3}
 |U-\zeta^n|+|V-\zeta^{n+g}|<10^{-290},\qquad|r|\le10^{146}n^2(0.56)^n<10^{-99}.
\end{equation}
For the first bound sum the two suppressed terms of each column.
For the second use the baseline Lipschitz bound and the change of \(c_{dl}\) times \(\hat\alpha\) or \(\hat\gamma\).
At \(\hat\alpha=\hat\gamma=0\) we have \(r=r_{\hat\alpha}=r_{\hat\gamma}=0\), since the baseline minus its own critical value is stationary there.
All estimates are independent of the common translation and of the last gap.

\emph{The case \(\varpi\ge1000\): slope, value and five frequencies.}
Solve \(F=0\) and \((F_w|_{\alpha,\gamma}-nF)/g=0\) for \(\hat\alpha,\hat\gamma\) as functions of \(w\).
The second equation reads
\[
 0=\frac{H'-nH}g-\frac{\hat\alpha U'}g-\hat\gamma\Big(V+\frac{V'}g\Big)+\frac{r_w+n\hat\alpha r_{\hat\alpha}+(n+g)\hat\gamma r_{\hat\gamma}-nr}g .
\]
The linear matrix in \((\hat\alpha,\hat\gamma)\) is within \(10^{-275}\) in row norm of \(\begin{pmatrix}U&V\\0&V\end{pmatrix}\) on \(|w|\le10^{-8}\), up to a common sign.
Its inverse has norm below \(4\).
The constant parts have norm below \(10^{13}n\) by the baseline bound.
By \eqref{eq:J3} and Cauchy's estimate the last remainder is below \(10^{-89}\), because \((n+g)/g\le n+1\).
Inverting the matrix is a contraction on \(|\hat\alpha|,|\hat\gamma|\le10^{16}n\).
The solutions \(\hat\alpha(w),\hat\gamma(w)\) vanish at \(0\).

Since \(\mathcal G\equiv0\), a real analytic curve of solutions passes through zero.
At zero the third complex equation, after elimination, has derivatives \(-U(0),-V(0)\) in \(\alpha,\gamma\).
Both are nonzero by \eqref{eq:J3}, and proportional over the reals because the rank is three.
Eliminate the real component that sees \(\gamma\).
The residual vanishes identically on the remaining free coefficients \(\alpha\) and the middle coefficient.
With the middle coefficient equal to zero there is a real analytic function \(\gamma=\gamma(\alpha)\) with exact solutions.
The stationary coordinate \(w=w(\alpha)\) is analytic with nonzero derivative, because \(\alpha=\hat\alpha(w)e^{-nw}\) and differentiation gives a product equal to one.
Along the real curve \(F_\gamma/F_\alpha=-1/\gamma'(\alpha)\) is real and nonzero.
Hence
\[
 p(w)=w+\frac1g\log\Big(\frac{V-r_{\hat\gamma}}{U-r_{\hat\alpha}}\,\frac{U(0)}{V(0)}\Big)
\]
is real on it.
Also
\[
 \mathcal K(w)=e^{nw}\big(\alpha+\gamma F_\gamma/F_\alpha\big)=\frac{H+r-\hat\alpha r_{\hat\alpha}-\hat\gamma r_{\hat\gamma}}{U-r_{\hat\alpha}}.
\]
The numerator vanishes to order at least two.
On \(|w|\le10^{-8}\),
\begin{equation}\label{eq:J4}
 |p-w|<10^{-94},\qquad|\mathcal K-H/U|<10^{-94},\qquad|p-p_0|\le10^{134}n^2(0.56)^n,
\end{equation}
where \(p_0=w+\frac1g\log\big(\frac VU\frac{U(0)}{V(0)}\big)\).
Indeed \(|r_{\hat\alpha}|,|r_{\hat\gamma}|\le2\cdot10^{128}n(0.56)^n\) and \(|H|\le10^5\).
So \(p\) is a local parameter, and its inverse \(\Lambda\) exists on \(|p|\le5\cdot10^{-9}\) with \(|\Lambda(p)-p|<10^{-94}\).

The germ \(e^{-n\Lambda(p)}\mathcal K(\Lambda(p))\) is real on the real axis, because it equals \(\alpha+\gamma F_\gamma/F_\alpha\) there.
Divide it by \(p^2\), normalize the constant to one, and take the logarithm.
Let \(\ell(w)=\log\big(H(w)/([w^2]H\cdot w^2)\big)\) and \(\mathcal IA=(A-A^\#)/(2i)\), the series of imaginary parts of the coefficients.
The matched baseline satisfies the following inequalities, for \(1\le a\le6\):
\begin{equation}\label{eq:J1}
 |\Im[w]\ell|>1.5,\qquad|[w^a]\ell|<50 .
\end{equation}
This is a finite certified computation, described in Appendix~\ref{su:Acensus}.
The coefficients of orders \(1\) to \(6\) lie within \(0.002\) of
\[\begin{gathered}
 2.8615+1.5245i,\ 0.6266+0.2809i,\ 0.5380-2.0269i,\\
 2.9915-4.2194i,\ 8.7581-4.5981i,\ 18.3646+0.4475i .
\end{gathered}\]
Through degree six one gets
\begin{equation}\label{eq:J5}
 n\,\mathcal I\Lambda=\mathcal I\ell+\epsilon,\qquad\text{each coefficient of }\epsilon\text{ of modulus below }10^{-10}.
\end{equation}
Indeed the normalized logarithm before taking imaginary parts is
\[
 -n\Lambda+\ell(\Lambda)+2\log\frac \Lambda{p\Lambda'(0)}-\log\frac{U(\Lambda)}{U(0)}+\log\frac{(\mathcal KU/H)(\Lambda)}{(\mathcal KU/H)(0)} .
\]
By \eqref{eq:J4} and Cauchy's estimate, \(\Lambda-p\) through degree eight costs at most \(2\cdot10^{-94}(5\cdot10^{-9})^{-8}<10^{-26}\), and \(\mathcal K-H/U\) costs less than \(2\cdot10^{-30}\).
The coefficient \([w^2]H\) has modulus above \(1\), by the same enclosure.
The reciprocal of \(H/w^2\) normalized has norm at most \(\sum_{j\le6}300^j/j!<2\cdot10^{12}\) by \eqref{eq:J1}.
Logarithms of factors near one cost at most twice their distance from one.
Substituting \(\Lambda\) into \(\ell\) changes it by less than \(10^{-21}\).
Note that \(n\Lambda\) must be kept intact, however small \(\Lambda-p\) is.

To return to \(w\), use the exact identity
\[
 (\mathcal I\Lambda)(p(w))=-(\mathcal Ip)(w)\int_0^1(\Lambda^\#)'\big(p^\#(w)+s(p(w)-p^\#(w))\big)\,ds .
\]
The integral differs from \(1\) by less than \(10^{-23}\) through degree six.
By \eqref{eq:J4} and Cauchy, \(n(p-p_0)\) has norm below \(10^{-50}\) through degree six.
Hence \(n\,\mathcal Ip_0\) agrees with \(-\mathcal I\ell\) within \(10^{-7}\) per coefficient through degree six.

Put \(\Gamma(w)=V(w)U^\#(w)\).
Its constant is real of modulus within \(10^{-289}\) of one, and \(\Gamma/\Gamma(0)-1\) has norm below \(10^{-230}\) through degree six.
Since \(g\,\mathcal Ip_0=\mathcal I\log(\Gamma/\Gamma(0))\), the series
\[
 \mathcal Y(w)=\frac{n}{g\Gamma(0)}\,\mathcal I\Gamma(w)
\]
satisfies \(|[w]\mathcal Y|>1\) and \(|[w^l]\mathcal Y|<51\) for \(1\le l\le6\), by \eqref{eq:J1}.
The difference quotient of the logarithm between \(\Gamma/\Gamma(0)\) and its coefficient conjugate is within \(10^{-220}\) of one, so this passage incurs no error multiplied by an uncontrolled \(n\).

The two low coefficients of each \(U_l\) are real multiples of \(\zeta^i\) and \(\zeta^j\).
So in \(VU^\#\) the products of terms with the same index are real, and the products with opposite indices have the same frequency.
The constant of \(\mathcal I\Gamma\) at \(w=0\) vanishes.
Therefore \(\mathcal Y'\) is a sum of exponentials with rates \(-d\) for
\[
 d\in\{\varpi,\ \varpi+h,\ \varpi+g,\ \varpi+g+h,\ 2\varpi+g+h\}.
\]
Apply \(\prod_d(1+\partial_w/d)\) to \(\mathcal Y'\) at zero, allowing repeated entries.
The result is zero, which requires
\[
 1<|\mathcal Y'(0)|\le51\sum_{l=1}^5\binom5l(l+1)!\,1000^{-l}<0.52 .
\]
This is a contradiction.
So \(\mathcal G\not\equiv0\), and the scale image has area zero.
This proves that every support of at most five powers has no local scale interior on a small neighborhood.
Together with Proposition~\ref{pr:upper} it proves Theorem~\ref{th:three}.
\end{proof}
\section{Four levels and more}\label{se:general}

We first state what is settled and what is open for \(N\ge4\).

For \(N\ge4\) the following is settled.
Six powers never suffice at four levels, so \(b_{\min}(4)\in\{7,8\}\), and \(\max\{7,cN\}\le b_{\min}(N)\le2N\) for every \(N\ge4\).
This is Theorem~\ref{th:sixfour} below, together with Theorem~\ref{th:detect} and Proposition~\ref{pr:upper}.
Section~\ref{su:partial} proves four partial exclusions of supports with fewer than \(2N\) powers.
They cover supports whose monomials share a common period at the physical angles, supports of small width, generic supports with a density bound, translates of a fixed pattern, and supports in which some conjugate rows are proportional.
Section~\ref{se:seven} proves further partial results at four levels.
Seven powers do not suffice if they are aligned at the third site, if six of them are aligned at both nonreal sites (the first two cases occur only if the corresponding physical angles are rational multiples of \(\pi\)), or if the first four gaps exceed a large multiple of the logarithm of the largest power.
The successful seven-subsets of \(\{1,\ldots,H\}\) number \(O(H^5(1+\log H)^{56})\).

The following is open.
The exact value of \(b_{\min}(N)\) is not known for any \(N\ge4\).
In particular we do not know whether \(b_{\min}(4)\) is \(7\) or \(8\), or whether any support with fewer than \(2N\) powers has local scale interior for some \(N\ge4\).
The partial exclusions leave the following cases undecided.
At four levels, mixed dependences between the two nonreal sites are excluded only in the families just listed.
Isolated supports and isolated successful translations that pass all these tests are not excluded, and neither are patterns outside the rank hypotheses of Theorems~\ref{th:rankloss} and~\ref{th:translate}.
Section~\ref{se:open} states the open problem in full.

\subsection{Inputs at four or more levels}\label{su:inputs4}

We use the following facts about all the centers.
They are finite certified computations from the table of Section~\ref{su:lanford} and their analytic consequences, stated with their checking rules in Appendix~\ref{su:Hinputs}.
Write \(r_j=|Y_j|\) and \(\theta_j=\arg Y_j\), and \(w_j=Q_*Y_j\), \(\beta=Q_*b_*\) for the scaled centers.
\begin{enumerate}
\item The bounds \eqref{eq:N3} on the radii, on \(|S_*'(Y_j)|\) and on the phases \(\arg(h_jY_j^2)\) hold for all \(j\).
The moduli of all centers are distinct.
\item The scaled centers converge geometrically to \(\beta\), with the explicit tail estimate \eqref{eq:N4}.
\item If \(d\theta_j\in\pi\mathbb Z\) for all \(3\le j\le N\), then the separation bounds \eqref{eq:N3b} hold.
\item For every \(j\ge3\), if \(\theta_j/\pi\) is rational, its reduced denominator exceeds \(10^5\).
\end{enumerate}
Lemma~\ref{le:physical} gives in addition the nonreal curvature at all sites \(j\ge8\).

\emph{The curvatures.}
The numbers \(h_j\) of \eqref{eq:C1b} obey a recursion.
Since \(S(Y_j)=\overline{Y_{j-1}}\) is the critical point of the reflected chart, differentiating \(H_j=F_{j-1}^{\rm ref}\circ S\) twice at \(Y_j\) and using \(F_{j-1}=H_{j-1}/q_*\) at \(E=0\) gives
\begin{equation}\label{eq:hrec}
 h_1=2f_*'(0)Q_*^2f_*'(Q_*u)^2,\qquad h_j=\overline{h_{j-1}}\,\frac{S_*'(Y_j)^2}{q_*}\quad(j\ge2).
\end{equation}
The certified computation of \eqref{eq:G4} gives \(0.03<|h_1|<1\) and \(|h_2|>0.06\).
For \(j\ge3\) we have \(|S_*'(Y_j)|>1\) and \(|q_*|<1\), so \(|h_j|>|h_{j-1}|\).
Hence \(|h_j|>0.06>0.03\) for \(j\ge3\).
In the other direction \(|S_*'(Y_j)|<3\) and \(1/|q_*|<2.51\), so each step multiplies \(|h_j|\) by less than \(23\).
Since \(|h_1|<1\), this gives
\begin{equation}\label{eq:hbounds}
 |h_j|>0.03\ (j\ge1),\qquad |h_j|\le30^j\ (j\ge1).
\end{equation}
For a direction \(P\) put \(V_j=\max(|P'(Y_j)|,|P'(\overline{Y_j})|)/|h_j|\).
At the two real sites the two numerators coincide, and the bounds on \(h_1,h_2\) give
\[
 V_1\le\frac{|P'(u)|}{0.03}\le34|P'(u)|,\qquad V_2\le\frac{|P'(v)|}{0.06}\le17|P'(v)|.
\]
Finally \(|v|/u<0.987\) by \eqref{eq:G4}.
So the first logarithmic gap \(\log(u/|v|)\) exceeds \(-\log0.987>0.013\).

\emph{The first variations.}
Put \(L_P=\sum_l|c_l|2^{e_l}\) for \(P=\sum_lc_lt^{e_l}\).
For directions with this norm
\begin{equation}\label{eq:N6}
 |\dot u_1[P]|,\ |(\dot S[P])(Y_j)|\le10^{10}L_P\qquad(2\le j\le N),
\end{equation}
and the same for coefficient conjugates.
Here \(\dot S\) differentiates at fixed argument.
Indeed the operator bound \eqref{eq:Dinv} gives \(\|\dot f\|\le10L_P\) and \(|\dot q|\le10L_P\), since \(\|t^e\|\le(3/2)^e\le2^e\) in the coefficient norm.
For \(t=w_j\), \(j\ge2\), we also need \(|S_*(t)|<1.65\) and \(|S_*^2(t)-\tfrac12|<0.65\).
Through level \(19\) and at \(\beta\), substitution gives the bounds \(1.62\) and \(0.6\), and the same bounds hold on the limit disk.
In the tail use \(|w_j-\beta|<4\cdot10^{-5}\) and \(|S_*'|<4\) on \(|t|\le1.7\).
At \(t\) and at \(S_*(t)\) the \(Q_*\)-child lies in the centered unit disk, and at the second step so does the other child.
Applying the continued equation of Section~\ref{su:coordinate} twice costs less than \(10^6L_P\) at \(w_j\), using \(1/|q_*|<3\), \(|2f_*'(S_*)f_*(Q_*t)|<20\) and the projection bound \(20\).
The continuations lie in the physical interior by Section~\ref{su:propagation}.
Differentiating \(S\) gives \eqref{eq:N6}.
The first velocity also follows directly from differentiating \(Q_*u_1=h_*(0)\), and more sharply from \eqref{eq:C6}, which is used below where the sharper constant matters.

\subsection{Six powers at four levels}\label{su:four}

\begin{theorem}\label{th:sixfour}
Every support of at most six positive powers has empty local scale interior at four levels.
Together with Theorem~\ref{th:detect} and Proposition~\ref{pr:upper}, this gives \(b_{\min}(4)\in\{7,8\}\) and \(\max\{7,cN\}\le b_{\min}(N)\le2N\) for \(N\ge4\).
This applies at each translation separately.
\end{theorem}

The theorem uses the motion from the larger third radius to the smaller fourth radius.
The two lost real rows would require this motion to be nearly radial in both charts, which the physical transport forbids.
Together with Theorem~\ref{th:detect} and Proposition~\ref{pr:upper} it proves Theorem~\ref{th:bmin}.

\begin{proof}[Proof of Theorem~\ref{th:sixfour}]
Pad the support to six exponents \(n_1<\cdots<n_6\).
Padding preserves feasibility, and a longer prefix of exact marks is forgotten by using only the first four.
Write
\[
 h=n_2-n_1,\quad k=n_3-n_2,\quad l=n_4-n_3,\quad \varpi=n_5-n_3,\quad g=n_6-n_5 .
\]
Let \(u,v,z,y\) be \(Y_1,Y_2,Y_3,Y_4\), and put \(r=|z|\), \(\varrho_{43}=|y|/r\) and \(\tau=v/u\).
The proof first solves the two real equations by correcting each of the last four monomials with the first two.
If \(\varpi<500\), the first five corrected columns have real rank five.
If \(\varpi\ge500\), a curve of exact solutions would force two incompatible angular equations at the third and fourth sites.

\emph{Inputs and the corrected columns.}
The following inequalities are finite certified computations from the enclosure of Section~\ref{su:lanford} and the center disks of Appendix~\ref{su:Hinputs}, described in Appendix~\ref{su:Afour}:
\begin{equation}\label{eq:R1}
 0.944<\varrho_{43}<0.9441,\qquad|v|<u<0.49|y|,\qquad C_*=\frac{\bar z}{y\,S_*'(y)},\quad|\Im C_*|>0.14,\ |C_*|<0.62 ,
\end{equation}
\begin{equation}\label{eq:R1b}
 |\sin(j\arg z)|>0.005\ \ (1\le j<500),\qquad|\sin(j\arg z)|>0.0001\ \ (1\le j\le1000).
\end{equation}

Use the monomials \((t/r)^{n_i}\).
At two real points \(a,b\) near \(u,v\), correct each of the last four monomials by the first two so that it vanishes at \(a,b\).
After removing the common factor \((t/r)^{n_3}\), the result for offset \(j\in\{0,l,\varpi,\varpi+g\}\), with \(p=k+j\) and \(\tau_{ab}=b/a\), is
\begin{equation}\label{eq:R2}
\begin{aligned}
 L_j(t;a,b)&=(t/r)^jF_j(t;a,b),\\
 F_j(t;a,b)&=1-\Big(\frac at\Big)^p\frac{1-\tau_{ab}^{h+p}}{1-\tau_{ab}^h}+\Big(\frac at\Big)^p\Big(\frac bt\Big)^h\frac{1-\tau_{ab}^p}{1-\tau_{ab}^h}.
\end{aligned}
\end{equation}
This is direct two-point interpolation.
At matching write \(a=u\), \(b=v\).
For \(t=z,y\), with \(\partial_{\log t}=t\partial_t\),
\begin{equation}\label{eq:R3}
 \tfrac14<|F_0(t)|<40,\qquad|\partial_{\log t}F_0(t)|<16|F_0(t)|.
\end{equation}
At all offsets
\begin{equation}\label{eq:R4}
 |F_j-1|\le310(0.49)^p,\qquad\max_{\nu=t,a,b}|\partial_{\log\nu}F_j|\le10^7(1+p)(0.49)^p .
\end{equation}
Indeed \(1-|\tau|^h>0.013\), \(j'|\tau|^{j'}<30\) for \(j'\ge1\), and \(h(0.49)^h<1\).
These bounds in \eqref{eq:R2} give \eqref{eq:R4}.
For \(k\ge40\) the bound \eqref{eq:R3} follows from \eqref{eq:R4}: the logarithmic derivative in \(t\) is bounded by \(310(1+k)(0.49)^k\), and \(|F_0-1|\) is tiny.
For \(1\le k<40\) it is a finite certified computation, described in Appendix~\ref{su:Afour}.

\emph{The short range \(\varpi<500\).}
We show that columns \(1,\ldots,5\) have real rank five.
Then Lemma~\ref{le:rankcurve} applies.
After the two real rows take the three corrected vectors \(V_j=(L_j(z),L_j(y))\) for \(j=0,l,\varpi\).
Put \([A,B]=\Im(\bar AB)\) and
\[
 G(V_0,V_l,V_\varpi)=\sum_{\rm cyclic}V_{0,2}\,[V_{l,1},V_{\varpi,1}],
\]
where the cyclic sum runs over the three offsets.
A nonzero complex number \(G\) gives rank five, using the two real components of the first coordinate and one component of the second.

If \(l\ge200\), the first summand has modulus above \(0.25\cdot0.00499\) by \eqref{eq:R1}--\eqref{eq:R4}, while the other two together have modulus at most \(81(0.9441)^{200}<0.00082\).
Now let \(1\le l<200\) and \(l<\varpi<500\).
For the raw vectors \(X_j=((z/r)^j,(y/r)^j)\) a finite certified computation over all \(79{,}401\) pairs \((l,\varpi)\), described in Appendix~\ref{su:Afour}, gives
\begin{equation}\label{eq:Rraw}
 |G(X_0,X_l,X_\varpi)|>10^{-8}\qquad(1\le l<200,\ l<\varpi<500).
\end{equation}
For \(k\ge40\) the component errors are at most \(310(0.49)^{40}\), so the change in \(G\) is below \(10^{-8}\), by expanding its three terms.

Let \(1\le k<40\).
For \(c\in\{u,v\}\) put \(X^c_j(t)=(t/r)^j-(c/t)^k(c/r)^j\) in the two coordinates \(t=z,y\), and let \(G_u,G_v\) be the corresponding determinants.
Then
\begin{equation}\label{eq:R5}
 \big|(1-\tau^h)\,G(V_0,V_l,V_\varpi)-G_u+\tau^hG_v\big|\le80(0.49)^{k+h}=:\epsilon_h .
\end{equation}
Indeed each column change from \(X^u\) is a real multiple of the same vector, with real scalar \((u/r)^j(1-\tau^{k+j})\).
Its vector in coordinate \(t\) is \((u/t)^k\big((v/t)^h-\tau^h\big)/(1-\tau^h)\).
The change from \(X^u\) to \(X^v\) uses exactly the same scalar and the vector \((u/t)^k\).
All terms containing two changes vanish by alternation over the reals.
Each remaining error column, after clearing the denominator, has component moduli at most \(2(0.49)^{k+h}\), while all unchanged components have modulus below \(1.5\).
The three expansions give \eqref{eq:R5}.
A finite certified computation, described in Appendix~\ref{su:Afour}, shows that for all \(1\le l<200\), \(l<\varpi<500\), \(1\le k\le39\) and \(h\ge1\), either \(|G_u-\tau^hG_v|>\epsilon_h\), or a direct evaluation of \(G(V_0,V_l,V_\varpi)\) from \eqref{eq:R2} gives \(|G|>0\).
By \eqref{eq:R5}, \(G\ne0\) in all cases.
Thus the exact fiber lies locally in a curve and both scales have image of area zero.

\emph{The wide range \(\varpi\ge500\): values and velocities.}
The two real rows are independent, and after their elimination the corrected columns of offsets \(0\) and \(\varpi+g\) are independent by \eqref{eq:R3} and \eqref{eq:R4}, since \(\varrho_{43}^\varpi<3.3\cdot10^{-13}\).
If the real rank is at least five, Lemma~\ref{le:rankcurve} applies.
Otherwise the four independent equations give an analytic graph over the coefficients of offsets \(l\) and \(\varpi\).
Interior forces both remaining equations to vanish identically on this graph, by the area argument in the reduction step of the proof of Theorem~\ref{th:three}.
Put the coefficient of offset \(l\) equal to zero and that of offset \(\varpi\) equal to a real parameter \(s\).
The other coefficients vanish at \(s=0\), so division by \(s\) gives analytic real coefficients \(A(s),B(s)\).
By \eqref{eq:C1}, with \(a=\tilde Y_1(s)\) and \(b=\tilde Y_2(s)\), the exact defect is
\begin{equation}\label{eq:R6}
 s\,(t/r)^{n_3}\Big(A(s)\varrho_{43}^\varpi L_0(t;a,b)+L_\varpi(t;a,b)+B(s)L_{\varpi+g}(t;a,b)\Big).
\end{equation}
The bracket vanishes at \(\tilde Y_3(s)\) and \(\tilde Y_4(s)\), and also at \(s=0\) by continuity.

Take \(s=0\).
At \(y\) divide the equation by \(\varrho_{43}^\varpi\).
It gives \(|A|\le4.01(1+\varrho_{43}^g|B|)\), while at \(z\) one gets \(|B|<1.00001+41\varrho_{43}^\varpi|A|\).
Thus \(|A|<9\) and \(|B|<1.001\).
At \(z\), \eqref{eq:R4} and the reality of \(B\) give \(|\sin(g\arg z)|\le361\varrho_{43}^\varpi+10^{-130}\).
By \eqref{eq:R1b} this forces \(g>1000\), so \(\varrho_{43}^g<1.1\cdot10^{-25}\).
Returning to the two equations gives
\begin{equation}\label{eq:R7}
 |A|<5,\qquad0.999<|B|<1.001,\qquad0.999<|AF_0(y)|<1.001 .
\end{equation}

Let \(P\) be the derivative of \eqref{eq:R6} at zero.
Write \(\tilde Y_3^0=\dot{\tilde Y}_3/z\), \(\tilde Y_4^0=\dot{\tilde Y}_4/y\) and \(K_3=P'(z)/(h_3z)\).
We claim
\begin{equation}\label{eq:R8}
 |K_3|>g/901>1,\quad|\tilde Y_3^0-K_3/2|<10^{-6},\quad|\tilde Y_4^0-C_*\overline{K_3}|<0.05,\quad|\dot a/a|,\ |\dot b/b|<5\cdot10^{-7}.
\end{equation}
For the first bound apply \(t\partial_t-(n_3+\varpi)\) to \(P\) at \(z\).
The term \(gBL_{\varpi+g}\), up to the unit common factor, has modulus above \(0.998g\).
Indeed \eqref{eq:R4} and the value equation at \(z\) give \(|BL_{\varpi+g}(z)|>1-10^{-9}\).
The low term costs at most \(200\varrho_{43}^\varpi(\varpi+16)<10^{-6}\), and the two high \(F\)-derivatives cost less than \(10^{-130}\).
By the curvature recurrence \(|h_3|<9\), and \(r<10\).
This gives the first bound.
At \(y\) the same calculation bounds \(|yP'(y)|\) by \(\varrho_{43}^\varpi(2(\varpi+16)+2g\varrho_{43}^g+1)<10^{-8}\).

For the interior and the two real derivatives, each corrected monomial of exponent \(e=n_3+j\) contributes to \(L_P\), before its amplitude, at most \(310(u/r)^e\), by expanding \eqref{eq:R2}.
At \(u,v\) the modulus of \(t\partial_t\) of the corrected monomial is at most \(310(e+30)(u/r)^e\).
Indeed all three exponents are at most \(e\), and both correcting coefficients cost at most \(2/(1-|\tau|^h)\) in units of the largest value at \(u\).
Using \(u/r<0.49\), \(n_3\ge3\) and the decreasing geometric bounds, \(L_P<6\cdot10^{-11}\) and \(|P'(u)|,|P'(v)|<2\cdot10^{-9}\).
By \eqref{eq:N3}, the first-site bounds \eqref{eq:C6} and \eqref{eq:C1b}, the first two actual critical velocities have moduli below \(7\cdot10^{-7}\) and \(1.4\cdot10^{-6}\), and \(|\dot u_3|<3\cdot10^{-6}\).
The sharper bounds \eqref{eq:C6} are needed here.
At the first two sites \(10^4L_P<6\cdot10^{-7}\), the two kicks cost at most \(34\cdot2\cdot10^{-9}\) and \(17\cdot2\cdot10^{-9}\), and \(|S_*'(v)|>1.06\).
At the third site the baseline velocity is below \(3\cdot10^{-6}\), from the second full velocity plus the fixed-argument variation in \eqref{eq:C6}.
This gives the real-point bounds and the estimate for \(\tilde Y_3^0\).
Finally
\[
 \tilde Y_4^0=\frac{\overline{\dot u_3+P'(z)/h_3}-\dot S(y)}{yS_*'(y)}+\frac{P'(y)}{2h_4y}.
\]
For the fourth site the cruder bound \eqref{eq:N6} suffices.
Use \(|\dot S(y)|\le10^{10}L_P\), \(|S_*'(y)|>1.7\), \(|y|>8\) and \(|h_4|>0.06\), which follow from \eqref{eq:N3} and the curvature recurrence.
This proves \eqref{eq:R8}.

\emph{The wide range \(\varpi\ge500\): the incompatible angular equations.}
Write \(\kappa_3=|K_3|>1\).
By \eqref{eq:R8}, \(|\tilde Y_3^0|<0.51\kappa_3\) and \(|\tilde Y_4^0|<0.67\kappa_3\).
Derivatives are taken along the real curve at \(s=0\), with all moving points retained.
In either chart write \(V\) for \(\tilde Y_3^0\) or \(\tilde Y_4^0\), respectively.
Then
\begin{equation}\label{eq:R9}
 \Big|\frac{\dot L_0}{L_0}\Big|\le16|V|+4,\qquad\Big|\frac{\dot L_j}{L_j}-jV\Big|<10^{-130}\kappa_3\quad(j=\varpi,\,\varpi+g).
\end{equation}
For the first bound, each logarithmic derivative of \(F_0\) in \(a,b\) is at most \(10^6\), by \eqref{eq:R2}, \(k(0.49)^k<1\), \(h(0.49)^h<1\), \(l'|\tau|^{l'}<30\) and the denominator bound in \eqref{eq:R4}.
Apply \eqref{eq:R3} and \eqref{eq:R8}.
The high bounds follow from \eqref{eq:R4}.

In the third and fourth charts use, respectively, the identities
\[
 B=-\frac{L_\varpi}{L_{\varpi+g}}(1+\epsilon),\qquad A=-\frac{L_\varpi}{\varrho_{43}^\varpi L_0}(1+\gamma),\qquad\epsilon=\frac{A\varrho_{43}^\varpi L_0}{L_\varpi},\quad\gamma=\frac{BL_{\varpi+g}}{L_\varpi}.
\]
Here \(\epsilon\) uses the third point and \(\gamma\) the fourth.
At \(s=0\), \(|\epsilon|\le201\varrho_{43}^\varpi\) and \(|\gamma|\le2\varrho_{43}^g\).
Put \(X=\dot B/B\) and \(Y_0=\dot A/A\).
Both are real.
Taking logarithmic derivatives and using \eqref{eq:R9},
\[
\begin{aligned}
 |X+g\tilde Y_3^0|&\le10^{-120}\kappa_3+410\varrho_{43}^\varpi\big(|Y_0|+(\varpi+21)\kappa_3\big),\\
 |Y_0-\varpi \tilde Y_4^0|&\le15\kappa_3+5\varrho_{43}^g\big(|X|+(g+1)\kappa_3\big).
\end{aligned}
\]
In the second line \(16(0.67)+4<15\).
Since \(\varpi\varrho_{43}^\varpi<2\cdot10^{-10}\) and \(g\varrho_{43}^g<2\cdot10^{-22}\), division by \(g\kappa_3\) and \(\varpi\kappa_3\) gives
\[
 \max\{|X|/(g\kappa_3),|Y_0|/(\varpi\kappa_3)\}\le0.8+10^{-8}\max\{|X|/(g\kappa_3),|Y_0|/(\varpi\kappa_3)\}.
\]
So both ratios are below \(1\).
Since \(X\) and \(Y_0\) are real, the imaginary parts give
\[
 |\Im \tilde Y_3^0|<10^{-6}\kappa_3,\qquad|\Im \tilde Y_4^0|<0.031\kappa_3 .
\]
By \eqref{eq:R8}, \(|\Im K_3|<4\cdot10^{-6}\kappa_3\).
But \eqref{eq:R1} and \eqref{eq:R8} imply
\[
 |\Im \tilde Y_4^0|\ge0.14|\Re K_3|-0.62|\Im K_3|-0.05>0.08\,\kappa_3 .
\]
This contradiction excludes the required analytic plane.
So no six-power support has local scale interior at four levels, at any translation.
No upper cutoff on any exponent, including the common exponent, entered the proof.
The values \(b_{\min}(4)\in\{7,8\}\) and \(\max\{7,cN\}\le b_{\min}(N)\le2N\) follow from the padding argument, Theorem~\ref{th:detect} and Proposition~\ref{pr:upper}.
\end{proof}

\subsection{Partial exclusions for \texorpdfstring{\(N\ge4\)}{N>=4}}\label{su:partial}

Theorem~\ref{th:sixfour} is pointwise at four levels.
For general \(N\ge4\) and \(b\le2N-1\) powers we prove four exclusions.
All of them use the linear section test of Proposition~\ref{pr:section}.
Each shows that a section cuts the observation algebra to finite length, either because the observation differential already has corank one, or because the quadratic parts at the nonreal sites factor into products of linear forms that Lemma~\ref{le:products} controls.

\begin{itemize}
\item Theorem~\ref{th:real} excludes supports whose monomials, after one omission, share a common period at all physical angles with a phase condition.
\item Theorem~\ref{th:rankloss} excludes every support of width at most \(2N-1\).
It characterizes linear rank loss on \(2N-1\) columns, off finitely many hyperplanes, by an exact collision of conjugate rows, and it bounds the density of supports that could have interior.
\item Theorem~\ref{th:translate} shows that a fixed pattern of \(2N-1\) exponents, under two rank hypotheses, has interior at only finitely many translations.
\item Theorem~\ref{th:mixed} excludes supports in which some conjugate rows are proportional and the others are well separated.
\end{itemize}

The cases that these four theorems leave undecided are listed at the start of Section~\ref{se:general}.

\subsubsection{Real powers and common periods}\label{su:Hreal}

\begin{theorem}\label{th:real}
Let \(N\ge4\) and \(|A|\le2N-1\).
Suppose that after omitting at most one exponent every remaining monomial is real at all physical sites.
The signs may vary with both indices.
The same conclusion holds if, for some positive integer \(d\), all but at most one exponent are congruent to \(a\) modulo \(d\) and
\begin{equation}\label{eq:N1}
 d\theta_j\in\pi\mathbb Z,\qquad|\sin(a\theta_j-\arg(h_jY_j^2))|\ge1/10\qquad(3\le j\le N).
\end{equation}
Then \(A\) has no local scale interior, and \(1+d_A(r)\ge(r+1)/2^{N-2}\).
\end{theorem}

The real-power case takes \(a=0\), with \(d\) the gcd of the retained exponents.
No rationality of a physical angle is claimed as a fact.
The theorem concerns the consequence if there is a common period.

\begin{proof}[Proof of Theorem~\ref{th:real}]
We use the coefficient of one extra power as the section.
On the section the linear parts vanish at every nonreal site after a phase rotation, and the quadratic parts factor into two real linear forms.
We then show by weighted radial blocks that every choice of one factor per site, together with the linear forms, spans the dual space.

\emph{The quadratic factors.}
We reduce to \(2N-2\) terms.
If after omitting one exponent all remaining monomials are real at all sites, take \(a=0\) and \(d\) the gcd of the retained exponents.
Then \eqref{eq:N1} holds with the phase bound of \eqref{eq:N3}, since \(\sin(0-\arg(h_jY_j^2))\) has modulus above \(\tfrac12\).
Retain at most \(2N-2\) terms obeying \eqref{eq:N1}, omitting at most one original exponent.
If there is a single original term its evaluation at \(u\) already excludes interior.
Pad the retained set to \(2N-2\) terms in the progression and add one extra positive power, namely the omitted one when present.
Padding preserves feasibility and both scale readouts, by setting the added coordinates to zero.
Let the section \(\lambda\) be the coefficient of the extra power.
On the section write \(P(t)=\sum_lc_lt^{e_l}\) with increasing exponents.
The linear rows of \eqref{eq:C1} impose \(P(Y_j)=0\).

At a site \(j\ge3\), multiply the \(j\)-th difference of \eqref{eq:C1} by \(e^{-ia\theta_j}\) and take the imaginary part.
The linear part vanishes on the section.
By \eqref{eq:C1b} the quadratic part is the product of two real linear forms,
\[
 e^{-ia\theta_j}Y_jP'(Y_j),\qquad\Im\frac{\dot{\tilde Y}_j[P]}{Y_j}.
\]
Here \(\Im\) applies to the coefficients of a linear form before extending complex-linearly to the input.
So at each nonreal site either \(P'(Y_j)=0\), or
\begin{equation}\label{eq:N2}
 \Im\frac{\dot u_j[P]}{Y_j}+\Im\frac{Y_jP'(Y_j)}{2h_jY_j^2}=0 .
\end{equation}
Since \(e^{-ia\theta_j}Y_jP'(Y_j)\) is a form with real coefficients, \eqref{eq:N1} bounds the second term of \eqref{eq:N2} below in modulus by \(|P'(Y_j)/h_j|/(20|Y_j|)\).

\emph{The full motion.}
Under \eqref{eq:N1} the two numerators in \(V_j\) have equal modulus.
Let \(\Upsilon_j\) be the larger modulus of the two baseline velocities \(\dot u_j\) of the coefficient-conjugate directions.
For \(j\ge3\) both alternatives above give \(V_j\le20\Upsilon_j\).
Indeed if \(P'(Y_j)=0\) then \(V_j=0\), and otherwise \eqref{eq:N2} and the lower bound after it give \(|P'(Y_j)/h_j|\le20|Y_j|\,|\Im(\dot u_j/Y_j)|\le20\Upsilon_j\).
Differentiating \(S(u_j)=\overline{\hat Y_{j-1}}\) gives \(S'(u_j)\dot u_j+\dot S(u_j)=\overline{\dot{\hat Y}_{j-1}}\).
By \eqref{eq:C1b}, \(\dot{\hat Y}_{j-1}=\dot u_{j-1}+P'(Y_{j-1})/h_{j-1}\).
Since \(|S_*'(Y_j)|>1\) by \eqref{eq:N3}, the bound \eqref{eq:N6} gives
\[
 \Upsilon_j\le\Upsilon_{j-1}+V_{j-1}+10^{10}L_P .
\]
Put \(B_0=L_P+|P'(u)|+|P'(v)|\).
Start from \(\Upsilon_1\le10^{10}L_P\), \(V_1\le34|P'(u)|\) and \(V_2\le17|P'(v)|\), and use \(V_j\le20\Upsilon_j\) for \(j\ge3\).
The first two steps give \(\Upsilon_3\le3\cdot10^{10}L_P+34|P'(u)|+17|P'(v)|\le3\cdot10^{10}B_0\), and for \(j\ge4\) the recurrence is \(\Upsilon_j\le21\Upsilon_{j-1}+10^{10}L_P\).
The geometric sum gives \(\Upsilon_j\le(3+\tfrac1{20})10^{10}\,21^{j-3}B_0\), which is below \(21^{j-3}\cdot4\cdot10^{10}B_0\) for \(j\ge3\).
Since \(|Y_jP'(Y_j)|\le11|h_j|V_j\le220\cdot30^j\Upsilon_j\) by \eqref{eq:hbounds}, and \(30\cdot21<1000\), it follows with ample slack that
\begin{equation}\label{eq:N7}
 \max_{3\le j\le N}|Y_jP'(Y_j)|\le10^{16}\,1000^N\big(L_P+|P'(u)|+|P'(v)|\big).
\end{equation}
This uses the actual previous critical motion, including the part from \(P'(Y_{j-1})\).

\emph{Weighted radial blocks.}
Suppose a nonzero complex direction \(P\) satisfies the linear rows, the section, and a choice of one factor at each nonreal site.
Order the sites by increasing modulus with logarithmic radii \(x_1<\cdots<x_N\).
The first site is \(v\) and the second is \(u\).
Assign the two lowest exponents singly to blocks \(1\) and \(2\), and the remaining consecutive pairs to blocks \(3\) to \(N\).
Let \(l_i,b_i\) be the least and greatest exponent of block \(i\), equal for a singleton.
Define the weights
\[
 B_1=1,\qquad B_{i+1}/B_i=\exp\big((b_i+l_{i+1})(x_{i+1}-x_i)/2\big).
\]
Scale \(P\) so that the maximum over assigned columns \(l\) in blocks \(i\) of \(|c_l|\exp(e_lx_i)/B_i\) equals one.

A column of exponent \(e\) from another block \(k\) contributes to the value row at block \(i\), divided by \(B_i\), at most
\begin{equation}\label{eq:N8}
 e^{-6|k-i|}\exp\big(-6(\varsigma_e/d-1)\big),
\end{equation}
where \(\varsigma_e\) is the distance of \(e\) from \([l_i,b_i]\).
Indeed each intervening midpoint is at least \(d/2\) from \(e\), and the midpoint adjacent to block \(i\) is at least \(\varsigma_e/2\) from \(e\).
Use \eqref{eq:N3b} and telescope the weights.
At a paired block use as second row \((tP'-l_iP)/((b_i-l_i)B_i)\) at the site.
The extra factor in \eqref{eq:N8} is then at most \(1+\varsigma_e/d\).
For \(\varsigma_e/d\ge1\) the product of this factor with the second exponential is at most \(2\).
Summing over at most four columns at each block distance, the total off-block modulus is below \(8/(e^6-1)<0.021\) in either row.

At \(v\) each term has modulus at most one, so \(L_P\le2N\).
At a singleton subtract \(l_iP\) from \(tP'\).
For a column of exponent \(e\) in another block, the contribution after division by \(B_i\) is at most \(|e-l_i|\exp(-0.013|e-l_i|/2)<100\).
Indeed the first intervening midpoint from the singleton is at distance at least \(|e-l_i|/2\) from \(e\), and the first log gap exceeds \(0.013\) in either direction.
Therefore \(L_P+|P'(u)|+|P'(v)|<300NB_2\).
At every paired block \(B_i/B_2\ge\exp\big((d/2)\log(8/4.35)\big)>e^{0.3d}\).
By \eqref{eq:N3b} and \eqref{eq:N7} the second row has modulus below \(0.001\) there, and all value rows vanish.
Within a paired block the second row picks out the higher weighted coefficient up to a unit phase.
So that coefficient has modulus below \(0.022\).
The value row then bounds the lower coefficient by \(0.043\).
Each singleton coefficient is bounded by \(0.021\).
This contradicts the normalization.
So every choice of factors, together with the linear rows and the section, spans the dual space.

\emph{Conclusion.}
There are \(N-2\) nonreal sites, and each contributes a product of two linear forms.
By the weighted block argument every choice of one factor per site, together with the linear rows and the section, spans the dual space.
Lemma~\ref{le:products} with \(p=N-2\), and Proposition~\ref{pr:section}, give \(1+d_A(r)\ge(r+1)/2^{N-2}\).
Hence \(A\) has no local scale interior.
\end{proof}

\subsubsection{Rank loss}\label{su:Hrank}

Write \(b=2N-1\), so that the observation differential of \(b\) powers has \(b-1=2N-2\) real rows.

\begin{theorem}\label{th:rankloss}
Let \(N\ge4\).
\begin{enumerate}
\item For every support of at most \(b\) powers with width at most \(b\), \(d_A(r)=r\) for all \(r\).
Hence no such support has local scale interior.
\item Outside a finite union of proper affine hyperplanes of the exponent tuple, depending on \(N\), linear rank loss on \(b\) columns holds exactly when some subset of \(s\) columns, \(N+2\le s\le b\), has at least \(b+1-s\) distinct conjugate pairs that are projectively equal.
Projectively equal means that every exponent difference in the subset times \(\theta_j\) lies in \(\pi\mathbb Z\).
This condition always suffices for rank loss.
Off both exceptional sets \(d_A(r)=r\).
\item Among all \(b\)-subsets of \(\{1,\ldots,H\}\), the upper limiting fraction of those that could have interior is at most
\((N-2)\binom{2N-1}{N+2}10^{-5(N+1)}\).
Moreover, write the support as \(e_1<\cdots<e_b\), with column \(l\) belonging to \(e_l\).
List the levels \(3,\ldots,N\) in increasing order of \(|Y_j|\) as \(j_1,\ldots,j_{N-2}\).
For \(3\le l\le b-1\) assign the column pair \((l,l+1)\) to the level \(j_{\lfloor(l-1)/2\rfloor}\).
Call the gap \(e_{l+1}-e_l\) \emph{aligned} if \((e_{l+1}-e_l)\theta_j\in\pi\mathbb Z\) at its assigned level \(j\).
For each \(N\) there is \(G_N\) such that, if every gap \(e_{l+1}-e_l\) is at least \(G_N\), linear rank loss requires an aligned gap \(e_{l+1}-e_l\) with \(l\) odd and an aligned gap \(e_{l'+1}-e_{l'}\) with \(l'\) even.
This holds also on the hyperplanes of item~2.
No effective \(G_N\) is asserted.
\end{enumerate}
\end{theorem}

All three items rest on one observation.
If the observation differential of \(b\) powers has rank \(b-1\), its kernel is a line, and any real section that is nonzero on this line cuts the formal algebra to length one.
Proposition~\ref{pr:section} then gives \(d_A(r)=r\).
For the first item a log-concavity property of the polynomial whose roots are the scaled centers forbids rank loss.
For the second, the theorem of Evertse, Schlickewei and Schmidt on unit equations and a selection lemma of Rado type turn rank loss into the collision condition.
For the third, the collision condition forces many exponents into one residue class modulo a large denominator.
The static monomial matrix is a generalized Vandermonde matrix in the sense of Fr\"oberg and Shapiro \cite{FrobergShapiro}.
The rank-five obstruction of Lemma~\ref{le:inverse-rankfive} also uses the first variations of the nodes.

\begin{proof}[Proof of Theorem~\ref{th:rankloss}]
The complexified observation matrix of a support \(A=\{e_1<\cdots<e_b\}\) has the \(b-1\) rows
\[
 y_1=v,\quad y_2=u,\quad\text{and}\quad Y_j,\ \overline{Y_j}\quad(3\le j\le N),
\]
and the entry \(y_a^{e_c}\) in row \(a\) and column \(c\).
Its complex rank equals the real rank of the observation differential, because the rows \(\Re P(Y_j),\Im P(Y_j)\) and \(P(Y_j),P(\overline{Y_j})\) are related by an invertible change of rows.
\emph{Linear rank loss} means that this rank is below \(b-1\).

\begin{lemma}\label{le:fullrank}
If the observation differential of a support of \(b\) powers has rank \(b-1\), then \(d_A(r)=r\) for all \(r\ge2\), and \(A\) has no local scale interior.
\end{lemma}

\begin{proof}
The kernel of the observation differential on \(\R^b\) is a line spanned by some \(\kappa\ne0\).
Let \(\lambda\) be any real linear form with \(\lambda(\kappa)\ne0\).
These forms make up a nonempty open set.
The \(b-1\) linear parts of the components of \(M_A\) are independent, and together with \(\lambda\) they span the dual space of \(\C^b\).
The initial forms of the components of \(M_A\) are these linear parts.
So \(\mathrm{in}(I_\lambda)\) contains every linear form, and \(\C[x]/\mathrm{in}(I_\lambda)=\C\).
Proposition~\ref{pr:section} with \(\ell_0=1\) gives \(1+d_A(r)\ge r+1\).
Since \(d_A(r)\le r\) by definition, \(d_A(r)=r\), and Proposition~\ref{pr:section} also excludes local scale interior.
\end{proof}

A support with fewer powers inherits this conclusion from any support containing it.
Indeed if \(A\subset A'\), a feasible jet for \(A\) extended by zero coordinates is feasible for \(A'\) and has the same scale readouts.
So \(d_A(r)\ge d_{A'}(r)\), and \(d_{A'}(r)=r\) forces \(d_A(r)=r\).
We call this \emph{padding}.

\emph{Part 1: one missing power.}
Let \(A\) have at most \(b\) powers and width at most \(b\).
Then \(A\) lies in an interval of \(b+1\) consecutive positive integers.
By padding we may assume that \(A\) has exactly \(b\) elements in such an interval.
If \(A\) is an interval of \(b\) consecutive powers, the \(b-1\) nodes are distinct and nonzero, and any \(b-1\) consecutive columns form a Vandermonde matrix times a diagonal matrix.
So the rank is \(b-1\) and Lemma~\ref{le:fullrank} applies.

Otherwise \(A\) is the interval \(\{e,\ldots,e+b\}\) with one interior power \(e+c\) removed, \(1\le c\le b-1\).
Multiply column \(e+i\) by \(Q_*^{e+i}\) and divide row \(a\) by \((Q_*y_a)^{e}\).
These are invertible scalings.
The entry in row \(a\) and column \(e+i\) becomes \((Q_*y_a)^i\), and the nodes become the scaled centers \(w_1=Q_*u\), \(w_2=Q_*v\), \(w_j\) and \(\overline{w_j}\).
A vector in the kernel on the full interval is the coefficient vector of a polynomial of degree at most \(b\) that vanishes at these \(b-1\) distinct points.
Such polynomials are exactly
\[
 (A_0+A_1x)\mathcal X_N(x),\qquad \mathcal X_N=(x-w_1)\Xi_N,\qquad \Xi_N=(x-w_2)\prod_{j=3}^N\big(x^2-2\Re(w_j)x+|w_j|^2\big).
\]
Write \(\mathcal X_N=\sum_{i=0}^{b-1}d_ix^i\) and \(\Xi_N=\sum_{i=0}^{b-2}g_ix^i\).
The kernel on \(A\) consists of those polynomials whose coefficient of \(x^c\) vanishes, that is \(A_0d_c+A_1d_{c-1}=0\).
This is one linear condition on \((A_0,A_1)\).
It leaves a line unless \(d_c=d_{c-1}=0\).
So the rank on \(A\) is \(b-1\) unless two consecutive coefficients of \(\mathcal X_N\) vanish.

We show that this never happens.
The following inequalities are certified computations from the center disks of Appendix~\ref{su:Hinputs}, carried out by \texttt{centers.py} and rerun by \texttt{centers\_rerun.py}.
\begin{enumerate}
\item For \(N=4,5\) every coefficient of \(\mathcal X_N\) has modulus above \(0.4\).
\item For \(6\le N\le20\) the coefficients of \(\Xi_N\) are positive and satisfy \(g_i^2>1.05\,g_{i-1}g_{i+1}\) at every interior index.
\item Let \(Z\) be the square of half-width \(5\cdot10^{-5}\) in each coordinate about the rounded limit center.
For any three points \(\zeta_1,\zeta_2,\zeta_3\in Z\), the product \(\prod_{k=1}^3(x^2-2\Re(\zeta_k)x+|\zeta_k|^2)\) has positive coefficients satisfying the same inequality with \(1.03\).
\end{enumerate}
The coefficients are computed by multiplying out from \((-w_2,1)\) with the update \(g_i\mapsto|w_j|^2g_i-2\Re(w_j)g_{i-1}+g_{i-2}\) and zero extension.
For the triples one starts at \(1\) and encloses the three independent factors by ball operations.
By \eqref{eq:N4} every center \(w_j\) with \(j\ge19\) lies in \(Z\), since \(|w_j-\beta|<4\cdot10^{-5}\) there.

Call a finite sequence of positive numbers \emph{strictly log-concave} if \(g_i^2>g_{i-1}g_{i+1}\) at every interior index.
Such a sequence has strictly decreasing ratios \(g_{i+1}/g_i\).
We claim that the convolution of two strictly log-concave positive sequences is again strictly log-concave and positive.
For sequences \(a\) and \(b'\) supported on \([0,p]\) and \([0,q]\), extend by zero.
Every ordered \(2\times2\) minor of the corresponding Toeplitz matrices is nonnegative.
Indeed, if both off-diagonal entries are positive, the diagonal indices lie between the off-diagonal indices with the same sum, and decreasing successive ratios gives the inequality.
If either off-diagonal entry vanishes, nonnegativity follows directly.
The Toeplitz matrix of the convolution is the product of the two Toeplitz matrices.
At an index \(n\) of the convolution choose \(n=i+j\) with \(0\le i\le p\) and \(0\le j\le q\).
In the Cauchy--Binet formula for the rows \(0,1\) and the columns \(n,n+1\), choose the intermediate columns \(i,i+1\).
The term is \((a_i^2-a_{i-1}a_{i+1})(b_j'^2-b'_{j-1}b'_{j+1})>0\), using zero extension at the endpoints, and all other terms are nonnegative.
Only finitely many intermediate indices contribute.
So every adjacent minor of the product is strictly positive at every index of its support, which is the claim, including the case of singleton factors.

For \(N\ge21\) write \(\Xi_N\) as the product of \(\Xi_{N_0}\), with \(N_0\in\{18,19,20\}\) and \(N-N_0\) divisible by three, and of \((N-N_0)/3\) products of three consecutive quadratic factors with indices at least \(19\).
Each factor is positive and strictly log-concave by the certified inequalities.
By the claim \(\Xi_N\) is positive and strictly log-concave for every \(N\ge6\).

Now suppose \(d_c=d_{c-1}=0\) for some \(1\le c\le b-1\).
Since \(d_i=g_{i-1}-w_1g_i\), with \(g_{-1}=g_{b-1}=0\), the end coefficients are \(d_0=-w_1g_0\ne0\) and \(d_{b-1}=1\).
So \(2\le c\le b-2\), and \(g_{c-1}=w_1g_c\), \(g_{c-2}=w_1g_{c-1}\).
Then \(g_{c-1}^2=g_{c-2}g_c\), which contradicts strict log-concavity at the interior index \(c-1\).
For \(N\le5\) the first certified inequality excludes the vanishing directly.
Hence the rank is \(b-1\), and Lemma~\ref{le:fullrank} proves Part~1.

\emph{The rank-loss set is a finite union of cosets.}
Let \(\mathcal Z\subset\mathbb Z^b\) be the set of integer tuples \(e=(e_1,\ldots,e_b)\), ordered or not, at which every maximal minor of the matrix \((y_a^{e_c})\) vanishes.
Fix a set \(T\) of \(b-1\) columns.
The minor on \(T\) is
\[
 \Delta_T(e)=\sum_\sigma\operatorname{sgn}(\sigma)\,\chi_\sigma(e),\qquad\chi_\sigma(e)=\prod_{c\in T}y_{\sigma(c)}^{e_c},
\]
where \(\sigma\) runs over the bijections from \(T\) to the rows.
Each \(\chi_\sigma\) is a character of the additive group \(\mathbb Z^b\) with values in \(\C^\times\).
Suppose \(\Delta_T(e)=0\).
Partition the set of bijections into classes so that the terms of each class sum to zero and no proper nonempty subsum of a class vanishes.
A class has at least two elements, since no single term vanishes.
Fix a class \(\mathcal K\) and an element \(\sigma_0\in\mathcal K\), and put \(x_\sigma=\chi_\sigma(e)/\chi_{\sigma_0}(e)\) for \(\sigma\in\mathcal K\setminus\{\sigma_0\}\).
Then
\[
 -\operatorname{sgn}(\sigma_0)\sum_{\sigma\in\mathcal K\setminus\{\sigma_0\}}\operatorname{sgn}(\sigma)\,x_\sigma=1,
\]
with no vanishing subsum.
The tuple \((x_\sigma)\) lies in the finitely generated subgroup of \((\C^\times)^{\mathcal K\setminus\{\sigma_0\}}\) generated by the values of the characters \(\chi_\sigma/\chi_{\sigma_0}\) on the standard basis.
By the theorem of Evertse, Schlickewei and Schmidt \cite[Theorem 1.1]{ESS}, such an equation has only finitely many solutions without vanishing subsums in a subgroup of finite rank.
So \((x_\sigma)\) takes finitely many values.
For each value the set of \(e\) with \(\chi_\sigma(e)/\chi_{\sigma_0}(e)=x_\sigma\) for all \(\sigma\in\mathcal K\) is empty or a coset of the kernel of the homomorphism \(e\mapsto(\chi_\sigma(e)/\chi_{\sigma_0}(e))_\sigma\).
For each partition, intersect one such fiber from each of its classes, and take the union over the finitely many fiber choices and partitions.
Every point in this union makes every class sum vanish, and every zero admits such a partition.
So the zero set of \(\Delta_T\) is a finite union of cosets of subgroups of \(\mathbb Z^b\).
Intersecting over the finitely many \(T\), and using that a nonempty intersection of cosets is a coset, shows that \(\mathcal Z\) is a finite union of cosets \(C_1,\ldots,C_s\).

A coset \(e+\Gamma\) with \(\operatorname{rank}\Gamma<b\) lies in a proper rational affine hyperplane, namely \(e\) plus any rational hyperplane containing \(\Gamma\).
Let \(\mathcal H\) be the union of these hyperplanes for the cosets of rank below \(b\) among the \(C_i\).
It is a finite union of proper affine hyperplanes depending only on \(N\).
If \(\Gamma\) has rank \(b\), it contains \(\varkappa\mathbb Z^b\) for some positive integer \(\varkappa\).
Enlarging \(\varkappa\), we may assume that \(\varkappa\) is a multiple of the denominator of \(\theta_j/\pi\) for every \(j\) at which this number is rational.
Then the full-rank coset contains \(\prod_c(e_c+\varkappa\mathbb Z)\) through each of its points \(e\).

\emph{Part 2: the selection condition.}
Fix a full-rank coset \(C\subset\mathcal Z\), a point \(e\in C\) and \(\varkappa\) as above.
For a column \(c\) let \(V_c\subset\C^{b-1}\) be the span of the vectors \(\big(y_a^{e_c+\varkappa k}\big)_a\) for \(k\in\mathbb Z\).
These are the evaluation vectors of column \(c\) along the progression.
Group the rows into classes on which \(y_a^\varkappa\) is constant.
By Vandermonde independence of the distinct numbers \(y_a^\varkappa\) in the variable \(k\), the space \(V_c\) is the direct sum, over the classes, of the line spanned by the restriction of \((y_a^{e_c})_a\) to that class.
Two rows in one class have equal modulus.
The moduli at distinct levels are distinct by the separation facts of Appendix~\ref{su:Hinputs}.
So a class is a single row, or a conjugate pair \(Y_j,\overline{Y_j}\) with \(\overline{Y_j}^\varkappa=Y_j^\varkappa\).
The latter means \(\varkappa\theta_j\in\pi\mathbb Z\), which by the choice of \(\varkappa\) happens exactly when \(\theta_j/\pi\) is rational.
On such a pair the line of column \(c\) is spanned by \((1,e^{-2ie_c\theta_j})\).
Two columns \(c,c'\) give the same line exactly when \((e_c-e_{c'})\theta_j\in\pi\mathbb Z\).
For a nonempty set \(S\) of columns, let \(k(S)\) be the number of conjugate pairs with rational angle on which all columns of \(S\) give the same line.
If \(|S|\ge2\), these are exactly the pairs at which the columns of \(S\) are projectively equal in the sense of Theorem~\ref{th:rankloss}.
The description of \(V_c\) gives
\[
 \dim\sum_{c\in S}V_c=b-1-k(S).
\]
Indeed the sum contains every single-row class, contains a line on each of the \(k(S)\) aligned pairs, and contains the whole plane of every other pair with a rational angle.

We use the following selection principle, which is the deficiency form of Rado's theorem on independent transversals.
We use the deficiency form of Rado's independent transversal theorem \cite{Rado1942}.

\begin{lemma}\label{le:rado}
Let \(V_1,\ldots,V_{n+1}\) be subspaces of \(\C^n\).
There are \(n\) indices \(c\) and vectors \(x_c\in V_c\) forming a basis of \(\C^n\) if and only if \(\dim\sum_{c\in S}V_c\ge|S|-1\) for every set \(S\) of indices.
\end{lemma}

\begin{proof}
If such vectors exist on an index set \(T\), then \(\dim\sum_{c\in S}V_c\ge|S\cap T|\ge|S|-1\) for every \(S\).
For the converse we first prove the following statement by induction on \(k\).
If subspaces \(U_1,\ldots,U_k\) of a vector space satisfy \(\dim\sum_{c\in S}U_c\ge|S|\) for every \(S\), then there are linearly independent \(x_c\in U_c\), \(1\le c\le k\).
For \(k=1\) take any nonzero vector of \(U_1\).
Let \(k\ge2\).
Suppose first that some nonempty proper subset \(T\) has \(\dim\sum_{c\in T}U_c=|T|\).
The hypothesis holds for the subfamily indexed by \(T\), so by induction there are independent \(x_c\in U_c\) for \(c\in T\).
They span \(W=\sum_{c\in T}U_c\).
In the quotient by \(W\) put \(U_c'=(U_c+W)/W\) for \(c\notin T\).
For a set \(S\) of such indices, \(\dim\sum_SU_c'=\dim\sum_{S\cup T}U_c-|T|\ge|S|\).
By induction there are independent \(x_c'\in U_c'\), and we lift them to \(x_c\in U_c\).
All the vectors \(x_c\) together are independent.
Suppose next that every nonempty proper subset has \(\dim\sum_SU_c\ge|S|+1\).
Choose a nonzero \(x_k\in U_k\) and pass to the quotient by the line it spans.
Every nonempty \(S\subset\{1,\ldots,k-1\}\) loses at most one dimension, so the hypothesis holds there.
By induction we find \(x_1,\ldots,x_{k-1}\) independent modulo \(x_k\), and then \(x_1,\ldots,x_k\) are independent.
This proves the statement.

Now assume \(\dim\sum_SV_c\ge|S|-1\) for every \(S\).
In \(\C^n\oplus\C\) put \(V_c^+=V_c\oplus\C\).
Then \(\dim\sum_SV_c^+\ge|S|\), and the statement gives independent \(x_c^+\in V_c^+\) for all \(n+1\) indices.
They form a basis of \(\C^{n+1}\).
Their projections \(x_c\in V_c\) therefore span \(\C^n\), and some \(n\) of them form a basis.
\end{proof}

Apply the lemma with \(n=b-1\).
Suppose the selection were possible for the spaces \(V_c\), with basis vectors \(x_c\in V_c\) on a set \(T\) of \(b-1\) columns.
Then \(\det(x_c)_{c\in T}\ne0\).
Each \(x_c\) is a finite linear combination of actual vectors \((y_a^{e_c+\varkappa k})_a\).
Expanding the determinant multilinearly, some choice of integers \(k_c\) gives a nonzero minor on \(T\) at the tuple with entries \(e_c+\varkappa k_c\) for \(c\in T\) and \(e_c\) otherwise.
This tuple lies in \(C\subset\mathcal Z\), where every maximal minor vanishes.
This contradiction shows that the selection fails.
By Lemma~\ref{le:rado} there is a set \(S\) of \(s\) columns with \(\dim\sum_SV_c\le s-2\).
Then \(s\ge2\), and \(b-1-k(S)\le s-2\), that is
\[
 k(S)\ge b+1-s .
\]
Since there are only \(N-2\) conjugate pairs, \(b+1-s\le N-2\), so \(s\ge b+3-N=N+2\).
This is the collision condition of Theorem~\ref{th:rankloss}, at the point \(e\).

Conversely let \(e\) be any tuple, on the hyperplanes or not, and let \(S\) be a set of \(s\) columns with \(k(S)\ge b+1-s\) at \(e\).
Consider the subspace of \(\C^{b-1}\) whose component on each aligned pair is the common line, with no restriction on the other rows.
The evaluation vectors of the columns in \(S\) lie in it.
It has dimension \(b-1-k(S)\le s-2\).
The other \(b-s\) columns add at most \(b-s\) to the rank.
So the rank is at most \(b-2\), and linear rank loss holds.

We can now prove Part~2.
Let \(e\notin\mathcal H\).
If \(e\) has linear rank loss, then \(e\in\mathcal Z\), so \(e\) lies in one of the cosets \(C_i\).
This coset has full rank, since otherwise \(e\in\mathcal H\).
By the argument above the collision condition holds at \(e\).
Conversely the collision condition implies rank loss at every tuple.
This proves the characterization off \(\mathcal H\) and the sufficiency everywhere.
Finally let \(e\) lie off \(\mathcal H\) and fail the collision condition.
Then the rank is \(b-1\), and Lemma~\ref{le:fullrank} gives \(d_A(r)=r\).

\emph{Part 3: the density bound.}
A \(b\)-subset of \(\{1,\ldots,H\}\) is identified with its increasing tuple of elements.
By Lemma~\ref{le:fullrank} a subset with local scale interior has linear rank loss.
By Part~2 its tuple lies in \(\mathcal H\) or satisfies the collision condition.

The tuples in one proper affine hyperplane \(\{a\cdot e=\gamma\}\) with \(a_c\ne0\) are determined by their other \(b-1\) entries.
So at most \(H^{b-1}\) of the \(\binom Hb\) subsets lie in it.
Since \(\binom Hb\ge(H-b)^b/b!\) and \(\mathcal H\) has finitely many hyperplanes, the fraction of subsets in \(\mathcal H\) tends to zero.

Suppose the collision condition holds for a set \(S\) of \(s\ge N+2\) columns.
Since \(k(S)\ge b+1-s\ge1\), there is a level \(j\ge3\) at which all columns of \(S\) are projectively equal.
Some difference of exponents in \(S\) is a nonzero integer \(g\) with \(g\theta_j\in\pi\mathbb Z\).
So \(\theta_j/\pi=a/q_j\) is rational, in lowest terms, and \(q_j>10^5\) by the denominator bound of Appendix~\ref{su:Hinputs}.
The condition \((e_c-e_{c'})a/q_j\in\mathbb Z\) means that \(e_c\equiv e_{c'}\pmod{q_j}\).
So the subset contains \(N+2\) elements in one residue class modulo \(q_j\).

Fix such a level \(j\) and write \(q'=q_j\).
We count the pairs \((A,T)\) with \(A\) a \(b\)-subset of \(\{1,\ldots,H\}\) and \(T\subset A\) a set of \(N+2\) elements in one residue class modulo \(q'\).
Each residue class has at most \(\lceil H/q'\rceil\) elements.
So there are at most \(q'\binom{\lceil H/q'\rceil}{N+2}\) choices of \(T\), and each extends to at most \(\binom{H-N-2}{b-N-2}\) sets \(A\).
The subsets containing such a \(T\) are therefore at most a fraction
\[
 \frac{q'\binom{\lceil H/q'\rceil}{N+2}\binom{H-N-2}{b-N-2}}{\binom Hb}
 \longrightarrow q'\cdot\frac{q'^{-(N+2)}}{(N+2)!}\cdot\frac{b!}{(b-N-2)!}
 =\binom b{N+2}q'^{-(N+1)}
\]
of all subsets, as \(H\to\infty\).
With \(b=2N-1\) and \(q'>10^5\) this limit is below \(\binom{2N-1}{N+2}10^{-5(N+1)}\).
Levels with irrational \(\theta_j/\pi\) admit no projective equality.
Summing over the at most \(N-2\) nonreal levels and adding the hyperplane contribution, which tends to zero, gives the upper limiting fraction \((N-2)\binom{2N-1}{N+2}10^{-5(N+1)}\).
This bounds the subsets with linear rank loss, and a fortiori those with local scale interior.

\emph{Part 3: large gaps.}
Sort the \(b-1\) rows by increasing modulus.
The two real rows \(v,u\) come first, by \eqref{eq:N3}.
Each conjugate pair then forms a block of two adjacent rows of equal modulus, and different blocks have different moduli.
Consider the two square submatrices formed by the first \(b-1\) columns and by the last \(b-1\) columns.
In each square assign the columns, in increasing order, to the sorted rows.
In the first square the columns \(1,2\) go to \(v,u\), and the pairs receive the column pairs \((3,4),(5,6),\ldots,(b-2,b-1)\).
In the second square the columns \(2,3\) go to \(v,u\), and the pairs receive \((4,5),(6,7),\ldots,(b-1,b)\).
In both squares the column pair \((l,l+1)\) goes to the level \(j_{\lfloor(l-1)/2\rfloor}\) of item~3, and aligned gaps are as defined there.
The first square uses only gaps with odd index \(l\), and the second only gaps with even index.

We claim that for each \(N\) there is \(G_N\) with the following property.
If every gap of the tuple is at least \(G_N\) and the determinant of one of the two squares vanishes, then that square has an aligned gap.
Linear rank loss makes both determinants vanish.
So under the gap condition it requires one aligned gap of odd index and one aligned gap of even index.
These are two exact angular alignments in two distinct gaps.

To prove the claim, fix one of the two squares and regard its determinant \(\Delta\) as a function of the \(b-1\) exponents of its columns.
By the coset argument above, the zero set of \(\Delta\) in \(\mathbb Z^{b-1}\) is a finite union of cosets \(e^{(i)}+\Gamma_i\).
Call a coset \emph{expanding} if \(\Gamma_i\) contains a vector \(\gamma\) with \(\gamma_{l+1}>\gamma_l\) for every \(l\).
On a coset that is not expanding the smallest gap is bounded.
Indeed if it contained tuples \(e'\) and \(e''\) with the smallest gap of \(e''\) larger than the largest gap of \(e'\), then \(\gamma=e''-e'\in\Gamma_i\) would have increasing entries.
Let \(G_N\) exceed the smallest gap of every tuple in every coset that is not expanding, for both squares.

Now let \(e'\) be a zero of \(\Delta\) with every gap at least \(G_N\).
It lies in an expanding coset, with a vector \(\gamma\) as above.
The ray \(e(t)=e'+t\gamma\), \(t=0,1,2,\ldots\), stays in the coset, so \(\Delta(e(t))=0\) for all \(t\).
Every gap of \(e(t)\) tends to infinity.
Expand
\[
 \Delta(e)=\sum_\sigma\operatorname{sgn}(\sigma)\prod_ly_{\sigma(l)}^{e_l}
\]
over the bijections \(\sigma\) from columns to rows, and let \(\rho_a=\log|y_a|\).
The modulus of the term of \(\sigma\) is \(\exp\big(\sum_le_l\rho_{\sigma(l)}\big)\).
Since the \(e_l\) increase, the rearrangement inequality shows that this is largest exactly for the bijections that send the assigned columns of each block to the rows of that block.
Call these bijections \emph{block-preserving}.
Let \(\delta>0\) be the smallest difference between distinct values of \(\rho\).
If \(\sigma\) is not block-preserving, there are columns \(l<l'\) with \(\rho_{\sigma(l)}>\rho_{\sigma(l')}\).
Exchanging their images increases the exponent by \((e_{l'}-e_l)(\rho_{\sigma(l)}-\rho_{\sigma(l')})\ge\delta\min_l(e_{l+1}-e_l)\).
Repeating such exchanges reaches a block-preserving bijection.
So, after division by the common modulus \(\mathcal M(e)\) of the block-preserving terms, the other terms contribute at most \((b-1)!\exp(-\delta\min_l(e_{l+1}-e_l))\).
The block-preserving terms form the determinant of a block-diagonal matrix.
A real row contributes \(y^{e_l}\), of modulus \(|y|^{e_l}\).
A pair block at the level \(j\) with columns \(l,l+1\) contributes
\[
 Y_j^{e_l}\overline{Y_j}^{e_{l+1}}-\overline{Y_j}^{e_l}Y_j^{e_{l+1}}=-2i\,r_j^{e_l+e_{l+1}}\sin\big((e_{l+1}-e_l)\theta_j\big).
\]
Hence
\[
 \frac{|\Delta(e)|}{\mathcal M(e)}=\prod_{\text{pairs}}2\big|\sin\big((e_{l+1}-e_l)\theta_j\big)\big|+O\Big((b-1)!\,e^{-\delta\min_l(e_{l+1}-e_l)}\Big).
\]
Along the ray the left side is zero and the error tends to zero.
So the product of the sines tends to zero along the ray.

Suppose now that \(e'\) has no aligned gap in this square.
Write \(g_j(t)=g_j+t\gamma_j'\) for the assigned gap at the level \(j\), where \(\gamma_j'\) is the corresponding positive difference of entries of \(\gamma\).
The point \(\phi=(\gamma_j'\theta_j)_j\) of the torus \((\R/\pi\mathbb Z)^{N-2}\) has a convergent subsequence of multiples \(t_i\phi\), and we may take \(t_{i+1}-t_i\to\infty\).
Then \((t_{i+1}-t_i)\phi\to0\) in the torus.
Along the times \(t=t_{i+1}-t_i\) each sine \(|\sin(g_j(t)\theta_j)|\) tends to \(|\sin(g_j\theta_j)|\).
So the product tends to \(\prod_j2|\sin(g_j\theta_j)|\), which is positive because no gap of \(e'\) is aligned.
This contradicts the previous paragraph.
Hence \(e'\) has an aligned gap in this square, which proves the claim and Part~3.
The argument applies to all tuples, including those on the hyperplanes of Part~2.
It gives no effective value of \(G_N\), because the cosets come from the finiteness theorem of \cite{ESS}.
This proves Theorem~\ref{th:rankloss}.
\end{proof}

\subsubsection{Translated supports and one lost row}\label{su:translate}

Fix \(b=2N-1\) exponents \(0=e_1<\cdots<e_b\) and consider supports \(n+\{e_1,\ldots,e_b\}\), \(n\ge1\).
Let \(\mathcal P\) be the complex span of \(t^{e_i}\), and use both conjugate evaluations in the complexification.
Let \(j_*\) be the last odd index through \(N\), and \(Y=Y_{j_*}\), \(R=|Y|\).
This is the unique largest radius.
Indeed through level \(20\) each odd radius exceeds all previous radii and the following even one, by the center disks of Appendix~\ref{su:Hinputs}, and after level \(20\) the radial deficits of the table in that appendix give the same comparisons.
Write \(A_0\) for the observation differential at all levels, and \(A_-\) for its restriction to levels before \(j_*\).

\begin{theorem}\label{th:translate}
Suppose that
\begin{enumerate}
\item \(A_-\) has independent rows on \(\mathcal P\), and
\item the space \(\{P\in\ker A_0:P'(Y)=P'(\overline Y)=0\}\) has complex dimension at most one.
\end{enumerate}
Then only finitely many positive translations \(n\) give local scale interior.
In fact for all sufficiently large translations the complexified observation germ is cut to finite length by a linear section.
No bound for the last exceptional \(n\) is asserted.
\end{theorem}

For example, with one lost row, if the relation uses the largest pair and some kernel polynomial has nonzero derivative there, both conditions hold.
With two lost rows the derivative test asks for rank two on the three-dimensional kernel.
Theorem~\ref{th:translate} concerns fixed gaps and needs an unbounded set of successful translations.
It gives no exclusion of an isolated successful translation.

\begin{proof}[Proof of Theorem~\ref{th:translate}]
The new input is that a dependence on a whole moving pair must respect both stationary equations, including their reflected versions.
We treat the translation \(n\) as an indeterminate.
An infinite family of bad translations then gives a common solution of a model system over the algebraic closure of \(\C(n)\).
Two physical facts, proved first, show that this model system has no such solution.
Put \(h=2+\mathbf 1_{j_*<N}\).

\emph{Two physical facts.}
In the log coordinate define
\[
 H(w)=q_*f_*(Ye^w)-q_*^{1-j_*},\qquad H^\#(w)=\overline{H(\bar w)}
\]
on the matched direct charts.
Both have zeros of order exactly two.
If \(j_*<N\), put \(U(w)=\Psi(Ye^w)=Q_*^{-1}h_*(\sqrt{Ye^w})\) and \(V=U^\#\).
These give the two later centers in one order at zero.

\begin{lemma}\label{le:Qfacts}
\textup{(i)} The quotient \(H^\#(w)/H(w)\) is not rational in \(e^w\).

\textup{(ii)} If \(j_*<N\), the germs \(U(w)\) and \(V(w)\) are algebraically independent over \(\C\).
Moreover \(U\) is transcendental over \(\C(e^w)\).
\end{lemma}

\begin{proof}[Proof of \textup{(ii)}]
In the input \(z=\sqrt{Ye^w}\), the two functions are, up to constant factors, \(h_*(z)\) and \(h_*(\eta z)\) with \(\eta=\overline{\sqrt Y}/\sqrt Y\) nonreal.
The intersection of the half-planes \(\Im z<0\) and \(\Im(\eta z)>0\) is an open sector that contains the initial input.
One boundary ray is real, and the rotated input there lies strictly in the upper half-plane, away from zero.
Approach the infinitely many real corners of \(h_*\) on that ray from this sector.
Suppose an irreducible polynomial relation \(\Pi(U,V)=0\) held.
Then the product of the leading coefficient and the discriminant in the first value would have to vanish at every corresponding second value.
Otherwise the first branch would extend by simple root inversion beyond the corner.
These second values are all distinct by univalence of \(h_*\).
So the polynomial in the second value has infinitely many zeros and is zero, contradicting separability.
The same argument with one input shows that \(U\) is transcendental over \(\C(e^w)\), since \(z\) itself is algebraic over \(\C(e^w)\).
The assertions for \(V\) follow by reflection.
\end{proof}

\begin{proof}[Proof of \textup{(i)}]
We first show that both direct germs continue down their radii to the germ at zero.
Use the scaled variable \(z=Q_*t\), the map \(\widehat S(z)=Q_*f_*(z)^2\), the centers \(w_j=Q_*Y_j\) and \(\beta=Q_*b_*\).
It suffices to bring each segment \([0,w_j]\) for odd \(j\ge3\) into the disk \(\mathbb D(0.12,0.1)\) by iterating \(\widehat S\) inside \(|z|<1.7\).
This disk lies in \(|z|<2Q_*\).
A finite certified computation, described in Appendix~\ref{su:Arays}, gives the following facts.
\begin{enumerate}
\item The disk \(\mathbb D(0.12,0.1)\) is strictly invariant under \(\widehat S\).
\item The germ at zero is regular on the sector \(|\arg t|<0.0001\), \(|Q_*t|<1.69\).
\item The iteration of disks of Appendix~\ref{su:Arays} terminates for every starting disk, with all intermediate disks of modulus below \(1.69\).
The resulting disks cover \(w_j(1-\delta)\) whenever \(|\delta|\le1\) and \(|\delta-|\delta||\le0.045|\delta|\), at the odd indices \(3\le j\le19\).
At the limit they cover \(\beta(1-\delta)\) under the same conditions with \(|\delta|\ge0.0005\).
\end{enumerate}
By the first fact, a common sufficiently long iterate defines the continued function by \(q_*^{-k}f_*(\widehat S^k(z)/Q_*)\), which agrees with \(f_*\) near zero by the return equation \eqref{eq:feig}.
At its endpoint it agrees with the stipulated direct chart, since the center orbit tends to zero and further iterations use the original germ on the real interval.
By the third fact this settles the odd indices through \(19\).

\emph{The infinite part.}
Start from \(w_j(1-\delta)\) with \(j\ge21\) odd and \(\delta\in[0,1]\).
Whenever \(0<|\delta|<0.0005\) write \(\widehat S^2(w_j(1-\delta))=w_{j-2}(1-\delta')\).
Then
\begin{equation}\label{eq:Q1}
 \Big|\frac{\delta'}{\kappa\delta}-1\Big|\le20(|w_j-\beta|+|\delta|),\qquad\kappa=|\widehat S'(\beta)|^2 .
\end{equation}
Indeed \(|w_j-\beta|<7\cdot10^{-6}\) by \eqref{eq:N4} and the odd seed.
Within \(0.001\) of \(\beta\) the first derivative of \(\widehat S\) has modulus below \(2\), the image lies within \(0.002\) of \(\bar\beta\), and the derivative there is also below \(2\).
So \(|(\widehat S^2)''|\le30\) there.
Compare \((\widehat S^2)'(w_j)\) with \(\kappa\), use \(|w_j/w_{j-2}-1|\le5|w_j-\beta|/1.68\) from the first derivative bound for \(\widehat S^2\), and bound the Taylor remainder by \(15|w_j\delta|^2\).
This gives \eqref{eq:Q1} and keeps both steps inside the disk.

Each such step increases the modulus of the displacement by a factor between \(3.8\) and \(4\).
Until exit the sum of the input moduli is at most \(0.0005/(1-1/3.8)\), and the sum of the center distances is below \(10^{-5}\) by \eqref{eq:N4}.
So the product of the relative factors in \eqref{eq:Q1} differs from \(1\) by less than \(0.015\).
In particular \(|\delta-|\delta||\le0.031|\delta|\) at exit.
For an unperturbed center use its exact center orbit.
For a nonzero displacement, if the index reaches \(19\) the finite covering applies directly.
Otherwise \(|\delta|\ge0.0005\), and replacing \(w_j\) by \(\beta\) is covered by the same disks about the limiting segment.
Indeed \(|1-\delta|\le1\) for the original real displacements and for the small displacements at exit, and the additional error is below \(7\cdot10^{-6}\), less than \(0.009|\beta||\delta|\).
Including the mesh, the relative cost is at most \(0.05+0.031+0.009=0.09\), within the covering radius.
This completes the continuation.

Now suppose that \(H^\#/H\) were rational in \(e^w\).
At zero it gives, for \(H_0(t)=q_*f_*(t)-q_*^{1-j_*}\),
\[
 H_0(\vartheta t)=\chi_Y(t)H_0(t),\qquad\vartheta=\bar Y/Y,\quad \chi_Y\in\C(t).
\]
The powers of \(\vartheta\) are either dense in the circle or have order above \(10^5\), by the denominator bound of Appendix~\ref{su:Hinputs}.
In either case finitely many rotations of the regular sector cover the punctured disk.
Iterating the identity gives meromorphic continuations on these rotations that agree at zero, hence on overlaps by radial continuation.
So \(f_*\) is meromorphic on a disk.
By the same continuation down the radii it has all the odd \(Y_j\), \(j\ge3\), as critical points, and their limit \(b_*\) lies strictly inside the disk.
The derivative of a nonconstant meromorphic function cannot have zeros accumulating at an interior point.
This proves \textup{(i)}.
\end{proof}

\emph{The translation as an indeterminate.}
Work with complex coefficients.
Write the defect as \(E(t)=(t/R)^nP(t)\) with \(P\in\mathcal P\), and let \(x\) be the vector of amplitudes of \(P\).
Include as unknowns \(w,v\), the log coordinates of the two actual critical points at \(Y,\bar Y\).
By \eqref{eq:C1b} they can be eliminated by stationarity with an invertible differential.
At every other level use \(P(\tilde Y_i)=0\) and its reflected equation where appropriate.
At the largest pair impose equality of the direct and baseline critical values and stationarity at the specified arguments.
Write the baseline, with its own stationary value subtracted, as \(H_x(w)\).
With \(\zeta=(Y/R)^n\) the equations are
\begin{equation}\label{eq:Q2}
 P(Ye^w)=\zeta^{-1}e^{-nw}H_x(w),\qquad(tP')(Ye^w)=\zeta^{-1}e^{-nw}\big(H_x'(w)-nH_x(w)\big).
\end{equation}
On the other side use \(\bar Y,v,\zeta^{-1}\), and conjugate the coefficients of the baseline before complexification.
Subtracting \(n\) times the value from the derivative equation does not differentiate a moving amplitude.

Put \(\mathcal W=\ker A_-\subset\mathcal P\), so \(\dim\mathcal W=2h-1\).
Treat \(n\) and \(\zeta\) as indeterminates, with \(\zeta\) invertible, in the model
\begin{equation}\label{eq:Q3}
\begin{aligned}
 &P\in\mathcal W,\\
 &\big(P(Ye^w),(tP')(Ye^w)\big)=\zeta^{-1}e^{-nw}\big(H(w),H'(w)-nH(w)\big),\\
 &\big(P(\bar Ye^v),(tP')(\bar Ye^v)\big)=\zeta e^{-nv}\big(H^\#(v),(H^\#)'(v)-nH^\#(v)\big),\\
 &P(U(w))=P(V(v))=0\quad\text{if }j_*<N .
\end{aligned}
\end{equation}
For actual positive translations each fixed Taylor coefficient in \(x,w,v\) of the difference between the exact system and \eqref{eq:Q3} is exponentially small in \(n\).
The reason is as follows.
All fixed spatial jets of the defect columns on the inner arguments and at every smaller radius are exponentially small, with a polynomial loss in \(n\) allowed at each order.
The interval inverse and the continuations of \(S\) have the same property, by the estimates of Section~\ref{su:continuation} and Section~\ref{su:inputs4}.
So all critical and aligned centers before \(j_*\) have exponentially small variations, and so does \(H_x-H\).
At the largest pair the fixed jets grow at most polynomially, by the simple stationary recursion.
Consider the difference between the aligned and the baseline centers at the last pair.
It vanishes when the later direct perturbation is set to zero, by the aligned-root construction of Section~\ref{su:moving}.
So each nonzero term of it contains at least one exponentially small direct factor.
Its other factors cost at most powers of \(n\).
Replacing the tested inverse transport by \(\Psi\) therefore gives the last row of \eqref{eq:Q3}.

Suppose infinitely many translations admit no linear section through zero in \(x\) that cuts the observation algebra to finite length.
Interior of the scale image at such a translation implies this failure, by Proposition~\ref{pr:section} and the proof of Theorem~\ref{th:criterion}.
Adjoin an arbitrary real linear section and truncate all products of the equations and the section by monomials through degree \(l\) in \(x,w,v\).
At each of these translations the quotient has dimension at least \(l+1\), for every \(l\).
Indeed a finite formal quotient has a power of the maximal ideal equal to zero, and the filtration of the maximal ideal has no vanishing layer before the truncation.
So all minors testing dimension below \(l+1\) vanish.
Take the corresponding minors in \eqref{eq:Q3} for all \(l\) and all sections.
They are Laurent polynomials in \(\zeta\) with coefficients polynomial in \(n\), and each is exponentially small on the sequence.
They cannot generate \(1\) in \(\C(n)[\zeta,\zeta^{-1}]\), because a finite identity expressing \(1\) would have multipliers of at most polynomial growth on \(|\zeta|=1\).
By the one-variable Euclidean algorithm there is a common nonzero root in \(K=\overline{\C(n)}\), and we choose \(1\) if every minor vanishes identically.

So \eqref{eq:Q3} holds over \(K\) with \(n\) transcendental and one fixed \(\zeta\in K^\times\), such that every real section has infinite formal length.
We now contradict this.

\emph{The two critical coordinates.}
On \(\mathcal W\) the coefficient matrix \(\mathbf A(w,v)\) of \eqref{eq:Q3} has \(h\) rows depending on \(w\) and \(h\) rows depending on \(v\), each group made of the value, the log derivative and, if present, the transported value.
Let \(b(w,v)\) be the right side, with a zero for each transported row.

At a free variable \(w\) the first group has rank \(\min(h,l)\) on any fixed \(l\)-dimensional polynomial space.
For two independent polynomials the Wronskian is a nonzero polynomial, since their ratio is nonconstant.
For three, the extra evaluation at an independent variable gives a nonzero determinant by expansion in the three independent polynomials of that variable, because \(U(w)\) is transcendental over \(\C(e^w)\) by Lemma~\ref{le:Qfacts}.
The second group has the same property.
So at independent \(w,v\) the matrix \(\mathbf A\) has full column rank \(2h-1\).
Indeed specialize the second group at an ordinary nearby point where its rank is \(h\), and then use the first group on its fixed kernel of dimension \(h-1\).

The augmented determinant \(F=\det[\mathbf A\mid b]\in K[[w,v]]\) is nonzero.
To see this take the unique row relation on \(\mathbf A\) over the fraction field of \(\C[[w,v]]\).
Its coefficients on the four stationary rows cannot all vanish, since the two transported evaluations, when present, are independent at free \(w,v\) by the same specialization argument.
Compatibility would then give
\begin{equation}\label{eq:Q4}
 L(w,v,n)+\zeta^2e^{n(w-v)}M(w,v,n)=0,
\end{equation}
with \(L,M\) of degree at most one in \(n\) over that field, not both zero.
Indeed \(H\) and \(H'-nH\) are linearly independent over the field without \(n\), and likewise on the other side.
If both terms occur, logarithmic differentiation in \(w\) gives \(n=L_w/L-M_w/M\), which is impossible because the right side has degree at most zero in \(n\) at infinity.
Here \(n\) is still transcendental over the field, by comparing coefficients after clearing denominators.

For a nonzero \(F\) in two formal variables over an infinite field there are only finitely many nonmaximal primes containing it.
Indeed choose linear coordinates \(a,b_0\) such that \(F(0,b_0)\) has finite order \(k\).
Modulo \(F\) every element reduces to a polynomial in \(b_0\) of degree below \(k\), with coefficients in the series ring in \(a\).
To see this, divide first modulo \(a\), and repeat on the error divided by \(a\).
Primes containing \(a\) must then be maximal.
After inverting \(a\) the ring is a finite-dimensional algebra over the Laurent series field and has finitely many primes.
Every prime quotient is a finite field extension, and any finite list of different maximal ideals gives a surjection onto the product of the residue fields.

Consider a nonmaximal prime of \(K[[w,v]]\) containing \(F\), and reduce into the fraction field of its quotient.
We show that either \eqref{eq:Q3} is inconsistent there, or its coefficient matrix has full column rank.

If just one coordinate vanishes, say \(w=0\), the constant group at zero has rank at least \(h-1\) on \(\mathcal W\).
Indeed its conjugate group has the same rank at zero, and their combined rank is at least \(2h-2\) by hypothesis 2 of Theorem~\ref{th:translate}.
The other group at free \(v\) is injective on the remaining constant kernel, which has dimension at most \(h\).
The case \(v=0\) is identical.
Both coordinates zero gives the maximal prime.

Suppose both coordinates are nonzero and the column rank drops.
Some nonzero maximal minor of \(\mathbf A\) vanishes on the curve.
This gives a nonzero relation \(g(w,v)=0\) over the original constants \(\C\), before adjoining \(n\) and \(\zeta\).
Divide out powers of \(w\) so that \(g(0,v)\ne0\).
By the same formal reduction in \(v\), the field \(L_0\) generated by the images of \(\C[[w,v]]\) is finite algebraic over \(\C((w))\).
The element \(n\) remains transcendental over \(L_0\), since \(K[[w]]\) injects into the quotient and \(n\) is transcendental over \(\C((w))\).

On this curve \(v\) is algebraic over \(\C((w))\).
Take its separable minimal polynomial and clear denominators to an element \(p\in\C[[w]][v]\).
In the fraction field use
\[
 \partial=\partial_w-(p_w/p_v)\partial_v .
\]
This derivation is well defined modulo the curve prime.
Indeed \(p_v\partial_w-p_w\partial_v\) kills \(p\) and preserves each minimal prime over \((p)\).
To see the latter, localize the quotient at that prime, where the maximal ideal consists of nilpotents.
In characteristic zero a derivation sends nilpotents to nilpotents, by differentiating \(a^l=0\) a total of \(l\) times and reducing modulo the nilradical.
Our prime is minimal over \((p)\) by the finite-algebra argument, and \(p_v\ne0\) there.
This also gives the chain rule for the exponential in \eqref{eq:Q4}.
The constants of \(L_0\) under \(\partial\) are exactly \(\C\), because differentiating a monic minimal polynomial of a constant element forces its coefficients to be constants of \(\C((w))\).

Rank loss gives at least two row relations over \(L_0\), and one of them involves a stationary row.
Otherwise both transported rows would vanish on \(\mathcal W\), whereas evaluating a nonzero polynomial at the nonconstant \(U(w)\) cannot vanish identically.
Compatibility again gives \eqref{eq:Q4}, now over \(L_0\), and both terms must occur.
Applying \(\partial\) gives
\[
 n(1-\partial v)=\partial L/L-\partial M/M .
\]
Comparison at infinity in \(n\) forces \(\partial v=1\).
So \(v-w\) is constant, and it is zero at the origin.
The prime is the diagonal prime \(\{v=w\}\).

\emph{The diagonal and the section.}
On the diagonal restrict \(\mathcal W\) by the two transported values, when present.
Their rank is two by Lemma~\ref{le:Qfacts}\,(ii).
Call the resulting space of dimension three over \(\C((w))\) \(\mathcal W_w\).
The four stationary rows have rank at most two on it, by the assumed drop.
On each side the two rows are independent by consistency, since \(H\) and \(H'-nH\) are independent over \(\C((w))\), and similarly for \(H^\#\).
Write \(a,b_1\) for the first value and the log derivative as functionals on the original \(\mathcal W\), and \(\tilde a,\tilde b_1\) for the reflected ones.
On \(\mathcal W_w\),
\[
 \tilde a=Aa+Bb_1,\qquad\tilde b_1=Ca+A_1b_1
\]
with coefficients in \(\C((w))\).
Substitution gives
\[
 A+B(H'/H-n)=\zeta^2H^\#/H,\qquad C+A_1(H'/H-n)=\zeta^2\big((H^\#)'-nH^\#\big)/H .
\]
Multiply the first line by \((H^\#)'/H^\#-n\) to eliminate the common factor on the right, and compare the quadratic and linear terms in \(n\).
This gives \(B=0\) and \(A_1=A\), and the first line gives \(A=\zeta^2H^\#/H\).
In particular \(\zeta^2\) is constant in \(w\), and the constant term gives \(C=A'\).

The row \(\rho=\tilde a-Aa\), taken on the fixed space \(\mathcal W\), therefore vanishes on \(\mathcal W_w\), together with its derivative \(\rho'=\tilde b_1-A'a-Ab_1\).
If transported rows are present, write \(\rho\) in their span and differentiate on the fixed space.
The two transported values and their two derivatives are independent there.
Indeed at two independent arguments this is Hermite interpolation on four independent polynomials of \(\mathcal W\), first imposing value and derivative at one ordinary point, and then applying the two-polynomial Wronskian test on the kernel.
The determinant is a nonzero polynomial in those arguments, by Lemma~\ref{le:Qfacts}\,(ii) and \(U'V'\ne0\).
Since \(\rho'\) also lies in the span of the values alone, both coefficients representing \(\rho\) must vanish.
Without transport \(\rho=0\) already.

Taking any nonzero polynomial in \(\mathcal W\) now gives \(A=P(\bar Ye^w)/P(Ye^w)\), which is rational in \(e^w\).
This contradicts Lemma~\ref{le:Qfacts}\,(i), since \(A=\zeta^2H^\#/H\) with \(\zeta^2\) a nonzero scalar.
Hence a compatible rank drop is impossible on every nonmaximal prime above \(F\).

\emph{Conclusion.}
On each compatible full-rank curve there is a unique vector of coefficients in the curve field solving the linear system.
It is nonzero, since the value on at least one side is nonzero.
Choose a real linear form on \(x\) that is nonzero on all these finitely many vectors, and on a generator of the kernel at \(w=v=0\) if that kernel is nontrivial.
This excludes only finitely many proper real subspaces of the dual.
Every prime containing the model equations and this section contracts in \(K[[w,v]]\) to a prime containing \(F\), by expanding the augmented determinant.
A nonmaximal contraction is impossible by the diagonal argument, and this remains true in any further extension.
At the maximal contraction the kernel condition and the section force \(x=0\).
So the only prime of the section algebra is its maximal ideal.
Each variable is then nilpotent, which gives finite length.
This contradicts the property derived from the infinite family, so only finitely many translations \(n\) admit no finite-length section.
By Proposition~\ref{pr:section} each remaining translation has no local scale interior.
\end{proof}

\subsubsection{Mixed proportional rows}\label{su:HS}

The last exclusion allows some conjugate pairs to be proportional, as in Theorem~\ref{th:real}, and the others to be separated as in a generic support.

\begin{theorem}\label{th:mixed}
Let \(N\ge4\) and \(n_1<\cdots<n_{2N-1}\) be the positive powers.
Call the pair at a level \(j\ge3\) proportional if \((n_i-n_1)\theta_j\in\pi\mathbb Z\) for every \(i\).
Let \(\mathcal I'\) be the set of these levels.
Suppose \(3\in\mathcal I'\) and \(|\sin(n_1\theta_j-\arg(h_jY_j^2))|\ge.1\) for \(j\in\mathcal I'\), \(j>3\).
There is no phase restriction at level \(3\).
If all pairs are proportional these hypotheses suffice.
Otherwise order the sites by increasing radius with logarithmic radii \(x_1<\cdots<x_N\), and put \(d=\min_i(n_{i+1}-n_i)\) and \(\Delta=\min_i(x_{i+1}-x_i)\).
Assign column \(1\) to \(Y_2\), columns \(2,3\) to \(Y_1\), and successive pairs to the remaining sites in this order.
Require \(d\Delta\ge100N\), require \(|\sin(g\theta_j)|\ge e^{-d\Delta/4}\) at every nonproportional pair whose assigned columns have gap \(g\), and require that for each \(j\in\mathcal I'\) with \(j>3\) every earlier nonproportional pair has smaller radius than \(Y_j\).
Then there is no local scale interior, and \(1+d_A(r)\ge(r+1)/2^{|\mathcal I'|}\).
\end{theorem}

Two instances at \(N=4\) show what the hypotheses ask.
If both nonreal pairs are proportional, the theorem needs only the phase condition at level \(4\), for every gap pattern.
If the pair at level \(3\) is proportional and the pair at level \(4\) is not, it needs \(d\Delta\ge400\) and \(|\sin(g\theta_4)|\ge e^{-d\Delta/4}\) for the gap \(g\) of the two columns assigned to \(Y_4\).
Theorem~\ref{th:mixed} covers some proportionalities of conjugate rows and requires no phase comparison at the third level.
It does not cover an arbitrary dependence that mixes the two nonreal sites.
At four levels Theorem~\ref{th:inverse-third} removes all its hypotheses when the third pair is proportional, and Section~\ref{se:seven} treats further mixed dependences.

\begin{proof}[Proof of Theorem~\ref{th:mixed}]
We use the linear rows, and at each \(j\in\mathcal I'\) the product of factors of Section~\ref{su:Hreal} with \(a=n_1\).
There are \(N\) sites and \(2N-2-|\mathcal I'|\) linear rows after keeping one row of each proportional pair.
At level \(3\) first impose the derivative factor \(P'(Y_3)=0\).
We show that the resulting \(2N-2\) real forms have a one-dimensional kernel and that the angular factor at level \(3\) is nonzero on it.
Then either choice at \(3\) gives full row rank, including over the complexification.

\emph{Blocks.}
Work on real directions \(P=\sum c_it^{n_i}\).
In radial block \(i\) let \(l_i,b_i\) be the extreme assigned exponents, and \(g_i=b_i-l_i\) for \(i\ge2\).
Use the weights \(B_1=1\) and \(B_{i+1}/B_i=\exp((b_i+l_{i+1})(x_{i+1}-x_i)/2)\) of Section~\ref{su:Hreal}, and normalize a nonzero kernel element in the same way, so that the maximal assigned term divided by its weight equals one.
In the all-proportional case the greatest common divisor of all differences is a common period as in Appendix~\ref{su:Hinputs}, and it is at most \(d\).
So \(d\Delta>12\), \(d>1000N\) and \(d>10^6\).
In the mixed case \(d>10^5\) by the denominator bound and \(d\Delta\ge100N\).

The comparison \eqref{eq:N8} works with these blocks and the minimum gap, with \(6\) replaced by \(d\Delta/2\).
The total off-block error in the value and in the row \((tP'-l_iP)/(g_iB_i)\) at a paired site, with the value also divided by \(B_i\), is at most
\[
 e_0=\frac8{\exp(d\Delta/2)-1}<0.021 .
\]
It uses no phase information.
At a nonproportional block invert the two value rows at the site and its conjugate.
The determinant in the assigned coefficients has modulus \(2|\sin(g_i\theta_j)|\), so each coefficient has normalized modulus at most \(e_0e^{d\Delta/4}<0.001\).
At the singleton the normalized coefficient has modulus at most \(e_0\).
As in Section~\ref{su:Hreal}, \(L_P\le2N\) and \(|P'(v)|\le200N\).
At every paired block, subtracting \(l_iP\) shows
\begin{equation}\label{eq:S2}
 |Y_jP'(Y_j)|\le2g_iB_i,
\end{equation}
since the within-block derivative row picks out only the higher term.

\emph{Proportional blocks.}
At a proportional block other than \(3\) the chosen factor gives \(V_j\le20\Upsilon_j\) in the notation of Section~\ref{su:Hreal}, and at \(3\) we have \(V_3=0\), so the derivative factor at level \(3\) makes the transport estimate for that block immediate.
Iterating the velocity inequality of Section~\ref{su:Hreal} for a proportional site of radial index \(i\) gives
\begin{equation}\label{eq:S3}
 |Y_jP'(Y_j)|\le10^{17}\,1000^N\Big(N+g_2B_2+\sum_kg_kB_k\Big),
\end{equation}
where the sum runs over the radial indices \(k\) of earlier nonproportional pairs.
At a proportional predecessor the recursion costs a factor at most \(21\).
At a nonproportional predecessor use \eqref{eq:S2}, together with \(|h_j|>0.03\) and the recursion with \(|S_*'|>1\).
At the final site use \(|Y_j|<11\) and \(|h_j|\le30^j\).
This keeps the full critical motion through every intervening site.

The right side of \eqref{eq:S3} is below \(0.001\,g_iB_i\).
In the mixed case every index \(k\) in the sum is below \(i\), and
\[
 \frac{g_kB_k}{g_iB_i}\le(g_k/d)e^{-g_k\Delta}\le e^{-d\Delta}.
\]
This holds also at \(k=2\).
In the all-proportional case the sum is empty and the first log gap after \(u\) exceeds \(0.6\), so the ratio for \(k=2\) is at most \(e^{-0.6d}\), which suffices by the bounds on \(d\).
In both cases \(N\le g_2B_2\), also using \(\Delta<1\).

Consequently every proportional block has normalized higher coefficient at most \(0.001+e_0\) and lower coefficient at most \(0.001+2e_0\).
So the maximum occurs at \(u\), and the value equation there forces both assigned coefficients to have normalized modulus at least \(1-e_0\).
The kernel is nonzero by the row count, and its projection to column \(2\) is injective.
So the kernel is one-dimensional.
Moreover \(|uP'(u)|\ge(1-2e_0)g_2B_2\).
Here \(B_2\ge e^{0.0065d}\) by the log gap bound and \((n_1+n_2)/2\ge d/2\).

\emph{The angular factor at \(3\).}
The bounds on \(L_P\), \(P'(v)\), \eqref{eq:N3} and the first-site bounds \eqref{eq:C6} imply
\[
 \Big|\dot{\hat Y}_2-\frac{P'(u)}{h_1S_2'}\Big|\le10^5N,\qquad|\dot S(z)|\le2\cdot10^4N,
\]
with \(z=Y_3\).
Indeed the error in \(\dot{\hat Y}_2\) is at most \(2\cdot10^4L_P/|S_2'|+17|P'(v)|<10^5N\), and \(|\dot S(z)|\le10^4L_P\le2\cdot10^4N\).
In this comparison \(\dot{\hat Y}_2\) is real.
Since \(P'(z)=0\), the angular factor at the third pair is \(\Im\big((\dot{\hat Y}_2-\dot S(z))/(zS_3')\big)\).
It is nonzero by \(|\Im(1/(zS_3'))|>4/121\), which follows from \(|\Im(zS_3')|>4\) and \(|zS_3'|<11\), and by the lower bound \(|uP'(u)|\ge(1-2e_0)g_2B_2\) with \(B_2\ge e^{0.0065d}\) just proved.
So the other choice at \(3\) also gives full row rank.
A single real section avoids the finitely many kernel lines for all choices.
Lemma~\ref{le:products} then bounds the quotient dimension by \(2^{|\mathcal I'|}\), and Proposition~\ref{pr:section} gives \(1+d_A(r)\ge(r+1)/2^{|\mathcal I'|}\).
This proves Theorem~\ref{th:mixed}.
\end{proof}
\section{Seven powers at four levels}\label{se:seven}

This section proves partial results on the first case left open by Theorem~\ref{th:bmin}.
The question is whether some support of seven powers has local scale interior at four levels.
None of the results below decides it.
Seven powers aligned at the third site never suffice, with no condition on gaps or phases (Theorem~\ref{th:inverse-third}).
Neither do seven powers of which six are aligned at both nonreal sites (Theorem~\ref{th:inverse-aligned-six}).
Alignment at a site forces the physical angle there to be a rational multiple of \(\pi\).
This is not known (Section~\ref{su:7tools}), so these two theorems may have empty content.
The last two theorems are unconditional.
A support whose first four gaps exceed a large multiple of \(\log(2e_7)\) never suffices (Theorem~\ref{th:inverse-log-spacing}).
At most \(O(H^5(1+\log H)^{56})\) of the seven-subsets of \(\{1,\ldots,H\}\) can succeed (Theorem~\ref{th:inverse-four-count}).
The open problem is restated in Section~\ref{se:open}.

The proofs use the moving equations of Section~\ref{su:moving} at second and higher order.
Three mechanisms recur.
First, at an aligned pair the two real equations factor exactly into a derivative branch and an angular branch, and on the intersection of the two branches the defect has a double zero at the critical point (Lemma~\ref{le:inverse-branches}).
Cutting a hypothetical surface of solutions by such conditions gives real analytic curves, along which jets can be computed.
Second, the curvature of the fourth baseline sees the second derivative of the defect at the third site through the reflected chart, and the fourth node sees the cubic term of the transported baseline.
These give nonreal coefficients that the remaining terms cannot cancel.
Third, along rays in the rank-loss cosets of Theorem~\ref{th:rankloss} the extreme terms of exponential sums force rigidity, and a sampling lemma for oscillatory sums bounds the number of exceptional powers.
This section states the results with their scope, proves the lemmas and collects the inputs that underlie them, and describes each proof.
The complete proofs are long jet computations, and they are given in Appendix~\ref{ap:seven}.

\subsection{Notation and tools}\label{su:7tools}

We work at four levels, \(N=4\), except in Lemma~\ref{le:inverse-rankfive}.
Write \(D=t\,d/dt\), \(u=Y_1\), \(v=Y_2\), \(z=Y_3\), \(y=Y_4\), \(R=|z|\), \(r=|y|\), \(\varrho=r/R\), \(J_j=h_jY_j^2\) and \(\theta_j=\arg Y_j\).
Thus \(\varrho\) is the ratio \(\varrho_{43}\) of the proof of Theorem~\ref{th:sixfour}, and \(r=r_4\), \(R=r_3\) in the notation of Section~\ref{su:inputs4}.
A support is written \(e_1<e_2<\cdots\), and the defect as \(E=\sum_ic_it^{e_i}\).
A support is \emph{aligned} at \(j\ge3\) if the powers have a common argument modulo \(\pi\) on evaluation at \(Y_j\), that is, \((e_i-e_1)\theta_j\in\pi\mathbb Z\) for all \(i\).
Equivalently, the two real evaluation rows at that pair are proportional.
This is the proportionality of Theorem~\ref{th:mixed}.
Alignment at \(j\) forces \(\theta_j/\pi\) to be rational.
It is not known whether \(\theta_3/\pi\) or \(\theta_4/\pi\) is rational.
By Appendix~\ref{su:Hinputs} a rational value has reduced denominator above \(10^5\).
So Theorem~\ref{th:inverse-third} has content only if \(\theta_3/\pi\) is rational, and Theorem~\ref{th:inverse-aligned-six} only if both \(\theta_3/\pi\) and \(\theta_4/\pi\) are rational.
Theorems~\ref{th:inverse-log-spacing} and~\ref{th:inverse-four-count} are unconditional.
Theorems~\ref{th:inverse-third} and~\ref{th:inverse-aligned-six} are used in their proofs as the rational cases.
Write \(V_e\in\R^6\) for the four-level observation column at the exponent \(e\), formed by the rows \(P(v),P(u),\Re P(z),\Im P(z),\Re P(y),\Im P(y)\).
For a real direction \(P\) write
\[
 W_j(P)=\Im\big(\dot{\tilde Y}_j[P]/Y_j\big)
\]
for the angular velocity of the moving node.
Every assertion about interior refers to the image under \(L_A\) of the zero germ of \(M_A\).
We put
\[
 C_*=\frac{\bar z}{yS_*'(y)},\qquad L_*=\frac1{zS_*'(z)} .
\]
The number \(C_*\) is the one of \eqref{eq:R1}.
It is the derivative at \(\bar z\) of the logarithmic transport from the third site to the fourth.
Its imaginary part is the source of the nonreal coefficients mentioned above.

\emph{Physical inputs.}
Besides \eqref{eq:G4}, \eqref{eq:N3} and \eqref{eq:R1} we use the following.
\begin{equation}\label{eq:sv-phys}
\begin{gathered}
 \Re C_*>0.58,\quad|\Im C_*|>0.14,\quad|C_*|<0.62,\quad|\Im L_*|>0.03,\quad|L_*|<0.25,\\
 |\Im(C_*\overline{L_*})|>0.01,\qquad1<|J_z|,\ |J_y|<10^5 .
\end{gathered}
\end{equation}
The bounds for \(C_*\) follow from its enclosure in Appendix~\ref{su:Afour}, within \(0.001\) of \(0.58961-0.14619i\).
The bounds for \(L_*\) follow from \(|\Im(zS_*'(z))|>4\) and \(|zS_*'(z)|<11\) in \eqref{eq:G4}.
The bound for \(\Im(C_*\overline{L_*})\) is a finite certified computation.
Since \(C_*\overline{L_*}=Q_*/(w_4\widehat S'(w_4)\overline{\widehat S'(w_3)})\) in the scaled plane, it is evaluated on the center disks of Appendix~\ref{su:Hinputs} by the ancillary script \texttt{seven\_inputs.py}, in \(160\)-bit ball arithmetic.
It gives \(\Im(C_*\overline{L_*})=-0.02143\ldots\).
The same value follows by hand from Table~\ref{ta:centers}.
The denominator is \(-2.4372+0.9084i\) up to a relative error \(0.03\), from the center errors below \(0.0002\) and the derivative errors below \(0.003\) given by \eqref{eq:Tbounds} and the table residuals, and \(Q_*>0.15\).
For the curvatures, \(|h_j|>0.03\) by \eqref{eq:hbounds} and \(|Y_j|>8\) give \(|J_z|,|J_y|>1\).
In the other direction \(|h_3|<9\), as in the proof of Theorem~\ref{th:sixfour}, and the recursion \eqref{eq:hrec} gives \(|h_4|<9\cdot3^2\cdot2.51<204\).
With \(|Y_j|<11\) this gives \(|J_z|,|J_y|<10^5\).

The matched third baseline in the logarithmic coordinate is
\(\mathcal G_3(w)=H_3(ze^w)-H_3(z)\) at \(E=0\).
Its quadratic coefficient is \(J_z/2\), and \(\mathcal G_3\) is the function \(H\) of \eqref{eq:J1}, because \(S_*^3(z)=0\).
Hence \eqref{eq:J1} gives
\begin{equation}\label{eq:sv-J1}
 \mathcal G_3(w)=\tfrac12J_zw^2\big(1+\kappa_1w+O(w^2)\big),\qquad|\Im\kappa_1|>1.5,\quad|\kappa_1|<50 .
\end{equation}
In particular the ratio \(\mathcal G_3'''(0)/\mathcal G_3''(0)=3\kappa_1\) has imaginary part of modulus above \(4.5\) and modulus below \(150\).

We also use exponential margins such as \(7(1+x)(0.987)^x<10^{-500}\), \(5(1+x)^3(0.945)^x<10^{-1500}\) and \((1+x)^5(0.946)^x<10^{-1800}\) for \(x\ge10^5\).
Each follows from the value at \(x=10^5\) and the decrease of the left side.

\emph{The first velocities.}
For a real direction \(P\in\mathcal P_A\), differentiate \(S(u_j)=\overline{\hat Y_{j-1}}\) and use \eqref{eq:C1b}, as in the proof of Theorem~\ref{th:real}.
Since \(\hat Y_1\) and \(\hat Y_2\) are real, this gives
\begin{equation}\label{eq:sv-vel}
\begin{gathered}
 A(P):=\dot{\hat Y}_2[P]=\frac{P'(u)}{h_1S_*'(v)}+\frac{\dot u_1[P]-\dot S[P](v)}{S_*'(v)}+\frac{P'(v)}{h_2},\\
 U(P):=\frac{\dot u_3[P]}z=L_*\big(A(P)-\dot S[P](z)\big),\qquad
 W_3(P)=\Im\Big(U(P)+\frac{DP(z)}{2J_z}\Big),\\
 W_4(P)=\Im\Big(C_*\overline{\Big(U(P)+\frac{DP(z)}{J_z}\Big)}-\frac{\dot S[P](y)}{yS_*'(y)}+\frac{DP(y)}{2J_y}\Big).
\end{gathered}
\end{equation}
By \eqref{eq:C6} and \eqref{eq:N6}, \(|\dot u_1|,|\dot S(v)|,|\dot S(z)|\le10^4L_P\) and \(|\dot S(y)|\le10^{10}L_P\).
The kick of a moving node is the coefficient \(a\) in Lemma~\ref{le:inverse-node}, the first-order coefficient of the derivative of the perturbation in the logarithmic chart at the node.
At the third site the part of it due to the defect is \(DP(z)/J_z\).
The fourth angular velocity sees the full preceding kick \(DP(z)/J_z\), while the third sees half of its own.
For complex directions the bar in \eqref{eq:sv-vel} conjugates coefficients, so that the formulas are complex linear.

The following lemma is the expansion of a moving node to second order.
It is used at the third and fourth sites, in the logarithmic coordinate centered at the moving critical point of the baseline.
The signed-root construction commutes with local changes of variable, so this coordinate may be used.

\begin{lemma}\label{le:inverse-node}
Let \(\mathcal G_s(w)\) and \(\mathcal V_s(w)\) be analytic in \((s,w)\) near zero, with \(\mathcal G_s(0)=\mathcal G_s'(0)=0\), \(\mathcal G_s''(0)=1+ks+O(s^2)\), \(\mathcal G_0'''(0)=h\), \(\mathcal V_0=0\), \(\mathcal V_s'(0)=sa+s^2b+O(s^3)\) and \(\mathcal V_s''(0)=sc+O(s^2)\).
Let \(w_c(s)\) be the critical point of \(\mathcal G_s-\mathcal V_s\) near \(0\), and \(\nu(s)\) the zero near \(0\) of the sum of the two square roots, as in Lemma~\ref{le:moving}.
Then
\[
 w_c=sa+s^2\big(b+ca-ka-\tfrac12ha^2\big)+O(s^3),\qquad
 \nu=\tfrac12sa+s^2\Big(\frac{b-ka}2+\frac38ca-\frac16ha^2\Big)+O(s^3).
\]
\end{lemma}

\begin{proof}
The equation \(\mathcal G_s'(w)=\mathcal V_s'(w)\) reads \((1+ks)w+\tfrac12hw^2+\cdots=sa+s^2b+scw+\cdots\), which gives \(w_c\).
As in the proof of Lemma~\ref{le:moving}, the node satisfies \(\mathcal V_s(\nu)=\mathcal V_s(w_c)-\mathcal G_s(w_c)\).
Suppose first \(a\ne0\).
Divided by \(s\), this equation tends to \(\mathcal V_1(\nu)=\mathcal V_1(0)\) with \(\mathcal V_1=\lim\mathcal V_s/s\), whose root at \(0\) is simple since \(\mathcal V_1'(0)=a\).
So the node is its unique root near \(0\).
Put \(\nu=s\nu_1+s^2\nu_2+O(s^3)\) and \(w_c=sa+s^2w_2+O(s^3)\).
The coefficient of \(s^2\) gives \(a(\nu_1-a)=-a^2/2\), so \(\nu_1=a/2\).
The coefficient of \(s^3\) gives
\[
 a(\nu_2-w_2)+b(\nu_1-a)+\tfrac12c(\nu_1^2-a^2)=-aw_2-\tfrac12ka^2-\tfrac16ha^3,
\]
and so \(\nu_2=b/2+3ca/8-ka/2-ha^2/6\).
Both sides are polynomials in the jets, so the identity also holds at \(a=0\).
\end{proof}

The next lemma describes the two real equations at an aligned pair.

\begin{lemma}\label{le:inverse-branches}
Let \(A\) be aligned at \(j\ge3\), and let \(\omega\) be a unit with \(Y_j^e/\omega\in\R\) for \(e\in A\).
Put \(w=\log(\tilde Y_j/Y_j)\) and \(F(X)=E(Y_je^X)/\omega\), a series with real coefficients, and
\[
 F[w,\bar w]=\int_0^1F'(\bar w+\sigma(w-\bar w))\,d\sigma .
\]
\begin{enumerate}
\item The equation \(E(\tilde Y_j)=0\) is equivalent to \(\Re F(w)=0\) and \((\Im w)\,F[w,\bar w]=0\), where \(F[w,\bar w]\) is real and real analytic in the coefficients.
Its first-order part is the real form \(D_j(P)=DP(Y_j)/\omega\), and the first-order part of \(\Im w\) is \(W_j(P)\).
\item If \(E(\tilde Y_j)=0\), \(\Im w=0\) and \(F[w,\bar w]=0\), then \(E\) has a double zero at \(\tilde Y_j\), and \(\tilde Y_j=u_j=\hat Y_j\).
Conversely, if \(E\) has a double zero at a point \(t_0\) of the ray \(Y_j\R_{>0}\) near \(Y_j\) and \(t_0\) is the critical point \(u_j\) of the baseline, then \(t_0=\hat Y_j=\tilde Y_j\).
\end{enumerate}
\end{lemma}

The two analytic sets \(\{\Im w=0\}\) and \(\{F[w,\bar w]=0\}\), intersected with \(\{\Re F(w)=0\}\), are the \emph{angular branch} and the \emph{derivative branch} at \(j\).
They are actual analytic branches of the zero set, not only components of its tangent cone.

\begin{proof}
Since \(E\) has real coefficients, \(F(\bar X)=\overline{F(X)}\).
The first factorization is the elementary divided-difference identity at \(w,\bar w\); the rest identifies the intersection of the two branches with a double zero in the moving charts.
Hence \(2i\Im F(w)=F(w)-F(\bar w)=(w-\bar w)F[w,\bar w]=2i(\Im w)F[w,\bar w]\).
The integral is symmetric in \(w,\bar w\), so it is real.
At \(E=0\) both \(F\) and \(F[w,\bar w]\) vanish, so the first-order part of \(F[w,\bar w]\) is that of \(F'(0)=DE(Y_j)/\omega\).
This proves the first item.
For the second, on the real axis \(F[w,\bar w]=F'(w)\), so \(F(w)=F'(w)=0\) and \(E\) has a double zero at \(\tilde Y_j\).
In the notation of Lemma~\ref{le:moving}, \(C_j^2-\tilde C_j^2=E+q\xi_j-\overline{\xi_{j-1}}\), and \(C_j=-\tilde C_j\) at the node.
Differentiating, \(E'(\tilde Y_j)=2C_j(\tilde Y_j)\big(C_j'+\tilde C_j'\big)(\tilde Y_j)\).
The second factor is close to \(2C_j'(Y_j)\ne0\).
So \(C_j(\tilde Y_j)=0=\tilde C_j(\tilde Y_j)\), which says \(\tilde Y_j=u_j=\hat Y_j\).
Conversely, a double zero of \(E\) at the baseline critical point \(u_j\) makes \(u_j\) a critical point of \(H_j-E\), hence \(u_j=\hat Y_j\) by local uniqueness.
Then both \(C_j\) and \(\tilde C_j\) vanish at \(t_0\), so \(t_0\) is the zero of \(C_j+\tilde C_j\).
\end{proof}

On \(b=2N-1\) powers the observation differential has \(b-1\) rows.
If its rank is \(b-1\), Lemma~\ref{le:fullrank} excludes interior.
At rank \(b-2\) the following condition is necessary.

\begin{lemma}\label{le:inverse-rankfive}
Let \(N\ge2\), let \(A\) have \(b\) powers, and suppose the observation differential has rank \(b-2\), with kernel \(K\subset\R^b\).
Write its real row relation in complex form as \(\sum_i\lambda_iP(y_i)=0\) for all \(P\in\mathcal P_A\), where \(y_i\) runs over \(u,v,Y_j,\overline{Y_j}\) and the coefficient at \(\overline{Y_j}\) is the conjugate of the coefficient at \(Y_j\).
If \(A\) has local scale interior, then
\[
 q_\lambda(P)=\sum_i\lambda_i\,DP(y_i)\,\frac{\dot{\tilde y}_i[P]}{y_i}=0\qquad(P\in K),
\]
where \(\dot{\tilde y}_i\) at \(\overline{Y_j}\) is the conjugate of \(\dot{\tilde Y}_j\).
Moreover \(\sum_i\lambda_iDP(y_i)=0\) for every \(P\in\mathcal P_A\).
\end{lemma}

\begin{proof}
Choose \(b-2\) independent real components of \(M_A\).
By the implicit function theorem their zero set is a graph \(x=\kappa+\mathcal Q(\kappa)+O(|\kappa|^3)\) over \(\kappa\in K\), with \(\mathcal Q\) quadratic.
For the given row relation, the corresponding \(\lambda\)-combination of the components is a real analytic function on this plane.
If it is not identically zero, its zero set has area zero, and so has its image under the Lipschitz map \(L_A\), as in the reduction step of the proof of Theorem~\ref{th:three}.
So interior forces it to vanish identically.
At second order \(E(\tilde y_i)=\kappa(y_i)+\mathcal Q(\kappa)(y_i)+\kappa'(y_i)\dot{\tilde y}_i[\kappa]+O(3)\), where a polynomial is identified with its coefficient vector.
The relation \(\lambda\) annihilates every evaluation vector, in particular those of \(\kappa\) and \(\mathcal Q(\kappa)\).
What remains is \(q_\lambda(\kappa)\), since \(\kappa'(y_i)=D\kappa(y_i)/y_i\).
The last assertion holds because \(D\) maps \(\mathcal P_A\) to itself.
\end{proof}

At an aligned pair \(j\) with unit \(\omega\) as in Lemma~\ref{le:inverse-branches}, the rotated imaginary row \(\Im(P(Y_j)/\omega)\) contributes \(D_j(P)W_j(P)\) to \(q_\lambda\).
This is the product of the two first-order factors of Lemma~\ref{le:inverse-branches}.
The test is necessary but not sufficient, as the following model shows.

\begin{remark}\label{re:inverse-model}
Take the six nodes \(3,-1,-7\pm3i,6\pm9i\) in place of the physical ones, with the same order of moduli and the same signs of the real parts.
Their node polynomial is
\[
 \begin{aligned}\chi(X)&=(X-3)(X+1)(X^2+14X+58)(X^2-12X+117)\\&=X^6+922X^3+4881X^2-16398X-20358 .\end{aligned}
\]
On the powers \(\{1,2,3,4,5,7,8\}\) the evaluation matrix has rank five, with kernel spanned by \(X\chi\) and \(X^2\chi\).
Neither conjugate pair is aligned, since the first two exponents are consecutive, and any five rows are independent on the first five columns.
With fixed nodes the equations are linear, and reading the coefficients of \(X^7\) and \(X^8\) gives the identity on the kernel.
With moving nodes \(t+E'(t)\) and the same linear part, the quadratic of Lemma~\ref{le:inverse-rankfive} on \(P=X\chi\) is, up to a nonzero factor, the coefficient of \(X^5\) in \((P')^2/X\) modulo \(\chi\).
It equals \(8\,383\,644\).
So the same radii, signs and corank give interior for fixed nodes and none for moving ones.
These integer computations are carried out by the same script \texttt{seven\_inputs.py}.
In the physical problem this support is excluded by Theorem~\ref{th:rankloss}\,(1), since its width is seven.
\end{remark}

\subsection{Alignment}\label{su:7align}

\begin{theorem}\label{th:inverse-third}
At four levels, a support of seven positive powers that is aligned at the third site has empty local scale interior.
No assumption is made on \(\theta_4\), on any gap or sine at the fourth site, or on the phases of the curvatures.
\end{theorem}

This removes, at four levels, the phase hypothesis of Theorem~\ref{th:mixed} when the third pair is proportional.
The contradiction comes from the first derivative of the transport from the third site to the fourth, seen at fifth order.
A real quadratic model of the third chart misses it.

The proof is in Appendix~\ref{su:Bthird}, and it runs as follows.
Alignment makes \(\theta_3/\pi\) rational, so every gap exceeds \(10^5\) by the denominator bound of Appendix~\ref{su:Hinputs}.
Impose the two real equations, the angle of the third baseline critical point \(u_3\), and a double zero of the defect at the point \(z'\) of the ray through \(z\) with \(|z'|=|u_3|\).
By interpolation estimates, these five equations can be solved for five amplitudes in terms of the fourth and the fifth.
If interior held, the area argument and Lemma~\ref{le:inverse-branches}\,(2) would give a real analytic curve of exact solutions along which both third factors vanish and \(z'=u_3\).
Along it \(E\) has a double zero at \(u_3\), where also \(H_3'\) vanishes.
Since \(H_4=F_3^{\rm ref}\circ S\) and \(F_3=(H_3-E)/q\), the logarithmic curvature of the fourth baseline at the solution \(u_4^0\) near \(y\) of \(S(u_4^0)=\overline{u_3}\) is
\begin{equation}\label{eq:sv-curv}
 (u_4^0)^2H_4''(u_4^0)=\frac1q\Big(\frac{u_4^0S'(u_4^0)}{\overline{u_3}}\Big)^2\,\overline{u_3^2H_3''(u_3)-D^2E(u_3)} .
\end{equation}
So the first variation of this curvature, relative to \(J_y\), contains the term \(-\overline{D^2P(z)/J_z}\) along the curve with tangent \(P\).
On the curve this second derivative is huge, of size \(M\ge(e_6-e_5)(e_7-e_5)\varrho^{-e_5}/(10^9(e_5-e_4))\), because the top two columns are eliminated against a double zero at \(z\).
The third derivative of the transported defect enters the fourth node through the factor \(1/C_*\).
After the radial terms are removed, the imaginary part of the coefficient of \(X^5\) in the scaled fourth equation must be below \(10^{-88}\Sigma\), where \(\Sigma=e_5+e_6+e_7\).
Its main term is a fixed nonzero multiple of \(\Sigma\,\Im(1/C_*)\), and this is a contradiction.

\begin{theorem}\label{th:inverse-aligned-six}
At four levels every seven-power support containing six powers aligned at both nonreal sites has empty local scale interior.
\end{theorem}

There is no spacing hypothesis on any power, and the statement applies at each translation separately.
The proof is in Appendix~\ref{su:Bsix}.
The gaps of the six aligned powers exceed \(10^6\), so interpolation on them is controlled.
If the seventh power keeps the alignment at the third site, Theorem~\ref{th:inverse-third} applies.
If it breaks both alignments, cut by the two real equations, the two rotated values and the derivative factor at the fourth site.
This gives a curve on the six columns on which the angle of the third node must vanish identically.
The expansion of a moving node to second order (Lemma~\ref{le:inverse-node}) shows that its second coefficient has imaginary part \(-\tfrac12\Im(\kappa_1\alpha^2)\) up to \(10^{-900}\).
Here \(\kappa_1\) is the nonreal cubic coefficient of the matched third baseline, and the kick \(\alpha\) is nearly real.
If the seventh power breaks only the third alignment, the fourth angular identity fails at second order.
Its main term \(\tfrac12\Im(\beta\bar c)\) has modulus above \(0.04\,|c|\), where \(c=D^2P(z)/J_z\), and the exponential growth of \(|c|\) beats the error.
No estimate depends on the size of the seventh exponent.

\subsection{Spacing and counting}\label{su:7spacing}

\begin{theorem}\label{th:inverse-log-spacing}
There exists \(C>0\) such that a seven-power support \(1\le e_1<\cdots<e_7=H\) has empty local scale interior at four levels whenever
\[
 \min_{1\le i\le4}(e_{i+1}-e_i)\ge C\log(2H).
\]
There is no additional condition on the last two gaps.
\end{theorem}

No rationality hypothesis on the angles is made, and \(C\) is not effective.
The proof is in Appendix~\ref{su:Blog}.
It uses a necessary condition on every successful support, Proposition~\ref{pr:inverse-phases}.
The four upper phases at the third site and a corrected phase at the fourth site satisfy a necessary estimate that decays exponentially in the smaller of the two gaps adjacent to the fourth power, up to a polynomial in the largest exponent.
Along a hypothetical sequence of successful supports on which the minimum of the first four gaps divided by \(\log(2e_7)\) tends to infinity, the top gaps are multiples of one integer \(q\) and \(\theta_3\) is superpolynomially close to \(\pi p/q\).
If \(\theta_3/\pi\) is irrational, rank loss forces alignment at the fourth site.
The derivative branch there is excluded by a rank computation, and the angular branch by comparing two quadratic forms on the zero set of the remaining third equation.
If \(\theta_3/\pi\) is rational and \(\theta_4/\pi\) irrational, the extreme frequency of the six-row minors along a rank-loss ray gives a contradiction.
If both angles are rational, rank loss forces four corrected points onto an affine line.
A Galois average shows that three positive values \(\rho^j|\sin(j\theta+\psi)|\) at rational angles cannot agree when \(0<\rho<0.945\) and the last two indices differ by more than \(10^5\) (Lemma~\ref{le:inverse-cyclotomic-sine}).
What remains is alignment at the fourth site, excluded as before, or six powers aligned at both sites, excluded by Theorem~\ref{th:inverse-aligned-six}.

\begin{theorem}\label{th:inverse-four-count}
Among the seven-subsets of \(\{1,\ldots,H\}\), those with local scale interior at four levels number \(O(H^5(1+\log H)^{56})\).
The same bound holds for the seven-subsets aligned at the fourth site, and the bound improves to \(O(H^5)\) when neither nonreal pair is aligned.
The spacing test of Theorem~\ref{th:inverse-log-spacing} alone gives \(O(H^6\log(2H))\).
\end{theorem}

Alignment at the fourth site forces \(\theta_4/\pi\) to be rational, which is not known.
The count itself makes no rationality assumption.
The count is uniform over the interval, not only along sequences with growing gaps.
It allows isolated successful supports, and the constants are not effective.
The proof is in Appendix~\ref{su:Bcount}.
For a support aligned at the fourth site, interior requires one of two six-row matrices to be deficient, by Lemma~\ref{le:inverse-branches}.
Fixing a basis of its columns fixes a real relation, which every further column must satisfy.
On each residue class this relation is an exponential sum in the exponent, and the angular row contains the fixed-argument variation of the profile.
That variation is not an exponential polynomial, but the transported kick from the first real site gives it a fixed nonzero slope at the radius \(u\).
A sampling lemma for oscillatory sums with polynomial coefficients (Lemma~\ref{le:inverse-sparse-sampling}) then bounds the zeros by \(O((1+\log H)^{28})\).
Without alignment, the rank-loss cosets of Theorem~\ref{th:rankloss} leave affine families of dimension at most five, or progressions on which both angles are rational.
The latter reduce to Theorem~\ref{th:inverse-aligned-six} and to a bound for five doubly aligned powers (Proposition~\ref{pr:inverse-aligned-five}).
\section{What remains open}\label{se:open}

\begin{enumerate}
\item \emph{The exact value of \(b_{\min}(N)\).}
For \(N\ge4\), determine \(b_{\min}(N)\), currently bounded by \(\max\{7,cN\}\le b_{\min}(N)\le2N\).
In particular \(b_{\min}(4)\in\{7,8\}\).
At four levels the question is whether there exists a seven-element positive-integer support \(A\) such that \(L_A(\{x:M_A(x)=0,\ |x|\le\epsilon\})\) has nonempty interior for every sufficiently small \(\epsilon>0\).
Such a support is not aligned at the third site (Theorem~\ref{th:inverse-third}), contains no six powers aligned at both nonreal sites (Theorem~\ref{th:inverse-aligned-six}), and fails the spacing condition of Theorem~\ref{th:inverse-log-spacing}.
Theorem~\ref{th:inverse-four-count} bounds the number of such supports in \(\{1,\ldots,H\}\), but it decides no individual support.

At observation rank five, choose five independent moving equations.
The sixth must vanish identically on their analytic two-dimensional zero germ, and the scale map on that germ must have rank two arbitrarily close to the origin.
At lower rank the corresponding condition is interior of the scale image of the common residual zero germ.
In particular the projected quadratic identity of Lemma~\ref{le:inverse-rankfive} alone does not decide the question (Remark~\ref{re:inverse-model}).

At general \(N\ge5\) it is open whether any support of fewer than \(2N\) powers has local scale interior.
\item \emph{Effective versions.}
Theorem~\ref{th:criterion} has no stopping index.
The number of exceptional translations in Theorem~\ref{th:translate} and the gap threshold \(G_N\) in Theorem~\ref{th:rankloss} are not effective.
Neither are the constant \(C\) of Theorem~\ref{th:inverse-log-spacing}, the constants of Proposition~\ref{pr:inverse-phases}, or the implied constant in the count of Theorem~\ref{th:inverse-four-count}.
\item \emph{Constants.}
The orders in Theorems~\ref{th:laws} and~\ref{th:masks} are sharp, but the constants \(C\) and \(\eta\) are not, and no common leading constant in the logarithm is asserted.
\item \emph{Other critical orders and returns.}
Theorem~\ref{th:universal} treats exact positions.
The fixed-tolerance theorem for other orders, and the case of returns that are not periodic points of the horseshoe, are not treated.
\end{enumerate}
\appendix

\section{Finite certified computations}\label{ap:computations}

This appendix states the finite certified computations used in the proofs, with the rules by which they are checked.
Each is carried out from Lanford's table, as described in Section~\ref{su:lanford}, by an ancillary script.
A second script, written separately, reruns it (Section~\ref{su:computer}).
The subsections follow the order in which the computations are used in the body.
Section~\ref{su:Acovering} gives the covering for the reflection lemma of Section~\ref{su:everydisk}.
Section~\ref{su:Gphys} collects the facts about the first three sites used in Sections~\ref{se:small} and~\ref{se:general}.
Section~\ref{su:Acensus} gives the two finite computations in the proof of Theorem~\ref{th:three}.
Section~\ref{su:Hinputs} encloses all the physical centers and derives the facts about their radii, phases and angles used in Section~\ref{se:general}.
It also contains the short analytic estimates that extend the finite data to all levels: the bounds \eqref{eq:N3} for \(j\ge25\), the tail estimate \eqref{eq:N4}, the separation bounds \eqref{eq:N3b} and the denominator bound.
Sections~\ref{su:Afour} and~\ref{su:Arays} give the finite computations in the proofs of Theorems~\ref{th:sixfour} and~\ref{th:translate}.
The center disks of Section~\ref{su:Hinputs} are constructed independently of the earlier subsections, and Sections~\ref{su:Gphys} and~\ref{su:Acensus} use them.

\subsection{The reflection covering}\label{su:Acovering}

This section completes the proof of Lemma~\ref{le:reflection}.
We use the notation of Step~2 of the proof of Proposition~\ref{pr:disk}: \(w=Q_*t\), \(\beta=Qb_*\), \(\widehat S(w)=Qf_*(w)^2\), \(\widehat\Psi(w)=h_*(\sqrt{\overline w/Q})\), \(\Phi(w)=Q\phi_*(w/Q)\) and the phase \(\sigma\).
All points are in the \(w\)-plane.
We also use the segment \(L_0\) from \(Q\beta\) to \(\widehat\Psi(Q\beta)\), the path \(\gamma\) from \(Q\beta\) to \(\beta\) and its image \(\gamma_0=\gamma/Q\) from \(\beta\) to \(b_*\), as in Lemma~\ref{le:reflection}.
The checks use the polynomial \(p\) and the errors of Section~\ref{su:lanford}, with disk arithmetic.
A disk is given by a center and a radius.
The product of the disks \((z,r)\) and \((u,s)\) is enclosed by the disk of radius \(|z|s+|u|r+rs\) about \(zu\).
For division by \(Q\) use the center \(z/Q_c\) and the radius \((r+6\cdot10^{-9}|z/Q_c|)/(Q_c-6\cdot10^{-9})\).
Use the square-root derivative bound \(1/(2\sqrt{|z|-r})\) off the cut.
At the negative real second center use the upper imaginary root, as in Section~\ref{su:physproof}.

The following statements are a finite certified computation, carried out in this disk arithmetic with outward rounding at \(112\) bits by the ancillary script \texttt{reflection.py}.
They were rerun twice, with Lanford's table through degree \(24\) or \(25\) in place of \(p\).
The first rerun, \texttt{reflection\_mp75.py}, used \(75\)-digit disk arithmetic without directed rounding and covered all \(997\) disks of both phases.
It gave largest output modulus below \(1.705006\) and largest output imaginary part below \(-0.4752760\).
The second rerun, \texttt{reflection\_directed.py}, was directed.
It used \(256\)-bit circular disks with dyadic centers, in which every non-dyadic center operation was recentered with its ball enclosure error added to the outward radius.
The \(100\) initial pieces each entered the terminal disk after at most \(10\) steps.
The resulting \(997\) test disks, including the terminal disk, passed for each of the two phases.
The largest certified output modulus was below \(1.705006\) and the largest upper bound on the output imaginary part was below \(-0.4752760\).
The phase and endpoint enclosures printed below also passed.
Both reruns use the covering, branch and inverse-comparison rules stated here.
\begin{enumerate}
\item The point \(\beta\) lies in the disk about \(\beta_0=-0.613897-1.568683i\) of radius \(3\cdot10^{-6}\).
The residual of \(Q_cp^2-\bar w\) at the center, plus \(10^{-6}\), plus \(2.5\) times the squared radius, is below \(0.95\) times the radius.
The linear term \(2Q_cpp'\) has modulus above \(1.95\) there.
The contraction of Section~\ref{su:physproof} therefore has its fixed point in this disk.
Also \(QY_1=0.69283522\) up to \(10^{-6}\).
\item For a disk \((z,r)\) inside \(|w|<1.8\) the value \(f_*\) is enclosed by \((p(z),\,6\cdot10^{-7}+|p'(z)|r+0.33r^2)\).
To enclose \(h_*(y)\) for \(y\) in a disk \((y_0,e)\) take six Newton steps on \(p(z)-y_0\) from \((y_0-1)/p'(0)\), for the center only.
With \(\Delta_y=|p(z)-y_0|+e+6\cdot10^{-7}\), take \(1.0001\) times the smaller root of \(0.33r^2-|p'(z)|r+\Delta_y=0\).
Check \(|z|+r<1.7\) and the strict negative sign of the quadratic at this radius.
Rouch\'e's theorem and the half-disk identification of Section~\ref{su:physproof} give the claimed inverse.
A real diameter is used only in the gap.
For \(\widehat\Psi(x)\) use this rule directly when it passes for \(|x|<1.78\).
Otherwise apply \eqref{eq:hfix} twice, which gives
\[
 \widehat\Psi(x)=Q^{-1}h_*\Big(\sqrt{Q^{-1}h_*\big(\sqrt{h_*(a_*\sqrt{\bar x})}\big)}\Big).
\]
\item For a disk within distance \(l<1.56\) of \(\beta\), replace \(\Phi(w)\) by \(w-\beta\) with added radius \(e(l)=l\big((1-l/1.56)^{-2}-1\big)\).
This is the Bieberbach--de Branges bound of Section~\ref{su:physproof}.
Use the direct inverse recursions for \(QY_j\) through \(j=11\).
For \(\Phi(QY_j)\) in a disk \((z,r)\), the disk about \(z/\bar z\) of radius \(2r/(|z|-r)\) contains \(\sigma\).
The two phase disks for the two parities lie inside \((0.0671-0.9978i,\,0.031)\) and \((0.7882-0.6155i,\,0.017)\).
\item Divide \(L_0\) into \(100\) equal pieces.
At each midpoint add to the half length of the piece the larger endpoint error.
The endpoint disks are contained in \((-0.097995-0.250406i,\,2\cdot10^{-6})\) and \((0.138316-0.710127i,\,3\cdot10^{-6})\).
Check the initial segment inequalities.
Apply \(\widehat\Psi\) to each piece disk successively until it lies within distance \(0.005\) of \(\beta\).
This takes fewer than \(16\) steps.
The last disk is invariant by the linear comparison at \(\beta\), since \(1.9\cdot0.005-2.5(0.005)^2>0.005\).
These disks cover \(\gamma\).
Before each step divide the current disk by \(Q\) and apply item~5 to the result.
Apply item~5 also to the terminal disk about \(\beta_0\) of radius \(0.005+3\cdot10^{-6}\), divided by \(Q\).
The divided disks cover \(\gamma_0\) and a neighborhood of \(b_*\).
\item For each divided disk \(w\) of item~4 take eight steps of \(\widehat\Psi\) on \(w\) and bound \(\sigma\overline{\Phi(\widehat\Psi^8w)}\) by the preceding rules.
For each resulting disk \((z,r)\), put \(t=|z|+r<0.04\) and \(s=1.06t\).
Then \(s>t+e(s)\), so Rouch\'e's theorem gives the local inverse under \(\Phi\) in \((\beta_0+z,\,r+3\cdot10^{-6}+e(s))\).
Apply \(u\mapsto\overline{\widehat S(u)}\) eight times.
All inputs have modulus below \(1.8\), and the outputs at step eight lie strictly below the real line with modulus below \(1.79\).
\end{enumerate}

\subsection{The first three sites}\label{su:Gphys}

The following inequalities are finite certified computations from the enclosure of Section~\ref{su:lanford}, with the table truncated at degree \(24\), and from the center disks of Section~\ref{su:Hinputs}.
We write \(u=Y_1\), \(v=Y_2\), \(z=Y_3\) and \(R=|z|\).
The bounds \eqref{eq:G4} are checked in \(128\)-bit ball arithmetic with outward rounding by the ancillary script \texttt{sites\_census.py}.
They were rerun in \(224\)-bit ball arithmetic, with centers computed afresh, by \texttt{sites\_rerun.py}.
The first three centers of \(Q_*f_*^2\), that is \(Q_*u,Q_*v,Q_*z\), are
\[
 0.69283521707339,\qquad -0.68321842108057,\qquad 0.47896955197994-1.42598281635614i,
\]
rounded to \(10^{-14}\), with the disks of Section~\ref{su:Hinputs} around them.
We obtain
\begin{equation}\label{eq:G4}
\begin{gathered}
 4.33<u<4.35,\quad 4.27<|v|<4.29,\quad 0.985<|v|/u<0.987,\\
 9<R<10,\quad 2.16<R/u<2.18,\quad -1.1<S_*'(v)<-1.06,\\
 |\Im(zS_*'(z))|>4,\quad |zS_*'(z)|<11,\quad 0.03<|h_1|<1,\quad 0.06<|h_2| .
\end{gathered}
\end{equation}
Here \(h_i\) is the matched second derivative of \eqref{eq:C1b}, and \(h_1=2f_*'(0)Q_*^2f_*'(Q_*u)^2\), \(h_2=h_1S_*'(v)^2/q_*\).

We also need a bound for the inverse of the differential of the fixed-point equation.
Let \(\mathcal A\) be the Banach algebra of power series in \(x=t-\tfrac12\) with the norm \(\|\sum a_ix^i\|=\sum|a_i|\).
On normalized variations the differential of the matching equation is
\[
 \mathcal Dw=w\circ S_*+2f_*'(S_*)f_*(Q_*t)\,w(Q_*t)-q_*w-\pi_*\,w(1),\qquad\pi_*=f_*-2tf_*' .
\]
Its value at \(t=0\) is \((1/q_*-q_*)w(0)\), so a solution of \(\mathcal Dw=P\) with \(P(0)=0\) is automatically normalized.
The following is a finite certified computation:
\begin{equation}\label{eq:Dinv}
 \|\mathcal D^{-1}\|_{\mathcal A\to\mathcal A}<10 .
\end{equation}
It is checked as follows.
Use here the degree-nine polynomial \(p_9\) displayed in Section~\ref{su:lanford} and \(q_0=p_9(1)\).
With \(x=t-\tfrac12\) put \(A_0=q_0^2t\), \(S_0=p_9(A_0)^2\), \(c_0=2p_9'(S_0)p_9(A_0)\) and \(\pi_0=p_9-2tp_9'\).
Their needed coefficient norms satisfy \(\|S_0-\tfrac12\|<0.761\), \(\|A_0-\tfrac12\|<0.58\), \(\|c_0\|<2.861\) and \(\|\pi_0\|<3.385\).
Form \(C_i=(S_0-\tfrac12)^i+c_0(A_0-\tfrac12)^i-2^{-i}\pi_0\).
The low block has entries \([x^j]C_i-q_0\delta_{ij}\) for \(0\le i,j<14\), truncated toward zero to multiples of \(10^{-9}\).
Exact rational elimination gives inverse norm below \(6.758\) for this block, and the tail block \(-q_0I\) has inverse norm below \(3\).
The ancillary script \texttt{sites\_rational.py} carries out this elimination and the norms above in exact rational arithmetic.
The script \texttt{sites\_rerun.py} repeats them separately and prints the inverse norm \(6.7575\ldots\).
So the block matrix completed by \(-q_0I\) on the higher monomials has inverse of norm below \(7\).
The omitted coefficients in any low column have norm below \(0.001\).
For any high column the difference from \(-q_0x^i\) has norm at most \(0.761^i+2.861\cdot0.58^i+3.385\cdot2^{-i}<0.024\).
Hence the truncation and matrix rounding cost less than \(0.024+14\cdot10^{-9}\).
Replacing \(p_9,q_0\) by \(f_*,q_*\) costs less than \(0.01\).
Indeed the Cauchy coefficient majorants on arguments of norm at most \(1.5\) give substitution errors at most \(3.6\cdot10^{-6}\) for \(f_*\) and \(1.2\cdot10^{-5}\) for \(f_*'\).
The argument \(Q_*t\) differs from \(A_0\) by less than \(10^{-8}\), so the errors for \(S_*\), the composition weight and \(\pi_*\) are below \(2\cdot10^{-5}\), \(0.0003\) and \(0.00005\), respectively.
For each centered argument the error in its \(i\)-th power is at most twenty times the argument error, uniformly in \(i\), by the differentiated geometric series at \(0.762\).
Together the total operator error is below \(0.035\).
The Neumann series yields \(\|\mathcal D^{-1}\|\le7/(1-7\cdot0.035)<10\).
The closed disk \(|t-\tfrac12|\le1\) lies in \(\V_*\), so this inverse is the variation of the profile used by the charts.

We also need the sharp first-site bounds on the motion of the baseline under a perturbation \(E=\epsilon P\).
Put \(L_P=\sum_l|c_l|2^{e_l}\) for \(P=\sum_lc_lt^{e_l}\).
The first variations satisfy
\begin{equation}\label{eq:C6}
 |\dot u_1|\le10^4L_P,\qquad|\dot S(Y_i)|\le10^4L_P\quad(i=2,3).
\end{equation}
Here \(\dot S\) differentiates at fixed argument.
By \eqref{eq:Dinv}, \(w=\dot f\) has norm at most \(10L_P\) and \(|\dot q|\le10L_P\).
At \(t=Q_*Y_i\) both arguments \(Q_*t\) and \(S_*(t)\) lie in the centered unit disk, by substitution.
Indeed \(|S_0(t)-\tfrac12|<0.9\) at the second and third centers, with room for the disk errors, and at the first center one may use \(t\in J\).
At this point \(|2f_*'(S_*(t))f_*(Q_*t)|<8\) and \(|\pi_*(t)|<15\).
Solving the continued equation \(\mathcal Dw=P\) therefore gives \(|\dot f(t)|\le700L_P\).
This is the continuation used by the charts.
Finally differentiate \(f(Q_*u_1)=0\) and \(S(t)=f(Q_*t)^2\) at fixed \(Y_2,Y_3\), using \(|f_*(t)|<2.2\), \(|f_*'(t)|<2.27\), \(|\dot q|\le10L_P\) and the lower bound on \(|f_*'(Q_*u)|\).
The substitutions in this paragraph are checked by \texttt{sites\_census.py} and rerun by \texttt{sites\_rerun.py}.
This gives \eqref{eq:C6}.

By the period facts \eqref{eq:periods}, \(-\arg z/\pi\) lies within \(8.3\cdot10^{-12}\) of \(43903/110628\), and therefore
\begin{equation}\label{eq:C5}
 \frac{252}{635}<\frac{|\arg z|}{\pi}<\frac{227}{572}.
\end{equation}
The script \texttt{sites\_rational.py} checks \eqref{eq:C5} directly in exact rational arithmetic, and \texttt{sites\_rerun.py} checks it in \(224\)-bit ball arithmetic.
The endpoints \(252/635\) and \(227/572\) have cross determinant one.
Hence every reduced fraction strictly between them has denominator at least \(635+572=1207\).
From \eqref{eq:C5}, \(|\sin\arg z|\) and \(|\sin(3\arg z)|\) exceed \(0.5\), and \(|\sin(5\arg z)|>0.049\).
A further certified computation from the same enclosure gives
\begin{equation}\label{eq:sine1000}
 |\sin(l\arg z)|>10^{-5}\qquad(1\le l<1000).
\end{equation}
It evaluates \(\sin(l\arg z)\) on the interval for \(\arg z\) multiplied by \(l\).
This is done by \texttt{sites\_census.py} and rerun by \texttt{sites\_rerun.py}, which gives the minimum \(0.0011359\ldots\).

\subsection{The census and the logarithmic baseline at three levels}\label{su:Acensus}

This section gives the two finite computations in the proof of Theorem~\ref{th:three}.
We use the notation of that proof.

\emph{The census \eqref{eq:census}.}
It covers \(24{,}650\) pairs \((k,\varpi)\) with \(1\le k\le25\) and \(k<\varpi<1000\), and for each pair every \(h\ge1\).
The infinitely many \(h\) are handled as follows, separately for each parity of \(h\).
Since \(|\tau|<1\), the term \(d\tau^h\) is monotone in \(h\) on each parity, and \(|\Im((y\bar\zeta)^he)|\le|y|^h|e|\).
On an interval \([a,b]\) of one parity, if \(c+d\tau^a\) and \(c+d\tau^b\) are both above \(|y|^a|e|\), or both below \(-|y|^a|e|\), then \eqref{eq:census} holds on the whole interval.
For the infinite tails \(h\ge2999\) and \(h\ge3000\) this test passes, with \(\tau^\infty=0\) at the right end.
On the finite ranges from \(1\) to \(2999\) and from \(2\) to \(3000\) one bisects at the middle whenever the test fails.
Every singleton interval at which the test still fails has \(h\le80\).
There the displayed number is evaluated directly and has strictly positive absolute value.
The computation uses only the three center disks, with outward rounding at \(128\) bits, and is carried out by \texttt{sites\_census.py}.
The script \texttt{sites\_rerun.py} reruns the census \eqref{eq:census} and the sine bound \eqref{eq:sine1000} in \(224\)-bit ball arithmetic with both infinite tails.
In that rerun the singleton intervals all have \(h\le8\).

\emph{The logarithmic baseline \eqref{eq:J1}.}
The ancillary script \texttt{sites\_census.py} carries it out in \(128\)-bit ball arithmetic.
It encloses the Taylor series of the baseline by composing \(Q_*f_*^2\) at \(Q_*z\), \(Q_*v\), \(Q_*u\) on the increment \(Q_*ze^w-Q_*z\) through degree eight.
To the Taylor coefficient of order \(l\) at a center \(c\) it adds the Cauchy error \(7\cdot10^{-13}/(1.8-|c|)^l\).
It then normalizes by the quadratic coefficient and takes the series logarithm.
The coefficients of orders \(1\) to \(6\) lie within \(0.002\) of the six values displayed after \eqref{eq:J1}.
A separate enclosure in \(224\)-bit ball arithmetic by \texttt{sites\_rerun.py} gives all six coefficients again and \(|\Im[w]\ell|\) within \(4\cdot10^{-9}\) of \(1.52446210\).

\subsection{The physical centers}\label{su:Hinputs}

This section collects the finite numerical facts about all the centers used in Sections~\ref{se:small} and~\ref{se:general}.
Each is a finite certified computation from the table of Section~\ref{su:lanford}.
We state each one as an explicit inequality, together with the rule by which it is checked.
Every inequality was evaluated in \(160\)-bit ball arithmetic with outward rounding by the ancillary script \texttt{centers.py}.
All of them were rerun in \(256\)-bit ball arithmetic by \texttt{centers\_rerun.py}, from the table coefficients and centers computed afresh by Newton's method.
The infinite statements are then derived from them by the analytic estimates written out below.

\emph{Center disks.}
Let \(w_j=Q_*Y_j\) and \(\beta=Q_*b_*\).
Let \(p\) be the table truncated at degree \(24\), with error below \(7\cdot10^{-13}\) on \(|t|\le1.8\), and put \(Q_c=p(1)^2\).
Start at \(w_0=0\).
For \(j\ge1\) take the root of \(p(w)=\sqrt{\overline{w_{j-1}}/Q_c}\) on the side prescribed by Section~\ref{su:physproof}.
This square-root equation is a recipe for trial points only, and the certified statements below concern the rounded centers.
Take nine Newton steps from the linear approximation, using at level \(3\) the positive imaginary square root on the right side, and round to \(10^{-14}\).
For the tail use the limit point \(-0.61389734557342-1.56868279301835i\), which is its own predecessor.
The certified computation gives the following inequalities at these rounded centers, for \(1\le j\le24\) and at the limit.
\begin{enumerate}
\item The residuals of \(p\) at the first center and of \(Q_cp^2\) against the conjugate predecessor at every later center, including the limit, are below \(10^{-13}\).
\item The derivative moduli of these same expressions exceed \(1.2\), \(1.03\) and \(1.03\) for \(j=1,2,3\), and \(1.7\) afterwards.
\item All arguments have modulus below \(1.69\).
The table values have modulus below \(2.2\) for \(j\le3\) and below \(3.3\) afterwards.
\end{enumerate}
Hence the error of the comparison with the exact map is below \(5\cdot10^{-12}\) for \(j\le3\) and below \(8\cdot10^{-12}\) afterwards.
The linear boundary comparison of Section~\ref{su:physproof} then places the true centers in disks of radii \(10^{-12}\), \(10^{-11}\) and \(2\cdot10^{-11}\) for \(j=1,2,3\), and \(2\cdot10^{-11}\) afterwards and at the limit.
From these disks the certified computation gives
\begin{equation}\label{eq:N3}
\begin{gathered}
 4<r_2<r_1<4.4,\qquad 8<r_j<11\ (j\ge3),\qquad 1<|S_*'(Y_j)|<3\ (j\ge2),\\
 |\sin\arg(h_jY_j^2)|>\tfrac12\ (j\ge3),
\end{gathered}
\end{equation}
where the bounds for \(j\ge25\) come from the tail estimate \eqref{eq:N4} below.
The phase bound is proved below.

\emph{Tail.}
Write \(s_j=\log(w_j/\beta)\) and \(\mu=1/\kappa\).
By substitution \(3.8717<\kappa<3.8719\).
For \(j\ge19\),
\begin{equation}\label{eq:N4}
 |s_{j+2k}/\mu^k-s_j|\le3.5|s_j|^2\qquad(k\ge0).
\end{equation}
To see this, put \(G(s)=\Phi(\beta e^s)/\beta\).
By the schlicht estimate of Section~\ref{su:physproof} with disk radius \(1.56\), and the exponential remainder, \(|G(s)-s|\le2.7|s|^2\) for \(|s|\le10^{-4}\).
The two inputs at levels \(19\) and \(20\) have modulus below \(1.6\cdot10^{-5}\).
Inverting on the small disk by the linear boundary comparison gives \(|s_{j+2k}|\le1.001\mu^k|s_j|\), and this is the actual inverse by univalence of \(\Phi\).
The two errors in \(G(s_{j+2k})=\mu^kG(s_j)\) cost at most \(2.7(1+1.001^2\mu^k)|s_j|^2\) after division, which is below the stated bound for \(k\ge1\).

\emph{Phases.}
Put \(H_1=1\) and \(H_j=\overline{H_{j-1}}\,\widehat S'(w_j)^2\).
The quotient \(h_j/H_j\) is real and nonzero, by \eqref{eq:hrec}.
Multiplication through level \(20\) gives \(|\Im(H_jw_j^2)|>0.64|H_jw_j^2|\) for \(j\ge3\), using the center disks and the Cauchy error \(7\cdot10^{-12}\) for \(p'\).
In the tail \(\sum_{j\ge19}|w_j-\beta|<10^{-4}\) by \eqref{eq:N4}.
Replace the derivatives after the seed \(19\) or \(20\) by \(\widehat S'(\beta)\) in the two-step products.
The new factors are positive, and the relative error of all replacements is below \(0.002\), since \(|\widehat S''|<5\) and \(|\widehat S'(\beta)|>1.9\).
Replacing the seed square by the limit square costs less than \(0.001\).
This gives the phase bound in \eqref{eq:N3}.

\emph{Periods.}
The center arguments, with errors \(r/(|z|-r)\) for a disk of radius \(r\) at \(z\), give the following certified inequalities:
\begin{equation}\label{eq:periods}
 \Big|-\frac{\theta_3}\pi-\frac{43903}{110628}\Big|<8.3\cdot10^{-12},\qquad
 \operatorname{dist}\Big(\frac{110628\,k\,\theta_4}{\pi},\mathbb Z\Big)>0.001\quad(1\le k\le9).
\end{equation}
Suppose \(d\le10^6\) and \(d\theta_3\in\pi\mathbb Z\).
Since \(43903\) and \(110628\) are coprime, the first inequality forces \(110628\mid d\).
Otherwise the distance from \(d\cdot43903/110628\) to an integer is at least \(1/110628\), whereas the first inequality bounds that distance by \(d\cdot8.3\cdot10^{-12}\le8.3\cdot10^{-6}<1/110628\).
The second excludes all these multiples of \(110628\) up to \(9\cdot110628\), and \(10^6<10\cdot110628\).
Hence \(d>10^6\) whenever \(d\theta_3\in\pi\mathbb Z\) and \(d\theta_4\in\pi\mathbb Z\).

\emph{Separation.}
Put \(p_j=-\Re s_j=\log(|\beta|/|w_j|)\), using the same formula at the two real centers.
Thus \(|p_i-p_j|=|\log(r_i/r_j)|\).
The following finite facts are certified from the center disks.
The minimum separation of the \(p_j\) through level \(15\) exceeds \(2.1\cdot10^{-5}\).
For \(16\le j\le19\) the distance of \(p_j\) from every preceding entry exceeds \(0.02\sigma_j\), with \(\sigma_j=|\theta_j-\theta_{j-1}|\) decreasing.
Among the first \(18\) entries \(2.30<10^6p_{17}<2.32\), and all others exceed \(8.8\) in these units.
By \eqref{eq:N4}, in units of \(10^{-6}\mu^k\),
\[
\begin{array}{c|rr}
 j & p_j&\Im s_j\\\hline
 19+2k&0.597\pm0.003&15.197\pm0.003\\
 20+2k&2.827\pm0.002&-7.194\pm0.002 .
\end{array}
\]
So \(\sigma_j\) keeps decreasing.
At \(20+2k\) the nearest candidates of the preceding odd family are bounded above by \(0.600\) and \(0.600\kappa\), and all earlier members of that family are at least \(0.594\kappa^2\).
The initial entry \(17\) at \(k=0\) is covered by its own bound, and the earlier even family is separated by the factor \(\kappa\).
Hence the gap in these units is at least \(0.49\).
At \(21+2k\) the gap is at least \(0.594-0.600/\kappa>0.43\).
Both exceed \(0.02\sigma_j\) in the same units.

For \(j\ge16\) the pair \((\sigma_{j-1}/\sigma_j,\sigma_{j-2}/\sigma_j)\) lies in the open rectangle of its parity in
\begin{equation}\label{eq:N5}
\begin{array}{c|cc}
 j\ \text{even}&(1.9224,1.9229)&(3.87146,3.87208)\\
 j\ \text{odd}&(2.01358,2.01394)&(3.87147,3.87206).
\end{array}
\end{equation}
This is a certified computation from \(\log(z_j/z_\infty)\) of the rounded centers with error \(3\cdot10^{-11}\) through level \(4\) and \(2.5\cdot10^{-11}\) afterwards, taking successive absolute differences of imaginary parts for rows \(16\) to \(24\).
In the last two rows each input imaginary interval is first enlarged by \(3.5|s_l|^2\) at its own index \(l\).
By \eqref{eq:N4} the common factor \(\mu^k\) cancels, so all translates are covered.
Neither rectangle contains a point \((a/m',b/m')\) with integers \(a,b\) and \(1\le m'\le200\).
The test is as follows.
Multiply each interval endpoint by \(10^5\) to get \(L,U\).
For each \(m'\le200\) and each row, at least one of the two intervals satisfies \(\lfloor(m'L+99999)/10^5\rfloor>\lfloor m'U/10^5\rfloor\).

Now suppose \(d\theta_j\in\pi\mathbb Z\) for \(3\le j\le N\).
The periods give \(d>10^6\).
If \(N\le15\), the separation \(2.1\cdot10^{-5}\) then gives \(d|\log(r_j/r_i)|>21\) for all \(i<j\le N\).
Let \(16\le j\le N\).
The numbers \(d\sigma_j/\pi\), \(d\sigma_{j-1}/\pi\) and \(d\sigma_{j-2}/\pi\) are positive integers.
So the pair of ratios in \eqref{eq:N5} has the form \((a/m',b/m')\) with \(m'=d\sigma_j/\pi\), and the rectangle test forces \(m'>200\).
Hence \(1/d<\sigma_j/(200\pi)\).
The separation of \(p_j\) from all earlier entries exceeds \(0.02\sigma_j>4\pi/d>12/d\).
This gives
\begin{equation}\label{eq:N3b}
 d>10^6,\qquad d>1000N,\qquad d\,|\log(r_j/r_i)|>12\quad(1\le i<j\le N).
\end{equation}
For \(N\le20\) the middle inequality follows from \(d>10^6\).
For larger \(N\) it follows from \(d>200\pi/\sigma_N\), since each further pair of levels multiplies the upper bound for \(\sigma_N\) by \(\mu<0.26\).
Only the hypothesis \(d\theta_j\in\pi\mathbb Z\) is used.

\emph{Denominators.}
For every \(j\ge3\), if \(\theta_j/\pi\) is rational its reduced denominator exceeds \(10^5\).
Extend the scaled center disks through level \(40\) with radius \(2\cdot10^{-11}\), residual below \(10^{-13}\), derivative modulus above \(1.7\) and table modulus below \(3.3\).
For each level \(3\le j\le40\) take the interval for \(-\theta_j/\pi\) given by the center argument and its error.
Also take the limit interval with an extra \(6\cdot10^{-12}\) on either side.
It covers the remaining levels by \eqref{eq:N4}, because \(15.21\cdot10^{-6}(0.259)^{11}<6\cdot10^{-12}\).
Begin with \(0/1,1/1\).
While the sum of denominators is at most \(10^5\), replace the endpoint on the side of the mediant by that mediant.
This is a Stern--Brocot descent.
The certified computation shows that in each of the \(39\) tests the interval lies strictly on one side of the mediant at every step.
Both \texttt{centers.py} and \texttt{centers\_rerun.py} run this descent.
The two endpoints always have cross determinant one.
So every fraction strictly between them has denominator at least the sum of their denominators, which exceeds \(10^5\) when the descent stops.
Hence no fraction with denominator at most \(10^5\) lies in the interval.
This is the denominator assertion.

\subsection{Four levels}\label{su:Afour}

This section gives the finite computations in the proof of Theorem~\ref{th:sixfour}.
We use the notation of that proof.
Each was carried out in \(160\)-bit ball arithmetic with outward rounding by the ancillary script \texttt{fourlevels.py}.
Each was rerun in \(192\)-bit ball arithmetic by \texttt{rays\_fourlevels\_rerun.py}, from the table coefficients and centers computed afresh.

\emph{The inequalities \eqref{eq:R1} and \eqref{eq:R1b}.}
They follow from the enclosure of Section~\ref{su:lanford} and the center disks of Section~\ref{su:Hinputs}.
The comparison for \(C_*\) uses \(\widehat S'(Q_*y)\) and gives \(C_*\) within \(0.001\) of \(0.58961-0.14619i\).
The sine bounds follow from the argument of the center with the disk error, multiplied by \(j\).

\emph{The bound \eqref{eq:R3} for \(1\le k<40\).}
For \(1\le h\le200\) substitute in \eqref{eq:R2} and bound the derivative by the sum of the moduli of the two corrections weighted by \(k\) and \(k+h\).
For \(h>200\) drop the last correction, which has size below \(10^{-50}\) also in the derivative.
In the middle term enclose \(\tau^h\) by successive intervals of length \(0.01\) in \([-0.1,0.1]\).
The resulting modulus lies between \(0.26\) and \(39\), with derivative ratio below \(15\).
This gives \eqref{eq:R3}.

\emph{The raw minors \eqref{eq:Rraw}.}
The computation runs over all \(79{,}401\) pairs \((l,\varpi)\) with \(1\le l<200\) and \(l<\varpi<500\), in both scripts.
Both scripts give the minimum \(0.0011882\ldots\) over these pairs.

\emph{The corrected minors for \(1\le k<40\).}
A lower bound for \(|G_u-\tau^hG_v|\) is
\[
 \max\big\{|G_u|-0.987|G_v|,\ |[G_u,G_v]|/|G_v|\big\}.
\]
The first entry uses \(|\tau|^h\le|\tau|<0.987\), and the second is the distance from \(G_u\) to the real line through \(G_v\).
The second entry is omitted if its denominator is not separated from zero.
In the computation, powers of unit phases are taken by multiplying the angle before exponentiating.
For all \(1\le l<200\), \(l<\varpi<500\) and \(1\le k\le39\) the lower bound above exceeds \(\epsilon_{100}\).
Since \(\epsilon_h\le\epsilon_{100}\) for \(h\ge100\), this settles every \(h\ge100\) by \eqref{eq:R5}.
For \(h=1,\ldots,99\) the computation checks \(|G_u-\tau^hG_v|>\epsilon_h\), or else evaluates \(G(V_0,V_l,V_\varpi)\) directly from \eqref{eq:R2}.
Each direct evaluation gives \(|G|>0\), and a direct evaluation is needed only for \(h\le14\).
Both scripts make the same \(2{,}229{,}930\) direct evaluations, and in the rerun the smallest of them exceeds \(0.00021774\).

\subsection{The radial continuation for translated supports}\label{su:Arays}

This section gives the finite part of the proof of Lemma~\ref{le:Qfacts}\,(i).
We use the scaled variable \(z=Q_*t\), the map \(\widehat S(z)=Q_*f_*(z)^2\), the centers \(w_j=Q_*Y_j\) and \(\beta=Q_*b_*\).
The inequalities in this section are finite certified computations in \(160\)-bit ball arithmetic with outward rounding, carried out by the ancillary script \texttt{rays.py}.
They were rerun in \(192\)-bit ball arithmetic by \texttt{rays\_fourlevels\_rerun.py}, from the table coefficients and centers computed afresh.

\emph{The invariant disk and the regular sector.}
Let \(p\) be the degree-\(24\) table and \(Q_c=p(1)^2\).
On the disks used below \(p\) approximates \(f_*\) within \(7\cdot10^{-13}\), and \(p'\) approximates \(f_*'\) within \(7\cdot10^{-12}\) by Cauchy's estimate.
Then \(\sum_{i\ge1}i|p_i|(0.22)^{i-1}+7\cdot10^{-12}\) bounds \(|f_*'|\) on \(|z|\le0.22\).
Call it \(d\) and put \(a=|p(0.12)|+7\cdot10^{-13}\).
Then
\[
 |Q_cp(0.12)^2-0.12|+10^{-11}+(Q_c+6\cdot10^{-13})\,0.1d\,(2a+0.1d)<0.1 .
\]
This proves invariance of \(\mathbb D(0.12,0.1)\).
On the real segment \([0,1.69]\), monotonicity and \(|f_*(1.69)|<1.21\) give \(0\le\widehat S<0.24\), and then \(0.057<\widehat S^2<0.16\) because \(0.6<f_*(0.24)<0.65\).
The bound \(|\widehat S'|<4\) on \(|z|\le1.7\) allows a change below \(0.00017\) in the initial argument.
This proves that the germ at zero is regular on the sector \(|\arg t|<0.0001\), \(|Q_*t|<1.69\).

\emph{The covering of the radii.}
Let \(z_j\) be the rounded centers of Section~\ref{su:Hinputs}, including the rounded limit.
For \(s=0.95^l\) start at the center \(x=z_j(1-s)\) with radius \(r=0.1|z_j|s+3\cdot10^{-11}\).
Use \(0\le l<500\) at the odd indices \(3\) through \(19\), adding there the disk centered at \(z_j\) of radius \(1.1|z_j|(0.95)^{500}+3\cdot10^{-11}\).
At the limit use \(0\le l<150\).
Until \(|x-0.12|+r<0.1\), check \(|x|+r<1.7\) and replace simultaneously
\[
 x\longleftarrow Q_cp(x)^2,\qquad r\longleftarrow(|2Q_cp(x)p'(x)|+0.00002+2.5r)r+10^{-11}.
\]
This update follows from the table errors and \(|\widehat S''|<5\).
The certified computation shows that this loop terminates for every starting disk, with all intermediate disks of modulus below \(1.69\).
The rerun gives the largest modulus \(1.68453\ldots\).
The maximal step counts, in the order of the indices \(3,5,\ldots,19\), are \(4,6,8,10,12,14,16,18,20\), and \(15\) at the limit.
The resulting disks cover \(w_j(1-\delta)\) whenever \(|\delta|\le1\) and \(|\delta-|\delta||\le0.045|\delta|\), at the finite indices of the test.
At the limit they cover \(\beta(1-\delta)\) under the same conditions with \(|\delta|\ge0.0005\).
Indeed choose \(s\ge|\delta|\ge0.95s\), so \(|s-\delta|\le0.095s\), and use the extra terminal disk at very small sizes.
\section{Proofs for Section~\ref{se:seven}}\label{ap:seven}

This appendix proves Theorems~\ref{th:inverse-third}, \ref{th:inverse-aligned-six}, \ref{th:inverse-log-spacing} and~\ref{th:inverse-four-count}.
The notation and the inputs are those of Section~\ref{su:7tools}, and we work at four levels.
Sections~\ref{su:Bthird} and~\ref{su:Bsix} prove the two alignment theorems.
Section~\ref{su:Bphases} proves a necessary estimate for the top phases, which is used in Section~\ref{su:Blog} to prove the spacing theorem.
Section~\ref{su:Bcount} proves the count.

\subsection{Proof of Theorem~\ref{th:inverse-third}}\label{su:Bthird}

\begin{proof}[Proof of Theorem~\ref{th:inverse-third}]
\emph{Setup.}
Let \(e_1<\cdots<e_7\) with \((e_i-e_1)\theta_3\in\pi\mathbb Z\).
Then \(\theta_3/\pi\) is rational, every gap is a multiple of its reduced denominator, and by the denominator bound of Appendix~\ref{su:Hinputs} the minimum gap \(d\) exceeds \(10^5\).
In particular \(e_4>3\cdot10^5\) and \(e_5>4\cdot10^5\).
Put \(n=e_4\), \(m=e_5\), \(p=e_6\), \(l=e_7\), \(g=m-n\), \(\Sigma=m+p+l\) and \(\delta_0=u/r<0.49\).
Let \(\omega\) be a unit with \(z^{e_i}/\omega\) real for all \(i\), let \(\alpha\) be the unit proportional to \(\omega/J_z\), and put \(C(P)=DP(z)/(\alpha J_z)\), a real form.
Write \(x_i=c_ir^{e_i}\) for the amplitudes.

\emph{Step 1: reduction to a curve.}
Consider the five real equations
\begin{equation}\label{eq:sv-cut}
 E(\tilde Y_1)=E(\tilde Y_2)=0,\qquad\Im\log(u_3/z)=0,\qquad E(z')=DE(z')=0,\qquad z'=ze^{\Re\log(u_3/z)},
\end{equation}
where the last two are single real equations after division by \(\omega\).
By Lemma~\ref{le:inverse-branches}, near zero \eqref{eq:sv-cut} holds exactly when the two real equations, the rotated real value at \(z\) and both factors at the third pair vanish.
At first order these five equations are the real rows at \(v,u\), the rotated value at \(z\), the form \(C\), and \(\Im U\), which differs from \(W_3\) by a multiple of \(C\).
We show in Step~3 that \eqref{eq:sv-cut} can be solved for \(x_1,x_2,x_3,x_6,x_7\) as analytic functions of \(x_4,x_5\), and in Step~4 that the fourth value has nonzero derivative in \(x_4\) at zero.
Granting this, choose a real projection \(\pi_1\) of the complex fourth equation that is nonzero on its \(x_4\)-derivative, and let \(\pi_2\) be the other projection.
The two real equations, the rotated value at \(z\), the two third factors and \(\pi_1\) then have independent differentials.

Suppose the support has local scale interior.
Then one of the two third branches carries interior.
On it, omitting \(\pi_2\) leaves five equations with independent differentials, whose zero set is a smooth surface.
If \(\pi_2\) does not vanish identically on this surface, the solutions on the branch have area zero, and so has their image under \(L_A\).
So \(\pi_2\) vanishes identically on the surface.
Imposing the other third factor on the surface gives a real analytic curve through zero of exact solutions on which both third factors vanish.
By Lemma~\ref{le:inverse-branches}\,(2) this curve satisfies \eqref{eq:sv-cut} and both fourth equations.
We show that no such curve exists.

\emph{Step 2: interpolation estimates.}
For a real polynomial \(X=\sum_ic_it^{e_i}\) put
\[
 \begin{gathered}H_X=\max_{i\ge4}|c_i|r^{e_i},\qquad M_X=\max_{i\le3}|c_i|u^{e_i},\qquad j_0=n-e_3,\\ F_X=|X(u)|+|X(v)|\,|u/v|^{e_1}+|\Im U(X)| .\end{gathered}
\]
We claim
\begin{equation}\label{eq:sv-low}
 M_X\le10^{25}\big\{(1+m)F_X+(1+j_0)\delta_0^nH_X\big\}.
\end{equation}
Write \(b_i=c_iu^{e_i}\) and \(\sigma=|v|/u<0.987\).
By \eqref{eq:sv-vel}, \(\Im U(X)=a\,DX(u)+a'DX(v)+R_X\) with
\[
 a=\frac{\Im L_*}{uh_1S_*'(v)},\quad|a|>0.006,\qquad a'=\frac{\Im L_*}{vh_2},\quad|a'|<1,\qquad|R_X|\le10^5L_X,
\]
using \eqref{eq:G4} and \eqref{eq:sv-phys}.
Divide \(X(v)\) by \((v/u)^{e_1}\).
Every term after the first then carries a factor \(\sigma^{e_i-e_1}\), and the terms with \(i\ge4\) are at most \(\delta_0^{e_i}H_X\).
With \(D_X=M_X+\delta_0^nH_X\) and the margin for \(0.987\) this gives
\[
 |b_1|\le F_X+10^{-500}D_X,\qquad|DX(v)|\le mF_X+10^{-500}D_X,
\]
the second after subtracting \(e_1X(v)\).
Also \(L_X\le|b_1|+10^{-500}D_X\), since \(2/u<1/2\).
So \(|DX(u)|\le10^8mF_X+10^{-490}D_X\).
Now \(DX(u)-e_2X(u)=\sum_i(e_i-e_2)b_i\), whose third term is \((e_3-e_2)b_3\).
Divide by \(e_3-e_2\).
The first term is bounded by \((1+m)|b_1|\), and for \(i\ge4\)
\[
 \frac{e_i-e_2}{e_3-e_2}|c_i|u^{e_i}\le(1+e_i-e_3)\delta_0^{e_i}H_X\le(1+j_0)\delta_0^nH_X .
\]
This bounds \(b_3\), and the value at \(u\) then bounds \(b_2\).
Absorbing the small multiples of \(M_X\) proves \eqref{eq:sv-low}.
Two consequences are
\begin{equation}\label{eq:sv-low2}
\begin{gathered}
 \|X\|_{\mathbb D_5}\le10^{30}\big\{(1+m)F_X(5/u)^{e_3}+(5/r)^nH_X\big\},\\
 \sum_{i\le3}|c_i|r^{e_i}(1+n-e_i)^2\le10^{30}m^3\delta_0^{-e_3}F_X+10^{-1000}H_X .
\end{gathered}
\end{equation}
For the first use \((1+j_0)\delta_0^n(5/u)^{e_3}=(1+j_0)(u/5)^{j_0}(5/r)^n\) and \(u/5<0.88\).
For the second, \((1+n-e)^2(r/u)^e\) is largest at \(e=e_3\) for \(e\le e_3\), and \(10^{26}(1+j_0)^3\delta_0^{j_0}<10^{-1000}\).

For the upper two powers suppose \(X(z)=0\).
Solving the value and the Euler derivative at \(z\) for \(c_6,c_7\) gives
\begin{equation}\label{eq:sv-up}
 |c_6|r^p\le\sum_{i\le5}|c_i|r^{e_i}\frac{l-e_i}{l-p}\varrho^{p-e_i}+\frac{|DX(z)|}{l-p}\varrho^p,\qquad
 |c_7|r^l\le\sum_{i\le5}|c_i|r^{e_i}\frac{p-e_i}{l-p}\varrho^{l-e_i}+\frac{|DX(z)|}{l-p}\varrho^l .
\end{equation}
Indeed \((l-p)c_6z^p=-\sum_{i\le5}(l-e_i)c_iz^{e_i}-DX(z)\), and similarly for \(c_7\).
Each sum stays below \(10^{-1500}\max_{i\le5}|c_i|r^{e_i}\) after multiplication by \((1+p-m)^2\), respectively \((1+l-m)^2\).
Indeed each ratio is at most \(1+x\) with \(x=p-e_i\) or \(l-e_i\) at least \(10^5\), and \(5(1+x)^3(0.945)^x<10^{-1500}\).

\emph{Step 3: elimination and analytic bounds.}
We first record analytic bounds for the inner charts.
On defects with \(\|E\|_{\mathbb D_5}<10^{-140}\), the following functions are analytic in the coefficients, including their continuations to conjugate coefficients: the first two critical points and nodes, the critical point \(u_3\) of the third baseline, the solution \(u_4^0\) near \(y\) of \(S(u_4^0)=\overline{u_3}\), their logarithms relative to the physical centers, \(u_3^2H_3''(u_3)\), \(1/q\), \(S'(u_4^0)\) and the logarithmic derivatives through order five of the fourth baseline at \(u_4^0\).
They are bounded by \(10^{40}\), and they differ from their values at \(E=0\) by at most \(10^{25}\|E\|_{\mathbb D_5}\).
For the first three charts this is the size estimate in the proof of Theorem~\ref{th:three}, on disks of radius \(0.01\).
At the fourth site apply the two interior steps of the proof of \eqref{eq:N6}.
For \(|t-y|<10^{-6}\) the argument \(Q_*t\) is within \(10^{-6}\) of \(w_4\), its first image by \(S_*\) has modulus below \(1.65\), and the second is within \(0.65\) of \(\tfrac12\).
An input error \(\epsilon\) at either stage gives an output error at most \(10^5(\epsilon+\|E\|_{\mathbb D_5})\), by the square formula, \(|q-q_*|\le40\|E\|_{\mathbb D_5}\) and the bounds on \(f_*,f_*'\) of Section~\ref{su:lanford}.
Substituting twice in \(f=(f\circ S-E)/q\) gives \(|S(t)-S_*(t)|\le10^{25}\|E\|_{\mathbb D_5}\) near \(y\).
For the inversions at \(z\) and \(y\) use circles of radius \(10^{-8}\) about the centers.
There the matched derivatives exceed one in modulus and the second derivatives are below \(5\) after scaling, by \eqref{eq:Tbounds}.
Rouch\'e's theorem and Cauchy's estimate give the bounds.
Consequently the first and second coefficients of these functions along a line \(s\mapsto sX\) are bounded by \(10^{330}\|X\|_{\mathbb D_5}^i\), \(i=1,2\).
These bounds do not concern the chart \(F_3\) with its direct defect term at \(z\), which is kept separately below.

At a prescribed real \(a=\log(z'/z)\) the double zero at \(z'\) gives
\begin{equation}\label{eq:sv-elim}
 x_6=-\sum_{i\le5}\frac{l-e_i}{l-p}\,x_i\Big(\frac r{z'}\Big)^{p-e_i},\qquad x_7=\sum_{i\le5}\frac{p-e_i}{l-p}\,x_i\Big(\frac r{z'}\Big)^{l-e_i}.
\end{equation}
The powers of \(r/z'\) are real, since the support is aligned at \(z\).
For \(|a|<0.001\) we have \(\varrho e^{0.001}<0.946\), so even after a weight \((1+e_k-e_i)^4\) each multiplier from \(i\le5\) to \(k=6,7\) is below \(10^{-1800}\).

We claim that the solution of \eqref{eq:sv-cut} is an analytic graph over \(\max(|x_4|,|x_5|)<10^{-100}\), and that on this bidisk
\begin{equation}\label{eq:sv-graph}
 \max_{i\le3}|x_i|+\|E\|_{\mathbb D_5}+|a|+|\log(u_4^0/y)|<10^{-3000}.
\end{equation}
Prescribe first \(x_4,\ldots,x_7\) of modulus at most one.
Solve for \(b_i=c_iu^{e_i}\), \(i\le3\), by the two real equations, the \(v\) equation divided by \((v/u)^{e_1}\), and the angle of \(u_3\).
By the proof of \eqref{eq:sv-low} with \(n\) in place of \(m\), the inverse of the linear part costs at most \(10^{25}n\), and the linear solution has norm at most \(10^{25}(1+j_0)\delta_0^n\).
On the ball \(\max_{i\le3}|b_i|\le10^{30}(1+j_0)\delta_0^n\) we have \(\|E\|_{\mathbb D_5}\le10^{35}(5/r)^n\).
The nonlinear remainders of the three equations are bounded there by \(10^{500}(5/r)^{2n}\).
For the angle this follows from the analytic bounds above.
For the values, the nodes move by at most \(10^{330}\|E\|_{\mathbb D_5}\), and summing \(e\delta_0^e\) from \(n\) with the factor \((1+10^{330}\|E\|_{\mathbb D_5})^e\) bounds the change of the upper terms.
Since \((5/r)^{2n}/\delta_0^n=(25/(ur))^n<0.79^n\), iteration with the linear inverse is a contraction on the half ball, by Cauchy's estimate.
Then \eqref{eq:sv-elim} maps the unit bidisk in \(x_6,x_7\) into the bidisk of radius \(10^{-1700}\) and is a contraction on its half, again by Cauchy's estimate.
This proves the claim, the bound \eqref{eq:sv-graph}, and the nonsingularity of \eqref{eq:sv-cut} in the eliminated coefficients.

\emph{Step 4: the two free amplitudes and the large curvature.}
At zero the derivatives of \(E(y)\) on the graph with respect to \(x_4,x_5\) are within \(10^{-1500}\) of \((y/r)^n\) and \((y/r)^m\), by \eqref{eq:sv-elim}, \eqref{eq:sv-graph} and Cauchy's estimate.
This gives the projection \(\pi_1\) used in Step~1.
If the two derivatives are independent over the reals, the fourth equation and \eqref{eq:sv-cut} have seven independent differentials and there is no curve.
Otherwise use the coordinates
\[
 x_5=s/g,\qquad x_4=(a_0/g)s+t,\qquad|a_0|\le2,
\]
with the real \(a_0\) chosen so that the derivative of the fourth value in \(s\) vanishes.
A curve of solutions then has the form \(t=t(s)=O(s^2)\), real analytic.
Let \(P=\partial_sE|_0\), \(\eta=(y/r)^m\), and put
\[
 b=\frac{DP(y)}{J_y},\qquad\gamma=\frac{\partial_tE(y)|_0}{J_y},\qquad M=\Big|\frac{D^2P(z)}{J_z}\Big|,\qquad\upsilon=\frac{\overline{D^2P(z)/J_z}}{M}.
\]
Here \(\upsilon\) is a unit.
The direction \(P\) satisfies \(P(u)=P(v)=0\), \(\Im U(P)=0\), \(P(z)=DP(z)=0\) and \(P(y)=0\).
So \(F_P=0\), and \eqref{eq:sv-low} applies with only the term in \(H_P\).
Applying \(D-n\) at \(y\), and then \((D-n)(D-m)\), gives
\begin{equation}\label{eq:sv-15}
 |b-\eta/J_y|<10^{-1200},\qquad10^{-9}<|b|,|\gamma|<2,\qquad\Big|\frac{D^2P(y)}{J_y}-(n+m)b\Big|<10^{-1200}m .
\end{equation}
In the lower three terms \eqref{eq:sv-low} applies with weights \((n-e_i)(m-e_i)/g\le(1+n-e_i)^2\) against \(\delta_0^{n-e_i}\).
Above \(m\), \eqref{eq:sv-elim} absorbs the weights in the same way, using the whole gap to \(n\) for the columns six and seven.
No estimate loses an unbounded factor \(n/g\).

Since \(P(z)=DP(z)=0\), applying \((D-p)(D-l)\) at \(z\) gives the exact identity
\begin{equation}\label{eq:sv-D2}
 D^2P(z)=\sum_{i\le5}(p-e_i)(l-e_i)c_iz^{e_i},
\end{equation}
with the coefficients \(c_i\) of \(P\).
The fifth term has modulus \((p-m)(l-m)\varrho^{-m}/g\), since \(c_5r^m=1/g\).
Relative to it each earlier term costs at most \(3(1+m-e_i)^2\varrho^{m-e_i}\), by \eqref{eq:sv-low}, \eqref{eq:sv-elim} and \(|a_0|\le2\).
Hence \(D^2P(z)/J_z\) lies on the line \(\alpha\R\), whatever the common shift, and
\begin{equation}\label{eq:sv-M}
 M\ge\frac{(p-m)(l-m)}{10^9g}\varrho^{-m},\qquad M>10^{5000}\Sigma ,
\end{equation}
the second by \(\Sigma\le3l\), \(l/(l-m)\le1+m\), \(g\le m\) and \(m>4\cdot10^5\).
Applying \((D-p)(D-l)(D+p+l)\) in the same way gives \(D^3P(z)=\sum_{i\le5}(p-e_i)(l-e_i)(p+l+e_i)c_iz^{e_i}\), and therefore
\begin{equation}\label{eq:sv-D3}
 |D^3P(z)-\Sigma\,D^2P(z)|\le10^{-1200}\Sigma\,|D^2P(z)| .
\end{equation}

\emph{Step 5: the stationary expansion at the fourth site.}
Put \(b_0=\log(u_4^0/y)\) and use the logarithmic coordinate \(w\) about \(u_4^0\).
Define
\[
 \mathcal V(w)=\frac{E(u_4^0e^w)}{J_y},\qquad\mathcal G(w)=\frac{H_4(u_4^0e^w)-H_4(u_4^0)}{J_y}.
\]
Along the cut \eqref{eq:sv-cut}, \(\hat Y_3=u_3\), so \(u_4^0\) is the critical point of the fourth baseline and \(\mathcal G(0)=\mathcal G'(0)=0\).
By Lemma~\ref{le:moving} the fourth equation holds exactly when \(\mathcal V-\mathcal G\) has a stationary zero near \(w=0\), since the critical value of \(H_4-E\) must equal that of \(H_4\).
The stationary point depends analytically on \((s,t)\), since \(\mathcal G''(0)=1\) at \(E=0\).

The curvature of the fourth baseline is given by \eqref{eq:sv-curv}, since \(z'=u_3\) on the cut \eqref{eq:sv-cut}.
At \(E=0\) it is \(J_y\), and the coefficient of \(s\) in \(\mathcal G''(0)\) is \(-\overline{D^2P(z)/J_z}+k_0=-\upsilon M+k_0\), with \(|k_0|\le10^{500}\) by the analytic bounds.
For the third derivative write
\[
 \chi(w)=\log\big(S(u_4^0e^w)/\overline{z'}\big),\qquad\chi(0)=0,\qquad\chi'(0)=1/C_*\ \text{at }E=0 .
\]
The direct term of \(F_3\) contributes to \(\mathcal G\) the series
\begin{equation}\label{eq:sv-19}
 -\frac1{qJ_y}\sum_{k=2}^5\frac{\overline{D^kE(z')}}{k!}\chi(w)^k
\end{equation}
through spatial order five, and the regular part of \(F_3\) contributes a function whose dependence on \((s,t)\) costs less than \(10^{-1000}\) in positive degrees through weight five, by the analytic bounds and \eqref{eq:sv-graph}.
To bound \eqref{eq:sv-19} uniformly in \(l\), eliminate the two top columns before differentiating.
For \(2\le k\le5\), \eqref{eq:sv-elim} gives
\begin{equation}\label{eq:sv-20}
 D^kE(z')=\sum_{i\le5}x_i(z'/r)^{e_i}(p-e_i)(l-e_i)\,h_{k-2}(e_i,p,l),
\end{equation}
where \(h_{k-2}\) is the complete homogeneous symmetric polynomial of degree \(k-2\) in three variables.
Indeed \(h_{k-2}(e,p,l)\) is the second divided difference of \(x^k\) at \(e,p,l\), and multiplying it by \((e-p)(e-l)\) subtracts the linear interpolant at \(p,l\), which is exactly the eliminated part.
The coefficient of parameter degree \(1\le\iota\le5\) in \eqref{eq:sv-20} is at most \(10^{20}M\Sigma^{k-2}(1+m)^{\iota-1}\).
Indeed each weight for \(i<5\), including the radial power, is at most \((1+m-e_i)^2\varrho^{m-e_i}\) times the fifth, a factor \(g\) from the normalization of the fifth term is absorbed by \(m-e_i\ge g\), and the factor \(e^{e_ia}\) costs at most \(10^{-2000}(1+m)^{\iota-1}\) in degree \(\iota-1\ge1\) by \eqref{eq:sv-graph}.
For \(k=2\) the coefficient of \(s^2\) is below \(10^{-500}M(1+m)\) and the coefficient of \(t\) below \(10^{-500}M\).
In \eqref{eq:sv-19} with \(k=2\), the coefficient of \(w^2\) is \(-\overline{D^2E(z')}/(2\overline{J_z})\) at first order, since \(qJ_yC_*^2=\overline{J_z}\) at \(E=0\).
This recovers the term \(-\upsilon M\).
The coefficient of \(s\) in \(\mathcal G'''(0)\), divided by \(M\), is \(-\upsilon\Sigma/C_*+a_3'\) with \(|a_3'|<100+10^{-400}\Sigma\).
Indeed the term \(k=3\) gives \(-\overline{D^3P(z)}/(C_*\overline{J_z})\), and \eqref{eq:sv-D3} compares it with \(-\Sigma\upsilon M/C_*\).
The term \(k=2\) gives \(-\overline{D^2P(z)/J_z}\cdot3\chi''(0)/\chi'(0)\), and \(|3\chi''(0)/\chi'(0)|<40\) at \(E=0\).

The matched ratio \(a_3=\mathcal G'''(0)/\mathcal G''(0)\) at \(E=0\) satisfies \(|a_3|<1000\).
To see this, write \(\psi_j\) for the logarithmic third-to-second derivative ratio of the matched \(j\)-th baseline at \(Y_j\).
At the first site \(\psi_1=3+3w_1f_*''(w_1)/f_*'(w_1)\), of modulus below \(6\) by the coefficient bounds of Section~\ref{su:lanford}.
Since \(H_j(Y_je^w)=\overline{F_{j-1}}(\chi_j(w))\) with \(\chi_j=\log(S(Y_je^w)/\overline{Y_{j-1}})\), the chain rule gives
\[
 \psi_j=\overline{\psi_{j-1}}\,s_j+3\Big(1+\frac{Y_jS_*''(Y_j)}{S_*'(Y_j)}-s_j\Big),\qquad s_j=\frac{Y_jS_*'(Y_j)}{\overline{Y_{j-1}}}=\frac{w_j\widehat S'(w_j)}{\overline{w_{j-1}}}.
\]
By Table~\ref{ta:centers} the moduli of \(s_2,s_3,s_4\) are below \(1.2\), \(2.6\) and \(2\), and the additive terms are below \(40\) by \eqref{eq:Tbounds}.
So \(|\psi_4|<((6\cdot1.2+40)2.6+40)2+40<1000\), and \(a_3=\psi_4\).
The same recursion gives \(|3\chi''(0)/\chi'(0)|<40\) used above, since \(\chi\) is \(\chi_4\) up to the moving center.

Put \(X=Ms\), \(\hat t=M^2t\) and \(\hat w=Mw\).
Assign weight one to \(X\) and \(\hat w\) and weight two to \(\hat t\), and truncate Taylor polynomials at weight five.
The norm of a polynomial is the sum of the moduli of its coefficients.
Write the coefficients of \(\mathcal V(0)\) as \(\gamma\) at \(t\) and \(\gamma_{20},\gamma_{30},\gamma_{11}\) at \(s^2,s^3,st\), those of \(\mathcal V'(0)\) as \(b\) at \(s\) and \(\beta_{20},\beta_{01}\) at \(s^2,t\), and let \(f\) be the coefficient of \(s\) in \(\mathcal V''(0)\) minus \(k_0\).
Then, with \(\Lambda(X)=1-\upsilon X\),
\begin{equation}\label{eq:sv-17}
\begin{aligned}
 M^2(\mathcal V-\mathcal G)(\hat w/M)&=\gamma\hat t+\gamma_{20}X^2+bX\hat w-\tfrac12\Lambda\hat w^2+\mathcal R\\
 &\quad+M^{-1}\Big\{\gamma_{30}X^3+\gamma_{11}X\hat t+(\beta_{20}X^2+\beta_{01}\hat t)\hat w+\tfrac12fX\hat w^2\\
 &\qquad\qquad-\tfrac16\big(a_3-\upsilon\Sigma X/C_*+a_3'X\big)\hat w^3\Big\},
\end{aligned}
\end{equation}
with
\begin{equation}\label{eq:sv-18}
 \begin{gathered}|\gamma_{20}|<10^{-500},\qquad|\gamma_{30}|<10^{-400}\Sigma,\qquad|\gamma_{11}|+|\beta_{20}|+|\beta_{01}|+|f|<100\Sigma,\\ |a_3|<1000,\qquad\|\mathcal R\|<10^{-300}\Sigma/M .\end{gathered}
\end{equation}
For the direct terms let \(E_\iota(s,t)=D^\iota E(y)/J_y\), \(0\le\iota\le4\).
Their linear coefficients are bounded by \(5m^\iota\), and \(f\) is within \(10^{500}\) of the coefficient \((n+m)b\) of \eqref{eq:sv-15}.
Every coefficient of total degree two to five of \(E_0\) is below \(10^{-1000}\), since the middle amplitudes are linear and the others obey \eqref{eq:sv-elim} and \eqref{eq:sv-graph}, by Cauchy's estimate on radii \(10^{-110}\).
With \(\iota\) Euler derivatives the same bound holds with a factor \(m^\iota\), since \(e_k^\iota\le m^\iota(1+e_k-m)^4\) for \(k=6,7\).
All coefficients of positive degree through five of \(b_0\) are below \(10^{-1500}\), by the analytic bounds and \eqref{eq:sv-graph}.
Expanding \(\mathcal V\) in \(E_\iota(w+b_0)^\iota/\iota!\) gives the bounds for \(\gamma_{20}\) and \(\gamma_{30}\), the latter using \eqref{eq:sv-15} for the coefficient \(f\).
The other direct terms omitted in \eqref{eq:sv-17} cost at most \(10^{10}(1+m)^4/M^2\) after scaling.
All further terms from \eqref{eq:sv-19} have scaled norm at most \(10^{100}\Sigma^2/M^2\) through weight five, by \eqref{eq:sv-20}.
For instance the quartic spatial term linear in \(s\) costs \(O(M\Sigma^2)/M^3\), and terms with two parameter powers and three spatial powers cost \(O(M\Sigma(1+m))/M^3\).
The bound \eqref{eq:sv-M}, which grows exponentially in \(m\), absorbs these and the direct errors into \(\mathcal R\).

\emph{Step 6: removing the radial terms.}
The scaled stationary equation and the value equation give, to leading order,
\[
 \hat w_0=\frac{bX}\Lambda,\qquad\hat t_0=-\frac{\gamma_{20}X^2}\gamma-\frac{b^2X^2}{2\gamma\Lambda}.
\]
Let \(F_1(X,\hat t,\hat w)\) be the braces in \eqref{eq:sv-17}.
Substituting, we get through degree five in \(X\)
\begin{equation}\label{eq:sv-21}
 0=\gamma\hat t+\gamma_{20}X^2+\frac{b^2X^2}{2\Lambda}+M^{-1}F_1(X,\hat t_0,\hat w_0)+R_1,\qquad\|R_1\|<10^{-100}\Sigma/M .
\end{equation}
To see this, work in the truncated series algebra in \(X\) with the coefficient norm.
Solve the derivative equation through degree four and the value equation through degree five.
The derivative of the leading value in \(\hat w\) vanishes at \(\hat w_0\).
With \(\hat w=\hat w_0+\xi\) and \(\hat t=\hat t_0+\zeta\), the remaining leading terms are \(-\Lambda\xi\) and \(\gamma\zeta-\Lambda\xi^2/2\).
The inverses of \(\Lambda\) and \(\gamma\) cost at most \(6\) and \(10^9\), and \(\|\hat w_0\|<12\), \(\|\hat t_0\|<10^{11}\).
On a unit ball about these the perturbation and its first two derivatives have norm below \(10^{70}\Sigma/M\), by \eqref{eq:sv-17} and \eqref{eq:sv-18}.
Solving with the diagonal leading inverse is a contraction on the ball of radius \(10^{85}\Sigma/M\).
Replacing \(\hat w,\hat t\) in the perturbation by \(\hat w_0,\hat t_0\) and dropping the square costs less than the allowance in \eqref{eq:sv-21}, by \eqref{eq:sv-M}.

On a real curve \(\hat t\) is a real series in \(X\).
The two fourth value derivatives are proportional over the reals, so \eqref{eq:sv-15} and the linear derivative of the fifth amplitude give \(|\Im(b/\gamma)|<10^{-1100}\) and \(1/2<|b/\gamma|<2\).
The coefficient of \(X^2\) in \eqref{eq:sv-21} divided by \(\gamma\) gives \(|\Im(b^2/\gamma)|<10^{-470}\).
Therefore \(b\) and \(\gamma\) are real up to factors within \(10^{-430}\) of real signs.
The coefficient of \(X^3\) gives \(|\Im\upsilon|<10^{-400}\), using \(|b^2/\gamma|>10^{-19}\), \eqref{eq:sv-M} and \eqref{eq:sv-18}.
Write \(\varepsilon=\operatorname{sign}\Re\upsilon\in\{1,-1\}\).

Now divide \eqref{eq:sv-21} by \(\gamma\), multiply by \((1-\upsilon X)(1-\bar\upsilon X)\), and take the imaginary part of the coefficient of \(X^5\).
The three leading terms disappear exactly.
The term in \(\hat t\) has real coefficients, and the other two have degree at most four.
Thus
\begin{equation}\label{eq:sv-22}
 \Big|\Im[X^5]\,\frac{(1-\upsilon X)(1-\bar\upsilon X)}\gamma\,F_1(X,\hat t_0,\hat w_0)\Big|<10^{-88}\Sigma .
\end{equation}
Only now replace \(b,\gamma,\upsilon\) by \(\Re b,\Re\gamma,\varepsilon\), and \(\gamma_{20}\) by zero, in this expression.
The change is below \(10^{-200}\Sigma\), since the truncated geometric inverses cost at most \(6\), changes of \(1/\gamma\) cost at most \(10^{20}\) times those of \(\gamma\), and the bounds used for \eqref{eq:sv-21} apply.
Write \(b_r=\Re b\), \(\gamma_r=\Re\gamma\) and \(\Lambda_\varepsilon=1-\varepsilon X\).
After the replacement \(\hat w_0=b_rX/\Lambda_\varepsilon\) and \(\hat t_0=-b_r^2X^2/(2\gamma_r\Lambda_\varepsilon)\).
Multiplication by \(\Lambda_\varepsilon^2\) leaves degree at most four in all terms except \(\gamma_{30}X^3\) and the cubic in \(\hat w_0\).
The coefficient of \(X^5\) becomes
\[
 \frac{\gamma_{30}}{\gamma_r}-\frac{b_r^3}{6\gamma_r}\Big(a_3-\frac\Sigma{C_*}+\varepsilon a_3'\Big),
\]
for either sign \(\varepsilon\).
The first term is below \(10^{-380}\Sigma\).
But \(|\Im(1/C_*)|>0.14/0.62^2>0.36\), \(\Sigma>10^6\), and \eqref{eq:sv-18} show that the imaginary part in parentheses exceeds \(0.35\Sigma\) in modulus.
Since \(|b_r|>10^{-10}\) and \(|\gamma_r|<2\), this contradicts \eqref{eq:sv-22}.
So no curve exists, and the support has empty local scale interior.
\end{proof}

\subsection{Proof of Theorem~\ref{th:inverse-aligned-six}}\label{su:Bsix}

The proof uses two different cuts of the actual primary surfaces, according to the rank of the fourth pair on the seven columns.
We first record interpolation estimates on the six columns.

Let the six aligned exponents be \(i<j<n<m<p<l\), and put \(g=l-p\).
Every gap among them is a multiple of a common \(d\) with \(d\theta_3,d\theta_4\in\pi\mathbb Z\), so \(d>10^6\) by \eqref{eq:N3b}.
For a real polynomial \(X=\sum_ec_et^e\) on these six powers put
\[
 A_X=\sum_e|c_e|r^e,\qquad E_X=(r/u)^j\big(|X(u)|+(u/|v|)^i|X(v)|\big),\qquad V_X=|X(z)|+|DX(z)|/g,
\]
where the values at \(z\) and \(y\) are rotated to their real lines.
Then
\begin{equation}\label{eq:sv-16}
 \begin{gathered}A_X\le10^{12}\big\{(1+n)(E_X+|X(y)|)+|DX(y)|+(1+p)^2\varrho^pV_X\big\},\\
 |D^2X(y)|\le10^{12}\big\{m^2A_X+(1+p)^3\varrho^pV_X\big\}.\end{gathered}
\end{equation}
In particular the six real rows at \(v,u,y,D_y,z,D_z\) are invertible on the six columns.
To see this, solve the two real rows for \(c_i,c_j\) in units of \(u^e\), dividing the second by \((v/u)^i\).
The inverse has entries below \(100\), since \(|v/u|<0.987\), and for \(e=i,j\)
\[
 |c_e|r^e\le300\big\{(u/r)^{j-e}E_X+(u/r)^{n-e}A_X\big\}.
\]
Solve the last pair at \(z\), as in \eqref{eq:sv-up}.
A lower term of exponent \(e\le m\) contributes at most \((1+k-e)\varrho^{k-e}|c_e|r^e\) to the amplitude at \(r\) of \(k=p,l\), and the inhomogeneous term contributes at most \((1+p)\varrho^kV_X\), since \(l/g=1+p/g\).
At \(y\) use the value and \((D-n)/(m-n)\).
The weights of the latter are at most \(1+k-m\) at \(k=p,l\) and at most \(1+n-e\) at \(e=i,j\).
So the terms returning from outside \(\{n,m\}\) with a factor \(A_X\) have total coefficient below \(10^{-1000}\), by \(10^5(1+x)^4(0.945)^x<10^{-1000}\) for \(x\ge10^6\).
The inhomogeneous terms give the first bound of \eqref{eq:sv-16} after absorption, using \((1+l-m)\varrho^{l-p}\le100(1+p)\).
The second bound follows by weighting the upper solution by \(k^2\) and using \((1+g)^2\varrho^g<1\).

If \(P(u)=P(v)=0\), the same lower solution gives
\begin{equation}\label{eq:sv-17six}
 \|P\|_{\mathbb D_5}\le10^4(5/r)^nA_P,\qquad|DP(u)|+(u/|v|)^i|DP(v)|\le10^5n(u/r)^nA_P .
\end{equation}
If \(E=sP+s^2Q+O(s^3)\) satisfies the two real moving equations, then at \(u\) and \(v\) the value of \(Q\) is minus the first Euler derivative of \(P\) times the logarithmic node velocity.
So the analytic bounds of Step~3 in the proof of Theorem~\ref{th:inverse-third} give
\begin{equation}\label{eq:sv-18six}
 E_Q\le10^{350}n(5/r)^nA_P^2 .
\end{equation}
The coefficients through order two of the earlier logarithmic motions, of the third baseline curvature relative to \(J_z\), of \(q\) and of the fixed-argument map near \(y\) are at most \(10^{400}A_P\) at first order and \(10^{400}(A_Q+A_P^2)\) at second order.
For these bounds \(\|X\|_{\mathbb D_5}\le A_X\) suffices.
Finally the matched ratio \(3\kappa_1\) of \eqref{eq:sv-J1} has modulus below \(150\) and imaginary part above \(4.5\) in modulus.

\begin{proof}[Proof of Theorem~\ref{th:inverse-aligned-six}]
If the seventh power keeps the alignment at the third site, Theorem~\ref{th:inverse-third} applies.
If it keeps the alignment at the fourth site and breaks the one at the third, we are in the second case below.
Otherwise it breaks both, and we are in the first case.
Let \(\alpha\) and \(\beta\) be the unit directions of \(DE(z)/J_z\) and \(DE(y)/J_y\) on the six columns.

\emph{First case: the seventh power breaks both alignments.}
The two real rows, one rotated real third row and both fourth rows are independent on the seven columns.
Indeed on the six the four primary rows are independent by \eqref{eq:sv-16}, and the seventh column adds the missing fourth row.
Interior therefore forces the other third equation to vanish identically on the smooth surface cut out by these five equations.

Set the seventh coefficient to zero and impose the two real equations, the two rotated real values and the divided difference at the fourth site of Lemma~\ref{le:inverse-branches}.
By \eqref{eq:sv-16} these five equations on the six columns define a smooth curve, and it lies on the surface just described.
Parametrize it by \(s=DE(z)/(\alpha J_z)\), and write \(E=sP+s^2Q+O(s^3)\).
Both third equations hold on the curve, and the divided difference at the third site is nonzero at first order in \(s\).
By Lemma~\ref{le:inverse-branches}, \(\Im\log(\tilde Y_3/z)\equiv0\) along the curve.
The direction \(P\) vanishes at all four sites, \(DP(y)=0\), \(DP(z)=\alpha J_z\) and \(DQ(z)=0\).
Put \(U=[s]\log(u_3/z)\) and \(c=D^2P(z)/J_z\).
By \eqref{eq:sv-16} and \eqref{eq:sv-phys},
\begin{equation}\label{eq:sv-19six}
 A_P\le10^{20}(1+p)^2\varrho^p/g,\qquad|U|+|\Im\alpha|\le10^{430}(1+p)^2\varrho^p/g .
\end{equation}
Here the first-order angle is \(\Im(U+\alpha/2)=0\).
The double Euler elimination at \(z\) gives
\[
 J_zc=(p+l)DP(z)+\sum_{e\le m}(p-e)(l-e)c_ez^e,
\]
with the coefficients of \(P\).
Hence \(c/\alpha\) is real, and \(|c|\le10^{22}(p+l)(1+p)^3\) by \eqref{eq:sv-19six} and \(\varrho^{-e}\le\varrho^{-p}\).
In particular \((|U|+|\Im\alpha|)|c|<10^{-1000}\), since \((p+l)/g\le1+2p\) and \(-\log\varrho>0.05\).
This estimate is uniform in the last exponent.

At \(y\) we have \(Q(y)=0\).
Expanding the divided difference in the two reflected logarithmic arguments gives \(DQ(y)=-D^2P(y)\,\Re\big([s]\log(\tilde Y_4/y)\big)\).
That fourth velocity has modulus below two, by \eqref{eq:sv-vel} and \eqref{eq:sv-19six}.
At \(z\) the moving value gives \(|Q(z)|\le2|J_z|\).
Consequently \eqref{eq:sv-16}--\eqref{eq:sv-19six} give \(A_Q\le10^{500}(1+p)^{10}\varrho^p\).
For instance the term in \(D^2P(y)\) costs at most \(10^{33}(1+p)^4\varrho^p/g\), and \eqref{eq:sv-18six} contains two factors \(A_P\).
All earlier second motions are therefore below \(10^{-1000}\).

Apply Lemma~\ref{le:inverse-node} at \(z\), in the logarithmic coordinate about the moving baseline critical point, after division by \(J_z\).
The first kick is \(\alpha\).
The second coefficient of the defect derivative is \(DQ(z)/J_z+cU=cU\).
The first relative curvature change is at most \(10^{400}A_P\), and the matched cubic ratio is \(3\kappa_1\).
So
\[
 [s^2]\log(\tilde Y_3/z)=[s^2]\log(u_3/z)+\tfrac12(Uc-k\alpha)+\tfrac38c\alpha-\tfrac12\kappa_1\alpha^2 ,
\]
with \(|k|\le10^{400}A_P\).
Its imaginary part differs from \(-\Im(\kappa_1\alpha^2)/2\) by less than \(10^{-900}\).
For the term \(3c\alpha/8\) use that \(c/\alpha\) is real, so that \(|\Im(c\alpha)|\le2|c||\Im\alpha|\).
Since \(|\Im\kappa_1|>1.5\) and \(\alpha\) is within \(10^{-1000}\) of a real sign, the angular identity fails.
This proves the first case, with no estimate involving the size of the seventh exponent.

\emph{Second case: the seventh power breaks only the third alignment.}
On the seven columns the two real values, both third rows and the rotated fourth value have rank five.
The kernel of these rows is the kernel on the six, and the fourth derivative factor is nonzero on it by \eqref{eq:sv-16}.
So its zeros on the primary surface have area zero, and interior forces the fourth angular equation to vanish identically on that surface.
On the tangent with \(DP(z)=\alpha J_z\) and \(DP(y)=0\) the first bound in \eqref{eq:sv-19six} still applies.
The angular equation therefore gives \(|\Im(C_*\bar\alpha)|<10^{-1000}\), and so \(|\Im\alpha|>0.1\) by \eqref{eq:sv-phys}.

Now take the curve on the six columns defined by the two real equations, the two rotated real values and the divided difference at the third site.
It lies on the primary surface and has the parameter \(s=DE(y)/(\beta J_y)\), by \eqref{eq:sv-16}.
Here \(DP(z)=0\) and \(DP(y)=\beta J_y\).
Write \(U=[s]\log(u_3/z)\), \(c=D^2P(z)/J_z\) and \(M=|c|\).
We have \(A_P\le10^{20}\).
By \eqref{eq:sv-17six} and the analytic bounds, \(U\) and the first variation of the fixed-argument map at \(y\) are below \(10^{-2000}\).
So the first-order fourth angle condition forces \(|\Im\beta|<10^{-1900}\).

The elimination of the last pair at \(z\) gives
\begin{equation}\label{eq:sv-20six}
 \frac{(p-m)(l-m)}{10^9(m-n)}\varrho^{-m}\le M\le10^{22}(p-m)(l-m)\varrho^{-m},\qquad c/\alpha\in\R .
\end{equation}
Indeed at \(y\) apply \((D-n)/(m-n)\), which singles out the term of exponent \(m\).
The off-block error is bounded by \(10^{-1000}A_P\), both in the centered Euler equation and in the companion value equation.
The sum of the four off-block amplitudes is at most \(10^{-1000}A_P\), by the homogeneous real and upper solutions.
Together with the value equation this gives \(A_P\le3|c_m|r^m\).
The centered Euler equation then gives \(|c_m|r^m\ge|J_y|/(2(m-n))>1/(2(m-n))\).
Applying \((D-p)(D-l)\) at the double zero \(z\), each earlier term costs at most \(3(1+m-e)^2\varrho^{m-e}\) relative to the term of exponent \(m\).
This proves \eqref{eq:sv-20six}.

The second amplitudes satisfy
\[
 Q(z)=0,\qquad DQ(z)=-\Re U\,D^2P(z),\qquad DQ(y)=0,\qquad|Q(y)|\le2|J_y| ,
\]
by the divided difference at \(z\) for the second identity and the exact fourth value for the last bound.
Therefore \(A_Q\le10^{500}(1+m)^4\), by \eqref{eq:sv-16}, \eqref{eq:sv-18six} and \eqref{eq:sv-20six}, since \((p-m)(l-m)/g\le(p-m)(1+p-m)\) and \((1+p)^2\le(1+m)^2(1+p-m)^2\).
This keeps the factor \(\varrho^{p-m}\) on the apparently large term.

By Lemma~\ref{le:inverse-node} with zero first kick, stationarity in the third logarithmic chart gives
\[
 [s^2]\log(\hat Y_3/z)=[s^2]\log(u_3/z)+c\,(U-\Re U).
\]
The first relative displacement of the critical point is zero, so the only second-order terms in the derivative difference are \(DQ(z)/J_z+Uc\).
Transporting this point to the fourth baseline by \(S\), its second logarithmic coefficient is bounded by \(10^{-1900}M+10^{1000}(1+m)^4\).
The first relative variation of the fourth logarithmic curvature is \(-\bar c\) up to an error below \(10^{-1000}\).
Indeed the perturbed third critical point and its baseline have identical first motions, and \(F_3=(H_3-E)/q\), so the second spatial derivative contributes exactly this term, as in Step~5 of the proof of Theorem~\ref{th:inverse-third}.
All other first variations are controlled by \eqref{eq:sv-17six} and the inner estimates.

Lemma~\ref{le:inverse-node} at the fourth site now gives
\[
 [s^2]\Im\log(\tilde Y_4/y)=\tfrac12\Im(\beta\bar c)+\mathcal E,\qquad|\mathcal E|\le10^{-1800}M+10^{1100}(1+m)^4 .
\]
The direct terms use \(DQ(y)=0\), \(|D^2P(y)|\le10^{32}m^2\) by \eqref{eq:sv-16}, and the bound \(|a_3|<1000\) for the matched cubic ratio at the fourth site from Step~5 of the proof of Theorem~\ref{th:inverse-third}.
The main term has modulus above \(0.04M\), since \(\beta\) is within \(10^{-1900}\) of a real sign and \(|\Im\alpha|>0.1\).
By \eqref{eq:sv-20six}, \(m>10^6\) and \(-\log\varrho>0.05\), it exceeds the error.
This contradicts the fourth angular identity and proves the second case.
\end{proof}

When the first case occurs with five aligned powers instead of six, the rank-five test of Lemma~\ref{le:inverse-rankfive} leaves only boundedly many possibilities.
This is used in the proof of Theorem~\ref{th:inverse-four-count}.

\begin{proposition}\label{pr:inverse-aligned-five}
At four levels the four rotated value rows on any five powers aligned at both nonreal sites have a one-dimensional real kernel.
If \(P\ne0\) lies in that kernel, then \(DP(z)\ne0\), \(DP(y)\ne0\), and \((W_3(P),W_4(P))\ne(0,0)\).
Suppose two further powers break both alignments and a relation on the seven columns is supported on the two rotated imaginary rows.
If the seven powers have local scale interior, the relation annihilates the vector
\[
 \big(e^{-ia\theta_3}DP(z)W_3(P),\,e^{-ia\theta_4}DP(y)W_4(P)\big),
\]
where \(a\) is any retained power.
The number of such pairs of further powers is bounded independently of the five powers.
\end{proposition}

\begin{proof}
The gaps of the five powers exceed \(10^6\) by \eqref{eq:N3b}.
The two square matrices formed by the four value rows and one appended derivative row, \(D_z\) or \(D_y\), are invertible.
This follows from the midpoint rule \eqref{eq:N8} with block sizes \(1,1,1,2\) or \(1,1,2,1\) in the order \(v,u,y,z\).
So the kernel is a line, and \(DP(z)\ne0\ne DP(y)\) on it.
Normalize \(P\) with the first assignment and write \(B_\bullet\) for its block weights.
The maximum can occur only at \(z\), and \(|DP(z)|\ge0.98\,gB_z\), with \(g\) the final gap.
All earlier derivatives are bounded by \(10^4B_y\), by centering at the singleton exponent and \(x\exp(-0.013x/2)<100\), and \(L_P\le5B_y\).
Since \(B_y/B_z\le\exp(-0.05\cdot10^6/2)\), \eqref{eq:sv-vel} gives, with \(K_3=DP(z)/J_z\),
\[
 W_3(P)=\Im(K_3/2)+O(10^{-100}|K_3|),\qquad W_4(P)=\Im(C_*\overline{K_3})+O(10^{-100}|K_3|).
\]
Since \(C_*\) is not real, the two cannot both vanish.

If two further columns break both alignments and a relation is supported on the two rotated imaginary rows, the rank on the seven columns is five, and \(P\) extended by zeros lies in the kernel.
By Lemma~\ref{le:inverse-rankfive} and the paragraph after it, the relation annihilates the displayed vector, which is nonzero.
This fixes the line of the relation before either further exponent is chosen.
Both angles are rational, since the five powers are aligned at both sites.
For a fixed residue of a further exponent \(e\) modulo a common period of the two angles, its two rotated imaginary entries are fixed nonzero numbers times \(R^e\) and \(r^e\).
Their ratio determines \(e\), since \(R/r>1\).
There are finitely many residues, which proves the bound.
\end{proof}

\subsection{A necessary estimate for the top phases}\label{su:Bphases}

The next proposition is a necessary condition on every individual successful support.
It needs no rationality of the angles and no lower bound for any physical sine.
Let \(F_0(t;a,b)\) be the correction factor of \eqref{eq:R2} for the column \(e_3\), that is, with \(h=e_2-e_1\) and \(p=e_3-e_2\).
At the physical nodes put \(F_0(t)=F_0(t;u,v)\).
By \eqref{eq:R3}, \(\tfrac14<|F_0(y)|<40\) and \(|DF_0(y)|<16|F_0(y)|\).

\begin{proposition}\label{pr:inverse-phases}
At four levels let \(e_1<\cdots<e_7=H\), put \(g=\min(e_4-e_3,e_5-e_4)\), and
\[
 \Delta_4=\max_{4\le i<j\le7}\big|\sin\big((e_j-e_i)\theta_3\big)\big|,\qquad\Gamma=\Big|\Im\frac{(y/r)^{e_4-e_3}}{F_0(y)}\Big| .
\]
There are absolute constants \(c,C>0\) such that every support with local scale interior satisfies
\[
 \max(\Gamma,\Delta_4)\le CH^Ce^{-cg} .
\]
\end{proposition}

Only the two gaps adjacent to the fourth power are tested.
No value of \(c\) or \(C\) is asserted.

Proposition~\ref{pr:inverse-phases} supplies the simultaneous sine estimates.
The common fraction follows by the elementary integer cross-product argument.

\begin{corollary}\label{co:inverse-fraction}
There is \(C'\) such that if \(g\ge C'\log(2H)\) on a successful support, then the gaps \(e_5-e_4,e_6-e_5,e_7-e_6\) are multiples of one positive integer \(q\), with \(\theta_3=\pi p/q+\delta\), \(\gcd(p,q)=1\) and \(|\delta|\le CH^Ce^{-cg}\).
If \(\theta_3/\pi\) is rational, the top four powers are then aligned at the third site for all sufficiently large \(H\).
Moreover
\[
  |\sin((e_4-e_3)\theta_4)|
       \le C H^C e^{-cg}+1240(0.49)^{e_3-e_2}.
\]
\end{corollary}

\begin{proof}
Let \(g_i\) be the three gaps and \(p_i\) the nearest integer to \(g_i\theta_3/\pi\).
Since \(|\sin x|\ge2\operatorname{dist}(x/\pi,\mathbb Z)\), the proposition gives \(|g_i\theta_3/\pi-p_i|\le\Delta_4/2\).
The integer \(g_ip_k-g_kp_i\) has modulus at most \(H\Delta_4<1\), so it vanishes.
So all \(p_i/g_i\) are one fraction \(p/q\) in lowest terms, \(q\) divides each \(g_i\), and \(|\delta|\le\pi\Delta_4/(2q)\).
If \(\theta_3/\pi\) is rational, a nonzero sine of a multiple of \(\theta_3\) has a fixed positive lower bound, so \(\Delta_4=0\) for large \(H\).
For the last assertion put \(A=(y/r)^{e_4-e_3}\) and \(F=F_0(y)\).
Then \(|A|=1\) and \(|\Im A|=|\sin((e_4-e_3)\theta_4)|\).
Since \(A=A/F+(F-1)A/F\) and \(|\Im(A/F)|=\Gamma\), we get \(|\Im A|\le\Gamma+|F-1|/|F|\).
By \eqref{eq:R4}, \(|F-1|\le310(0.49)^{e_3-e_2}\), and \(|F|>\tfrac14\).
So \(|\Im A|\le\Gamma+1240(0.49)^{e_3-e_2}\), and the proposition bounds \(\Gamma\).
\end{proof}

The proof compares the actual equations with a system in which every exponentially small term is dropped, but the matched baseline and the matched transport are kept exactly.
In this comparison system a free amplitude cancels from the fourth equation, and two reality conditions remain.
They are incompatible by the following lemma.

\begin{lemma}\label{le:inverse-vdm}
Let \(X_4,\ldots,X_7\) be distinct complex numbers, let \(a=(a_i)\) and \(b=(b_i)\) be independent vectors in \(\C^4\) with \((a_i,b_i)\ne(0,0)\) for every \(i\), and suppose \(Xb=Aa+Bb\) for scalars \(A,B\), where \(Xb=(X_ib_i)\).
Let \(\kappa\ne0\) and \(\kappa'\) be scalars.
Then the four vectors \(a,\ b,\ Xa,\ X^2(\kappa a+\kappa'b)\) are independent.
\end{lemma}

\begin{proof}
If \(A\ne0\), every \(b_i\) is nonzero, since \(b_i=0\) would give \(a_i=0\), and \(a_i=(X_i-B)b_i/A\).
Divide the columns by \(b_i\).
The rows become polynomials in \(X_i\) of degrees \(1,0,2,3\), with cubic leading coefficient \(\kappa/A\ne0\), and the Vandermonde determinant is nonzero.
After column scaling this is the ordinary Vandermonde determinant; see \cite{FrobergShapiro} for the generalized Vandermonde framework.
If \(A=0\), then \((X_i-B)b_i=0\), so \(b\) is supported on one column, since the \(X_i\) are distinct and \(b\ne0\).
Expand along the row \(b\).
On the other three columns \(a_i\ne0\), and after division by \(a_i\) the rows \(a,Xa,\kappa X^2a\) have degrees \(0,1,2\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:inverse-phases}]
Bounded \(g\) is absorbed into the constant, so let \(g\ge1000\).
In this proof a quantity \(O(H^ae^{-c_0g})\) with absolute \(a,c_0>0\) is called small.

\emph{Step 1: the comparison system.}
Use the basis \((t/R)^{e_i}\).
Eliminate the two real equations exactly at the moving nodes \(a,b\), as in \eqref{eq:R2}, so that column \(i\ge3\) is replaced by \((t/R)^{e_i}F^{(i)}(t;a,b)\), with \(F^{(3)}=F_0\).
The node equations have identity Jacobian in the trial nodes at zero amplitude, so the actual nodes are recovered recursively.
Write the defect as
\[
 E=H^{-2}\Big(\varrho^{e_4-e_3}c_3(t/R)^{e_3}F^{(3)}+\sum_{i\ge4}c_i(t/R)^{e_i}F^{(i)}\Big),
\]
and put \(X_i=e_i/H\), \(\xi_i=(z/R)^{e_i}/J_z\) and \(\eta_i=(y/r)^{e_i}\).
Each fixed-order jet of the corrected defect on \(\mathbb D_5\) is small, since the corrected column has norm at most \(10^3(5/R)^{e_i}\) there, and differentiation in the trial nodes costs fixed powers of \(H\) because \(1-|v/u|^{e_2-e_1}>0.013\).
Put \(w=H\log(\hat Y_3/z)\), and keep the matched baseline and the matched transport exactly:
\[
 \mathcal J(w)=\frac{H^2}{J_z}\,\mathcal G_3(w/H)=\frac{w^2}2+jw^3+\cdots,\qquad\mathcal T(w)=H\log\frac{\Psi(\bar ze^{\bar w/H})}y=C_*\bar w+\cdots,
\]
where \(\Psi\) is the matched local inverse of \(S_*\) taking \(\bar z\) to \(y\).
By \eqref{eq:sv-J1}, \(j=\kappa_1/(2H)\), so \(|\Im j|>0.75/H\), and the higher coefficients of \(\mathcal J\) and \(\mathcal T\) are \(O(1/H)\).
Put \(\Phi(\tau)=F_0(ye^{\tau/H})\), so that \(\Phi(0)=F_0(y)\) and the logarithmic coefficients of \(\Phi\) are \(\varphi_1=D\log F_0(y)/H\), \(\varphi_2=O(H^{-2})\), and so on.
The comparison system is
\begin{equation}\label{eq:sv-comp}
\begin{gathered}
 \mathcal J'(w)=\sum_{i=4}^7X_i\xi_ic_ie^{X_iw},\qquad\mathcal J(w)=\sum_{i=4}^7\xi_ic_ie^{X_iw},\\
 c_3\eta_3e^{X_3\mathcal T(w)}\Phi(\mathcal T(w))+c_4\eta_4e^{X_4\mathcal T(w)}=0,
\end{gathered}
\end{equation}
together with the reflected equations, in which coefficients are conjugated and the reflected logarithmic variable is independent after complexification.
The first line is stationarity and the zero critical difference at the third site.
In the logarithmic variable \(w/H\), multiply the centered baseline minus the defect by \(H^2/J_z\).
The baseline becomes \(\mathcal J\), the derivative of stationarity in \(w\) has constant term one, and the corrections to the four top columns at \(z\) are small by \eqref{eq:R4}, as is the whole third column there.
At the fourth site divide by \(H^{-2}\varrho^{e_4}\).
Columns five to seven and the correction to column four contribute small terms, while the correction to column three is kept exactly as \(\Phi\).
The fourth node satisfies \(H\log(\tilde Y_4/y)=\mathcal T(w)+\)small.
Indeed the baseline center obeys this rule by inversion of \(S\), with small changes of the map, and the difference between the node and its baseline center contains a direct fourth defect factor, which is small even at its two assigned columns because of the factor \(\varrho^{e_4}\).
All fixed Taylor coefficients of the charts and of the critical and signed-node constructions grow at most polynomially in \(H\).
Consequently, after eliminating \(w\) by stationarity, the jets through order five in the amplitudes of the actual equations differ from those of \eqref{eq:sv-comp} by small quantities.

\emph{Step 2: primary graphs and the residual.}
The amplitudes are \(c_3,\ldots,c_7\).
Choose a pair \(\{a,b\}\subset\{4,\ldots,7\}\) realizing \(\Delta_4\).
The primary equations are the two real components of the third value, solved for \(c_a,c_b\), and one real projection \(\pi_1\) of the fourth equation, solved for \(c_3\).
Their pivot determinant \(\delta_{\rm piv}\) is a fixed nonzero multiple of \(|J_z|^{-2}|F_0(y)|\Delta_4\).
If \(\Delta_4=0\) there is nothing to prove.
Let \(\pi_2\) be the other projection of the fourth equation.
On a successful support \(\pi_2\) vanishes identically on the actual primary graph, by the area argument, unless the actual pivot determinant is below \(\delta_{\rm piv}/2\), in which case \(\Delta_4\) is already small.
The jets through degree five of the comparison graph are rational in the parameters, with denominators powers of \(\delta_{\rm piv}\), by successive solution with the same linear matrix.
The same holds for the actual jets.
Hence the coefficients through degree five of the comparison residual \(\pi_2\) on the comparison graph are bounded by \(C_1H^{a_1}\delta_{\rm piv}^{-a_1}e^{-c_0g}\).

\emph{Step 3: the comparison residual cannot vanish.}
We show that the comparison residual cannot vanish through degree five when certain explicit quantities are nonzero.
Write \(M_k(P)=\sum_{i=4}^7X_i^k\xi_iP_i\) for a vector \(P\) of top amplitudes.
Along a curve in the comparison graph with tangent \(P\) and second coefficient \(Q\), the first line of \eqref{eq:sv-comp} gives
\begin{equation}\label{eq:sv-moments}
 \begin{gathered}M_0(P)=0,\qquad w_1=M_1(P),\qquad M_0(Q)=-\tfrac12M_1(P)^2,\\ w_2=M_1(Q)+M_1(P)M_2(P)-3jM_1(P)^2 .\end{gathered}
\end{equation}
The tangent vectors \(P\) form the plane \(K_0=\ker M_0\) in \(\R^4\).

Suppose first that \(4\notin\{a,b\}\), so that \(c_4\) is a free coordinate.
If the residual vanishes through degree five, the whole fourth equation vanishes through degree five.
Divide it by the unit \(\eta_3e^{X_3\mathcal T}\Phi(\mathcal T)\), and put \(\rho_{43}=\eta_4/(\eta_3\Phi(0))\).
Since \(c_3\) and \(c_4\) are real, the imaginary part is \(c_4\Im\big(\rho_{43}e^{(X_4-X_3)\mathcal T}\Phi(0)/\Phi(\mathcal T)\big)\).
The free variable \(c_4\) cancels in the integral domain of series, so the imaginary part of \(\rho_{43}\exp\big(\vartheta_1\mathcal T+\vartheta_2\mathcal T^2+\cdots\big)\) vanishes through degree four, with \(\vartheta_1=X_4-X_3-\varphi_1\).
In degree zero this says that \(\rho_{43}\) is real.
In degree one, with \(\mu=\vartheta_1C_*\) and \(\lambda_0=1/\bar\mu\), it says that \(t_1=w_1/\lambda_0=\bar\mu w_1\) is real.
In degree two it says that \(\Im(w_2/\lambda_0)=\kappa''t_1^2\) for a fixed real \(\kappa''\), since \(\mathcal T\) and \(\log\Phi\) have fixed coefficients and \(\overline{w_1}=\overline{\lambda_0}t_1\).
Put \(\xi_i/\lambda_0=a_i+ib_i\).
Then \(w_1/\lambda_0\) is real for every \(P\in K_0=\ker(a,b)\), which means \(Xb=Aa+Bb\) for real \(A,B\).
By \eqref{eq:sv-moments}, \(\Im(M_1(Q)/\lambda_0)=A\Re(M_0(Q)/\lambda_0)+B\Im(M_0(Q)/\lambda_0)\) is a fixed real multiple of \((w_1/\lambda_0)^2\), and so is \(\Im(3jM_1(P)^2/\lambda_0)\).
The second reality condition therefore reads
\[
 (Xa\cdot P)\Big(X^2(\Im\lambda_0\,a+\Re\lambda_0\,b)\cdot P+c_0\,Xa\cdot P\Big)=0\qquad(P\in K_0)
\]
for a fixed real \(c_0\), where \(Xa\cdot P=\Re(M_1(P)/\lambda_0)\).
By Lemma~\ref{le:inverse-vdm} with \(\kappa=\Im\lambda_0\ne0\), neither factor vanishes on \(K_0\), and the product of two nonzero linear forms on a plane is nonzero.

Suppose next that \(4\in\{a,b\}\).
We claim that \(c_4\) has order at most three on the comparison graph.
Otherwise, through degree three the third equations hold with only the last three amplitudes.
At first order the tangent plane has \(c_4=0\) and lies in the kernel of the value rows on the columns five to seven, so \(\xi_5,\xi_6,\xi_7\) lie on one real line, \(\xi_i=\xi r_i\) with real \(r_i\ne0\).
Choose a real tangent with \(\sum r_ic_i=0\) and \(L_1=\sum X_ir_ic_i\ne0\), which is possible because the \(X_i\) are distinct.
Then \(w_1=\xi L_1\), and the quadratic value equation forces \(\xi^2L_1^2\) into \(\xi\R\), so \(\xi\) is real.
In the cubic value equation the terms involving \(w_2\) cancel, since the first-order stationarity gives \(w_1=\sum X_i\xi_iA_i'(0)\) along the curve with amplitudes \(A_i(s)\).
All remaining cubic terms are real except \(jw_1^3\), and \(\Im j\ne0\).
This proves the claim.
If a power series of order at most three times a series vanishes through degree five, the second series vanishes through degree two.
So the same two reality conditions follow, and the same contradiction.

\emph{Step 4: the polynomial identity.}
Treat the real and imaginary parts of all parameters of \eqref{eq:sv-comp} as variables: the \(X_i\), the \(\xi_i\), \(\eta_3,\eta_4\), \(\Phi(0)\), and the Taylor coefficients of \(\mathcal J\), \(\mathcal T\) and \(\log\Phi\) needed through degree five.
Impose the constraints \(|\eta_i|^2=1\) and \(|\xi_i|^2=|J_z|^{-2}\).
Clear the denominators of the residual coefficients and call the resulting polynomials \(f_\nu\).
Let \(D_*\) be the product of \(\delta_{\rm piv}\), \(\Im\mu\), \(|\mu|^2\), \(|\Phi(0)|^2\), \(\Im j\) and the differences \(X_i-X_k\), \(3\le i<k\le7\).
Step~3 shows that \(D_*=0\) on the real zero set of the \(f_\nu\) and the constraints.
The same implication holds on the complex zero set.
To see this, complexify the real coordinate identities, representing \(\zeta=a+ib\) by the pair \((a+ib,a-ib)\) with componentwise multiplication, so that coefficient conjugation exchanges the two components.
The constraints make \(\eta_i\) and \(\xi_i\) units in this algebra, and a vanishing imaginary part means equal components.
The division by the free variable and the comparison of coefficients are done componentwise, while the Vandermonde arguments and the absence of zero divisors are applied over the scalar field \(\C\).
A pair \((a_i,b_i)\) cannot be \((0,0)\) because \(\xi_i\) is a unit.
By the Nullstellensatz, \(D_*^q\) lies in the ideal generated by the \(f_\nu\) and the constraints for some \(q\).
All variables are bounded at the actual comparison data, so evaluating this fixed identity bounds \(|D_*|^q\) by a constant times the largest \(|f_\nu|\), which is at most \(C_1H^{a_1}e^{-c_0g}\) by Step~2.
On the other hand \(|D_*|\ge c_2\Delta_4H^{-12}\).
Indeed the exponents are distinct integers, \(|\Im j|>0.75/H\), \(|\Phi(0)|>1/4\), and \(\mu=\vartheta_1C_*\) has \(|\vartheta_1|\ge0.98(e_4-e_3)/H\) and an argument within \(0.02\) of that of \(C_*\), since \(|D\log F_0(y)|<16\) and \(g\ge1000\).
Taking a fixed root proves the bound for \(\Delta_4\).

\emph{Step 5: the fourth phase.}
By the bound for \(\Delta_4\), the four third-site phases may be replaced by signed copies of \(\xi=\xi_4\) at an additional small cost in every fixed jet, since unit vectors with sine at most \(\Delta_4\) agree up to sign within \(2\Delta_4\).
If \(\Gamma\ne0\), take the two projections of the fourth equation as pivots for \(c_3,c_4\), and the real projection of the third value along \(\xi\) as pivot for one of \(c_5,c_6,c_7\).
After complexification, divide both components by the unit phase \(\xi\) in the pair algebra, and take their arithmetic mean as the real projection.
The pivot determinant is a fixed multiple of \(\Gamma|F_0(y)|^2\).
On the comparison graph \(c_3\) and \(c_4\) vanish identically, since the two fourth equations are homogeneous in them with a matrix invertible at zero.
The remaining residual is the imaginary part of the third value divided by \(\xi\).
It cannot vanish through degree three, by the quadratic and cubic argument of Step~3 with the common line now given.
With the determinant of the fourth pair and \(\Im j\) in the product \(D_*\), Step~4 bounds \(\Gamma\) in the same way.
\end{proof}

\subsection{Proof of Theorem~\ref{th:inverse-log-spacing}}\label{su:Blog}

The proof uses two auxiliary results.
The first controls rank loss when the third angle is irrational.

The finite-coset input is the application of Evertse, Schlickewei and Schmidt \cite{ESS} explained in the proof of Theorem~\ref{th:rankloss}.
The new conclusion here identifies the fourth-site alignment from the physical radii and the irrational third-site angle.

\begin{proposition}\label{pr:inverse-upper-rank}
If \(\theta_3/\pi\) is irrational, there exists \(G\) such that rank loss on seven powers at four levels, with \(\min_{3\le i\le6}(e_{i+1}-e_i)\ge G\), implies alignment at the fourth site.
\end{proposition}

\begin{proof}
If this fails, take rank-loss tuples whose gaps \(3\) to \(6\) tend to infinity.
By the coset argument of the proof of Theorem~\ref{th:rankloss}, infinitely many of them lie in one coset of the rank-loss set.
Pass to a subsequence on which each of the first two gaps is constant or strictly increasing and the other four are strictly increasing.
A multiple of the difference of two tuples is a direction with slopes \(\lambda_1\le\lambda_2\le\lambda_3<\lambda_4<\cdots<\lambda_7\), and all six-row minors vanish on the integer ray from the chosen tuple.
A common translation of the slopes does not matter.
Pass to a multiple that fixes the real signs and the phases at rational angles.

Take the columns \(1,2,4,5,6,7\).
In the sorted leading assignment, as in Part~3 of the proof of Theorem~\ref{th:rankloss}, the two real rows receive the first two columns, the two fourth rows receive \(4,5\), and the third rows receive \(6,7\).
A tie between the first two slopes is harmless, since their real determinant divided by the sorted modulus product stays above \(1-|v|/u>0\).
If the fourth angle is irrational, recurrence to the initial phases along the ray keeps both sine factors away from zero, a contradiction.
So the fourth angle is rational.
The color of a column \(e\) at a site \(j\) is the real line \(\R Y_j^e\) in \(\mathbb C\), equivalently \(e\theta_j\) modulo \(\pi\).
Two columns have the same color at \(j\) when their two real rows there are proportional.
The fourth color is the color at \(j=4\).
The colors at the fourth site are fixed along the ray.

Let \(V\) be the real matrix of the four rows at \(v,u,y,\bar y\), with real and imaginary parts at the pair.
On the columns \(4,5,6\) it has rank at least three, by the sorted assignment to \(v,u,y\).
Suppose \(V\) has rank three on the first six columns throughout the ray.
The minors on the columns \(1,2,i,j\) with \(4\le i<j\le6\) then vanish, and dominance forces a common fourth color on \(4,5,6\).
So the rotated imaginary row at \(y\) is a combination of the other three rows on the first six columns, and it vanishes on \(4,5,6\), where those rows are independent.
Hence it vanishes on the first six columns.
The rows \(v,u,y,z,\bar z\) have rank five on the first six somewhere on the ray, by the columns \(1,2,4,5,6\) and recurrence at \(z\).
So the same fourth color is forced on the seventh column.

Otherwise \(V\) has rank four on the first six columns at all large ray indices, since a nonzero minor is a finite sum of fixed coefficients times positive real bases to the power of the index, and its largest surviving base dominates.
Put \(I=\{i:\lambda_i=\lambda_1\}\subset\{1,2,3\}\).
In each six-row minor use the complex rows \(z,\bar z\), and keep the terms that assign \(z\) to column seven and \(\bar z\) to a column of \(I\).
These are exactly the terms of frequency \((\lambda_7-\lambda_1)\theta_3\) modulo \(2\pi\), by irrationality, and distinct complex bases separate by Vandermonde's identity.
So their sum vanishes identically.
Using the minors formed by any five of the first six columns and the seventh, this says that the row \(\psi\) with entries \(\bar z^{e_i}\) on \(I\) and zero elsewhere lies, on the first six columns, in the complex row span of \(V\).
The coefficients of this combination annihilate the columns \(4,5,6\), so they are a complex multiple of one real vector.
Hence the nonzero entries of \(\psi\) have one phase modulo \(\pi\), which is impossible if \(|I|>1\).
If \(I=\{1\}\), the real vector annihilates the columns \(2\) to \(6\), so \(V\) has rank three there.
The argument of the previous paragraph, with \(2,3\) in place of \(1,2\), puts one fourth color on the columns \(2\) to \(6\).
The rows \(v,u,y,z,\bar z\) are independent there somewhere on the ray, which forces this color on both outside columns.
In all cases the colors are fixed along the ray, so the conclusion holds at the original tuple.
\end{proof}

The second auxiliary result concerns equal absolute sines in geometric progression.

\begin{lemma}\label{le:inverse-cyclotomic-sine}
Let \(0<\rho<0.945\), let \(\theta,\psi\) be rational multiples of \(\pi\), and let \(a<b<c\) be integers with \(c-b>10^5\).
If the three numbers \(\rho^j|\sin(j\theta+\psi)|\), \(j=a,b,c\), are positive, they cannot all be equal.
\end{lemma}

\begin{proof}
Suppose they are equal.
For \(|\xi|=1\) put \(S(\xi)=(2-\xi-\xi^{-1})/4\), so that \(S(e^{i\phi})=\sin^2(\phi/2)\).
Let \(\xi_a,\beta,\xi_c\) be the roots of unity \(e^{2i(j\theta+\psi)}\) for \(j=a,b,c\).
Eliminating \(\rho\) gives
\[
 S(\beta)^{c-a}=S(\xi_a)^{c-b}S(\xi_c)^{b-a}.
\]
This identity between roots of unity holds in every conjugate under the Galois group of a cyclotomic field containing them, and \(S\) takes values in \([0,1]\) at roots of unity.
So for every conjugation \(\sigma\), \(S(\sigma\beta)=S(\sigma\xi_a)^{w_a}S(\sigma\xi_c)^{w_c}\) with weights \(w_a=(c-b)/(c-a)\) and \(w_c=(b-a)/(c-a)\).
The endpoint \(\xi\) of larger weight, which does not depend on \(\sigma\), therefore satisfies \(S(\sigma\xi)\ge S(\sigma\beta)^2\).
The middle sine is at most \(\rho^{c-b}<0.945^{100000}<10^{-100}\).
Since \(\sin(\pi/n)\ge2/n\) for \(n\ge2\), the order \(m\) of \(\beta\) exceeds \(10^{100}\).
Neither endpoint is \(\beta^{\pm1}\), by the strict inequalities among the three powers of \(\rho\).

The endpoint \(\xi\) is not \(-1\).
For a root of unity of order \(n\ge2\), the geometric mean of \(|1-\xi'|\) over its conjugates is \(\Phi_n(1)^{1/\varphi(n)}\), which lies between \(1\) and \(n^{1/\varphi(n)}\), by factoring \((X^n-1)/(X-1)\) at \(1\).
For \(\beta\) the upper bound is below \(\sqrt2\), since \(\varphi(n)\ge\sqrt{n/2}\).
If \(\xi=-1\), then \(S(\sigma\xi)=1\), and the geometric mean over conjugates of \(S(\sigma\beta)\), which is below \(1/2\), would equal that of \(S(\sigma\xi')^{w'}\) for the other endpoint \(\xi'\ne1\) and its weight \(w'\le1/2\), which is at least \(1/2\).
This is impossible.

Let \(\mathbb E\) denote the average over the Galois group.
A root of unity of order \(n\) averages to \(\mu(n)/\varphi(n)\), where \(\mu\) is the M\"obius function, by inclusion and exclusion on the primitive roots.
For \(n>2\cdot10^6\) this has modulus below \(0.001\).
Put \(\mathcal D=S(\beta)^4\cdot4^4/\binom84\).
Its Laurent coefficients at \(\beta^j\), \(-4\le j\le4\), are \(c_j=(-1)^j\binom8{4+j}/\binom84\), with absolute sum below four.
The constant term of \(\mathcal DS(\beta)^2\) is \(33/40\), and its coefficient norm is below four.
Every nonconstant power of \(\beta\) occurring here has order at least \(m/6\).
Since \(\mathcal D\ge0\) and \(\Re\sigma\xi=1-2S(\sigma\xi)\le1-2S(\sigma\beta)^2\),
\[
 \mathbb E(\mathcal D\,\Re\xi)\le\mathbb E\mathcal D-2\,\mathbb E(\mathcal DS(\beta)^2)\le-\tfrac{13}{20}+0.012 .
\]
On the other hand \(\mathcal D\Re\xi=\Re\sum_jc_j\xi\beta^j\).
Among the roots \(\xi\beta^j\), \(|j|\le4\), at most one has order at most \(2\cdot10^6\), since otherwise \(m\le8(2\cdot10^6)^2\).
If the exceptional one is \(j=0\), its mean has modulus at most \(1/2\), because \(\xi\ne\pm1\).
At \(j=\pm1\) the root is not \(1\), its coefficient is negative, and the contribution is at least \(-|c_1|/2\), since the root of order two has negative mean.
All other \(|c_j|\) are at most \(2/5\).
So the average is at least \(-1/2-0.004\), a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:inverse-log-spacing}]
Suppose the theorem fails.
Then there is a sequence of successful supports with \(g_*/\log(2H)\to\infty\), where \(g_*\) is the minimum of the first four gaps.
We use the following notation for comparisons along the sequence, after passing to subsequences.
Write \(\alpha_1\preceq\alpha_2\) if \(|\alpha_1|\le H^{C}|\alpha_2|\) eventually for some fixed \(C\), \(\alpha_1\asymp\alpha_2\) if both \(\alpha_1\preceq\alpha_2\) and \(\alpha_2\preceq\alpha_1\), and \(\alpha_1\prec\alpha_2\) if \(|\alpha_1|/|\alpha_2|\) tends to zero faster than every inverse power of \(H\).
Write \(o_*(\alpha)\) for a quantity \(\prec\alpha\) and \(O_*(\alpha)\) for one \(\preceq\alpha\), with zero errors for zero scales.
These are applied to coefficient norms of fixed jets.
For a finite list of ratios one may pass to limits of their logarithms divided by \(\log H\), treating zeros separately.

By Proposition~\ref{pr:inverse-phases} and Corollary~\ref{co:inverse-fraction}, the gaps among the top four powers are multiples of one \(q\), with \(\theta_3=\pi p/q+\delta\) and \(\delta\prec1\).
By Theorem~\ref{th:inverse-third}, the support is not aligned at the third site.
Since interior requires rank loss by Lemma~\ref{le:fullrank}, the observation differential has rank at most five.

\emph{Step 1: an irrational third angle gives alignment at the fourth site.}
If \(\theta_3/\pi\) is irrational, then \(q\to\infty\) along the sequence, so the last two gaps tend to infinity, and \(\delta\ne0\).
Proposition~\ref{pr:inverse-upper-rank} shows that the support is aligned at \(y\).

\emph{Step 2: the derivative branch at the fourth site.}
In the situation of Step~1 we show that the two real values, the rotated value and Euler derivative at \(y\), and both rows at \(z\) are independent.
Then the derivative branch at \(y\) lies in a curve, and only the angular branch can carry interior.
Eliminate the rows \(v,u,y,D_y\) with the columns one to four, in the basis \((t/R)^{e_i}\).
For an incoming column \(i\in\{5,6,7\}\) let \(A_{ki}\) be the coefficient of column \(k\le4\) in this elimination, and put
\[
 B_{ki}=\prod_{l=k}^4(r_l/R)^{e_l'-e_l},\qquad(r_1,r_2,r_3,r_4)=(|v|,u,r,r),\qquad e_l'=e_{l+1}\ (l<4),\ e_4'=e_i .
\]
Then
\begin{equation}\label{eq:sv-Aki}
 |A_{ki}|=(1+o_*(1))B_{ki}\frac{e_i-e_4}{e_4-e_3}\quad(k\le3),\qquad|A_{4i}|=(1+o_*(1))B_{4i}\frac{e_i-e_3}{e_4-e_3},
\end{equation}
with \(B_{4i}=\varrho^{e_i-e_4}\).
Indeed, in each four-column determinant ordered by exponent, the leading assignment puts the last two columns at \(y\), whose rotated value and Euler derivative have determinant equal in modulus to their exponent gap times their two modulus factors.
In the numerator for \(A_{ki}\) this pair is \(4,i\) for \(k\le3\) and \(3,i\) for \(k=4\).
All exchanges between different radii cost \(o_*(1)\), since only the first four gaps and one incoming column are involved, and Cramer's rule gives \eqref{eq:sv-Aki} by telescoping the products.

Rotate and sign the corrected third entries of the columns five to seven so that the uncorrected entries become \(e^{ie_i\delta}\).
Their arguments are \(e_i\delta+\epsilon_i\).
Suppose some column is not congruent to \(e_4\) modulo \(q\), and let \(k_0\le3\) be the last such column, with phase \(\phi_{k_0}=(e_{k_0}-e_4)\pi p/q\).
Put \(b_i=|A_{k_0i}\sin\phi_{k_0}|>0\).
Then \(\big||\epsilon_i|-b_i\big|\le o_*(b_i)+o_*(|\delta|)\).
The earlier noncongruent contributions are relatively \(o_*(1)\), by the first three gaps and \(|\sin\phi_{k_0}|\ge2/q\ge2/H\), and the congruent corrections cost \(o_*(|\delta|)\), by the fourth gap.
By \eqref{eq:sv-Aki}, \(b_i/b_5\le2(1+e_i-e_5)\varrho^{e_i-e_5}\) for \(i=6,7\), and likewise \(b_7/b_6\le2(1+e_7-e_6)\varrho^{e_7-e_6}\).
Real collinearity of the three corrected entries would make the three arguments equal.
Comparing six and seven gives \(|\delta|\le4b_6/(e_7-e_6)\), and comparing five and six then gives \(b_5\le10(1+e_6-e_5)b_6\).
This is impossible, since \(e_6-e_5\to\infty\).
If every column is congruent, the errors are \(o_*(|\delta|)\), and equality of the arguments \(e_i\delta+o_*(\delta)\) is impossible.
This proves the required rank six.

\emph{Step 3: the angular branch, setup.}
We keep the situation of Step~1 and use the notation \(\delta,p,q\) there.
Write
\[
 E(t)=\sum_{i=1}^7s_ic_i(t/R)^{e_i},\qquad s_i=\pm1,
\]
and choose the signs, with \(s_4=1\), so that the evaluations at \(z\) divided by \(J_z\) have coefficients \(\alpha\exp(i\phi_i+ie_i\delta)\).
Here \(\alpha=\exp(ie_4\pi p/q)/J_z\) divided by its modulus, \(\phi_i=0\) on the columns congruent to \(e_4\) modulo \(q\), and \(\phi_i=(e_i-e_4)\pi p/q\) modulo \(2\pi\) on the others, with the chosen sign.
At \(y\) the evaluations divided by \(2J_y\) are \(\gamma\epsilon_i\varrho^{e_i}\) with \(\epsilon_i=\pm1\), \(\epsilon_4=1\), and \(\gamma\) of fixed phase and modulus after passing to a subsequence, since \(\theta_4/\pi\) is rational.
The primary equations are the three smaller moving values, with the rotated real projection at \(y\), and \(\Re\mathcal G=0\), where
\[
 \mathcal G=\frac{E(\hat Y_3)-H_3(\hat Y_3)+H_3(u_3)}{\alpha J_z},\qquad\mathcal W=\Im\log(\tilde Y_4/y),
\]
and \(u_3\) is the actual third baseline center.
The remaining third equation is \(\mathcal F=\Im\mathcal G\).
Coordinates on the primary graph are
\[
 x=c_4,\qquad P=\Re\frac{DE(z)}{\alpha J_z},\qquad Y=\Re\frac{D^2E(z)}{\alpha J_z}.
\]
These are fixed linear functionals of the amplitudes, also at second order.
Interior on the angular branch at \(y\) requires \(\mathcal W\) to vanish on \(\{\mathcal F=0\}\).
If \(\mathcal F_1=d\mathcal F(0)\ne0\), analytic division in a coordinate \(\mathcal F\) gives, with subscripts for homogeneous parts,
\begin{equation}\label{eq:sv-W1}
 \mathcal W_1=f\mathcal F_1,\qquad\mathcal W_2|_{\ker\mathcal F_1}=f\mathcal F_2|_{\ker\mathcal F_1}
\end{equation}
for one real number \(f\).

Put \(d_i=\prod_{k=i}^3(r_k/R)^{e_{k+1}-e_k}\) for \(i\le3\), with \((r_1,r_2,r_3)=(|v|,u,r)\), and \(d_i=1\) for \(i\ge4\).
Divide each of the first three amplitudes by \(d_i\), and each smaller equation by \(d_i(r_i/R)^{e_i}\) after a constant rotation.
At \(E=0\) row \(i\le3\) then has terms of modulus one in the columns \(i,i+1\), and all others are \(o_*(1)\), by the successive ratios.
So in the linear solution each \(c_i/d_i\), \(i\le3\), is \(\pm x+o_*(1)\) on the last four columns.
On the columns five to seven the rows of \(\Re\mathcal G,P,Y\) after this substitution are \(1,e_i,e_i^2\) up to \(o_*(1)\), with Vandermonde determinant of modulus at least one.
So the graph exists, and its linear coefficients in the scaled basis are \(O_*(1)\).

Let \(B\) be the exact coefficient of \(x\) in \(\mathcal F_1\) coming from the last noncongruent column \(k_0\le3\) through \(c_{k_0}\), and \(B=0\) if there is none.
Its size is between \(d_{k_0}/H\) and \(2d_{k_0}\), since the nonzero sine is at least \(2/q\) and the sorted three-row determinant dominates.
Put \(\nu=\varrho^{e_4}\) and \(\sigma=\varrho^{e_4-e_3}(u/R)^{e_3}\).
These are, up to powers of \(H\), the direct fourth derivative and the preceding baseline motion reaching the third site.
They satisfy \(\sigma/\nu=(u/r)^{e_3}\prec1\) and
\[
 \frac{d_{k_0}}{\sigma\nu}\ge\frac{d_1}{\sigma\nu}=(R/u)^{e_1}(|v|/u)^{e_2-e_1}\varrho^{-e_4}\ge(0.985/0.945)^{e_4},
\]
so a nonzero \(B\) satisfies \(B\succ\sigma\nu\).

Write \(a=\Re\alpha\), \(b=\Im\alpha\), \(l+ik=C_*\bar\alpha\) and \(h=\Im\gamma\).
On the graph put \(Z=DE(z)/(\alpha J_z)\) and \(U=\dot u_3/z\) for a tangent.
With signed real numbers \(n\asymp\nu\) and \(s\asymp\sigma\), the linear parts are
\begin{equation}\label{eq:sv-lin}
\begin{aligned}
 \mathcal F_1&=\delta P+Bx+o_*(B)+O_*(|\delta|^3),\qquad Z_1=P+i\big\{\delta Y+O_*(|B|+|\delta|^3)\big\},\\
 U&=L_*sx+o_*(\sigma),\qquad\Big[\frac{DE(y)}{2J_y}\Big]_1=\gamma\big(nx+o_*(\nu)\big),\\
 \mathcal W_1&=kP-l\delta Y+hnx+\Im(C_*\overline{L_*})sx+o_*(|h|\nu+\sigma)+O_*(|B|+|\delta|^3),
\end{aligned}
\end{equation}
where the error multiplying \(\gamma\) is real.
For \(\mathcal F_1\) and \(Z_1\) subtract \(\delta\) times the next real Euler moment and use \(\sin t-t\cos t=O(t^3)\) on the congruent columns.
For \(n\) subtract \(e_3E(y)\), which gives \(n=(e_4-e_3)\varrho^{e_4}\) up to a relative \(o_*(1)\).
At \(u\) subtract \(e_2E(u)\): the surviving third term of \(DE(u)\) is \(\pm(e_3-e_2)\sigma x+o_*(\sigma)\).
At \(v\) the whole derivative is \(o_*(\sigma)\) by the first radial separation, and the norm on the disk of radius \(2\) is \(o_*(\sigma)\), by \(2<u\) and the three weights.
So \(s\) is the signed third contribution divided by \(uh_1S_*'(v)\), by \eqref{eq:sv-vel}, and the same estimates apply to the fixed-argument variations of \(S\) at \(z\) and \(y\).
The full critical kick at \(z\) and the half kick at \(y\) in \eqref{eq:sv-vel} give the formula for \(\mathcal W_1\).

For the second-order terms, take a line in the coordinates \((x,P,Y)\) with coefficients \(O_*(1)\).
Let \(m\prec1\) bound the first-order sizes of \(P,\delta,B,\sigma\) up to powers of \(H\), and put \(M=\max(m,\nu)\).
The first-order logarithmic motions at the four sites are \(O_*(M)\).
Every normalized second-order right side of the three smaller equations is a first Euler derivative times such a motion.
At \(z\), let \(V\) be the logarithmic shift of the actual third critical point.
Its first-order shift relative to \(U\) is \(\alpha Z_1\), by Lemma~\ref{le:inverse-node}, and the centered critical value contributes exactly
\begin{equation}\label{eq:sv-3}
 Z_1V-\frac{(V-U)^2}{2\alpha}=UZ_1+\tfrac12\alpha Z_1^2
\end{equation}
in degree two.
The other two coordinates are linear exactly.
So the same inverse bounds the second-order amplitudes by \(O_*(M)\) in the scaled basis, and on these amplitudes \(P\) and \(Y\) vanish.
The sine subtraction applied to them gives
\begin{equation}\label{eq:sv-4}
 \mathcal F_2=\Im\big(UZ_1+\tfrac12\alpha Z_1^2\big)+O_*\big((|B|+|\delta|^3)M\big).
\end{equation}
For a polynomially bounded line with a first moment of order one, \eqref{eq:sv-4} holds with \(M=1\).

For the fourth angle on lines with \(m\prec1\),
\begin{equation}\label{eq:sv-5}
 \mathcal W_2=\Im\big\{C_*\bar\alpha^2\,\overline{Z_1}\,Y+\gamma\bar\alpha\,nxY\big\}+o_*(M)+O_*(\sigma).
\end{equation}
Indeed, by Lemma~\ref{le:inverse-node} the second logarithmic displacement of the third critical point contains \((D^2E(z)/J_z)_1(U+\alpha Z_1)\), whose first factor is \(\alpha Y+O_*(|B|+|\delta|)\).
The direct second-amplitude derivative at \(z\) is \(O_*((|B|+|\delta|^3)M)\), by the two moment coordinates.
The second baseline motion is \(O_*(\sigma)\), from the linear response on the second amplitudes and the squared earlier-chart norm.
The local stationary and spatial inverse remainders are \(O_*(M^2)+o_*(M)\).
Inverting \(S\) at \(y\) gives the first term after reflection.
In the fourth logarithmic curvature the relative first variation is \(-\bar\alpha Y+o_*(1)\), by the chain rule in \(F_3^{\rm ref}\circ S\), and inverting this curvature in the half kick gives the second term, with its sign.
All other direct terms are \(O_*(\nu M)\), by Lemma~\ref{le:inverse-node}.
For the baseline bounds, the norm on \(\mathbb D_5\) of a scaled first direction is \(O_*(d_3(5/R)^{e_3})\), and its square is \(o_*(\sigma)\) since \(25/(uR)<1\).
So the analytic bounds of Step~3 of the proof of Theorem~\ref{th:inverse-third} apply to the quadratic variations of the inner charts and of \(S\), while the linear variations on the second amplitudes use \eqref{eq:C1b}, \eqref{eq:N6} and the scaled weights.
In the computation of \eqref{eq:sv-5} with a first moment of order one the terms quadratic in the first displacements must be kept.
On the plane of the first case below they contribute only multiples of \(P^2\), modulo \(o_*(1)\).

\emph{Step 4: comparing the two quadratics.}
By \eqref{eq:sv-lin} the norm of \(\mathcal F_1\) is comparable to \(\max(|\delta|,|B|)\), which is nonzero.

\emph{First case: \(|\delta|\preceq|B|\).}
On \(\ker\mathcal F_1\) use \(P,Y\) as coordinates, so that \(x=O_*(1)P+o_*(1)Y\).
Then \(\mathcal W_1=0\) there forces \(k\prec1\).
So \(b\) and \(\Im(C_*\bar\alpha^2)\) stay away from zero, since \(C_*\bar\alpha\) approaches the real axis with modulus above \(0.58\) and \(\Im C_*\ne0\).
On this plane
\[
 \mathcal F_2=\tfrac12bP^2+o_*(1),\qquad\mathcal W_2=\Im(C_*\bar\alpha^2)PY+c'P^2+o_*(1),\quad c'=O_*(1).
\]
The minor of the coefficients of \(P^2\) and \(PY\) contradicts \eqref{eq:sv-W1}.

\emph{Second case: \(|B|\prec|\delta|\).}
Put \(p_0=B/\delta\prec1\), signed and possibly zero, and use \(x,Y\) as coordinates on \(\ker\mathcal F_1\).
There
\begin{equation}\label{eq:sv-6}
 P=-p_0x+o_*(p_0)+O_*(\delta^2),\qquad f\delta=k+o_*(1),
\end{equation}
the latter by the coefficients of \(P\) in \eqref{eq:sv-lin}.
Let \(m_0=\nu\) if \(h\ne0\) and \(m_0=\sigma\) otherwise.
The coefficient \(c_0=hn+\Im(C_*\overline{L_*})s\) satisfies \(|c_0|\asymp m_0\), by \eqref{eq:sv-phys}.
The linear part of \(\mathcal W\) on \(\ker\mathcal F_1\) becomes
\begin{equation}\label{eq:sv-7}
 0=(c_0-kp_0)x-l\delta Y+o_*\big(\max(m_0,|kp_0|,|\delta|)\big).
\end{equation}

Suppose \(|p_0|\preceq|\delta|\).
Then \(m_0\preceq|\delta|\) and \(l\prec1\) by \eqref{eq:sv-7}, so \(k\) and \(b\) stay away from zero, since \(\Re C_*\ne0\).
By \eqref{eq:sv-4}, \(\mathcal F_2=O_*(\delta^2)\).
If \(|\delta|\prec\nu\), then \(h=0\), and the term \(-\Re(\gamma)b\,nxY\) of \eqref{eq:sv-5} dominates all others, since \(\sigma\prec\nu\).
This contradicts \eqref{eq:sv-W1} and \eqref{eq:sv-6}.
So \(\nu\preceq|\delta|\), and therefore \(\sigma\prec|\delta|\).
On \(x=0\) we have \(Z_1=i\delta Y+o_*(\delta)\).
The coefficients of \(Y^2\) in \eqref{eq:sv-4} and \eqref{eq:sv-5} are \(-b\delta^2/2+o_*(\delta^2)\) and \(-(al+bk)\delta+o_*(\delta)\).
Subtracting \(f\mathcal F_2\) leaves \(-bk\delta/2+o_*(\delta)\), a contradiction.

Suppose \(|\delta|\prec|p_0|\).
Then \(m_0\asymp|kp_0|\).
Indeed, if \(k\asymp1\) this follows from the coefficient of \(x\) in \eqref{eq:sv-7}.
If \(k\prec1\), then \(l\) stays away from zero, so the coefficient of \(Y\) first gives \(|\delta|\prec\max(m_0,|kp_0|)\) and then the same conclusion.
We have \(B\ne0\).
If \(h=0\), then
\begin{equation}\label{eq:sv-8}
 |\delta p_0|\succ\sigma\nu,\qquad|kp_0|\asymp\sigma,\qquad|\delta|\succ|k|\nu,
\end{equation}
by \(B\succ\sigma\nu\).
In particular \(k\asymp1\) is impossible when \(h=0\), since then \(|p_0|\asymp\sigma\prec\nu\).
If \(k\prec1\), then \(\nu\prec|p_0|\).
For \(h\ne0\) this is \(m_0\asymp|kp_0|\).
For \(h=0\) use \(|\delta|\prec\sigma\), which the coefficient of \(Y\) in \eqref{eq:sv-7} gives, together with \eqref{eq:sv-8}.
The comparison of the first case now applies with \(P\) replaced by \(-p_0x\).
Explicitly, \eqref{eq:sv-4} divided by \(p_0^2\) gives \(bx^2/2+o_*(1)\), and \eqref{eq:sv-5} divided by \(p_0\) gives \(-\Im(C_*\bar\alpha^2)xY+o_*(1)\), and their minor is nonzero.

It remains that \(k\asymp1\), \(h\ne0\) and \(|p_0|\asymp\nu\).
Then \(\sigma\prec|\delta|\), since \(|\delta|=|B|/|p_0|\succ\sigma\nu/\nu\).
By \eqref{eq:sv-W1}, \eqref{eq:sv-5} and \eqref{eq:sv-6}, \(\mathcal F_2=O_*(|\delta p_0|)\) on the plane.
Its coefficient of \(x^2\) in \eqref{eq:sv-4} forces \(|bp_0|\preceq|\delta|\), since \(\Re Z_1=P\), \([x]P=-p_0+o_*(p_0)\), \(\Im Z_1=\delta Y+o_*(\delta)\), and the error in \eqref{eq:sv-4} is \(o_*(|\delta p_0|)\).
So \(b\prec1\), and \(a\) stays away from zero.
The mixed coefficient of \(\mathcal F_2\) is now \(-ap_0\delta+o_*(|\delta p_0|)\).
The possible term \(b[x]P[Y]P\) is negligible by the bound just obtained and \([Y]P=o_*(p_0)\).
In \eqref{eq:sv-5} the mixed coefficient is
\[
 -(ak-bl)p_0+(ah-b\Re\gamma)n+o_*(p_0)=o_*(p_0),
\]
by \eqref{eq:sv-7}.
But \(f\) times the mixed coefficient of \(\mathcal F_2\) is \(-akp_0+o_*(p_0)\).
This contradiction excludes the angular branch, and completes the case of an irrational third angle.

\emph{Step 5: a rational third angle and an irrational fourth angle.}
If \(\theta_3/\pi\) is rational, Corollary~\ref{co:inverse-fraction} shows that the last four powers have one color at \(z\), and each of the last three gaps is a multiple of the denominator of \(\theta_3/\pi\), so exceeds \(10^5\).
Rotate the rows at \(z\) to \(Z,Z'\), with \(Z'\) zero on those four columns.
Some entry of \(Z'\) is nonzero, by Theorem~\ref{th:inverse-third}.
Suppose \(\theta_4/\pi\) is irrational.
Pass to a rank-loss ray as in the proof of Proposition~\ref{pr:inverse-upper-rank}, with slopes strictly increasing through column five and nondecreasing afterwards.
Bounded final gaps are kept fixed after passing to a subsequence, and unbounded ones are made strictly increasing.
Pass to a multiple that fixes the phases at \(z\) and the signs.
Let \(J\subset\{5,6,7\}\) be the last block of equal slopes.
Among the first three columns choose the first \(i\) for which the row supported at \(i\) alone is not a multiple of \(Z'\) on the first three columns.
An earlier column cannot be used for a fourth row in a nonzero term, because \(Z'\) would then vanish on the remaining columns.

Expand the six-row minors along the two rows at \(y\).
The largest surviving frequency is \((\lambda_7-\lambda_i)\theta_4\), which uses the row \(\bar y\) on the column \(i\) and the row \(y\) on \(J\).
As in the proof of Proposition~\ref{pr:inverse-upper-rank}, the sum of these terms vanishes identically.
So the matrix with the rows \(v,u,Z,Z'\), the row \(y\) restricted to \(J\) and padded by zeros, and the row supported at \(i\), has rank at most five along the ray.
The rows at \(v,u,Z\) are independent on the columns \(5,6,7\), and on \(4,5,6\), by the sorted product and the logarithmic gaps above \(0.013\) between their radii, also when the last gaps stay fixed.
Since \(Z'\) and the row at \(i\) are independent and supported on the first three columns, the restricted row at \(y\) lies on the columns four to seven in the span of \(v,u,Z\), along the whole ray.
If \(|J|=1\), independence on \(4,5,6\) contradicts this.
If \(|J|=2\), annihilating the columns \(4,5\) leaves a complex multiple of one real coefficient vector, whereas the two values at \(y\) on \(J\) have different phases modulo \(\pi\).
If \(|J|=3\), the exponents of \(5,6,7\) increase at the same rate \(\lambda_7\).
The unique coefficients expressing the restricted row at \(y\) on these columns in the basis \(v,u,Z\) are the initial coefficients multiplied at the ray index \(k\) by \((y/v)^{k\lambda_7}\), \((y/u)^{k\lambda_7}\) and \((y/R)^{k\lambda_7}\).
On column four their sum, with the row entries, can vanish identically only if every initial coefficient vanishes, since the three resulting bases have distinct moduli because \(\lambda_4<\lambda_7\).
So \(\theta_4/\pi\) is rational.

\emph{Step 6: both angles rational.}
Keep the rows \(Z,Z'\), and rotate the rows at \(y\) to \(Y,Y'\) with \(Y'_4=0\).
By Corollary~\ref{co:inverse-fraction}, \(|\sin((e_4-e_3)\theta_4)|\prec1\), since \(e_3-e_2\) and \(\min(e_4-e_3,e_5-e_4)\) are at least \(g_*\) and \(g_*/\log(2H)\to\infty\), so that both terms of its bound are \(\prec1\).
Moreover a nonzero sine at a rational angle has a fixed lower bound, so \(Y'_3=0\) as well.
All phases, signs and rotations are fixed after passing to a subsequence.
Eliminate the rows \(v,u,Z'\) with the first three columns.
Their determinant is nonzero for large indices, by the sorted assignment with the last nonzero entry of \(Z'\) assigned to \(Z'\).
On the other four columns divide by the signed entries \(Z_i=\pm R^{e_i}\) before the correction.
Put \(A_i=\varrho^{e_i}\), and write the uncorrected fourth rows in these units as \(A_i(a_i,b_i)\) with \(a_i^2+b_i^2=1\).
The corrected third row is \(1+\eta_i\) and the corrected fourth rows are \(A_ia_i+P_i\) and \(A_ib_i+Q_i\), with
\begin{equation}\label{eq:sv-11}
 |\eta_i|\le C(u/R)^{e_i-e_3},\qquad|P_i|+|Q_i|\le CA_i(u/r)^{e_i-e_3}.
\end{equation}
Indeed, in solving for a row of radius \(\varsigma=R\) or \(r\) on the first three columns, expand numerator and denominator along \(Z'\).
For each index used there, the two-row determinant of \(v,u\) on the other two indices \(l<m\) has size comparable to \(|v|^{e_l}u^{e_m}\).
Replacing either of its rows, of radius \(r_0\), by the incoming row costs at most \(C(\varsigma/r_0)^{e_3}\) relatively, and only the corrections from \(v,u\) contribute on the last four columns.
Moreover either \(Q_i=0\) for all \(i\), or
\begin{equation}\label{eq:sv-12}
 Q_4\ne0,\qquad|Q_i/Q_4|\le C(u/R)^{e_i-e_4}\quad(i>4).
\end{equation}
If \(Y'\) and \(Z'\) are proportional on the first three columns, all \(Q_i\) vanish.
Otherwise the cofactors for the two real corrections use \(Y',Z'\) on two of the first three indices and a singleton at the remaining one.
If \(Z'_3\ne0\), the dominant assignment puts \(Z'\) at three and \(Y'\) at its last nonzero index, since \(Y'_3=0\).
If \(Z'_3=0\), the two rows use the columns one and two, and the singleton is at three.
In either case the ratio of the absolute coefficients of \(v\) and \(u\) is at most \(C(u/|v|)^{e_3}\), so the contribution of \(u\) dominates from column four on.

Rank loss means that the four points \(\big((A_ia_i+P_i)/(1+\eta_i),(A_ib_i+Q_i)/(1+\eta_i)\big)\), \(4\le i\le7\), lie on an affine line.
Since \(b_4=0\) and \(A_5/A_4\to0\), the slope \(\lambda\) of this line is \(o(1)\), by the columns four and five.
If \(b_5\ne0\), the last three ordinates agree up to \(o(A_5)\).
Then both last gaps are bounded, and we may fix them.
The three uncorrected ordinates then agree exactly, since their ratios to \(A_5\) are fixed.
This contradicts Lemma~\ref{le:inverse-cyclotomic-sine} with \(j=e_i-e_4\).

So \(b_5=0\).
If all \(Q_i\) vanish, the line is horizontal at zero, so \(b_6=b_7=0\).
Otherwise \eqref{eq:sv-11} and \eqref{eq:sv-12} give \(|\lambda|\sim|Q_4|/A_4\) and \(Y_i^*=A_ib_i/(1+\eta_i)+o(|\lambda|A_i)\) for \(i=5,6,7\), where \(Y_i^*\) is the ordinate.
The intercept is \(-\lambda X_5^*+o(|\lambda|A_5)\), with abscissa \(|X_5^*|\sim A_5\).
Since \(A_6/A_5<0.945^{100000}\), both \(|A_6b_6|\) and \(|A_7b_7|\) are comparable to \(|\lambda|A_5\) and nonzero.
So \(e_6-e_5\to\infty\) while \(e_7-e_6\) stays bounded, by the fixed phases, and we may fix the last gap.
Subtracting the last two line equations gives \(A_6b_6=A_7b_7\) exactly, by the fixed ratio and \(A_6/A_5\to0\).
Since \(|A_ib_i|\asymp|\lambda|A_5\) and \(b_6\) is fixed and nonzero, \(|\eta_i|=o(|\lambda|)\) at \(i=6,7\), by \eqref{eq:sv-11} and \(u/R<\varrho\).
The difference of the corrected ordinates is therefore \(o(|\lambda|A_6)\), while the abscissas differ by at least \(A_6/2\), because the uncorrected points have equal ordinates and moduli \(A_6,A_7\), and the corrections are \(o(A_6)\).
This is impossible.
So all \(b_i\) and all \(Q_i\) vanish: \(Y'\) is zero on the last four columns, and on the first three it is a multiple of \(Z'\).

If \(Y'\) vanishes identically, the support is aligned at \(y\).
For the derivative branch use \eqref{eq:sv-Aki} with \(\delta=0\) and the fixed denominator of \(\theta_3/\pi\): there is a noncongruent column since \(Z'\ne0\), and the last two gaps exceed \(10^5\), which still contradicts the final comparison of Step~2, since \(20(1+g')^2(0.945)^{g'}<1\) for \(g'>10^5\).
The angular branch is excluded by the first case of Step~4, which uses only \(\mathcal F_1=Bx+o_*(B)\) and the first four gaps.
Otherwise the two imaginary rows are supported on one common column, which is the first or the second, since \(Y'_3=0\).
Indeed on two columns the ratio of their entries would change in modulus by an unbounded factor, by \(R/r>1\), the fixed sines and the first gaps.
The other six powers are aligned at both sites, and Theorem~\ref{th:inverse-aligned-six} excludes the support.
This completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{th:inverse-four-count}}\label{su:Bcount}

The fourth angular row contains the fixed-argument variation of the profile, which is not an exponential polynomial in the exponent.
It is handled by the following sampling lemma, whose point is that the coefficients at the largest radius may be arbitrary, while the transported kick from the first real site supplies a fixed nonzero slope at a smaller radius.
For frequency-sensitive zero counts on squares and for norming inequalities on finite real sets, see Tijdeman \cite{Tijdeman1971} and Friedland and Yomdin \cite{FriedlandYomdin}.
Here the samples have geometrically separated radii or satisfy a relative exponential decrease condition, and the required count is uniform in their phases.
For a polylogarithmic bound for exact common complex zeros of fixed coprime exponential polynomials, compare Yao \cite{YaoCommonZeros2026}.
Lemma~\ref{le:inverse-sparse-sampling} applies to integer samples of a single sum with a relative error.

\begin{lemma}\label{le:inverse-sparse-sampling}
Fix \(0<\tau<1\) and \(K\ge1\).
For arbitrary complex coefficients and \(|\zeta|=1\) put \(L(n)=a+bn+(c+dn)\zeta^n\).
If \(L\) is nonzero on \(\mathcal S\subset\{1,\ldots,H\}\) and \(|L(m)|\le H^K\tau^{m-n}|L(n)|\) for \(n<m\) in \(\mathcal S\), then \(|\mathcal S|=O_{\tau,K}((1+\log H)^{14})\).
Consequently, for distinct fixed radii \(\lambda_i>2\) and
\[
 U_i(n)=(a_i+b_in)e^{in\theta_i}+(c_i+d_in)e^{-in\theta_i},
\]
the number of zeros of \(\sum_i\lambda_i^nU_i(n)+\mathcal E(n)\) in \([1,H]\) at which the largest summand has positive modulus and \(|\mathcal E(n)|\) is at most half that modulus is \(O((1+\log H)^{28})\), uniformly in the coefficients and phases.
\end{lemma}

\begin{proof}
\emph{Nested points.}
Let \(D_0=\lceil C_0\log(2H)\rceil\), with \(C_0\) large depending only on \(\tau,K\).
A configuration of order \(j\) consists of four terminal points and \(j\) successively earlier points, each separated from all points chosen before it by at least \(D_0\) times one plus their diameter.
Let \(F_j(M)\) be the largest size of a subset of an interval of \(M\) integers with no configuration of order \(j\).
Then \(F_0\le3\).
For \(M\ge8D_0\), let \(x\) be the smallest point of such a subset, and split the integers of \([x,x+M)\) into the first \(\lceil M/2\rceil\) of them and at most \(4D_0\) intervals, each containing at most \(\lfloor M/(4D_0)\rfloor\) consecutive integers, which cover the others.
The point \(x\) extends every configuration of order \(j-1\) inside one of the short intervals.
So \(F_j(M)\le F_j(\lceil M/2\rceil)+20D_0F_{j-1}(M)\), using that \(F_j\) is nondecreasing, and \(F_j(M)\le8D_0\) for \(M<8D_0\).
Iterating gives \(F_j(H)=O_j((D_0\log(2H))^j)\).
So if \(|\mathcal S|>C(1+\log H)^{14}\), it contains a configuration of order seven.
Let \(\mathcal S_0\) be its terminal four points and \(\mathcal S_t\) the set including the first \(t\) extensions, and let \(w_t\) be one plus the diameter of \(\mathcal S_t\).

\emph{Four-row polynomials.}
Subtract the smallest index of \(\mathcal S_7\) from all indices, which changes the coefficients but not the hypothesis.
For four indices \(n_1<\cdots<n_4\) form the determinant of the rows \((1,n_k,X^{n_k},n_kX^{n_k})\), and divide by \(X^{n_1+n_2}\).
Call the result \(P(X)\).
At \(X=\zeta\) the division does not change the modulus.
Expanding along the last two columns, \(P\) has at most six terms, each a signed product of two differences of indices times a power of \(X\).
For a group in \(\mathcal S_t\), \(P\) has degree at most \(2w_t\) and coefficient sum at most \(6H^2\).
The extreme powers occur only once, so \(P\ne0\) and \(P(0)\ne0\).
A polynomial with at most six terms has multiplicity at most five at a nonzero root, by applying the Euler derivatives and inverting the Vandermonde matrix of its exponents.
For four later points and one earlier point \(n\), the five rows have rank at most four, so the alternating sum of the five four-row cofactors times the values of \(L\) vanishes.
If the nearest of the four later points is at distance \(g'\) from \(n\), the hypothesis gives
\begin{equation}\label{eq:sv-23}
 |P_{\rm later}(\zeta)|\le4H^K\tau^{g'}\max|P_{\rm other}(\zeta)| ,
\end{equation}
where \(P_{\rm later}\) belongs to the four later points and \(P_{\rm other}\) runs over the other four cofactors.

\emph{Orders at one algebraic point.}
We may assume that \(\zeta\) is not a root of the finitely many nonzero integer polynomials above.
Indeed a small perturbation of \(\zeta\) on the unit circle, with the coefficients fixed, keeps the hypothesis on this finite set with an extra factor two, which we absorb by replacing \(K\) by \(K+1\).
Applying \eqref{eq:sv-23} to the last extension and the terminal four gives \(|P_0(\zeta)|\le24H^{K+2}\tau^{D_0w_6}\) for the polynomial \(P_0\) of the terminal four.
Some derivative of order at most five of \(P_0\) at \(\zeta\) has modulus at least \(H^{-C_1}\), with \(C_1\) absolute, by inverting the Vandermonde matrix of its at most six exponents, whose determinant is a nonzero integer.
If \(d_0\) is the distance from \(\zeta\) to the nearest root of \(P_0\), the product rule bounds the \(t\)-th derivative by \(|P_0(\zeta)|(2H)^td_0^{-t}\).
So \(P_0\) has a root \(\xi\ne0\), algebraic of degree at most \(2w_0\), with
\begin{equation}\label{eq:sv-24}
 0<|\zeta-\xi|\le\exp(-c_1D_0w_6),
\end{equation}
where \(c_1>0\) depends only on \(\tau\), after enlarging \(C_0\).

For a four-row polynomial \(P\) from \(\mathcal S_t\), \(t\le6\), let \(\iota=\operatorname{ord}_\xi P\le5\).
We claim that, with an absolute \(C_2\),
\begin{equation}\label{eq:sv-25}
 H^{-C_2w_t}|\zeta-\xi|^\iota\le|P(\zeta)|\le H^{C_2}|\zeta-\xi|^\iota .
\end{equation}
The primitive irreducible polynomial \(\mathcal M\) of \(\xi\) divides \(P_0\), so its Mahler measure is at most \(6H^2\), by multiplicativity and the bound by the coefficient sum.
Put \(Q=P^{(\iota)}/\iota!\), an integer polynomial with coefficient sum at most \(6H^2(2H)^5\) and \(Q(\xi)\ne0\).
The resultant of \(\mathcal M\) and \(Q\) is a nonzero integer, which gives \(1\le|Q(\xi)|\,\|Q\|_1^{\deg\mathcal M-1}\operatorname{Mahler}(\mathcal M)^{\deg Q}\).
So \(|Q(\xi)|\ge H^{-C_3w_t}\) with absolute \(C_3\).
All derivatives through order six of \(P\) between \(\xi\) and \(\zeta\) are bounded by a fixed power of \(H\), since \eqref{eq:sv-24} makes the arguments of modulus at most \(1+H^{-2}\).
Taylor's formula and \eqref{eq:sv-24} prove \eqref{eq:sv-25}, after enlarging \(C_0\) once more, which does not change \(C_2\) or \(C_3\).

For each \(\mathcal S_t\), \(0\le t\le6\), let \(o_t\) be the least order at \(\xi\) of its four-row polynomials.
We claim \(o_{t+1}<o_t\).
Otherwise apply \eqref{eq:sv-23} to a minimizing four in \(\mathcal S_t\) and the next earlier point.
The lower bound in \eqref{eq:sv-25} and the upper bounds for the other four cofactors give \(H^{-C_2w_t}\le4H^{K+C_2}\tau^{D_0w_t}\), which is false for the chosen \(C_0\).
Six strict decreases starting from \(o_0\le5\) are impossible.
This proves the first assertion.

\emph{Many radii.}
At a zero of the sum, the two largest summands have moduli within a factor twice the number of summands.
Split the zeros according to this pair, with \(\lambda_i>\lambda_j\).
For \(n<m\) in one part, comparing the two ratios gives either \(|U_i(m)|\le C(\lambda_j/\lambda_i)^{(m-n)/2}|U_i(n)|\) or \(|U_j(n)|\le C(\lambda_j/\lambda_i)^{(m-n)/2}|U_j(m)|\).
After splitting into a fixed number of progressions of large stride, one of the two holds with constant one and exponent \((m-n)/3\).
Each relation is then transitive in increasing order.
At each point record the maximal lengths of chains of the two types ending there.
These pairs of lengths are distinct, since any two points are related by one type.
Since \(|U_i(n)|=|L(n)|\) for \(L\) as above with \(\zeta=e^{-2i\theta_i}\), and the second type becomes the first after reversing \(n\mapsto H+1-n\), each length is \(O((1+\log H)^{14})\).
This proves the second assertion.
\end{proof}

The lemma does not control zeros at which all summands vanish at once.
For a nonzero real polynomial \((a+bn)\lambda^n\) there is at most one such index, and for a nonzero pair with constant coefficients at an irrational angle there is also at most one.
In the applications one of these is always available.

\begin{proof}[Proof of Theorem~\ref{th:inverse-four-count}]
\emph{The spacing test.}
A support failing the hypothesis of Theorem~\ref{th:inverse-log-spacing} is determined by the index of a short gap among the first four, its value, at most \(C\log(2H)\), and the other six exponents.
This gives \(O(H^6\log(2H))\).

\emph{Alignment at the fourth site.}
Partition each column into progressions that fix its residue modulo a period of \(\theta_4\) and its real signs.
Consider the two six-row matrices formed by the five primary rows \(v,u,y,z,\bar z\), with the rotated real value at \(y\), and one of the two fourth factors \(D_y\) or \(W_4\).
Interior requires one of them to have rank at most five.
Indeed, by Lemma~\ref{le:inverse-branches} and the implicit function theorem, each branch lies in a curve if its matrix has rank six, whatever the rank of the primary rows.
If the support is also aligned at the third site, Theorem~\ref{th:inverse-third} excludes it.
Choose a basis of \(t\le5\) columns of the deficient matrix, fix their exponents, and choose a nonzero real relation \(\ell\) annihilating them.
Every other column of a completion for which these columns remain a basis satisfies the same relation.
If the only terms of \(\ell\) are at \(z,\bar z\), the relation forces alignment at the third site, and there is no successful completion.
Otherwise we bound the number of zeros, uniformly over \(\ell\).
If \(\ell\) has no angular term, then \(\ell\) applied to the column of exponent \(e\) is, on each progression, a sum as in Lemma~\ref{le:inverse-sparse-sampling} with zero error and with a nonzero real singleton polynomial at \(v\), \(u\) or \(y\).
So there are \(O((1+\log H)^{28})\) zeros, with at most one simultaneous zero.
If \(\ell\) has a nonzero angular coefficient, normalize it to one.
By \eqref{eq:sv-vel} and \eqref{eq:N6} the expression becomes
\begin{equation}\label{eq:sv-21count}
 R^e\big\{(a+be)e^{ie\theta_3}+(c+de)e^{-ie\theta_3}\big\}+\sum_{\varsigma=r,u,|v|}(a_\varsigma+b_\varsigma e)\varsigma^e+O(2^e),
\end{equation}
where the slope at \(u\) is the fixed number \(b_u=\Im(C_*\overline{L_*})/(uh_1S_*'(v))\ne0\), independent of \(\ell\).
Except for at most one integer, \(|a_u+b_ue|\ge|b_u|/2\).
So for all \(e\) beyond a fixed bound, uniformly, the error is at most half the largest summand, and the lemma gives \(O((1+\log H)^{28})\) zeros.
This uses the nonzero transported kick from the real site, even where it is negligible against an individual oscillating term.
Each of the remaining \(7-t\) exponents therefore has \(O((1+\log H)^{28})\) choices.
Summing \(O(H^t(1+\log H)^{28(7-t)})\) over \(t\le5\) and the finitely many choices of matrices, bases and residues gives \(O(H^5(1+\log H)^{56})\).

\emph{No alignment.}
Suppose neither pair is aligned on the seven columns.
Interior requires rank loss, by Lemma~\ref{le:fullrank}.
Choose \(t\le5\) basis columns of the complex evaluation matrix with rows \(v,u,z,\bar z,y,\bar y\), and \(t\) independent rows on them.
For every other power require the vanishing of all \((t+1)\)-minors formed with that power and the basis.
In the \(t+1\) exponent variables this is a finite union of cosets, by the coset argument of the proof of Theorem~\ref{th:rankloss} applied to the smaller minors.
For a fixed basis tuple, each fiber in the last variable is empty, a single point, or an infinite progression.
Single-point fibers lie on affine graphs over the basis tuple, since the defining subgroup then projects injectively onto the basis coordinates.
So there are boundedly many isolated completions for each basis tuple.
On an infinite progression every linear relation on the basis holds on the added column.
By Vandermonde's identity along the progression, the relation vanishes separately on each group of nodes with equal power of the step.
The real nodes form single groups, so a real relation has no terms at the real sites, and at each active pair it is the rotated imaginary row annihilating the progression.
An active pair therefore has a rational angle.
If only one pair is active, that pair is aligned on all seven columns, since the basis spans the columns, which is excluded.
So both angles are rational, the relation uses both imaginary rows, and each column is aligned at both pairs or at neither.
If all further powers come from single-point fibers, the affine graphs give \(O(H^5)\).
Otherwise fix the two lines and all residues.
For a column off both lines, the ratio of its two imaginary entries is fixed by the relation, and since \(R/r>1\) it determines the exponent within its residue class.
So with at least three such columns the exponents of all of them differ from the first one by fixed constants, which gives at least two independent affine restrictions and \(O(H^5)\) supports.
With at most one such column, six powers are aligned at both sites, and Theorem~\ref{th:inverse-aligned-six} applies.
With two, Proposition~\ref{pr:inverse-aligned-five} bounds the extensions of the five aligned powers.
This gives \(O(H^5)\).

Together with Theorem~\ref{th:inverse-third} for alignment at the third site, the total is \(O(H^5(1+\log H)^{56})\).
\end{proof}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}